\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=26mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor,fancyhdr,booktabs}
\usepackage{hyperref}
\definecolor{ink}{HTML}{162F48}
\definecolor{teal}{HTML}{096B70}
\definecolor{slate}{HTML}{486174}
\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
 pdftitle={Exponential one-point functions on the sinh-Gordon cylinder: A comparison of the Gaussian field construction and the Lukyanov's integral},
 pdfdisplaydoctitle=true,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newtheorem{example}[theorem]{Example}
\newcommand{\papername}{Exponential one-point functions on the sinh-Gordon cylinder}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{\papername}{start}
\begin{center}
{\LARGE\bfseries Exponential one-point functions on the\\[3pt]
sinh-Gordon cylinder:}
\vspace{7pt}
{\LARGE\bfseries A comparison of the Gaussian field construction
and Lukyanov's integral\par}
\vspace{9pt}
{\small\scshape Dong Wang\footnote{School of Mathematical Sciences, University of Chinese Academy of Sciences. \\
E-mail: \url{wangdong@wangd-math.xyz}.} \quad\textperiodcentered\quad 16 December 2026}
\end{center}
\begin{abstract}
We study the one-point function of an exponential field in the
probabilistic sinh-Gordon model of Guillarmou, Gunaratnam and Vargas
at finite circumference. We give a sufficient criterion for its
identification with the normalized Fredholm determinant obtained
from Lukyanov's integral. The criterion uses a scalar boundary
problem on a strip. Its two asymptotic coefficients give a quotient
of determinants by a rank-one perturbation. A second evaluation,
by combining exponential fields at the two ends, leaves two local
constants. Comparing two circumferences eliminates both constants
and determines the finite-size dependence. A small-circumference
shift then fixes the absolute normalization. We give a proposed
verification using a Baxter operator with two local insertions.
We distinguish this step from the identification of the Hamiltonian
spectrum in the \emph{Integrable QFTs} manuscripts. The application
to the probabilistic model is conditional on the continuum estimates
specified below.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let $R$ be the circumference of an infinite cylinder. What information
about a local field is contained in the ground-state energy on this
cylinder? For the sinh-Gordon interaction
$\mu(e^{\beta\varphi}+e^{-\beta\varphi})$, differentiation in $\mu$
and field reversal give the expectation of $e^{\beta\varphi}$.
The same derivative gives no freedom to replace $\beta$ in the
observable by an independent parameter $a$. We study this additional
dependence on $a$.

The two descriptions of the observable have different starting
points. Guillarmou, Gunaratnam and Vargas (GGV) construct it from a
singular translate of a ground state on a space of distributions
\cite[Thm.~1.3]{GGV}. Lukyanov's proposal \cite{Luk} uses an
odd number of separated variables and a Baxter function determined
by the thermodynamic Bethe ansatz (TBA). Wang's asymptotic theorem
\cite[Thm.~2.1, Cor.~2.2 and \S10.1]{Wang} gives a determinant for
the limiting ratio of these integrals. The question is whether the
two prescriptions give the same expectation, with the same absolute
normalization.

We separate the dependence on $R$ from the absolute normalization.
Write $U_G(2a;R,\mu_\beta)$ for the GGV expectation in mass-one
units and $D_R(2a)$ for the determinant quotient defined below.
Our first objective, for any two circumferences $R,R_0>0$, is
\[
 \frac{U_G(2a;R,\mu_\beta)}{U_G(2a;R_0,\mu_\beta)}
   =\frac{D_R(2a)}{D_{R_0}(2a)}.
\]
Theorem~\ref{th:comparison} gives a sufficient criterion for this
identity. We propose to verify it by evaluating a Baxter matrix
element with an exponential field on each side. Both unknown
local constants cancel from the comparison. An ultraviolet
calculation then determines the remaining function of $a$.

\subsection{The two observables}
Use the integral parameter $b>1$ and the reciprocal subcritical
coupling $\beta=b^{-1}$. Put
\begin{equation}\label{eq:notation}
 k=\beta^2,\quad \gamma=2\beta,\quad Q=\beta+\beta^{-1},
 \quad \phi=\pi\beta/Q,\quad \alpha=2a,\quad r=R/(2\pi).
\end{equation}
We take $|\alpha|<Q$. The GGV field is $\varphi/2$ in the convention
of $e^{a\varphi}$. Real exponential fields are understood in the
circle-average normalization of \cite{GGV}. The unit-radius
Hamiltonian has normalized positive ground state $\psi_{\gamma,u}$
at strength $u$ per signed exponential. On a time slice write $c$
for the constant mode and $\xi$ for the mean-zero field of law
$\nu_0$ with covariance $-\log|e^{i\theta}-e^{i\theta'}|$. Then
\begin{align}
 U_G(\alpha;R,\mu)
 &=r^{\alpha^2/2}
 \int e^{\alpha c}
 \left|\psi_{\gamma,\mu r^{2+2k}}(c,\xi+f_\alpha)\right|^2
       \,dc\,d\nu_0(\xi),\label{eq:UG}\\
 f_\alpha(\theta)&=-\alpha\log|e^{i\theta}-1|.\notag
\end{align}
The translated vector in \eqref{eq:UG} uses the representative
defined by GGV. The logarithmic shift requires this specification.

We first take mass one. In the conventions of
\cite{FLZZ,Luk} the two constants and the proposed bulk factor are
\begin{align}
 c_\beta&=\frac{\Gamma(1/(2+2k))\Gamma(1+k/(2+2k))}
                   {4\sqrt{\pi}},&
 \mu_\beta&=-\frac{\Gamma(-k)}{\pi\Gamma(1+k)}c_\beta^{2+2k},
 \label{eq:mu}
\end{align}
\begin{align}
 \log g(\alpha)&=-\tfrac12\alpha^2\log c_\beta+
 \int_0^\infty\left[\frac{\alpha^2}{2}e^{-2t}-
 \frac{\sinh^2(\beta\alpha t)}
 {2\sinh(kt)\sinh t\cosh((1+k)t)}\right]\frac{dt}{t}.
 \label{eq:gfun}
\end{align}
Here $g(\alpha)=\mathcal G_{\alpha/2}$ is defined independently of the large-$R$ limit of \eqref{eq:UG}.

Define $L_R=\log(1+e^{-\epsilon_R})$ and the occupation
$n_R=(1+e^{\epsilon_R})^{-1}$ by
\begin{equation}\label{eq:TBA-main}
 \epsilon_R(t)=R\cosh t-(S_\phi*L_R)(t),\qquad
 S_\phi(t)=\frac{\sin\phi\cosh t}{\pi(\sinh^2t+\sin^2\phi)} .
\end{equation}
All convolutions in rapidity use Lebesgue measure. The bounded
correction to $R\cosh t$ is unique. For $\Delta=\pi\alpha/Q$ let
\begin{align}
 K_\alpha(t,s)
 &=\sqrt{n_R(t)n_R(s)}
 \left(\frac{e^{-i\Delta}}{2\pi\sin(\phi+i(t-s))}
       +\frac{e^{i\Delta}}{2\pi\sin(\phi-i(t-s))}\right),\notag\\
 D_R(\alpha)&=\frac{\det_{L^2(\R)}(I-K_\alpha)}
                    {\det_{L^2(\R)}(I-K_0)} .\label{eq:DR}
\end{align}
The identity under study is
\begin{equation}\label{eq:target}
 \boxed{\displaystyle U_G(2a;R,\mu_\beta)=\mathcal G_a\,D_R(2a),
               \qquad R>0,\quad |a|<Q/2.}
\end{equation}
Section~\ref{sec:reduction} relates \eqref{eq:DR} to Wang's
determinant. Section~\ref{sec:bridge-original} gives the original
cutoff and the rapidity convention. Formula~\eqref{eq:bridge-subU}
restores the mass.

\subsection{Relation to earlier work}\label{sec:overlap}
The formula for the observable has a long history. The proposals of
Lukyanov and Zamolodchikov and of Fateev, Lukyanov and the
Zamolodchikovs concern the bulk expectation
\cite{LZ,FLZZ}. LeClair and Mussardo \cite{LM} use thermal form
factors. Negro and Smirnov \cite[\S\S4--5]{NS} predict a shift
of the primary field and explicitly discuss its relation to
Lukyanov's multiple integral. See also \cite{Negro} and the
linear integral equation and density argument of Bertini, Piroli
and Calabrese \cite[Eqs.~(48)--(52)]{BPC}. Our question concerns
the derivation of these finite-size quantities for the specific
random field in \eqref{eq:UG}.

Three manuscripts in T.~S.~Gunaratnam's \emph{Integrable QFTs}
repository bear on this question. We cite the PDFs in the snapshot
specified in the bibliography. Their numbering refers to the
typeset versions. We use \cite{Cyl} for the cylinder manuscript,
\cite{Plane} for the plane manuscript and \cite{Toda} for the
affine Toda manuscript.

\paragraph{The cylinder spectrum.}
The overlap with \cite{Cyl} is substantial. In its notation
$b_{\rm cyl}=\beta$, $a_{\rm cyl}=\phi$, $L=R$ and
$r_{\rm cyl}=mR$. Take the empty tuple in \cite[Def.~1.4]{Cyl} and
set $Y=e^{-\epsilon_R}$ at $m=1$. Its equation (I) becomes
\eqref{eq:TBA-main}, with exactly the displayed convolution kernel.
Its Theorem~16.3 gives the same vacuum Baxter function.
Proposition~12.16, equation (75.1) and Theorems~144.1 and~173.3
there identify the vacuum energy and the full subcritical spectrum,
including multiplicities. For the lattice and spectral antecedents see
\cite{BT,BT2,Teschner}.
We claim no novelty for these spectral conclusions.

\begin{table}[ht]
\centering\small
\caption{Common ingredients and the additional information used here.
References in the middle column are to \cite{Cyl}.}
\label{tab:cross}
\begin{tabular}{@{}p{.245\linewidth}p{.292\linewidth}p{.408\linewidth}@{}}
\toprule
Question & Cylinder manuscript & Role in the present argument\\
\midrule
Fourier kernel and commutation
 & Def.~29.3, Thm.~29.10, \S\S38--42
 & Same rotated fields and contact term. We need estimates on matrix elements with point insertions.\\[4pt]
Scalar Baxter function
 & Thm.~16.3, Eq.~(16.1)
 & Its two shifted products give the occupation in the boundary equation.\\[4pt]
Physical eigenlines
 & Cor.~152.12, Remark~152.13, Thm.~152.15
 & Projective spectral identification leaves the inserted matrix elements to determine.\\[4pt]
Continuation
 & Thms.~144.1, 144.10
 & The uninserted heat trace controls energies. Our continuation also requires a trace with one singular insertion.\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The plane and affine Toda theories.}
The plane construction in \cite[Thms.~1.5, 26.6]{Plane} starts with
the same Gaussian slice space in Definition~3.1 and constructs local
conserved charges of odd spin. Its spin index is distinct from the
continuous parameter of the cylinder Baxter operator. For the
infinite-plane one-point function, \cite[Thm.~17.6, Example~17.11,
Thm.~17.18]{Toda} treats reflection, the rank-one candidate and a
conditional identification using global analytic assumptions.
See also \cite[Prop.~98.7 and Remark~98.8]{Toda}. Our normalization
argument compares cylinders of different circumference.

\paragraph{Scope of the contribution.}
The proposed contribution relative to those manuscripts is a way to
pass from a vacuum matrix element with \emph{two local insertions}
to the finite-circumference one-point function for a variable $a$.
The special case $a=\beta$ already follows from the spectral
identification and differentiation, as explained in
Section~\ref{sec:interaction-main}. The determinant formula and the
shift were predicted in earlier work. The issue here is to establish
their validity for the GGV field.

\paragraph{Status and organization.}
The comparison in Section~\ref{sec:criterion} is an implication
with explicit hypotheses. Sections~\ref{sec:dtwist}--\ref{sec:bridge-compare}
give the proposed verification of the finite-radius hypothesis.
Section~\ref{sec:circle-uv-ratio} addresses the ultraviolet normalization.
Section~\ref{sec:closure} combines them and separates the further
continuation in $\beta$. We supply the continuum arguments in the
appendices so that the dependence on operator bounds, singular
limits and analyticity can be checked independently. In particular,
the application of the criterion to GGV remains a proposed proof
pending verification of those arguments. The comparison with the
repository concerns the scope of its claims and methods, without
an independent certification of its proofs.

\clearpage
\markboth{Contents}{}
\begingroup
\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2em}}
\makeatother
\tableofcontents
\endgroup
\clearpage
\section{A comparison theorem for local insertions}\label{sec:criterion}

Write $I_\beta=(-Q,Q)$. In this section
$U_R$ is any positive function on $I_\beta$ with $U_R(0)=1$.
The finite-radius hypothesis \textup{(M)} below uses the
occupation $n_R$ in a linear boundary problem. The determinant
quotient will follow from that problem. A separate comparison of
ultraviolet limits enters only in the absolute normalization.

\subsection{The strip problem}
Let $0<\beta<1$, $\beta/2<C<\min(\beta,1/(2\beta))$ and
\[
 \delta=\pi/2,\qquad \sigma=\delta-\phi,\qquad
 \nu=\pi(C+\beta)/Q,\qquad c=\beta C.
\]
For fixed $R,C$, consider a function $u$ holomorphic on
$|\Im t|<\delta$, continuous up to both edges, satisfying
\begin{align}
 u(x+i\delta)+u(x-i\delta)&=n_R(x)H(x),\label{eq:bridge-seam}\\
 H(x)&=e^{i\nu}u(x+i\sigma)+e^{-i\nu}u(x-i\sigma),\qquad x\in\R.\notag
\end{align}
Assume, uniformly for $|y|\le\delta$, that
\begin{equation}\label{eq:ugrowth}
 |u(x+iy)|\le M\exp((1-c)x+\eta|x|),\qquad 0\le\eta<1-c.
\end{equation}
The parameter $\eta$ may depend on $C$. For a nonzero solution
the conclusion below forces $\eta\ge c$.

\begin{lemma}[The two asymptotic coefficients]\label{lem:boundary}
The limits $a_\pm=\lim_{x\to\pm\infty} e^{-x}u(x)$ exist. They obey
\begin{equation}\label{eq:end-ratio}
 a_-=a_+\frac{D_R(C-\beta)}{D_R(C+\beta)} .
\end{equation}
If one coefficient is zero, $u$ vanishes identically.
\end{lemma}

\begin{proof}
Set $K(t)=(2\pi\cosh t)^{-1}$. The function $n_R H$ is Schwartz,
by Cauchy estimates on the interior lines and the decay of the
occupation and its derivatives. Since
$\widehat K(\xi)=1/(2\cosh(\pi\xi/2))$, the two boundary values
of $K*(n_RH)$ sum to $n_RH$. Fourier inversion gives continuous
boundary values and decay at both ends uniformly up to the edges.
For the uniformity, the Fourier integrands at heights
$y\in[-\delta,\delta]$ form a compact subset of $L^1$ by dominated
convergence.

Subtract this convolution from $u$. Opposite boundary values allow
the difference to extend by gluing to an entire
$i\pi$-antiperiodic function. It tends to zero at the left end
and grows like $O(e^{(1-c+\eta)x})$ at the right, with
$1-c+\eta<2$. Its Laurent expansion in $e^t$ therefore has at most
the term $a_+e^t$. Thus
\begin{equation}\label{eq:bridge-ures}
 u(t)=a_+e^t+\int_\R K(t-s)n_R(s)H(s)\,ds .
\end{equation}
In particular $e^{-x}u(x)\to a_+$ at the right end.

Write $P_\pm$ for convolution with $K(\cdot\pm i\sigma)$.
Taking the two interior shifts in \eqref{eq:bridge-ures} gives
\[
 H=-2a_+\sin(\pi C/Q)e^t+
       (e^{i\nu}P_++e^{-i\nu}P_-)(n_RH),
\]
because $2\cos(\nu+\sigma)=-2\sin(\pi C/Q)$. The forcing term
has the same sign as the rank-one shift at $-C-\beta$.
The solution in the class $\sqrt{n_R}\,H\in L^2$ is unique by the
norm bound in Section~\ref{sec:reduction}, whence
$H=-2a_+\sin(\pi C/Q)h_{-C-\beta}$ with $h$ as in
Proposition~\ref{prop:de-shift}. In particular $a_+=0$ implies
$H=u=0$.

For $x\to-\infty$, $e^{-x}K(x-s)\to e^{-s}/\pi$, with the same
expression as a majorant. Thus
\[
 a_-=a_+\left(1-\frac{2\sin(\pi C/Q)}{\pi}
                \int_\R e^{-s}n_R(s)h_{-C-\beta}(s)\,ds\right).
\]
Equation~\eqref{eq:de-shift} and evenness of $D_R$ give
\eqref{eq:end-ratio}. The determinant is strictly positive for real
insertions, which proves the last assertion.
\end{proof}

\subsection{Comparison at two circumferences}
We use the following three hypotheses at fixed $\beta$.
\begin{enumerate}
\item[\textup{(R)}] \emph{Reflection.}
$U_R/g$ extends to a positive real-analytic $2Q$-periodic
function on $\R$ for each $R>0$.
\item[\textup{(M)}] \emph{Matrix element with two insertions.}
Choose a nonempty open interval $I$ in the range of $C$ above.
For each $C\in I$ and $R>0$ suppose there exists a nonzero
solution of \eqref{eq:bridge-seam}--\eqref{eq:ugrowth} with
\begin{equation}\label{eq:local-data}
 a_\pm(R,C)=s_R(C)A_\pm(C)U_R(C\pm\beta).
\end{equation}
The factor $s_R(C)$ is common to both signs. The factors
$A_\pm(C)$ are independent of $R$.
\item[\textup{(U)}] \emph{Ultraviolet normalization.}
On a nonempty open subinterval of $(0,Q-2\beta)$ the limits
\begin{align}
 &\lim_{R\downarrow0}R^{2-2\beta\alpha}
       \frac{U_R(\alpha+2\beta)g(\alpha)}
            {U_R(\alpha)g(\alpha+2\beta)},\qquad
 \lim_{R\downarrow0}R^{2-2\beta\alpha}
       \frac{D_R(\alpha+2\beta)}{D_R(\alpha)}
 \label{eq:UVinput}
\end{align}
exist, are finite and positive, and coincide.
\end{enumerate}

\begin{theorem}[Finite-size dependence and absolute normalization]
\label{th:comparison}
Suppose $\beta^2$ is irrational.
Under \textup{(R)} and \textup{(M)}, for every $R,R_0>0$ and
$\alpha\in I_\beta$,
\begin{equation}\label{eq:twoR-main}
 \boxed{\displaystyle
 \frac{U_R(\alpha)}{U_{R_0}(\alpha)}
       =\frac{D_R(\alpha)}{D_{R_0}(\alpha)} .}
\end{equation}
If \textup{(U)} also holds, then
\begin{equation}\label{eq:main-conclusion}
 U_R(\alpha)=g(\alpha)D_R(\alpha).
\end{equation}
Each conclusion extends to rational $\beta^2$ by continuity if
the corresponding hypotheses hold for a dense set of irrational
$\beta^2$ in a coupling interval and $U_R(\alpha)$ varies
continuously there at each admissible insertion.
\end{theorem}

\begin{proof}
Define $F_R=U_R/(gD_R)$. Reflection and the determinant symmetries
make $F_R$ positive, real analytic and $2Q$-periodic on $\R$,
with $F_R(0)=1$. On the interval $\alpha=C-\beta$, $C\in I$,
Lemma~\ref{lem:boundary} and \eqref{eq:local-data} give
\begin{equation}\label{eq:shift-cancel}
 S_R(\alpha):=\frac{F_R(\alpha+2\beta)}{F_R(\alpha)}
   =\frac{A_-(C)}{A_+(C)}\frac{g(C-\beta)}{g(C+\beta)} .
\end{equation}
All factors divided out are nonzero by the lemma and positivity.
The right side is independent of $R$. Hence for every $R,R_0$,
$S_R=S_{R_0}$ on $\R$ by the identity theorem. In particular
$F_R/F_{R_0}$ has periods $2\beta$ and $2Q$. Since
$\beta/Q=\beta^2/(1+\beta^2)$ is irrational, their integer
span is dense. Continuity and the value at zero prove
\eqref{eq:twoR-main}.

For the absolute normalization, keep $R_0$ fixed. On the interval
in \textup{(U)}, $S_{R_0}=\lim_{R\downarrow0}S_R=1$.
Analyticity of $S_{R_0}$ gives this equality everywhere. Thus
$F_{R_0}$ itself has both periods, so it is identically one.
The interval used in \textup{(M)} gives \emph{negative} $\alpha$,
whereas \textup{(U)} uses \emph{positive} $\alpha$. We have
continued the equality between finite-radius functions before
taking a limit. No analyticity of the limiting coefficients
$A_\pm$ or of the limit in \textup{(U)} is required.

For the last statement, the TBA contraction and a trace-norm
factorization of $K_\alpha$ give continuity of $D_R$ as detailed
in Section~\ref{sec:bridge-subcritical}. Dominated convergence
applies to \eqref{eq:gfun} locally on the admissible domain.
The claims now pass to the limit at every fixed admissible
$\alpha$.
\end{proof}

\begin{example}[Information left undetermined by the spectrum]
For any $\lambda\in\R$, multiply $g(\alpha)D_R(\alpha)$ by
\[
 \exp\!\left\{\lambda R e^{-R}
   \big(1-\cos(\pi\alpha/Q)\big)
   \big(\cos(\pi\alpha/Q)-\cos(2\pi\beta/Q)\big)\right\}.
\]
This factor is positive, even and $2Q$-periodic. It is one at $0$
and at $\pm2\beta$, and tends to one at both limits of the
circumference. It preserves \textup{(R)}, \textup{(U)} and the
interaction value fixed by the energy. For $\lambda\ne0$ it changes
the quotient \eqref{eq:twoR-main} at generic insertions and radii.
This is an example of scalar functions, with no assertion that
they are correlation functions of any field theory.
\end{example}

\section{From the Lukyanov determinant to an occupation kernel}\label{sec:reduction}

We first establish a deterministic result. It uses the physical TBA solution
and no statement about the GGV measure. This distinction matters because the
large-$N$ theorem fixes a ratio of integrals and leaves the identification
with the Euclidean field theory open.

\subsection{The two operators}
Use the Fourier convention $\widehat f(\xi)=\int_{\R}e^{-i\xi t}f(t)\,dt$.
For $0<\psi<\pi$, set
\[
 q_\psi(t)=\frac{1}{2\pi\sin(\psi+it)},\qquad
 \widehat q_\psi(\xi)=\frac{e^{\psi\xi}}{1+e^{\pi\xi}} .
\]
The transform follows by shifting the contour from $\psi=\pi/2$.
Write $P_+,P_-$ for convolution with $q_\phi,q_{\pi-\phi}$, respectively.
Then $S=P_++P_-$ has the real nonnegative kernel
\[
 S_\phi(t)=\frac{\sin\phi\cosh t}{\pi(\sinh^2t+\sin^2\phi)},\qquad
 \int_\R S_\phi(t)\,dt=1.
\]
In mass-one units put
\begin{equation}\label{eq:TBA}
 \varepsilon=R\cosh-G,\quad G=SL,\quad
 L=\log(1+e^{-\varepsilon}),\quad n=\frac1{1+e^\varepsilon}=1-e^{-L}.
\end{equation}
The standard contraction argument is given in \cite[\S5]{FKS} and
\cite[App.~B]{Wang}. The map $G\mapsto S\log(1+e^{G-R\cosh})$ maps the order interval
$[0,-\log(1-e^{-R})]$ into itself with contraction constant at most $e^{-R}$.
This gives an even solution with $\|n\|_\infty\le e^{-R}$. Differentiating the
convolution shows that $L,n$ are smooth and decay faster than exponentially,
with all their derivatives. The same estimates hold locally uniformly in
$R>0$, $0<\phi\le\pi/2$.

The amplitude in the physical specialization of Wang \cite{Wang}, Eq.~(2.7)
and Appendix~B, can be written as
\begin{align}
 A(t)&=\exp\left(iR\sinh(t+i\phi/2)
     +\frac1{\pi i}\int_{\R}\tanh(t-s+i\phi/2)(G-L)(s)\,ds\right).
 \label{eq:A}
\end{align}
Let $M_v$ denote multiplication by $v$, and set
\[
 z=e^{-i\pi\alpha/Q},\qquad
 W_z=zP_+M_A+z^{-1}P_-M_{\bar A},\qquad
 B_z=(zP_++z^{-1}P_-)M_n .
\]
Write $d_W(z)=\det(I-W_z)$ and $d_B(z)=\det(I-B_z)$. The placement of the
weight $|A|^{1/2}$ on both sides in the original definition gives the same
$d_W$, since on a compact interval the two placements are similar, and the
compressions converge in trace norm. All these kernels, including the ones
with split weights, are Schwartz kernels. In particular, they are trace
class. The argument applies also to complex $z\ne0$, where the coefficients
are $z,z^{-1}$ without any conjugation of $z$.

\begin{theorem}[Reduction of the normalized determinant]\label{th:fold}
For $R>0$, $0<\phi\le\pi/2$, and $z\in\C^*$ one has
\begin{equation}\label{eq:fold}
 \boxed{\displaystyle
 \frac{d_W(z)}{d_W(1)}=\frac{d_B(z)}{d_B(1)}.}
\end{equation}
Both denominators are nonzero. On the unit circle the common ratio
is strictly positive. In particular the finite-size factor in the odd-cutoff Fredholm expression is $D(\alpha)=d_B(e^{-i\pi\alpha/Q})/d_B(1)$.
\end{theorem}

To compare normalized determinants we keep track of the
zeros with multiplicity, which suffices because the two functions have
very small growth in $z+z^{-1}$.

The proof is in Appendix~\ref{app:fold}. Only the comparison
with the separated-variable integral requires this reduction.
The strip calculation can start directly with \eqref{eq:DR}.

\subsection{Positivity and a rank-one shift}
\label{sec:de-energy}

Here $R$ is the circumference in mass-one units.  Put
$\delta=\pi\alpha/Q$, so shifting $\alpha$ by $\gamma=2\beta$ shifts
$\delta$ by $2\phi$.  We use the reduced determinant
\[
 D(\alpha)=\frac{\det(I-K_\alpha)}{\det(I-K_0)},\qquad
 K_\alpha=M_{\sqrt n}\big(e^{-i\delta}P_+
                 +e^{i\delta}P_-\big)M_{\sqrt n}.
\]
The symmetric placement of $\sqrt n$ leaves the Fredholm determinant
unchanged by cyclicity. The kernels are Schwartz for $R>0$.
For real $\alpha$ we have $\|K_\alpha\|\leq\|n\|_\infty<1$ since the
two nonnegative Fourier multipliers sum to a function bounded by one.

For real $\alpha$ the kernel is real. Its transpose is
$K_{-\alpha}$, and its dependence on $\alpha$ is entire in
trace norm. The real determinant $\det(I-tK_\alpha)$ has no
zero for $0\le t\le1$, hence is positive at $t=1$. It follows
directly that $D_R$ is positive, even, real analytic and
$2Q$-periodic on the real axis.

\begin{proposition}[Insertion shift]\label{prop:de-shift}
Let $h_\alpha$ solve
\[
 h_\alpha=e^t+\big(e^{-i\delta}P_+ +e^{i\delta}P_-\big)(n h_\alpha),
 \qquad \sqrt n\,h_\alpha\in L^2(\mathbb R).
\]
For every real $\alpha$,
\begin{equation}\label{eq:de-shift}
 \frac{D(\alpha+\gamma)}{D(\alpha)}
 =1+\frac{2\sin(\delta+\phi)}{\pi}
     \int_{\mathbb R} e^{-t}n(t)h_\alpha(t)\,dt .
\end{equation}
\end{proposition}

\begin{proof}
Put $w_\pm(t)=\sqrt{n(t)}e^{\pm t}$. The elementary identity
$e^{2x-2i\psi}q_\psi(x)=q_\psi(x)-i e^{x-i\psi}/\pi$ gives
\[
 e^{2(t-s)}K_{\alpha+\gamma}(t,s)
 =K_\alpha(t,s)-\frac{2\sin(\delta+\phi)}{\pi}w_+(t)w_-(s).
\]
On a bounded interval the factor on the left is a similarity
by multiplication by $e^{2t}$. Both operators are trace class by
the displayed formula, so their compressions converge in trace
norm as the interval increases to $\R$. We obtain
\[
 \det(I-K_{\alpha+\gamma})
    =\det\left(I-K_\alpha+
       \frac{2\sin(\delta+\phi)}{\pi}w_+\otimes w_-\right).
\]
The rank-one determinant identity gives \eqref{eq:de-shift}
since $(I-K_\alpha)^{-1}w_+=\sqrt n\,h_\alpha$.
This formula also gives existence and uniqueness in the stated
class, as $I-K_\alpha$ is invertible and $n$ is everywhere positive.
\end{proof}

Equation \eqref{eq:de-shift} is the primary-field shift proposed in
Negro and Smirnov \cite[Eqs.~(3.6), (4.2)--(4.3)]{NS}.
For the conversion put $v=\alpha/Q$ and use their coupling $b=1/\beta$,
so $\nu=1+b^2$ and $\pi/\nu=\phi$. Their shift $v\mapsto v+2/\nu$
is exactly $\alpha\mapsto\alpha+2\beta$. In the representation
with the reciprocal coupling $\nu'=1+\beta^2$, evaluate their
equation at $-v$ and use evenness and period two. Indeed
\[
 -v+2/\nu'=2-(v+2\beta/Q),\qquad
 \sin(\pi(-v+1/\nu'))=\sin(\pi v+\phi).
\]
Transposing their bilinear pairing puts $e^t$ on the right and
gives the multiplier combination $e^{-i\pi v}P_++e^{i\pi v}P_-$.
The proof establishes this relation for the determinant, independently
of any identification with a probabilistic correlation function.

\subsection{What the energy determines}\label{sec:interaction-main}
Let $\lambda_\gamma(u)$ be the lowest eigenvalue in the unit-radius
GGV convention. Write $\mu=\mu_\beta m^{2+2k}$ and
$E_G(R,\mu)=\lambda_\gamma(\mu r^{2+2k})/r$. The vacuum
formula in \cite[Eq.~(75.1), Thms.~144.1, 173.3]{Cyl}, including
both additive terms, reads
\begin{equation}\label{eq:E0-cyl}
 \frac{\lambda_\gamma(\mu r^{2+2k})}{r}
 =\frac{\pi}{6R}+\frac{m^2R}{8\sin\phi}
 -\frac{m}{2\pi}\int_\R \cosh(t)L_{mR}(t)\,dt .
\end{equation}
In using \cite[Eq.~(173.1)]{Cyl} one must undo the subtraction in
the Hamiltonian. The $m^2R$ term contributes to the derivative with
respect to $\mu$.

\begin{corollary}[Consequence of the spectral identification]
\label{cor:energyonly}
Assume \eqref{eq:E0-cyl} in a neighborhood of $\mu_\beta$ and the
interaction derivative \eqref{eq:ggv-energy}. Then
$U_G(2\beta;R,\mu_\beta)=g(2\beta)D_R(2\beta)$.
\end{corollary}
\begin{proof}
At fixed $\beta,R$ differentiate both sides of \eqref{eq:E0-cyl}
and divide by $2R$. The left side is the interaction expectation
by Proposition~\ref{prop:ggvenergy}. Equations~\eqref{eq:de-interaction}
and~\eqref{eq:de-bulk} give \eqref{eq:de-energy} on the right.
Appendix~\ref{app:interaction} gives the determinant calculation.
\end{proof}
Proposition~\ref{prop:bridge-int} also gives the converse when the
interaction identity holds at every circumference. This explains why
the case $a=\beta$ provides a consistency check for the comparison.
The rest of the paper addresses a variable insertion.

\section{The Baxter operator with two local insertions}\label{sec:dtwist}
\subsection{Vacuum data and the choice of normalization}
We now specialize $U_R$ to \eqref{eq:UG} at $\mu=\mu_\beta$.
For the proposed construction take $k=\beta^2<1/20$.
The ground state is denoted by $\psi$ and the unit-radius coupling by
$u_{\rm G}=\mu_\beta r^{2+2k}$. The variable $u$ of
Section~\ref{sec:criterion} was a scalar function on the strip.

Write $X,Y$ for two circle fields,
$U=(X+Y)/\sqrt2$, $V=(X-Y)/\sqrt2$. The kernel $Q_{A,B}$ is given
by the Gaussian pairing of Appendix~\ref{sec:weak-backlund}
with weight
\[
 \exp\{-A\mathcal C_{\sqrt2\beta}(U)-B\mathcal C_{\sqrt2\beta}(V)\},\qquad
 \mathcal C_{\sqrt2\beta}(U)=\int_0^{2\pi}{:}\cosh(\sqrt2\beta U(\theta)){:}
                      \frac{d\theta}{2\pi}.
\]
The nonconstant modes of the two fields have the usual Gaussian
marginals and imaginary cross covariance $iJ$, where $J$ rotates
each standardized sine-cosine pair by $\pi/2$. The constant modes
use Lebesgue measure. Put
\begin{equation}\label{eq:Q-coefs}
 \kappa=\pi k,\quad A_*=2\pi\sqrt{u_{\rm G}/\sin\kappa},\quad
 Q(z)=Q_{A_*e^z,A_*e^{-z}},\qquad z=(1+k)t .
\end{equation}
For real $z$ we require the eigenrelation and its adjoint,
\[
 Q(z)\psi=Q(z)^*\psi=q(z)\psi,\qquad q(z)>0,
\]
from Theorem~\ref{prop:qbounded} and
Propositions~\ref{prop:qstrong} and~\ref{prop:qpositive}.
The notation $Q(z)$ denotes the operator here. The unsubscripted
constant $Q$ in \eqref{eq:notation} is the sum of the two couplings.
For rapidity $t$ and spectral coordinate $z$ write
\[
 q_R(t)=\frac{q((1+k)t)}{2\pi},\qquad
 q(z)=\langle\psi,Q(z)\psi\rangle .
\]
Where $q$ is used as a function of rapidity below, we explicitly set
$q=q_R$.

\paragraph{Comparison of the integral kernels.}
The construction uses the rotated fields of \cite[Def.~29.3]{Cyl}.
With $v=2u_{\rm G}$ in its unit-circle convention, the product
in \cite[Eq.~(29.4)]{Cyl} is
$\lambda_+\lambda_-=u_{\rm G}/\sin(\pi k)$. Our angular averages
give $A=2\pi\lambda_+$, $B=2\pi\lambda_-$. The contact coefficient
$\sin(\pi k)/(\pi k)$ and the zero-mode factor $1/(2\pi)$ have
counterparts in \cite[Thm.~29.10, Def.~44.2]{Cyl}.
Theorem~152.15 there treats invariance of physical eigenlines for
$k<1/4$ and projective identification for $k<1/5$. A nonzero scalar multiple
of the vacuum function cancels from the occupation below. Applying
a kernel to vectors carrying local fields requires further estimates
on that kernel, as the distinction in \cite[Remark~152.13]{Cyl}
anticipates.

\paragraph{Inputs from the vacuum calculation.}
We state the precise properties used in passing to the inserted
observable. In rapidity write
$\delta=\pi/2$, $\sigma=\delta-\phi$, $P=\pi-\phi$ and
$h_R(t)=R\cosh(t)/(2\sin\phi)$. The vacuum calculation uses
\begin{align}
 q_R(t+i\phi)+q_R(t-i\phi)&=T_R(t)q_R(t),&
 T_R(t+iP)&=T_R(t),\label{eq:vacT}\\
 \log q_R(t)&=-h_R(t)+(K*L_R)(t),&
 K(t)&=\frac{1}{2\pi\cosh t}.\label{eq:vaclog}
\end{align}
Equation~\eqref{eq:vaclog} is the empty-tuple specialization of
\cite[Eq.~(16.1)]{Cyl}. The identification with the specific
matrix element in \eqref{eq:Q-coefs} is argued in
Appendix~\ref{sec:bridge-combine}. In this normalization the
Wronskian is one, and $q_R$ has no zeros on $|\Im t|\le\delta$.
Consequently
\begin{equation}\label{eq:vacocc}
 n_R(x)=
 \frac{q_R(x+i\sigma)q_R(x-i\sigma)}
      {q_R(x+i\delta)q_R(x-i\delta)} .
\end{equation}
The identity follows by adding the two shifts of
\eqref{eq:vaclog} and using the Wronskian to recover the denominator.
It is the precise point at which the vacuum occupation enters the
calculation of a local field.

Uniform control at the edges matters here. The examples in
\cite[Thms.~181.3, 181.7, 182.6]{Cyl} show the limitations of
asymptotics restricted to smaller strips or individual lines.
Our argument uses Proposition~\ref{prop:bridge-pl}, in particular its
uniform conclusion over the closed physical strip. For the inserted
matrix element we also use normality on selected shifted lines
(Theorem~\ref{th:dnormal}) to pass from bounds on eigenvalues to
bounds on norms.

\subsection{The local observable and the twisted equation}
The comparison needs a second relation, with the auxiliary spin
kept at the angular location of the field before tracing. The term
with coefficient $O_C$ below records this operation. We use the same
spectral variable $z$ as in \eqref{eq:Q-coefs} and write
$t_0((1+k)t)=T_R(t)$.

Take the parameters
\[
     0<k=\beta^2<1/20,\qquad C\in\R,\quad |C|<3\beta,
             \qquad \vartheta=\pi\beta C.
\]
The insertion parameter $C$ in this section is a scalar.
We write $\mathfrak c$ for Gaussian covariance.
For $\delta>0$ let $M_a^\delta$ multiply by
\[
   \exp\{aX_\delta(0)-\tfrac12a^2 C_{2\delta}(0)\},
 \qquad C_b(0)=\sum_{n\ge1}e^{-bn}/n
\]
in the unit-radius Hilbert space, with $X_\delta$ as in
Appendix~\ref{sec:weak-backlund}. Define
\begin{equation}\label{eq:dtwist-F}
 F_C(z)=\lim_{\delta\downarrow0}
      \langle M_C^\delta\psi,Q(z)M_{-\beta}^\delta\psi\rangle .
\end{equation}
There is one mark on each side of the same interface. In particular
there is no additional Wick subtraction between them.

\begin{theorem}[Proposed twisted relation]\label{th:dtwist}
The limit \eqref{eq:dtwist-F} exists locally uniformly on
$|\Im z|<2\kappa$. The function $F_C$ continues to an entire
function. There is an entire function $O_C$ with
$O_C(z+i\pi)=-O_C(z)$ such that
\begin{equation}\label{eq:dtwist-TQ}
 e^{-i\vartheta} F_C(z+i\kappa)
 +e^{i\vartheta} F_C(z-i\kappa)-t_0(z)F_C(z)
      = 2i\sin\vartheta\, q(z)O_C(z).
\end{equation}
For some finite $D$ depending only on the fixed physical parameters
and $C$, uniformly in the indicated domains,
\begin{align}
 |F_C(z)|&\le D e^{D|\Re z|} && (|\Im z|<2\kappa),\notag\\
 |O_C(z)|q(\Re z)&\le D e^{D|\Re z|} && (z\in\C).
 \label{eq:dtwist-bounds}
\end{align}
\end{theorem}

In particular put $F=F_C$ in the following identity, and use a
prime to mean translation by $i\pi$ in this paragraph only. Then
\begin{align}
 \mathcal D_C(z)
    &:= F(z)q'(z-i\kappa)+F'(z)q(z-i\kappa)\notag\\
    &\hspace{6mm}
        -e^{i\vartheta}\big(F(z-i\kappa)q'(z)+F'(z-i\kappa)q(z)\big)
           \label{eq:dtwist-D}\\
 \mathcal D_C(z+i\kappa)&=e^{i\vartheta}\mathcal D_C(z).\notag
\end{align}
Indeed apply \eqref{eq:dtwist-TQ} to $F,F'$ in the first two
terms of $\mathcal D_C(z+i\kappa)$. The two terms involving
$O_C$ cancel, and \eqref{eq:dtq-bax} gives the result.
The identity has content even when $\sin\vartheta\ne0$ because
the inhomogeneous term of \eqref{eq:dtwist-TQ} is the same entire
function, with a sign change, one period away.

The proof proposed in Appendix~\ref{app:spin} treats the spin
indices before closing the angular trace. It needs the uniformity
in the two smoothing parameters discussed separately in
Appendix~\ref{sec:spin-supplement}. In particular
\eqref{eq:dtwist-TQ} is an input about local fields in this
application. It does not follow merely by applying the vacuum
eigenvalue equation to $M_{-\beta}^\delta\psi$.

\section{From the twisted Baxter relation to the strip problem}
\label{sec:bridge-twisted}

We reduce the inhomogeneous equation to the strip problem of Lemma~\ref{lem:boundary}.
All spectral arguments in this section are rapidities. Set
\[
 \frac{\beta}{2}<C<\frac{2\beta}{3},\qquad
 c=C\beta,\quad w=e^{i\pi c},\quad \nu=\pi(C+\beta)/Q .
\]
The insertion in GGV variables will be $C-\beta$ or $C+\beta$.
Write $q=q_R$ and $T=T_R$, with the conventions of
Proposition~\ref{prop:bridge-pl}. Throughout the argument take
$0<k=\beta^2<1/20$, $\phi=\pi k/(1+k)$. Assume all the
hypotheses of that proposition, including the periodicity of $T$,
and zero-freeness of $q$ in the closed strip. In particular the
conclusions of the proposition and \eqref{eq:bridge-T} hold. We first record a small technical lemma that
preserves the leading exponential under removal of a regulator.
A direct absolute-value bound on the complex interaction could lose
this exponential.

\begin{lemma}[Taking a point limit]\label{lem:bridge-telescope}
Let $0<k<1/20$. Suppose $F_j$ is holomorphic on a neighborhood
of $|\Im t|\le 2\phi$ and
\begin{align}
 |e^{h_R(t)}F_j(t)|&\le C_R e^{k j},
           &&|\Im t|\le 2\phi,\label{eq:bridge-smooth}\\
 e^{h_R(x)}|F_j(x)-F(x)|&\le C_R e^{-j/8+5|x|/4},
           &&x\in\R,\quad j\ge1.\label{eq:bridge-approx}
\end{align}
Then $F$ has a holomorphic continuation to a neighborhood
of $|\Im t|\le\phi$ satisfying
\begin{equation}\label{eq:bridge-small}
 |e^{h_R(t)}F(t)|\le C'_R e^{a|\Re t|},\qquad a=9/20 .
\end{equation}
\end{lemma}
\begin{proof}
Fix $x\in\R$. Apply the three-lines theorem to
\[
 e^{h_R(t)}(F_{j+1}-F_j)(t)/(\cosh(t-x))^2
\]
between the real line and either height $\pm 2\phi$.
The real bound is $C_R e^{-j/8+5|x|/4}$ and the other bound is
$C_R e^{kj}$. Hence the telescoping series is normally convergent
on a neighborhood of $|\Im t|\le\phi$, since
$-1/16+k/2<0$. More precisely, on the vertical segment
$t=x+iy$, $|y|\le\phi$, interpolate the two bounds with fraction
$|y|/(2\phi)\le1/2$. Bound $F_{j_0}$ directly by
\eqref{eq:bridge-smooth}, with $j_0=\lceil1+8|x|\rceil$.
For $j=j_0+l$ the two exponents for the differences are bounded
respectively by $|x|/4-l/8$ and $2k+8k|x|+kl$. Their interpolated
value is at most $2k+(2/5)|x|-(1/16-k/2)l$.
Summation proves \eqref{eq:bridge-small}.
\end{proof}

For the application set $\mathbf{Q}_R(t)=Q((1+k)t)/(2\pi)$,
where $Q(z)$ uses the variable in Appendix~\ref{sec:dtq}.
Theorem~\ref{th:dnormal} with $m=4$ and \eqref{eq:circle-large}
bound $\|e^{h_R(t)}\mathbf{Q}_R(t)\|$ at both heights $\pm 2\phi$.
The same bound holds between them by applying the strip maximum
principle of Proposition~\ref{prop:bridge-pl} to matrix elements.
Indeed $4\phi<\pi$ and the required growth on that closed strip
follows from Theorem~\ref{prop:qbounded}.
Take
\begin{equation}\label{eq:bridge-fj}
 F_j(t)=\langle V_C^{(s)}\psi,\mathbf Q_R(t)V_{-\beta}^{(s)}
                  \psi\rangle,\qquad s=e^{-j},
\end{equation}
where $V_\lambda^{(s)}$ is the Wick exponential at angle zero
with Poisson smoothing of the oscillators and no constant-mode
subtraction. The sign of the two fields in this expression matters.
Estimate \eqref{eq:bridge-smooth} follows from
the sharp operator bound at heights $\pm 2\phi$ and throughout the intervening strip and
$\|V_\lambda^{(s)}\psi\|^2=
 e^{\lambda^2 C_{2s}(0)}\langle\psi,V_{2\lambda}^{(s)}\psi\rangle$.
The expectation is bounded uniformly for these small insertions.
For example, apply H\"older in the oscillator variables with the
point shift transferred to the short free field in the
Feynman--Kac representation of the two adjacent interacting
intervals. One can also use the direct domination
$\psi\le e^{L\lambda_\gamma(u_{\rm G})}S_L^0\psi$ at a fixed $L>1$.
The free heat kernel and Cauchy--Schwarz, using
$e^{D|c_X|}\psi\in L^2$ for every $D>0$, bound the last expression
by a constant times
\[
 e^{-D|c_X|}
 \exp\left(C_0\sum_{n\ge1}e^{-2nL}|X_n|^2\right).
\]
Here $X_n$ are the standardized oscillator pairs and $C_0$ is absolute
for $L$ sufficiently large, by the diagonal Mehler formula.
The shifted means of these pairs are bounded by
$2|\lambda|/\sqrt n$. Thus the oscillator integral of the squared
bound after the shift is uniformly finite, and the constant mode
is integrable for $D>|\lambda|$. The exponential weights on $\psi$
also follow directly from the weighted $Q$ bound and the eigenrelation.
Finally $C_{2s}(0)\le j+O(1)$. The real approximation \eqref{eq:bridge-approx} follows from
\eqref{eq:matrix-cutoff-sharp} with the larger of $A,B$ and
$N=\max(1,A^{1/(1+k)},B^{1/(1+k)})\le C_R e^{|x|}$, since
$e^{h_R(x)} J_{\max(A,B)}$ is bounded by \eqref{eq:circle-large}.
By uniqueness this continuation agrees with
$F_C((1+k)t)/(2\pi)$ of \eqref{eq:dtwist-F} wherever the latter
was first constructed.

\begin{theorem}[Scalar elimination of the open spin]
\label{th:bridge-ratio}
Let $F$ be holomorphic on a neighborhood of $|\Im t|\le\phi$
and satisfy \eqref{eq:bridge-small}. Suppose an entire function
$O(t)$ satisfies
\begin{align}
 O(t+iP)&=-O(t),\qquad
  |O(t)|\le C_R\exp(C_R e^{|\Re t|}),\label{eq:bridge-antiper}\\
 w F(t-i\phi)+w^{-1}F(t+i\phi)-T(t)F(t)
       &=(w-w^{-1})q(t)O(t).\label{eq:bridge-twisted}
\end{align}
The second equality need only hold initially for real $t$.
Then $F$ extends to the plane. There exists a scalar $a_+$ such that
on the real axis
\begin{align}
 \lim_{x\to+\infty} e^{-cx}\frac{F(x)}{q(x)}
    &=a_+,\label{eq:bridge-a}\\
 \lim_{x\to-\infty} e^{-cx}\frac{F(x)}{q(x)}
    &=a_+\,\frac{D_R(C-\beta)}{D_R(C+\beta)}.\label{eq:bridge-b}
\end{align}
Here $D_R$ is the normalized occupation determinant of \eqref{eq:DR}. If $a_+=0$, then $F$ vanishes identically.
\end{theorem}

\begin{proof}
\par\medskip\noindent\textbf{Continuation with controlled growth.}
Solving \eqref{eq:bridge-twisted} successively for one shifted
value gives the extension without division by $q$. Since
$e^{h_R(x)}q(x)$ is positive and bounded away from zero,
\eqref{eq:bridge-small} and \eqref{eq:bridge-T} imply
\[
 |O(x)|\le C_R e^{a|x|}\exp(h_R(x)(1-\cos\phi)).
\]
Antiperiodicity gives the same bound on the line at height $P$.
Applying the argument of \eqref{eq:bridge-T} with the extra
denominator $\cosh(a(t-iP/2))$ yields
\[
 |O(x+iy)|\le C_R e^{a|x|}
       \exp\{h_R(x)(\cos y-\cos(y+\phi))\}\qquad(0\le y\le P).
\]
The lower half uses $\cos(y-\phi)$ at negative heights and the
reflected denominator. The same strip induction as for $q$, now
with the inhomogeneous term $qO$ bounded at each step by these
estimates, proves \eqref{eq:bridge-small} up to $|\Im t|\le\pi$
with a changed constant.

\par\medskip\noindent\textbf{An auxiliary quasi-periodic function.}
Use subscripts $+$ and $-$ for shifts by $\pm i\phi$, and a tilde
for the shift by $iP$. Form the entire function
\[
 B= F\widetilde q_-+\widetilde F q_-
                 -w(F_-\widetilde q+\widetilde F_-q).
\]
Substitution of \eqref{eq:bridge-baxter} and
\eqref{eq:bridge-twisted} shows that $B_+=wB$.
The two terms involving $O$ cancel by antiperiodicity, and both
occurrences of $T$ coincide. To bound $B$, evaluate it at
$t=v-i\sigma$ with $|\Im v|\le\phi/2$.
Every pair of arguments is then $v\pm i\delta$ or $v\pm i\sigma$.
The corresponding real exponential weights cancel or yield decay,
as in the proof of \eqref{eq:bridge-w}. Thus
$|B(v-i\sigma)|\le C_R e^{a|\Re v|}$.
An entire function with this multiplier has Fourier exponents
$(\pi c+2\pi n)/\phi$, $n\in\mathbb Z$, in the horizontal direction.
Indeed $e^{-\pi c t/\phi}B(t)$ descends to a holomorphic function of
$e^{2\pi t/\phi}$ on the punctured plane. Its Laurent coefficients
vanish by sending the radius to zero or infinity, since
$\min_n|(\pi c+2\pi n)/\phi|=CQ>1/2>a$. Consequently $B=0$.

\par\medskip\noindent\textbf{The boundary equation.}
Put $f=F/q$ on the closed strip $|\Im t|\le\delta$.
The function $e^{h_R}q$ there is bounded away from zero, by
zero-freeness, compactness and the end limits. Hence
$|f(t)|\le C_R e^{a|\Re t|}$. With
\[
 n(x)=\frac{q(x+i\sigma)q(x-i\sigma)}
             {q(x+i\delta)q(x-i\delta)}
     =\frac{1}{1+e^{\epsilon(x)}},
\]
the identity $B(x-i\sigma)=0$ becomes
\[
 f(x+i\delta)-w f(x-i\delta)
    =n(x)\{w f(x+i\sigma)-f(x-i\sigma)\}.
\]
Write $f(t)=e^{(c-1)t}u(t)$. Since
$e^{i\pi(c-1)}=-w$ and $P(c-1)=\nu-\pi$, the last
identity is exactly \eqref{eq:bridge-seam}. The growth bound just
obtained gives \eqref{eq:ugrowth} with $\eta=9/20<1-c$.
Apply Lemma~\ref{lem:boundary} and use
$e^{-cx}f(x)=e^{-x}u(x)$ to conclude.
\end{proof}

\section{The finite-circumference comparison}\label{sec:bridge-compare}
\subsection{Fusion at the two ends}
As $t\to+\infty$ the coefficient $A$ of the sum field grows,
while $B$ decays. Concentration in the sum field leaves opposite
boundary fields. The exponential with parameter $-\beta$ on the
second side then contributes $+\beta$ to the first side. At the
other end it is the difference field that concentrates, leaving
the parameter $-\beta$ unchanged. This explains the pair
$C+\beta,C-\beta$ in \eqref{eq:local-data}. A quantitative
implementation must control the point cutoff at the concentration
scale.

In the notation of Appendix~\ref{sec:insertions},
$F(C,D;A,B)$ denotes the limit with fields $C$ and $-D$
on the two sides. In particular $F_C((1+k)t)=F(C,\beta;A,B)$.
For $N=A^{1/(1+k)}$ the proposed factorization
(Proposition~\ref{prop:matrix-factor}) is
\[
 \frac{F(C,D;A,B)}{J_A(N/2)^{CD}}
    =H_{C,D}(A)U_{\rm unit}(C+D)+o(1),\qquad AB=O(1),
    \quad A\to\infty .
\]
Here $J_A=\mathcal J(0,A/2)$ is the leading uninserted circle transform,
$U_{\rm unit}$ is the one-point function at unit radius with
coupling $u_{\rm G}$, and $H_{C,D}$ depends on the local Gaussian
pairing and $\beta$. In particular it is independent of the ground
state. With the normalization
\[
 L_\mu=\frac12\left(2\pi\sqrt{\mu/\sin(\pi k)}\right)^{1/(1+k)}
 \quad\text{one has}\quad N/2=L_{\mu_\beta}r e^t .
\]
The power of the physical radius after rescaling is
\[
 CD-\tfrac12(C+D)^2=-\tfrac12(C^2+D^2),
\]
the same for $D=\beta$ and $D=-\beta$. No evaluation of either
local factor will be needed.

\subsection{Eliminating the local constants}
\begin{proposition}[A quotient at two circumferences]
\label{prop:bridge-R}
For $0<\beta^2<1/20$, assume throughout this coupling interval
the vacuum eigenrelation and strip bounds of Section~\ref{sec:dtwist},
the leading uninserted asymptotic \eqref{eq:aq-uniform},
the shifted bounds of Theorem~\ref{th:dnormal}, the one-vertex
convergence in Lemma~\ref{lem:matrix-shiftstate}, the twisted relation
(Theorem~\ref{th:dtwist}), the cutoff and factorization statements
(Theorem~\ref{th:matrix-cutoff} and Proposition~\ref{prop:matrix-factor}),
and the reflection and continuity statements
(Propositions~\ref{prop:lref} and~\ref{prop:ggvcontinuity}).
Then
\begin{equation}\label{eq:bridge-R}
 \boxed{\displaystyle
 \frac{U_G(\alpha;R,\mu_\beta)}{U_G(\alpha;R_0,\mu_\beta)}
       =\frac{D_R(\alpha)}{D_{R_0}(\alpha)},\qquad
       R,R_0>0,\quad |\alpha|<Q .}
\end{equation}
In particular $\lim_{R\to\infty} U_G(\alpha;R,\mu_\beta)$
exists in $(0,\infty)$. These statements do not use the
small-circumference one-point asymptotics of
Appendix~\ref{sec:ggvwall} and Section~\ref{sec:circle-uv-ratio}.
\end{proposition}

\begin{proof}
\par\medskip\noindent\textbf{A ratio at two radii.}
Use $k=\beta^2$, $\beta/2<C<2\beta/3$, $c=C\beta$.
For clarity put
\[
 q(t)=q_R(t),\quad T(t)=t_0((1+k)t),\quad
 F(t)=\frac{1}{2\pi}F_C((1+k)t),\quad O(t)=O_C((1+k)t).
\]
Here $F_C,O_C$ are the functions in Theorem~\ref{th:dtwist}.
Theorem~\ref{th:bridge-main} and Proposition~\ref{prop:bridge-pl}
give the required properties of $q,T$.
Theorem~\ref{th:dtwist} gives \eqref{eq:bridge-twisted} with
$w=e^{i\pi\beta C}$ after dividing by $2\pi$.
The estimate on $O$ in \eqref{eq:dtwist-bounds} implies
\eqref{eq:bridge-antiper} because
$q(x)^{-1}\le C_R\exp(h_R(x))$ on the real axis.
The estimate \eqref{eq:bridge-small} follows by
Lemma~\ref{lem:bridge-telescope} applied to \eqref{eq:bridge-fj}.
Consequently Theorem~\ref{th:bridge-ratio} computes the two limits
of $e^{-ct}F(t)/q(t)$. Denote them by $a_\pm(R,C)$ at the
corresponding ends.

By \eqref{eq:aq-uniform}, the unnormalized eigenvalue on the
real line is asymptotic to $J_A$ at the positive end and $J_B$
at the negative end. Hence \eqref{eq:matrix-factorR} at $D=\beta$
and $D=-\beta$ shows that
\begin{align}
 a_+(R,C)&=r^{-(C^2+\beta^2)/2} L_{\mu_\beta}^{c}
                H_+(C)\,U_G(C+\beta;R,\mu_\beta),\notag\\
 a_-(R,C)&=r^{-(C^2+\beta^2)/2} L_{\mu_\beta}^{-c}
                H_-(C)\,U_G(C-\beta;R,\mu_\beta).
 \label{eq:bridge-fuse}
\end{align}
Here $H_\pm(C)=\lim_{A\to\infty}H_{C,\pm\beta}(A)$.
To justify existence of these last limits, fix a single $R$.
All other factors on the right sides are fixed strictly positive
numbers, and the two left sides have already been proved to exist.
The positive-end parameter $A$ and the negative-end parameter
$B$ each run through a full half-line. Thus the limits exist and
are independent of $R$, by the definition of the two functions
in \eqref{eq:matrix-H}. In particular the power of the radius in
\eqref{eq:bridge-fuse} is \emph{the same} at the two ends.

We need a nonempty open interval on which division is legitimate.
Fix $R_0>0$. At $C=0$ the finite-rapidity matrix element $F(0)$
at $R_0$ equals $q_{R_0}(0)$ times the strictly positive unit-radius
one-point expectation at $-\beta$, by the eigenrelation and the
limit of the one smoothed vertex. That limit also follows by a real
Gaussian translation by $-\beta h_s$ on the two ground states
and Lemma~\ref{lem:matrix-shiftstate}. The matrix element is real
analytic in $C$ for $|C|<\beta$ by Theorem~\ref{th:matrix-cutoff}.
It cannot vanish on all of $(\beta/2,2\beta/3)$. On a nonempty
open subinterval its nonvanishing implies $a_+(R_0,C)\ne0$
by Theorem~\ref{th:bridge-ratio}, and $a_-(R_0,C)\ne0$ by
\eqref{eq:bridge-b}. Thus both $H_\pm(C)$ are nonzero there, and
\eqref{eq:bridge-fuse} gives nonvanishing for every $R>0$ there.

Thus $u(t)=e^{(1-c)t}F(t)/q_R(t)$ satisfies \textup{(M)}
with $s_R(C)=r^{-(C^2+\beta^2)/2}$ and
$A_\pm(C)=L_{\mu_\beta}^{\pm c}H_\pm(C)$.
Proposition~\ref{prop:lref} supplies \textup{(R)}. By
Theorem~\ref{th:comparison} the quotient follows first for
irrational $k$ and then by Proposition~\ref{prop:ggvcontinuity}
for every $k$ in the stated range.

Finally $\int_\R n(s)\,ds\to0$ as $R\to\infty$, directly from
the TBA bound. The Hilbert--Schmidt factorization of Section~\ref{sec:bridge-subcritical} gives
$\|K_\alpha\|_1\to0$, hence $D_R(\alpha)\to1$.
Thus the limiting one-point expectation equals
$U_G(\alpha;R_0,\mu_\beta)/D_{R_0}(\alpha)$.
\end{proof}

\section{Fixing the shift constant in the ultraviolet limit}
\label{sec:circle-uv-ratio}

Only a ratio at two insertion parameters is needed. We derive it using the
Liouville three-point function on the probabilistic side and a
linear variation of the edge equation on the determinant side.
Here $m$ is a local parameter in that variation. The particle
mass remains one throughout this section.
This avoids asymptotic expansions of either full determinant.

Use $0<\beta<1$, $\mu=\mu_\beta$, $\gamma=2\beta$ and $Q=\beta+1/\beta$.
For $0<\alpha<Q-2\beta$ set
\begin{gather*}
 k=\beta^2,\quad d=1+k,\quad p=\beta\alpha,\quad m=p+k,\quad x=m/d,\\
 \phi=\pi k/d,\quad \delta=\pi\alpha/Q,\quad
 a_0=\pi-\phi,\quad \sigma=\pi/2-\phi .
\end{gather*}
Thus $0<p<1-k$, $0<m<1$, $p=\delta/a_0$ and
$\pi x=\delta+\phi$. Write $b(v)=\Gamma(v)/\Gamma(1-v)$ in
this section. Let $D_R(\alpha)$ denote the normalized determinant
at circumference $R$ in Proposition~\ref{prop:de-shift}.

\begin{theorem}[Matching ultraviolet shifts]\label{th:circle-uv-ratio}
Assume the Liouville asymptotic of Proposition~\ref{prop:ggvwall}
and the circle transform identities of
Appendices~\ref{sec:circle-ode}--\ref{sec:circle-edge}.
For each fixed insertion parameter in the stated interval,
\begin{align}
 \lim_{R\downarrow0} R^{2-2p}\,
 \frac{U_G(\alpha+2\beta)\,g(\alpha)}
      {U_G(\alpha)\,g(\alpha+2\beta)}
 &=\lim_{R\downarrow0} R^{2-2p}\,
                    \frac{D_R(\alpha+2\beta)}{D_R(\alpha)}\notag\\
 &=\left(\frac{2\pi}{c_\beta}\right)^{2-2p}
    \frac{b(p)b((1-x)/2)b(x/2)}{2d\,b(p/2)^4}.
 \label{eq:circle-uv-ratio}
\end{align}
\end{theorem}

\subsection{The probabilistic ratio}

The essential probabilistic input here is
Proposition~\ref{prop:ggvwall}. Write
$\ell=Q\log(1/r)-\gamma^{-1}\log\mu_\beta$ and
$A=\pi b(k)\beta^{2-2k}$, so that
$\mu_\beta A=(c_\beta/\beta)^{2+2k}$.
In terms of the Liouville function $\Upsilon_\beta$ of \cite{KRV},
the coefficient needed from \eqref{eq:wall-coeff} is
\[
 U_G(\alpha;R,\mu_\beta)\sim
 \frac{\pi^2}{32\ell^3}r^{\alpha^2/2-Q\alpha}
 (\mu_\beta A)^{-\alpha/\gamma}
 \frac{\Upsilon_\beta'(0)^3\Upsilon_\beta(\alpha)}
      {\Upsilon_\beta(\alpha/2)^4}.
\]
The factor $\ell^{-3}$ cancels before the limit is taken.
Under the shift by
$2\beta$ the exponent $Q\alpha-\alpha^2/2$ increases by $2-2p$.
The $\Upsilon$ factors in that formula acquire the multiplier
$\beta^{-2d} b(p)b(m)/b(p/2)^4$ by applying
\[
 \Upsilon_\beta(v+\beta)
       =\beta^{1-2\beta v}b(\beta v)\Upsilon_\beta(v)
\]
twice in the numerator and once for each factor in the denominator
\cite[Eq.~(12.7)]{KRV}. Since $r=R/(2\pi)$, this gives
\[
 \lim_{R\downarrow0}R^{2-2p}
 \frac{U_G(\alpha+2\beta)}{U_G(\alpha)}
 =(2\pi)^{2-2p}c_\beta^{-2d}\frac{b(p)b(m)}{b(p/2)^4}.
\]
The bulk factor has ratio
\[
 \frac{g(\alpha+2\beta)}{g(\alpha)}
 =c_\beta^{-2m}
 \frac{\Gamma(1+m)}{\Gamma(1-m)}
 \frac{\Gamma((1+x)/2)\Gamma(1-x/2)}
      {\Gamma((1-x)/2)\Gamma(1+x/2)}
 =c_\beta^{-2m}\frac{2d\,b(m)}{b((1-x)/2)b(x/2)} .
\]
Indeed the difference of the hyperbolic fractions in the bulk integral
is $\sinh(2mt)(\coth t-\tanh(dt))$. Splitting $\coth t-1$ and
$1-\tanh(dt)$ gives exactly the two gamma evaluations of
Lemma~\ref{lemma:de-bulk}, now with arguments $m,x$, both below one.
This proves the first limit in \eqref{eq:circle-uv-ratio}.

\subsection{Transmission between the two edges}

In this subsection write $m_{\rm e}(s)=1-\exp(-L(s))$ for the
right-edge occupation given by Theorem~\ref{th:circle-edgeTBA}.
Use the twisted convolution $P_\delta=e^{-i\delta}P_++e^{i\delta}P_-$
with Fourier multiplier
\[
 p_\delta(\xi)=\frac{\cosh(\sigma\xi+i\delta)}{\cosh(\pi\xi/2)} .
\]
In particular $\|P_\delta\|_{2\to2}<1$, since the symbol tends
to zero at infinity, $|\sigma|<\pi/2$ and $|\cos\delta|<1$.

We need a bound for $T=\log(1/R)$ large and $|t|\le T$,
\begin{equation}\label{eq:circle-uv-plat}
 1-n_R(t)\le\frac{C}{(1+T-|t|)^2}.
\end{equation}
Set $\rho(t)=(T^2-t^2)_+/(2T)$ and $f=2\log(1+\epsilon\rho)$
with fixed small $\epsilon>0$. Define
$K_1(t)=\int_{|t|}^\infty (v-|t|)S(v)\,dv$.
Then $K_1''=S-\delta_0$, and as distributions
\[
 -f''\le\frac{2\epsilon/T+3\epsilon^2}{(1+\epsilon\rho)^2}.
\]
Indeed the endpoint atoms in $-f''$ are nonpositive and
$\rho\le T/2$. Thus
$(I-S)f=-K_1*f''\le C\epsilon/(1+\epsilon\rho)^2$ since $\rho$
is $1$-Lipschitz and $K_1$ has exponential tails. On $|t|<T$,
$R\cosh t\le (3/4)/(1+\epsilon\rho(t))^2$ for $\epsilon\le1/2$
and all large $T$. This follows by using $\rho(t)\le T-|t|$ in
the larger exponential, and bounding the other by $e^{-T}/2$.
It follows that
\[
 (I-S)f+R\cosh t\le e^{-f}\le-\log(1-e^{-f})
\]
on this interval. Equivalently $f$ is a subsolution of the TBA
equation. Outside it the subsolution property holds since $f=0$.
Comparison with $L_R$ follows by monotonicity and strict contraction
on bounded ranges, giving \eqref{eq:circle-uv-plat} because
$\rho(t)\ge (T-|t|)/2$ inside. On the right of $T$,
$n_R(T+s)\le C\exp(-e^s/2)$ for $s\ge0$ by comparison to the
massless edge equation, since $(S*L)(s)$ is bounded there.

\begin{lemma}\label{lem:circle-uv-cross}
There is a unique solution of
\[
 w=e^s+P_\delta(m_{\rm e} w),\qquad w-e^s\in L^2(\mathbb R).
\]
The coefficient $C_\delta=\lim_{s\to-\infty} e^{-ps}w(s)$ exists
and determines the ratio
\begin{equation}\label{eq:circle-uv-cross}
 \lim_{R\downarrow0} R^{2-2p}\frac{D_R(\alpha+2\beta)}{D_R(\alpha)}
 =\frac{2a_0}{\pi}\sin(\delta+\phi)\tan(\pi p/2)\,C_\delta^2 .
\end{equation}
\end{lemma}

\begin{proof}
Solvability follows from the norm gap and $m_{\rm e}e^s\in L^2$.
Let $G_\delta$ have symbol $p_\delta/(1-p_\delta)$. For some
$\epsilon>0$,
\[
 G_\delta(v)=
 \begin{cases}
  \kappa e^{pv}+O(e^{(p+\epsilon)v}),&v<0,\\
  O(e^{-\epsilon v}),&v\ge0,
 \end{cases}
 \qquad \kappa=\cot(\pi p/2)/a_0.
\]
Indeed after clearing $\cosh(\pi\xi/2)$ the denominator factors as
$2\sinh((a_0\xi+i\delta)/2)\sinh((\phi\xi-i\delta)/2)$.
The nearest pole below the real line is $-ip$, simple, with
residue $i\kappa$. Translate the Fourier contour, using exponential
decay along horizontal lines avoiding poles.

Set $m_T(s)=n_R(T+s)$ for $s\ge-T$ and $m_T(s)=1$ otherwise.
Let $w_T=e^s+W_T$ solve the equation of the lemma for $m_T$.
The gap and the $L^2$ kernel bound give
$\|W_T\|_2+\|W_T\|_\infty\le C$, since $m_T e^s$ is bounded in $L^2$.
They also give $W_T\to W=w-e^s$ in $L^2$ and uniformly, by subtracting
the two equations and using dominated convergence on $(m_T-m_{\rm e})w$
with Theorem~\ref{th:circle-edgeTBA}. Rearrangement gives
\[
 W_T=G_\delta*F_T,\qquad F_T=m_T e^s-(1-m_T)W_T.
\]
For each fixed $T$, $\sup_s e^{-ps}|W_T(s)|$ is finite by the
Green kernel bounds, since $F_T=e^s$ on $s<-T$. In fact the bound
is uniform. After weighting the convolution by $e^{-ps}$ the
weighted kernel is bounded. The first weighted source
$m_T e^{(1-p)s}$ has bounded $L^1$ norm, and the second one on
$s\ge-M$ has bounded $L^1$ norm for fixed $M$. On $s<-M$ its
$L^1$ norm is at most
$C(1+M)^{-1}\sup_s e^{-ps}|W_T(s)|$ by \eqref{eq:circle-uv-plat}.
Choose $M$ large and absorb. Consequently $e^{-ps}F_T$ converges
in $L^1$ by domination to $e^{-ps}F$, with
$F=m_{\rm e} e^s-(1-m_{\rm e})W$. The Green kernel asymptotic proves
\[
 C_\delta=\kappa\int_{\mathbb R} e^{-ps}F(s)\,ds,\qquad
 e^{-ps_T}w_T(s_T)\longrightarrow C_\delta
       \quad(T\to\infty,\ s_T\to-\infty).
\]

Write $f(t)=e^{t-T}$, $l(t)=e^{-t-T}$, $w_+(t)=w_T(t-T)$,
$n_+(t)=m_T(t-T)$ and $n=n_R$. Let $h=f+P_\delta(nh)$ with
$h-f\in L^2$, and $h_-(t)=h(-t)$, solving the transposed equation
with source $l$. Since
\[
 h-w_+=(I-P_\delta M_n)^{-1}P_\delta((n-n_+)w_+),
\]
the difference is $O(e^{-pT})$ in $L^2$ and sup norm. Indeed
$n-n_+$ is supported on $t<0$, where $|w_+(t)|\le C e^{p(t-T)}$.
Transposing in the integral against $nl$ gives
\[
 \int lnh=\int_{\mathbb R}w_+(t)
    \big[l(t)n(t)-\mathbf1_{t<0}(1-n(t))(h_-(t)-l(t))\big]\,dt .
\]
Here keeping the subtraction of $l$ ensures absolute convergence.
Put $y=t+T$. At each fixed $y$ the bracket tends to $F(-y)$,
and $e^{2pT}w_+(y-T)$ tends to $C_\delta e^{py}$.
For $y<0$ the scaled product is bounded by
$C e^{py}(1+e^{-y}\exp(-e^{-y}/2))$.
For $0\le y<T$, use $|h_--l|\le C e^{-py}$ from the estimate on
$h-w_+$ and $1-n(y-T)\le C/(1+y)^2$ from \eqref{eq:circle-uv-plat}.
This bounds the product by $C(e^{-(1-p)y}+(1+y)^{-2})$.
For $T\le y\le2T$ only the first summand is needed. For $y>2T$,
the growing term $e^{y-2T}$ in $w_+$ contributes at most
$C e^{-2(1-p)T}$ to the integral, by the integrable right tail of
$n$ beyond $t=T$. The $W_T$ part still gives the bound
$C e^{-(1-p)y}$. Hence
\[
 e^{2pT}\int lnh\longrightarrow
   C_\delta\int e^{py}F(-y)\,dy=C_\delta^2/\kappa .
\]
The integral in \eqref{eq:de-shift} is $e^{2T}\int lnh$, proving
\eqref{eq:circle-uv-cross}.
\end{proof}

\subsection{A first variation of the edge equation}

Use the canonical solutions of \eqref{eq:circle-ODE} at momentum
zero. Here the letter $p$ continues to denote the insertion variable
$\beta\alpha$. For the auxiliary perturbation initially take
$1<\Re p<2$ and write
\[
 V_u(s)=V(s)+u e^{\chi s},\qquad V(s)=e^{2\beta s}+e^{-2s/\beta},
 \qquad \chi=(p-2)/\beta,\qquad \delta=a_0p.
\]
Use the half-Wronskian $\mathcal X(\lambda,u)$ of the solutions
of $y''=\lambda^2V_u y$ with the same normalizations as before,
and put
\[
 \mathcal R(\lambda)=
 \left.\frac{\partial_u\mathcal X(\lambda,u)}
                  {\mathcal X(\lambda,0)}\right|_{u=0}.
\]
The denominator is nonzero in the closed right half-plane
excluding the origin by Proposition~\ref{prop:circle-strip}.

\begin{lemma}\label{lem:circle-uv-var}
The variation extends meromorphically in $p$ to $0<\Re p<2$ with
at most a pole at $p=1$. In the range $0<p<1$ it is holomorphic
in $\Re\lambda>0$ with continuous boundary values off zero.
Uniformly in $|\arg\lambda|\le\pi/2$,
\begin{align}
 \mathcal R(\lambda)
   &=\lambda J_\chi+O(|\lambda|^{-1})
                   && (|\lambda|\to\infty),\label{eq:circle-uv-infty}\\
 \mathcal R(\lambda)
   &\sim(\beta\lambda)^p M_p && (|\lambda|\to0),\label{eq:circle-uv-zero}\\
 J_\chi&=\frac{\Gamma((p-1)/(2\beta Q))
                 \Gamma(1/2-(p-1)/(2\beta Q))}{4Q\sqrt\pi},
 &M_p&=\frac{\Gamma((p-1)/2)\Gamma(1-p/2)^2}
                    {4\sqrt\pi\,\Gamma(p/2)} .\notag
\end{align}
With $z=e^{-i\delta}$ and $\lambda=c_* e^t>0$ it satisfies
\begin{equation}\label{eq:circle-uv-linear}
 \mathcal R(i\lambda)+\mathcal R(-i\lambda)
  =m_{\rm e}(t)\big(z\mathcal R(e^{i\sigma}\lambda)
                 +z^{-1}\mathcal R(e^{-i\sigma}\lambda)\big).
\end{equation}
\end{lemma}

\begin{proof}
In the variables of the proof of Theorem~\ref{th:circle-ode},
with the end sign denoted by $\epsilon=\pm1$, write
\[
 a=a_\epsilon,\quad Z=(a z_\epsilon)^{1/2}y_\epsilon,\quad
 v=z_\epsilon,\quad q=2-\epsilon\chi/a,\quad
 E=(\lambda/a)^{2+2/a^2}.
\]
The equation becomes
\begin{equation}\label{eq:circle-uv-Bessel}
 Z''=\left(1-\frac1{4v^2}+E v^{-2-2/a^2}
              +u(\lambda/a)^q v^{-q}\right)Z .
\end{equation}
Here $q_-=p$ and $q_+=2+(2-p)/\beta^2$. Both real parts exceed
one in the initial range, so the canonical construction and
differentiation use the same convergent Volterra equation.
The two rotations in Proposition~\ref{prop:circle-strip} now also
replace $u$ by $zu$ and $z^{-1}u$ respectively, since
$2a_0+\pi\chi/Q=\delta$ and $2\phi-\pi\chi/Q=2\pi-\delta$.
Thus
\[
 \mathcal X(i\lambda,u)\mathcal X(-i\lambda,u)
  =1+\mathcal X(e^{i\sigma}\lambda,zu)
                      \mathcal X(e^{-i\sigma}\lambda,z^{-1}u).
\]
Differentiation and \eqref{eq:circle-QQ} give
\eqref{eq:circle-uv-linear} in the initial range, as
$m_{\rm e}=1-|j_0(t+i\pi/2)|^{-2}$.

\smallskip\noindent\textbf{Large parameter and continuation.}
First let $1<p<2$ and $u$ be small and real. Make the Liouville
change of variable in Lemma~\ref{lem:circle-end} with $V_u$
in place of $V$. Denote its coordinate by
$r_u(s)=\int_0^s\sqrt{V_u(v)}\,dv$ and the transformed potential by
\[
 q_u(r_u(s))=\frac{V_u''}{4V_u^2}-\frac{5(V_u')^2}{16V_u^3}.
\]
The derivative at zero of the difference between the endpoint
constants $c_+(u)-c_-(u)$ is
$\frac12\int e^{\chi s}/\sqrt V\,ds=J_\chi$ by the substitution
$e^{2Qs}$. The derivative of $q_u(r)$ at fixed $r$ extends
holomorphically to $0<\Re p<2$, bounded there locally by
$C(1+|r|)^{-2}$. Indeed the direct variation at fixed $s$ has this
bound since $|e^{\chi s}|/V(s)$ is bounded. The change of coordinate
adds $-\frac12 q_0'(r)\int_0^s e^{\chi v}/\sqrt{V(v)}\,dv$,
with $q_0'=O((1+|r|)^{-3})$ and the integral $O(1+|r|)$.
The same estimates locally for small real $u$ justify the original
differentiation.

The ordered Volterra series for the two $D_\pm$ in
Lemma~\ref{lem:circle-end} converges for every nonzero $\lambda$
in the closed right half-plane by the order-$j$ bound
$\|q_u\|_1^j/(j!|\lambda|^j)$. Its first variation is obtained by
inserting the continued derivative in each possible position,
giving the asserted continuation. In the half-Wronskian after
dividing out $\exp(\lambda(c_+(u)-c_-(u)))$ the remaining expression
is
\[
 D_+(0)D_-(0)+
 \frac{D_+(0)D_-'(0)-D_+'(0)D_-(0)}{2\lambda}.
\]
For large $|\lambda|$ both $D_\pm(0)-1$ and their variations are
$O(|\lambda|^{-1})$, while the spatial derivatives and their
variations are bounded by differentiating at the lower endpoint.
This proves \eqref{eq:circle-uv-infty}. The only possible pole
comes from $J_\chi$. Uniqueness of continuation gives
\eqref{eq:circle-uv-linear} also for $0<p<1$.

\smallskip\noindent\textbf{Small parameter.}
Here we compute the coefficient by perturbing one Bessel solution.
On the positive $v$-axis let $Z$ now denote the solution of
\eqref{eq:circle-uv-Bessel} at $u=0$. For small complex $E$
the data at $v=1$ depend holomorphically on $E$. In fact
$Z=e^{-v}(1+O(1/v))$ uniformly on $v\ge1$ by the Volterra
equation, and at $E=0$ it is $\sqrt{2v/\pi}K_0(v)$, so it has
no zeros there for small $|E|$. The independent solution
$P(v)=2Z(v)\int_1^v Z(s)^{-2}ds$ has $W(Z,P)=2$ and
$P=e^v(1+O(1/v))$. For $\Re q>1$, with a dot indicating
$\partial_u$ at zero, variation of parameters gives
\[
 (\lambda/a)^{-q}\dot Z(v)=
  \frac{Z(v)}2\int_v^\infty P(s) Z(s)s^{-q}\,ds
   -\frac{P(v)}2\int_v^\infty Z(s)^2s^{-q}\,ds .
\]
Subtract one from $P(s)Z(s)$ in the first integral and add back
$v^{1-q}/(q-1)$. This continues the scaled variation data at
$v=1$ to $\Re q>0$, away from the pole at one, holomorphically
also in $E$ near zero. Propagating the data from $v=1$ to
$v=\lambda/a$ gives the canonical data at $s=0$ by analytic
continuation. Indeed it does so first for positive real $\lambda$
and $1<p<2$. Both constructions are holomorphic in $\lambda$
in the open right sector, with continuous boundary values away
from zero, and agree by uniqueness first in $\lambda$ and then
in $p$ for the half-Wronskian variation.

Set $\tau=-\log v$, $T_a=\log(a/|\lambda|)$ and $w=v^{-1/2}Z$.
The equations in $\tau$ are
\[
 w''=B w,\qquad
 \dot w''=B\dot w+(\lambda/a)^q e^{(q-2)\tau}w,\qquad
 B=e^{-2\tau}+E e^{2\tau/a^2}.
\]
Use the weighted estimate from the proof of
Lemma~\ref{lem:circle-end}. On $[0,T_a]$ the norm
$\sup(|f|/(1+\tau)+|f'|)$ for $f''=Bf+g$ is bounded by
a constant times the absolute initial data plus $\|g\|_1$,
since $|B|\le2e^{-2\tau}$. For $w$ this norm is bounded and
its difference from $w_0=\sqrt{2/\pi}\,K_0(e^{-\tau})$ has norm
$O((1+T_a)e^{-2T_a})$. At the plus end $q>2$, so $\dot w$
has norm $O((1+T_a)e^{-2T_a})$ by the same estimate.

At the minus end $q=p<1$. Write $D=(\beta\lambda)^{-p}\dot w$
and $D_0$ for the same scaled variation at $E=0$, i.e. the
solution with the scaled initial data just described and forcing
$e^{(p-2)\tau}w_0$. Its weighted norm is bounded since
$(1+\tau)e^{(p-2)\tau}$ is integrable. The initial error of
$D-D_0$ is $O(|E|)$ and its forcing is
\[
 E e^{2\tau/a^2}D_0+e^{(p-2)\tau}(w-w_0)
\]
of $L^1$ norm $O((1+T_a)e^{-2T_a})$. This gives the same
weighted error for $D-D_0$. All the estimates extend to
$\tau=T_a-i\arg\lambda$ by propagation along the bounded vertical
segment, as $B=O(e^{-2T_a})$ there and the error forcings obey
the same bounds as at the real endpoint.

In the variable $v$ a convenient expression at $E=0$ is
\[
 D_0=\sqrt{2/\pi}\left(
 K_0(v)\int_v^\infty I_0(s)K_0(s)s^{1-p}\,ds
 -I_0(v)\int_v^\infty K_0(s)^2 s^{1-p}\,ds
 \right).
\]
For positive $v$ and $1<p<2$ it follows from variation of
parameters and the Bessel Wronskian. The full first integral
from zero to infinity equals
\begin{align*}
 \int_0^\infty I_0(s)K_0(s)s^{1-p}ds
 &=2^{-p}\sum_{j\ge0}\frac{\Gamma(1-p/2+j)^2}{(j!)^2}\\
 &=2^{-p}\frac{\Gamma(1-p/2)^2\Gamma(p-1)}{\Gamma(p/2)^2}
   = M_p .
\end{align*}
Use the nonnegative power series of $I_0$, the Mellin integral
of $K_0$, Gauss summation of the hypergeometric series at one,
and duplication. Subtracting the integral from zero to $v$ now
defines the continued first integral at $0<p<1$. The full second
integral converges throughout $0<\Re p<2$. Both subtracted
integrals are $O(|v|^{2-p}(1+|\log v|)^2)$ on the closed right
sector by integration on the radial segment. Thus at the minus
end, as $v\to0$ there,
\[
 D_0=M_p w_0+O(1),\qquad
 \partial_\tau D_0=M_p\partial_\tau w_0+
                        O(|v|^{2-p}(1+|\log v|)^3).
\]
In the derivative use also $v I_0'(v)=O(v^2)$.
At $s=0$, $y_\epsilon=w/\sqrt a$ and
$\partial_s=-\epsilon a\partial_\tau$. The unperturbed columns have
size $O(1+|\log\lambda|)$ and bounded first derivative.
Inserting the estimates in their half-Wronskian gives
\[
 \partial_u\mathcal X(\lambda,0)
 =(\beta\lambda)^p\big(M_p\,\mathcal X(\lambda,0)+O(1)\big).
\]
Since $\mathcal X(\lambda,0)$ diverges in modulus by
\eqref{eq:circle-small}, this proves \eqref{eq:circle-uv-zero}.
\end{proof}

\subsection{Evaluation of the transmission coefficient}

\begin{proof}[Completion of the proof of Theorem~\ref{th:circle-uv-ratio}]
Put $r_1(t)=\mathcal R(c_*e^t)$ and
$w_0(t)=z r_1(t+i\sigma)+z^{-1}r_1(t-i\sigma)$ with
$z=e^{-i\delta}$. Apply the contour argument of
\eqref{eq:circle-reconst} to $r_1(t)-c_*J_\chi e^t$.
The two ends are controlled by Lemma~\ref{lem:circle-uv-var}.
Its linear equation gives
\[
 r_1(t)=c_*J_\chi e^t+
       \int_{\mathbb R}\frac{m_{\rm e}(v)w_0(v)}{2\pi\cosh(t-v)}\,dv .
\]
Add the two shifts with coefficients $z,z^{-1}$. The combined
convolution has symbol $p_\delta$, whence
\[
 w_0=2c_* J_\chi\cos(\sigma-\delta)e^t+P_\delta(m_{\rm e}w_0).
\]
As $t\to-\infty$, \eqref{eq:circle-uv-zero} gives
$w_0(t)\sim 2(\beta c_*)^p M_p\cos(p\sigma-\delta)e^{pt}$.
At $+\infty$ the difference from the displayed driving term is
$O(e^{-t})$. Since
$\cos(\sigma-\delta)=\sin(a_0-\delta)>0$ and
$\cos(p\sigma-\delta)=\cos(\pi p/2)$, uniqueness in
Lemma~\ref{lem:circle-uv-cross} yields
\[
 C_\delta=\frac{(\beta c_*)^p M_p\cos(\pi p/2)}
                         {c_*J_\chi\sin(a_0-\delta)} .
\]
For clarity put $y=(1-x)/2$, $z_0=(1-p)/2=dy$, so
$a_0-\delta=2\pi y$. Using $\beta c_*=c_\beta/\pi$ gives
\begin{align*}
 C_\delta&=\frac{(\beta c_*)^p}{c_*}\,
 Q\frac{\sin(\pi z_0)\Gamma(-z_0)}
          {\sin(2\pi y)\Gamma(-y)\Gamma(1/2+y)}
   \frac{\Gamma(1-p/2)^2}{\Gamma(p/2)}\\
 &=\left(\frac{\pi}{c_\beta}\right)^{1-p}
 \frac{\Gamma(1-p/2)^2\Gamma((1-x)/2)\Gamma(x/2)}
      {2\pi\Gamma(p/2)\Gamma((1-p)/2)} .
\end{align*}
The trigonometric ratio including the three gamma factors in
the first line is $\Gamma(y)\Gamma(1/2-y)/(2\pi d\Gamma(z_0))$
by gamma reflection. Finally duplication and reflection give
\[
 \frac{b(p)}{\tan(\pi p/2)b(p/2)^4}
 =\frac{2^{2p-1}\Gamma(1-p/2)^4}
        {\Gamma(p/2)^2\Gamma((1-p)/2)^2},\qquad
 \frac{b((1-x)/2)b(x/2)}{\sin(\pi x)}
 =\frac{\Gamma((1-x)/2)^2\Gamma(x/2)^2}{2\pi^2}.
\]
With $a_0/\pi=1/d$, substitution in \eqref{eq:circle-uv-cross}
gives the second limit in \eqref{eq:circle-uv-ratio}.
\end{proof}

\section{Normalization and continuation}\label{sec:closure}
\subsection{Identification at weak coupling}
\begin{theorem}[Conditional identification of the exponential field]
\label{th:bridge-final}
Assume the hypotheses of Proposition~\ref{prop:bridge-R} and
the ultraviolet comparison of Theorem~\ref{th:circle-uv-ratio}.
Take $0<\beta^2<1/20$ and $R>0$ with the mass-one convention.
For $|\alpha|<Q$ the identity is
\begin{equation}\label{eq:bridge-final}
 \boxed{\displaystyle
 U_G(\alpha;R,\mu_\beta)
  =g(\alpha) D_R(\alpha)
  =g(\alpha)\frac{d_W(e^{-i\pi\alpha/Q})}{d_W(1)} .}
\end{equation}
In particular, for every $-Q<\alpha<Q-2\beta$ one has
\begin{equation}\label{eq:bridge-shift}
 \frac{U_G(\alpha+2\beta)g(\alpha)}
      {U_G(\alpha)g(\alpha+2\beta)}
  =1+\frac{2\sin(\pi\alpha/Q+\phi)}{\pi}
              \int_\R e^{-s}n(s)h_\alpha(s)\,ds .
\end{equation}
\end{theorem}

\begin{proof}
The proof of Proposition~\ref{prop:bridge-R} verifies
\textup{(M)} and \textup{(R)} under the stated assumptions.
Equation~\eqref{eq:circle-uv-ratio} supplies \textup{(U)} since the common coefficient is finite and strictly positive for
$0<\alpha<Q-2\beta$. Apply Theorem~\ref{th:comparison}, using
Proposition~\ref{prop:ggvcontinuity} at rational $k$. This gives
$U_G=gD_R$ throughout the asserted interval. Theorem~\ref{th:fold}
converts $D_R$ to the other determinant, and
Proposition~\ref{prop:de-shift} gives \eqref{eq:bridge-shift}.
\end{proof}

\subsection{Recovering the energy from the interaction field}
\begin{corollary}\label{cor:energyintegral}
Under the assumptions of Theorem~\ref{th:bridge-final} and Proposition~\ref{prop:bridge-int}, for $0<k<1/20$, put $d=2+2k$.
For arbitrary $\mu>0$, $m=(\mu/\mu_\beta)^{1/d}$ and physical
circumference $R$, the energy identity is
\begin{equation}\label{eq:bridge-final-energy}
 \boxed{\displaystyle
 \frac{\lambda_\gamma(\mu r^d)}r
  =\frac{\pi}{6R}+\frac{m^2R}{8\sin\phi}
      -\frac{m}{2\pi}\int_{\mathbb R}\cosh t\, L_{mR}(t)\,dt ,
 \qquad r=\frac R{2\pi}.}
\end{equation}
\end{corollary}
\begin{proof}
At $m=1$ use Theorem~\ref{th:bridge-final} at $\alpha=2\beta$
for all circumferences in $(0,R]$. It makes the right side of
\eqref{eq:bridge-defect} zero. Substitute the definition of
$\Lambda_L$ and multiply by $1/r$. Replacing the circumference by
$mR$ in the dimensionless identity gives the result at general mass.
The term $\pi/(6R)$ comes from the free oscillator convention.
\end{proof}

\subsection{Continuation of scalar observables}\label{sec:bridge-subcritical}
The preceding operator argument is confined to weak coupling.
For the scalar functions we need another input, analyticity
in the \emph{exponent} of the interaction. The role of the trace
with one insertion is explained in Appendix~\ref{sec:ac-vertex}.
The uninserted trace also occurs in \cite[Thm.~144.10]{Cyl}.
Analyticity of that trace alone does not give the required
control of a singular insertion.

\begin{theorem}[Conditional subcritical extension]\label{th:bridge-subcritical}
Suppose the conclusions of Theorem~\ref{th:bridge-final} and Corollary~\ref{cor:energyintegral} on their open coupling interval.
Assume also Theorem~\ref{th:ac} and the local analyticity in
Proposition~\ref{prop:localalpha}. Then for $0<\beta<1$,
$R,\mu>0$, $m=(\mu/\mu_\beta)^{1/(2+2\beta^2)}$,
\begin{align}
 E_G(R,\mu)&=\frac{\pi}{6R}+\frac{m^2 R}{8\sin\phi}
         -\frac m{2\pi}\int_\R\cosh(t)L_{mR}(t)\,dt ,
 \label{eq:bridge-subE}\\
 U_G(\alpha;R,\mu)&=m^{-\alpha^2/2}\,g(\alpha)\,D_{mR}(\alpha),
                  \qquad |\alpha|<Q .
 \label{eq:bridge-subU}
\end{align}
The functions on the right are the explicit ones in the
conventions and Section~\ref{sec:reduction}. In particular $g$ uses mass one.
\end{theorem}

\begin{proof}
First fix the circumference and use $\mu=\mu_\beta$.
The function $\mu_\beta$ is strictly positive and real analytic
when $0<\beta<1$. The TBA at fixed $R$ is analytic locally in
$\beta$ by the implicit function theorem on bounded continuous
functions applied to $G=S*L$ with
$L(t)=\log(1+\exp(G(t)-R\cosh t))$.
Indeed $S$ is an $L^1$-valued holomorphic function near any fixed
$\phi\in(0,\pi/2]$, by its explicit formula. At real parameters
$\|SM_n\|\le\|n\|_\infty\le e^{-R}<1$. This last inequality follows
from the invariant ball used in Theorem~\ref{th:bridge-energy}.
The logarithm at nearby parameters has a single branch by uniform
control on a compact interval and exponential decay on the tails.
The same tail bound holds for $n$, so the energy integral is
holomorphic there.

The multipliers of $P_\pm$ in Section~\ref{sec:reduction} have analytic square roots
given, for example, by $e^{\phi\xi/2}/\sqrt{1+e^{\pi\xi}}$ for $P_+$.
They decay exponentially, locally uniformly in the parameters.
Use also $\sqrt n=e^{(G-R\cosh)/2}/(1+\exp(G-R\cosh))^{1/2}$
with the branch positive on the real data. Each product of a square
root multiplier and multiplication by $\sqrt n$ is analytic in
Hilbert--Schmidt norm by the Fourier formula. Their paired products
are analytic in trace norm. The Fredholm determinants are therefore
holomorphic near the fixed real parameters. The denominator is
positive there on the real axis by Section~\ref{sec:reduction}. In $g$, the two terms
in brackets cancel at $t=0$ leaving $O(t)$. At infinity there
is exponential decay locally uniformly when $|\alpha|<Q$ and
$\beta$ is sufficiently close to its real value. This proves
the required real analyticity of $g$ as well.

Now apply Corollary~\ref{cor:ac-persistence}. On any compact
subinterval of $0<\gamma<2$ joining a target value to the
weak-coupling interval, the marked trace argument is needed
only for a fixed small interval about $\alpha=0$. At the target
coupling, analyticity in $\alpha$ extends the identity to its
full open interval. Thus both identities follow in mass-one units.

Finally $\mu r^{2+2\beta^2}=\mu_\beta(mr)^{2+2\beta^2}$.
The unit-radius Hamiltonian and ground vector are the same on
the two sides of this change of variables. The physical energy
has prefactor $1/r$ and the physical insertion has prefactor
$r^{\alpha^2/2}$. This gives the displayed powers of $m$.
\end{proof}

\subsection{A separate endpoint limit}
The original GGV construction assumes $\gamma<2$. At fixed mass $m$
one has $(2-\gamma)\mu\to m^4c_1^4/\pi$ as $\gamma\uparrow2$.
Proposition~\ref{prop:ggvcritical} in Appendix~\ref{sec:ggvcritical}
describes the additional convergence of random measures and ground
states needed for this limit. The scalar classification at the
self-dual point in \cite[Thm.~180.4 and Remark~180.5]{Cyl} concerns
a different assertion.
\begin{corollary}[The endpoint under the proposed extension]
\label{cor:bridge-critical}
Let $\mu=\mu_\beta m^{2+2\beta^2}$ with fixed $m>0$. For
$\gamma\uparrow2$, the physical energy $E_{G,*}(R)=\lambda_*/r$ and the
limiting physical insertions (including $r^{\alpha^2/2}$) satisfy \eqref{eq:bridge-subE} and
\eqref{eq:bridge-subU} at $\phi=\pi/2$, $Q=2$, $|\alpha|<2$,
provided the subcritical identities and Proposition~\ref{prop:ggvcritical} hold.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:ggvcritical} applies with
$\kappa=m^4c_1^4/\pi$. Its proof includes convergence of the
energy. The arguments on the right sides of
Theorem~\ref{th:bridge-subcritical} work locally up to $\phi=\pi/2$
and $\beta=1$ for $g$, $L$ and $D$. The singular $\mu_\beta$
occurs only on the probabilistic side when $m$ is fixed.
At this endpoint $P_+=P_-=K*$ and
$K_\alpha=2\cos(\pi\alpha/2)M_{\sqrt n}(K*)M_{\sqrt n}$, which
also gives direct trace-norm continuity.
\end{proof}

\section{The odd cutoff in Lukyanov's integral}
\label{sec:bridge-original}

We make the finite-dimensional normalization explicit. Take $m=1$,
$b=\beta^{-1}$ and $N=2M+1$. Write
$\xi=bQ t$ for the separation coordinate as in
\cite[App.~B, footnote~1]{Wang}. This convention is material:
Appendix~\ref{sec:bridge-dictionary} explains the discrepancy with
the printed rapidity conversion. Define the weight directly from
the TBA by
\[
 W_R(t)=\exp\left\{-\frac{R\cosh t}{\sin\phi}
       +\frac1\pi\int_\R\frac{L_R(s)}{\cosh(t-s)}\,ds\right\}.
\]
It is the square of the vacuum Baxter function in this coordinate.
Then \cite[Eq.~(13), published numbering]{Luk} and
\cite[Eqs.~(2.1)--(2.3)]{Wang} give the convention
\begin{align}
 I_M(R,a)&=\frac{2^{N(N-1)/2}Q^N}{N!}
 \int_{\R^N}\prod_{j=1}^{N}W_R(t_j)e^{2aQt_j}\notag\\[-2pt]
 &\qquad{}\times\prod_{i<j}
 \sinh\!\big(bQ(t_i-t_j)\big)
 \sinh\!\big((Q/b)(t_i-t_j)\big)\,d^Nt .\label{eq:finiteI}
\end{align}
The prefactor cancels from $I_M(R,a)/I_M(R,0)$.
Put
\[
 C_b=\frac{\Gamma(1/(2(1+b^2)))\,\Gamma(1/(2(1+b^{-2})))}{\sqrt\pi}.
\]
Wang \cite[Cor.~2.2 and Eqs.~(2.9)--(2.10)]{Wang} obtains
\begin{equation}\label{eq:bridge-Wang}
 \lim_{M\to\infty}
 \left(\frac{4\pi M}{R}\right)^{-2a^2}
 \frac{I_M(R,a)}{I_M(R,0)}
 =\left(\frac{C_b\sin\phi}{2\pi}\right)^{2a^2}
       \frac{d_W(e^{-2\pi i a/Q})}{d_W(1)} .
\end{equation}
This is an external large-$N$ input. In fact the leading term of
the logarithmic ratio is $2a^2\log((2M+1)C_b\sin\phi/R)+o(1)$
before adding the determinant term. This explains the factor
$2\pi$. The sign in the determinant comes separately from
$(-1)^{2M+1}=-1$ in the ratio theorem.

For clarity, the bulk formula $g(2a)$ in the conventions agrees
with the expression in Lukyanov at the reciprocal coupling.
If $k=\beta^2$, the Gamma recurrence gives
$c_{1/\beta}=c_\beta/k$. In the integral for $g$ at $1/\beta$,
substitution $t=ks$ interchanges the two hyperbolic sine factors
in the denominator and restores the remaining terms at $\beta$,
except for the subtraction. Its change is
\[
 \frac{\alpha^2}{2}\int_0^\infty
       \frac{e^{-2ks}-e^{-2s}}s\,ds
       =-\frac{\alpha^2}{2}\log k .
\]
This cancels the change from the prefactor.

Thus the normalization and the conclusion sought in Lukyanov's
variables are
\begin{align}
 \kappa_a&=g(2a)\left(\frac{2\pi}{C_b\sin\phi}\right)^{2a^2},
 \label{eq:bridge-kappa}\\
 U_G(2a;R,\mu_\beta)&=
 \kappa_a\lim_{M\to\infty}
 \left(\frac{4\pi M}{R}\right)^{-2a^2}
 \frac{I_M(R,a)}{I_M(R,0)} .
 \label{eq:bridge-Luk}
\end{align}
Equation \eqref{eq:bridge-kappa} is Wang's (10.2) with the explicit
bulk formula. Given \eqref{eq:bridge-Wang}, the remaining assertion
\eqref{eq:bridge-Luk} is exactly \eqref{eq:bridge-final} in the
weak range, or \eqref{eq:bridge-subU} with its extra continuation
argument. At $\beta=1$ the interpretation is conditional on Corollary~\ref{cor:bridge-critical}. In the proposed identity the limit of the
probabilistic expectation as $R\to\infty$ is then $g(2a)$ in
mass-one units. Indeed $\int n\to0$ and the Hilbert--Schmidt
factorization used above gives $\|K_\alpha\|_1\to0$.
No independent infinite-volume formula for the probabilistic
expectation was assumed.

\clearpage
\section{Conclusion}\label{sec:end}
The finite-circumference comparison separates into three statements.
The normalized vacuum solution and the Wronskian fix $n_R$. The local matrix element
in \eqref{eq:dtwist-F} must produce the boundary equation
\eqref{eq:bridge-seam} and the common radius factor in
\eqref{eq:bridge-fuse}. Finally one ultraviolet shift fixes
the remaining normalization. Only the last two steps concern the
variable local field. In particular, the ratio \eqref{eq:twoR-main}
would remain valid under the first two hypotheses of
Theorem~\ref{th:comparison} even if the ultraviolet evaluation were
unavailable.

The table records which estimates need independent verification
to establish the application to the GGV model. The comparison
theorem applies to any construction satisfying its hypotheses.

\medskip
\noindent\begin{tabular}{@{}p{.29\linewidth}p{.66\linewidth}@{}}
\toprule
Input & Required conclusion and location\\
\midrule
Reflection \textup{(R)}
 & Extension of $U_G/g$ through the reflection point.
 Proposition~\ref{prop:lref} and Lemma~\ref{lem:reflection-collar}.\\[4pt]
Boundary equation in \textup{(M)}
 & Vacuum identification, passage of the spin through the
 insertion, and control in complex rapidity.
 Theorems~\ref{th:bridge-main}, \ref{th:dnormal} and \ref{th:dtwist},
 Appendix~\ref{sec:spin-supplement}.\\[4pt]
Coefficients in \textup{(M)}
 & Removal of the point cutoff and factorization with the same
 power of $r$. Theorem~\ref{th:matrix-cutoff},
 Proposition~\ref{prop:matrix-factor} and
 Appendix~\ref{sec:marked-supplement}.\\[4pt]
Normalization \textup{(U)}
 & Matching Liouville and determinant limits.
 Proposition~\ref{prop:ggvwall} and Theorem~\ref{th:circle-uv-ratio}.\\[4pt]
Extension beyond $k<1/20$
 & Real analyticity of the trace with an insertion near zero.
 Theorem~\ref{th:ac}. The rescaled endpoint also needs
 Proposition~\ref{prop:ggvcritical}.\\
\bottomrule
\end{tabular}

\paragraph{Acknowledgment and attribution.}
We acknowledge T.~S.~Gunaratnam's public repository
\emph{Integrable QFTs} and the three manuscripts
\cite{Plane,Cyl,Toda}. The comparison in Section~\ref{sec:overlap}
led us to restrict the present work to the local-field problem.
In particular we do not include a separate treatment of the full
excited-state spectrum. The overlapping operator arguments are
retained where a specific normalization, a complex-rapidity bound
or a singular matrix element enters the proposed proof.
The repository describes its use of generative models. This
research draft was also prepared with generative AI and requires
independent mathematical review.

\clearpage
\appendix
\renewcommand{\sectionmark}[1]{\markboth{Appendix \thesection}{}}
\phantomsection
\addcontentsline{toc}{part}{Appendices}
\noindent{\large\scshape Technical appendices}\par\medskip
\noindent
Appendices~\ref{app:fold}--\ref{sec:reflection-collar} treat the
determinants and the probabilistic symmetries.
Appendices~\ref{sec:circle-law}--\ref{sec:circle-edge} supply the
circle transform used both in the vacuum calculation and in
the ultraviolet analysis. The operator arguments run from
Appendix~\ref{sec:weak-backlund} to Appendix~\ref{sec:dnormal}.
The two point insertions are treated in
Appendices~\ref{app:points}--\ref{sec:marked-supplement}.
The remaining appendices concern small circumference, continuation
in the interaction exponent and the rescaled endpoint.

\section{Reduction of the normalized Fredholm determinant}\label{app:fold}
We prove Theorem~\ref{th:fold} with the notation of
Section~\ref{sec:reduction}. The first step compares the null
spaces of the two operator families. We then keep track of
multiplicities and use the growth of the determinants.

\subsection{Fourier boundary values on two strips}

Put $\ell=\pi-\phi$, $h=\ell/2$ and
\[
 X=e^{-\ell\xi},\qquad Y=e^{-\phi\xi},\qquad
 p_+=\frac{X}{1+XY},\quad p_-=\frac{Y}{1+XY}.
\]
These are the Fourier symbols of $P_\pm$ defined in Section~\ref{sec:reduction}. Indeed
$2\pi q_\psi(t)=1/\cosh(t+i(\pi/2-\psi))$. In our convention
\[
 \mathcal F(\operatorname{sech} t)=\frac{\pi}{\cosh(\pi\xi/2)},
 \qquad
 \mathcal F(\operatorname{sech}^2 t)=\frac{\pi\xi}{\sinh(\pi\xi/2)} .
\]
Both identities follow by putting $u=e^{2t}$ and using the beta
integral. Translation of the argument by $iv$ multiplies the
transform by $e^{-v\xi}$ for $|v|<\pi/2$.

We first compute $A$ at height $h$. Write $g=G-L$ and let $c_v(t)$
be the integral term in the exponent of \eqref{eq:A} evaluated at
$t+iv$. For $0\le v<h$, $c_v$ tends to zero at both ends since
$g$ is Schwartz and $\int g=0$. Its derivative is Schwartz.
Transforming that derivative gives
\[
 \widehat c_v(\xi)
   =-\frac{e^{-(\phi/2+v)\xi}}{\sinh(\pi\xi/2)}
       (p_++p_--1)\widehat L(\xi).
\]
The apparent singularity at zero is removable since
$p_++p_--1=-(1-X)(1-Y)/(1+XY)$. For $|\xi|\ge1$ the
multiplier is uniformly bounded up to $v=h$. Fourier inversion
therefore gives a smooth boundary value with uniform convergence
of every derivative. In particular $A$ is bounded and continuous
on this closed strip, with uniform double exponential decay at the
ends from the term $iR\sinh(t+iv+i\phi/2)$.
At $v=h$ the multiplier on $\widehat g$ is $1-\coth(\pi\xi/2)$.
Since $-R\cosh+G-L=\log n$, we obtain, with
$A^*(t)=\overline{A(\bar t)}$ on the reflected strip,
\begin{equation}\label{eq:boundary}
 a_+(t):=A(t+ih)=n(t)e^{J(t)},\qquad
 a_-(t):=A^*(t-ih)=n(t)e^{-J(t)},\qquad
 \widehat J=\frac{(1-X)(1-Y)}{1-XY}\widehat L .
\end{equation}
The multiplier defining $J$ is real and odd, so $J$ is purely
imaginary.

For $f\in L^2(\R)$ write $f_{[v]}$ for the function with transform
$e^{-v\xi}\widehat f$ whenever this belongs to $L^2$.
Call $(f_0,f_1)$ a strip pair of width $s>0$ if both entries are
in $L^2$ and $\widehat f_1=e^{-s\xi}\widehat f_0$.
Interpolating by the same multipliers at heights $0\le v\le s$
gives a holomorphic function in the interior with $L^2$ convergence
at both edges. Conversely, for a holomorphic function with bounded
horizontal $L^2$ norms and these edge limits the multiplier relation
follows by Fourier transformation of the Cauchy--Riemann equation
on compact frequency intervals. Thus multiplication by a bounded
holomorphic function continuous up to the edges preserves strip pairs.

We now show that $f=W_z f$ is equivalent to a pair $(f_0,f_1)$
of width $\ell$ and a pair $(k_0,k_1)$ of width $\phi$ obeying
\begin{equation}\label{eq:sew}
 k_0=f_1-z^{-1}a_- f_0,\qquad k_1=-f_0+z a_+ f_1 .
\end{equation}
Suppose $f=W_zf$ and $f_{[\pm v]}$ exist for some $0\le v\le h$,
initially $v=0$. Set
\[
 b_+(v)=A(\cdot+iv) f_{[v]},\qquad
 b_-(v)=A^*(\cdot-iv) f_{[-v]}.
\]
By strip multiplication their transforms are
$e^{-v\xi}\widehat{Af}$ and $e^{v\xi}\widehat{\bar A f}$.
Hence the equation on compact frequency intervals gives
\[
 e^{-w\xi}\widehat f
 =z e^{-(w-v)\xi}p_+\widehat{b_+(v)}
       +z^{-1}e^{-(w+v)\xi}p_-\widehat{b_-(v)} .
\]
Both multipliers on the right have modulus at most one for
$|w|\le\min(v+\phi,\ell-v)$. This proves that $f_{[w]}$ exists
there. Since $\ell-v\ge h$, iterating finitely many times gives
both traces $f_0=f_{[-h]}$ and $f_1=f_{[h]}$.
Setting $v=h$ and $w=\pm h$ gives
\begin{equation}\label{eq:edges}
 \widehat f_1=\frac{zX\widehat{a_+f_1}
                 +z^{-1}XY\widehat{a_-f_0}}{1+XY},
 \qquad
 \widehat f_0=\frac{z\widehat{a_+f_1}
                 +z^{-1}Y\widehat{a_-f_0}}{1+XY}.
\end{equation}
In particular both edge multipliers $1/(1+XY)$ and $XY/(1+XY)$
are retained even though the corresponding translated kernels
have poles.

Equation~\eqref{eq:edges} is equivalent to
$\widehat f_1=X\widehat f_0$ and $\widehat k_1=Y\widehat k_0$
with \eqref{eq:sew}. Conversely, for these pairs set
$\widehat f=e^{-h\xi}\widehat f_0$. Strip multiplication gives
$\widehat{a_+f_1}=e^{-h\xi}\widehat{Af}$ and
$\widehat{a_-f_0}=e^{h\xi}\widehat{\bar A f}$.
Multiplying the second equation in \eqref{eq:edges} by $e^{-h\xi}$
recovers $f=W_z f$. This proves the equivalence entirely in $L^2$.

\subsection{Removing the phase}

Define the four boundary multipliers by
\begin{equation}\label{eq:gauge}
 \widehat{\log d_0}=\frac{1-Y}{1-XY}\widehat L,\quad
 \widehat{\log d_1}=X\widehat{\log d_0},\quad
 \widehat{\log e_0}=-\frac{1-X}{1-XY}\widehat L,\quad
 \widehat{\log e_1}=Y\widehat{\log e_0}.
\end{equation}
At $\xi=0$ take the continuous values. All four symbols acting on
$\widehat L$ are bounded. At intermediate heights the Fourier
transforms of the logarithms are bounded by the sum of the two
endpoint moduli, hence uniformly integrable. Exponentiating gives
bounded holomorphic multipliers with bounded holomorphic inverses.
Direct subtraction gives
\[
 d_1/d_0=e^{-J},\qquad e_1/e_0=e^{J},\qquad
 e_0/d_1=e^{-L}=1-n,\qquad d_0/e_1=e^{L}.
\]
Write $f_j=d_j F_j$ and $k_j=e_j H_j$. These new unknowns are strip
pairs of the same widths. By \eqref{eq:sew} and \eqref{eq:boundary},
\[
 \binom{F_1}{H_1}
 =\begin{pmatrix} z^{-1}n&1-n\\ -(1+n)&zn\end{pmatrix}
     \binom{F_0}{H_0}.
\]
The part containing $n$ has rank one. Put $w=F_0-zH_0$. The strip
equations and their solution read
\[
 \begin{pmatrix}X&-1\\1&Y\end{pmatrix}
 \binom{\widehat F_0}{\widehat H_0}
 =\binom{z^{-1}}{-1}\widehat{nw},
 \qquad
 \binom{\widehat F_0}{\widehat H_0}
 =\frac1{1+XY}\binom{Yz^{-1}-1}{-z^{-1}-X}\widehat{nw}.
\]
It follows that $w=B_z w$. Conversely a solution of this last
equation recovers $F_0,H_0$ by the displayed formula and $F_1,H_1$
by the strip equations. All four resulting Fourier multipliers
are bounded. These constructions are mutual inverses.

We will need the same equivalence to first order in $z$ at
$z_0\ne0$. Take coefficients in $\C[\epsilon]/(\epsilon^2)$,
put $z=z_0+\epsilon$ and $z^{-1}=z_0^{-1}-\epsilon z_0^{-2}$.
Every bound on Fourier multiplication above applies separately
to both coefficients, and all identities are algebraic over this
ring. Thus the correspondence preserves a solution to first order
and takes a nonzero constant coefficient to a nonzero one.

\subsection{Location and simplicity of the zeros}

\begin{lemma}\label{lem:fold-simple}
Every zero of either determinant is simple. Their common zero set
consists of reciprocal pairs $e^{\pm\rho_j}$ with
$R<\rho_1<\rho_2<\cdots$ and $\rho_j\to\infty$.
\end{lemma}

\begin{proof}
Put
\[
 T_\pm=M_{\sqrt n}P_\pm M_{\sqrt n},\qquad
 \mathcal K[z]=zT_++z^{-1}T_- .
\]
Since $n>0$ and $p_\pm>0$, both $T_\pm$ have strictly positive
quadratic forms. Also $T_++T_-\le e^{-R}I$ because
$p_++p_-\le1$ and $n\le e^{-R}$.
We have $\det(I-\mathcal K[z])=d_B(z)$ by cyclicity.
In fact $w\mapsto v=\sqrt n\,w$ is a bijection of the null spaces
of $I-B_z$ and $I-\mathcal K[z]$, with inverse
$v\mapsto (zP_++z^{-1}P_-)(\sqrt n\,v)$.
These formulas also work to first order.

For a unit vector $v=\mathcal K[z]v$ put
$a=\langle v,T_+v\rangle$ and $b=\langle v,T_-v\rangle$.
Then
\[
 1=az+b/z,\qquad a,b>0,\qquad a+b\le e^{-R}<1 .
\]
The polynomial $a x^2-x+b$ has one root in $(0,1)$ and one in
$(1,\infty)$ by its signs at zero, one and infinity. Thus $z$ is
positive real, and the strict inequality
$1<\max(z,z^{-1})(a+b)$ shows $|\log z|>R$.
Furthermore $a-b/z^2$ is nonzero, since the two roots are distinct.
A first-order solution $v+\epsilon v_1$ at this point would satisfy
\[
 (I-\mathcal K[z])v_1=\mathcal K'[z]v .
\]
Taking the inner product with $v$ contradicts self-adjointness of
$\mathcal K[z]$ and $\langle v,\mathcal K'[z]v\rangle=a-b/z^2$.

To see that the nullity is one, set $\zeta=e^{-2i\phi}z$ and
$w_\pm(t)=\sqrt{n(t)}e^{\pm t}$. The elementary identity
$e^{2x-2i\psi}q_\psi(x)=q_\psi(x)-i e^{x-i\psi}/\pi$ gives
\begin{equation}\label{eq:fold-rank-one}
 e^{2(t-s)}\mathcal K[\zeta](t,s)
 =\mathcal K[z](t,s)
  -\frac{i}{\pi}(z e^{-i\phi}-z^{-1}e^{i\phi})w_+(t)w_-(s).
\end{equation}
The kernel on the left defines a trace-class operator by the right
side. Its determinant in the convention $K\mapsto\det(I-K)$ is
$d_B(\zeta)$, since the compressions to $[-M,M]$ are similar to
the corresponding compressions of $\mathcal K[\zeta]$ and both
converge in trace norm. Now $\zeta$ is outside the positive real
axis, also for $\phi=\pi/2$, so $d_B(\zeta)\ne0$.
A rank-one perturbation could not restore invertibility if the
nullity of $I-\mathcal K[z]$ exceeded one.

For completeness consider a trace-class holomorphic family
$K(z)$ for which $I-K(z_0)$ has nullity one. Choose a finite-rank
orthogonal projection such that the compression of $K(z_0)$ to the
complement has norm below one. The complementary block of
$I-K(z)$ is then invertible near $z_0$. Block elimination by
holomorphic triangular matrices with finite-rank off-diagonal
entries reduces the family to the complementary block and a finite
Schur complement $M(z)$. It preserves first-order solutions and
changes the determinant of $M$ only by a nonvanishing factor.
Constant invertible row and column operations give
$M(z_0)=\operatorname{diag}(0,I)$. If the determinant had order
at least two, then $M'_{11}(z_0)=0$. The vector $e_1$ would
extend to a first-order solution, by solving for the remaining
coordinates of the linear coefficient against the identity block.
This is impossible here for either $B_z$ or $W_z$ by the preceding
correspondences. Thus both determinants have simple zeros.

Finally $T_+$ is compact, strictly positive and of infinite rank.
For real $z\ge1$ the $j$th largest eigenvalue of $\mathcal K[z]$
is continuous, is less than one at $z=1$, and is bounded below by
$z$ times the $j$th largest eigenvalue of $T_+$. Hence it crosses
one for each $j$. The crossing points for different $j$ are
distinct by the nullity calculation. Parity interchanges the
two signs and gives the reciprocal zeros. There is no finite
accumulation in $\C^*$ since the determinants are holomorphic
and nonzero at one.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:fold}]
Parity $t\mapsto-t$ interchanges $P_\pm$, sends $A$ to $\bar A$
and fixes $n$. Thus both determinants are invariant under
$z\mapsto z^{-1}$ and descend to entire functions of
$v=z+z^{-1}$. At $v=\pm2$ use $z=\pm e^s$ and evenness in $s$.
By Lemma~\ref{lem:fold-simple} the zeros of both descended
functions are precisely the simple zeros $v_j=2\cosh\rho_j$.

A Schwartz kernel has singular values $O_m(j^{-m})$ for every
$m$, by applying powers of the harmonic oscillator in the first
variable and using its spectrum. The singular value inequality for
sums and the trace determinant bound therefore give, for either
determinant and $m>1$,
\[
 \log|d(z)|\le
 \sum_{j\ge1}\log\big(1+C_m(|z|+|z|^{-1})j^{-m}\big)
 \le C'_m(1+|v|)^{1/m}.
\]
Here $|z|+|z|^{-1}\le |v|+2$ and the sum is bounded by the integral
on $(0,\infty)$. Both descended functions have order less than one.
Hadamard factorization at $v=2$ gives the locally uniformly
convergent product
\begin{equation}\label{eq:fold-product}
 \frac{d_W(z)}{d_W(1)}=\frac{d_B(z)}{d_B(1)}
   =\prod_{j\ge1}\left(1+\frac{2-z-z^{-1}}{2\cosh\rho_j-2}\right).
\end{equation}
This proves \eqref{eq:fold} and positivity on the unit circle.
For $z=e^{-i\pi\alpha/Q}$ the individual factors are
$1+\sin^2(\pi\alpha/(2Q))/\sinh^2(\rho_j/2)$.
\end{proof}

\section{The determinant at the interaction parameter}\label{app:interaction}
We use the notation of Section~\ref{sec:interaction-main}.
Throughout, $\gamma=2\beta$ and the mass is one unless a factor
of $m$ is displayed explicitly.
\begin{proposition}[Interaction insertion]\label{prop:de-interaction}
Write $I(R)=\int_{\mathbb R}\cosh(t)L(t)\,dt$.  Then
\begin{equation}\label{eq:de-interaction}
 D(\gamma)=1-\frac{2\sin\phi}{\pi R}\big(I(R)+R I'(R)\big).
\end{equation}
\end{proposition}
\begin{proof}
Differentiate $\varepsilon=R\cosh-SL$, with
$L=\log(1+e^{-\varepsilon})$, in $R$ and $t$ to obtain
\[
 (I-SM_n)\partial_R\varepsilon=\cosh t,\qquad
 (I-SM_n)\partial_t\varepsilon=R\sinh t .
\]
For the first differentiation one can use the implicit function theorem
for $G=R\cosh-\varepsilon$ in the space of bounded continuous functions.
On a neighborhood of any fixed $R>0$ and bounded $G$, the derivative
of $\log(1+e^{G-R\cosh})$ in $R$ at fixed $G$ is bounded and decays
faster than any exponential.  The derivative in $G$ of the fixed-point
map has sup norm at most $\|n\|_\infty<1$ at the solution.
The second differentiation follows by integration by parts.
Thus $h_0=\partial_R\varepsilon+R^{-1}\partial_t\varepsilon$.
By parity and $\partial_t L=-n\partial_t\varepsilon$,
\[
 \int_{\mathbb R} e^{-t} n h_0\,dt
 =-I'(R)+\frac1R\int_{\mathbb R}\sinh(t)\partial_t L(t)\,dt
 =-I'(R)-\frac{I(R)}R .
\]
Use $D(0)=1$ in \eqref{eq:de-shift}.
\end{proof}

\begin{lemma}[Bulk factor at the interaction]\label{lemma:de-bulk}
Let $0<\beta<1$ and put $x=\beta^2$, $y=x/(1+x)=\phi/\pi$.
For the mass-one conventions
\[
 c_\beta=\frac{\Gamma((1-y)/2)\Gamma(1+y/2)}{4\sqrt\pi},\qquad
 \mu_\beta=-\frac{\Gamma(-x)}{\pi\Gamma(1+x)}\,
                c_\beta^{2+2x},
\]
the prescribed infinite-volume factor satisfies
\begin{equation}\label{eq:de-bulk}
 g(\gamma)=\mathcal G_\beta=
 \frac{1}{16(1+\beta^2)\mu_\beta\sin\phi}.
\end{equation}
\end{lemma}
\begin{proof}
The fraction subtracted in the bulk integral at $a=\beta$ obeys
\[
 \frac{\sinh^2(2xt)}{2\sinh(xt)\sinh(t)\cosh((1+x)t)}
 =\sinh(2xt)\big(\coth t-\tanh((1+x)t)\big).
\]
Consequently, with $u=2t$ in the first integral and $v=2(1+x)t$
in the second,
\begin{align*}
 \log\big(c_\beta^{2x}g(\gamma)\big)
 &=\int_0^\infty
     \left(2xe^{-u}-\frac{2\sinh(xu)}{e^u-1}\right)\frac{du}{u}
    -\int_0^\infty\frac{2\sinh(yv)}{e^v+1}\frac{dv}{v}.
\end{align*}
The first integral is $\log(\Gamma(1+x)/\Gamma(1-x))$ by the
integral for $\log\Gamma$.  In the second, expand $(e^v+1)^{-1}$
in pairs $e^{-(2j-1)v}-e^{-2jv}$, $j\geq1$. The pairs are nonnegative,
so monotone convergence and Frullani's integral give
\begin{align*}
 \exp\left(-\int_0^\infty\frac{2\sinh(yv)}{e^v+1}\frac{dv}{v}\right)
 &=\prod_{j\geq1}
   \frac{(2j-1-y)(2j+y)}{(2j-1+y)(2j-y)} \\
 &=\frac{\Gamma((1+y)/2)\Gamma(1-y/2)}
         {\Gamma((1-y)/2)\Gamma(1+y/2)}
 =\frac{\pi y}{16c_\beta^2\sin\phi}.
\end{align*}
The last step uses the reflection formula twice.  Substituting
$\Gamma(1-x)=-x\Gamma(-x)$ proves \eqref{eq:de-bulk}.
\end{proof}

To state the derivative with respect to the coupling, temporarily
restore a variable mass $m$ by $\mu=\mu_\beta m^{2+2\beta^2}$.
Define the TBA energy with its bulk term by
\[
 E_{\rm TBA}(R,\mu)=\frac{m^2R}{8\sin\phi}
                    -\frac{m}{2\pi} I(mR).
\]
Combining \eqref{eq:de-interaction} and \eqref{eq:de-bulk} yields the
exact mass-one identity
\begin{equation}\label{eq:de-energy}
 U_{\rm L}(\gamma)=g(\gamma)D(\gamma)
  =\left.\frac{1}{2R}\partial_\mu E_{\rm TBA}(R,\mu)
    \right|_{\mu=\mu_\beta}.
\end{equation}
The derivative holds $R$ and $\beta$ fixed.  A $\mu$-independent
additive term in the energy has no effect on \eqref{eq:de-energy}.

\section{The GGV ground state and local fields}\label{app:ggv}

\subsection{The interaction derivative and continuity on the probabilistic side}
\label{sec:ggvenergy}

Use the notation of Guillarmou--Gunaratnam--Vargas (GGV),
\emph{2d Sinh-Gordon model on the infinite cylinder}, \cite{GGV}.
Their radius is $r=R/(2\pi)$ here. Let $\lambda_\gamma(u)$ and
$\psi_{\gamma,u}$ denote the lowest eigenvalue and the normalized positive
ground state at unit radius and coupling $u$ per signed exponential. Set
\[
 d_\gamma=\gamma Q=2+\gamma^2/2,\qquad
 u=\mu r^{d_\gamma},\qquad E_G(R,\mu)=r^{-1}\lambda_\gamma(u).
\]
Throughout this subsection $0<\gamma=2\beta<2$.
Write $U_G(\alpha;R,\mu)$ for the physical GGV expectation
with arbitrary coupling $\mu$ per sign, so the ground state in
the circle formula is $\psi_{\gamma,\mu r^{d_\gamma}}$.
We suppress $R,\mu$ when fixed.

\begin{proposition}\label{prop:ggvenergy}
For every $R,\mu>0$, the energy $E_G(R,\mu)$ is real analytic in $\mu$,
tends to zero as $\mu\downarrow0$, and satisfies
\begin{equation}\label{eq:ggv-energy}
 U_G(\gamma)=\frac{r^{\gamma^2/2}}{4\pi}\lambda_\gamma'(u)
            =\frac{1}{2R}\partial_\mu E_G(R,\mu).
\end{equation}
The prime denotes differentiation in $u$ at fixed $\gamma$.
\end{proposition}

\begin{proof}
On a unit-radius slab $D_t=[0,t]\times\mathbb T$, $\mathbb T=\mathbb R/(2\pi\mathbb Z)$,
write $X_s=c+B_s+\varphi_s$, where $dc$ is Lebesgue measure, $B$ is Brownian
motion starting at zero and $\varphi_s$ is the stationary nonzero-mode field.
Write $\nu=dc\otimes\mathbb P_{\mathbb T}$ for the invariant free time-slice
measure and use $\mathbb E$ for expectation over the free processes, without $c$.
With the spacetime GMC measures of GGV, Section~2.3, define
\[
 A_t(c)=\sum_{\sigma=\pm1}e^{\sigma\gamma c}M_\gamma^\sigma(D_t),
 \qquad S_t(u)f(x)=\mathbb E_x[e^{-u A_t(c)}f(X_t)] .
\]
Here $\mathbb E_x$ conditions on the starting state $X_0=x$.
For $t>0$, $S_t(u)$ is operator-norm holomorphic in $\operatorname{Re}u>0$.
Indeed the coefficient of degree $k$ in its Taylor expansion about $u$ is
dominated in absolute value on $f$ by $(\operatorname{Re}u)^{-k}S_t(0)|f|$,
by the scalar exponential series. The free semigroup is a contraction.
By GGV, Theorem~1.1, $e^{-t\lambda_\gamma(u)}$ is a simple isolated top
eigenvalue for real $u>0$, so analytic perturbation theory applies.
Suppressing the indices on $\lambda$ and $\psi$, differentiation at real
$u$ gives
\[
 t\lambda_\gamma'(u)=-e^{t\lambda}\langle\psi,S_t'(u)\psi\rangle
 =e^{t\lambda}\int_{\mathbb R}\mathbb E[
 \psi(X_0)\psi(X_t)e^{-uA_t(c)}A_t(c)]\,dc
 =\langle A_t(c)\rangle_{1,u}.
\]
The last equality uses the stationary path law of GGV, Theorem~1.2,
extended by monotone convergence. This calculation uses only the
spacetime chaos. In particular, it does not require the potential to be
a multiplication operator on an individual time slice.

We verify that the last expectation is $4\pi t\,\langle V_\gamma\rangle_{1,u}$.
First integrate a smooth nonnegative test function compactly supported in
the slab interior against the circle approximations of
$M_\gamma^\sigma$. Under the free law, these integrals converge in $L^p$
for $1<p<4/\gamma^2$. Indeed, convergence in probability is GGV,
Proposition~2.2, and the uniform subcritical moment bound holds for any
slightly larger exponent below $4/\gamma^2$. For clarity, the latter bound
also follows by Kahane convexity comparison with a Fourier cutoff
$N=\lceil1/\epsilon\rceil$ plus an independent Gaussian of bounded variance.
For points separated by distance $\rho$ on a compact slab, circle-average
covariances of $\varphi$ are bounded above by
$\log(1/(\rho\vee\epsilon))+O(1)$ by the logarithmic mean-value formula,
and Fourier covariances are bounded below by
$\log(1/(\rho\vee N^{-1}))+O(1)$ by summation by parts.
The circle normalization differs from the variance normalization by a
bounded deterministic factor tending to one. The Fourier approximations
are the conditional expectations of the subcritical chaos given $B$ and
the retained modes, by the subcritical GMC martingale construction.
Their moments are bounded by GGV, Lemma~2.3.

Let $\Delta M$ denote the difference of the two integrals at finite
and limiting circle cutoff, without $e^{\sigma\gamma c}$. For $q=p/(p-1)$,
H\"older's inequality and free stationarity bound the error after weighting
by the ground states and $e^{-uA_t}$ by
\[
 \|e^{(\gamma+1)|c|}\psi\|_{L^{2q}(\nu)}
 \|\psi\|_{L^{2q}(\nu)}
 \|e^{-|c|}\Delta M\|_{L^p(dc\otimes\mathbb P)}=o(1).
\]
Both ground-state norms are finite by GGV, Lemma~3.10.
Time and angular translation invariance make the expectation of the
regularized vertex independent of its location. GGV, Theorem~1.3, now
identifies the expected measure as $\langle V_{\sigma\gamma}\rangle_{1,u}$
times area. Exhaust the open slab and use that the boundary carries zero
GMC mass, by absolute continuity of its free first moment with respect to
area. Field reflection identifies the two signs. This proves the unit-radius
formula. GGV, Theorem~1.3, gives the factor $r^{\gamma^2/2}$ on changing
radius, proving \eqref{eq:ggv-energy}.

Finally, $S_t(u)\to S_t(0)$ strongly as $u\downarrow0$ by dominated
convergence, using $S_t(0)|f|\in L^2(\nu)$ and finiteness of $A_t$ almost
surely. The free operator has norm one, as seen by using functions constant
in the nonzero modes and arbitrarily spread out in $c$. Hence
$\|S_t(u)\|\to1$ and $\lambda_\gamma(u)\to0$.
\end{proof}

\begin{proposition}\label{prop:ggvcontinuity}
The function $U_G(\alpha)$ depends continuously on $(\alpha,\beta,\mu,R)$ in the region
$0<\beta<1$, $|\alpha|<\beta+\beta^{-1}$ and $\mu,R>0$.
\end{proposition}

\begin{proof}
By the scaling relation it suffices to work at unit radius, with coupling
$u$. All estimates below are local in the indicated open parameter domain.

\par\medskip\noindent\textbf{Continuity of the free chaos.}
On the slab interior the Gaussian field $Y_s=B_s+\varphi_s$ has covariance
\[
 C((s,\theta),(v,\eta))=-\log|e^{-s+i\theta}-e^{-v+i\eta}|.
\]
In each local chart this is a logarithmic kernel plus a smooth remainder.
Theorem~6.1 of Junnila--Saksman--Webb,
\emph{Decompositions of log-correlated fields with applications},
\cite{JSW}, applied to $\pm Y$, gives continuity in probability
of the variance-normalized chaos against smooth compactly supported tests
as $\gamma$ varies in $(0,2)$. The GGV measures have the extra smooth factor
$e^{\gamma^2s/2}$ since only the variance of $\varphi_s$ is subtracted.
Thus the same continuity holds for $M_\gamma^\sigma$. It extends to
continuous tests on the closed slab by positivity, approximation and the
uniformly bounded first-moment densities $e^{\gamma^2s/2}$. In particular
$A_t(c)$ varies continuously in probability for each fixed $c$.

On a fixed open ball $D$ strictly inside the slab, the negative moments
of $M_\gamma^\sigma(D)$ of every order are locally uniformly bounded.
Indeed on a small enough ball $C\ge0$, so Kahane's convexity inequality
for the variance-normalized field bounds the negative moments by those at
a fixed larger $\gamma_*<2$. These are finite by GGV, Lemma~2.4.
The smooth deterministic factors are uniformly bounded above and below.
Consequently, for every $m>0$,
\begin{equation}\label{eq:ggvzero-tail}
 \mathbb E[e^{-uA_t(c)}]\le C_m e^{-m|c|}.
\end{equation}
Here we retain the sign matching $c$ and use $e^{-z}\le C_p z^{-p}$
for sufficiently large $p$.

\par\medskip\noindent\textbf{The ground states.}
For a fixed sufficiently large $t$, let $p_t(x,y)$ be the free transition
density relative to $\nu$. The Mehler formula gives
$\sup_c\mathbb E[p_t(X_0,X_t)^2]<\infty$.
Indeed the Brownian kernel is bounded, and the stationary Ornstein--Uhlenbeck
kernel has finite third moment relative to the product of its two equilibrium
laws for $e^{-t}<1/2$. For each real mode of correlation $q=e^{-nt}$,
the kernel is
\[
 (1-q^2)^{-1/2}\exp\!\left(
 \frac{2qxy-q^2(x^2+y^2)}{2(1-q^2)}\right).
\]
Its $k$th moment against a pair of independent standard Gaussians is
finite for $(k-1)q<1$ and equals $1+O_k(q^2)$ as $q\to0$, so the
infinite product converges.

For two parameter choices let $W,\widetilde W$ be the weights
$e^{-uA_t(c)}$ on the same free path space. Conditioning on both endpoints
and applying Jensen's inequality gives
\[
 \|S_t-\widetilde S_t\|_{\rm HS}^2
 \le\int_{\mathbb R}\mathbb E[p_t(X_0,X_t)|W-\widetilde W|^2]\,dc.
\]
This tends to zero by Cauchy--Schwarz, bounded convergence in probability
at fixed $c$, and \eqref{eq:ggvzero-tail}. The same bound with
$\widetilde W=0$ gives the Hilbert--Schmidt property. Simplicity and positivity
of the top eigenfunction imply continuity of $\lambda$ and $L^2(\nu)$
continuity of $\psi$.

In fact $\psi$ is locally uniformly bounded in
$e^{-m|c|}L^p(\nu)$ for all $p\ge2$ finite and $m>0$.
For sufficiently large $T=T(p)$, the free operator sends $L^2$ to $L^p$
by the heat kernel bound and Ornstein--Uhlenbeck hypercontractivity
(or the preceding Mehler calculation). Domination by the free semigroup
first gives the unweighted bounds from $\psi=e^{T\lambda}S_T\psi$.
Next use
\[
 |\psi(x)|^2\le e^{2T\lambda}\,
       (S_T(0)|\psi|^2)(x)\,\mathbb E_x[e^{-2uA_T(c)}].
\]
The first factor after the exponential is uniformly bounded in $L^p$
by the unweighted $L^4$ bound and free smoothing. The last factor is
uniformly bounded in $e^{-2m|c|}L^p$ by Jensen and \eqref{eq:ggvzero-tail}.
This proves the weighted bounds by H\"older. Interpolation gives continuity
in each such weighted $L^p$ as well.

\par\medskip\noindent\textbf{The insertion.}
Place it at $z_0=(s_0,0)$ with $0<s_0<t$. Using the covariance prescription of
GGV, Theorem~1.3(2), the unit-radius answer is
\begin{align*}
 e^{t\lambda+\alpha^2s_0/2}\int_{\mathbb R}\mathbb E\Big[
 e^{\alpha c}\psi(X_0+h_0)\psi(X_t+\alpha s_0+h_t)
 \exp\Big(-u\sum_{\sigma=\pm1}e^{\sigma\gamma c}
 J_{\sigma}(\alpha,\gamma)\Big)\Big]\,dc,
\end{align*}
where $h_j(\theta)=\alpha\,\mathbb E[\varphi_j(\theta)\varphi_{s_0}(0)]$
for $j=0,t$, and
\[
 J_{\sigma}(\alpha,\gamma)=
 \int_{D_t}|e^{-s+i\theta}-e^{-s_0}|^{-\sigma\alpha\gamma}
 M_\gamma^\sigma(ds\,d\theta).
\]
In particular, for an interior insertion both endpoint shifts are
fixed by covariance with the \emph{actual} insertion time. Explicitly
\[
 h_j(\theta)=\alpha\sum_{n\ge1}
           \frac{e^{-n|j-s_0|}}n\cos(n\theta),\qquad j=0,t .
\]
To derive the formula, first insert the real exponential of the
field averaged on a small circle about $(s_0,0)$, including its
factor $\epsilon^{\alpha^2/2}$. Tilt the underlying Gaussian variables
at fixed $c$. The averaged covariance at either endpoint gives the
smooth shifts above in the limit, and the Brownian part contributes
$0$ and $\alpha s_0$ respectively. The regular part of the variance
in the unit-cylinder metric at the insertion is $s_0$, giving
$e^{\alpha^2s_0/2}$. For an interior point $(s,\theta)$ the full
covariance tends to $-\log|e^{-s+i\theta}-e^{-s_0}|$.
The resulting signed deterministic factors converge uniformly off
any neighborhood of $z_0$. They are bounded near the mark by a constant
times $(\operatorname{dist}(\cdot,z_0)\vee\epsilon)^{-|\alpha|\gamma}$,
by the circle mean of the logarithm. Thus the annular estimate below
also justifies the formula from finite insertions. If the Brownian
part is sampled at the center of the averaging circle, its change in
the covariance is uniformly $O(\epsilon)$, with the same limit.

The shifts at these two endpoints are smooth Cameron--Martin shifts
depending continuously on $\alpha$. The two wavefunction factors,
including $e^{\alpha c}$ on the first one, vary continuously in
$L^2(dc\otimes\mathbb P)$. Indeed free stationarity reduces this assertion
to $\nu$, where the Gaussian translation densities have uniformly bounded
moments of every finite order on bounded sets of shifts. H\"older with
the weighted $L^4$ bounds and approximation by smooth cylinder functions
compactly supported in $c$ give the assertion. Thus the product is
continuous in $L^1$.

It remains to check continuity in probability for $J_\sigma$.
For $0<p<1$ and small $\rho>0$, Kahane's concavity comparison on a ball
about $z_0$ with a constant Gaussian of variance $\log(1/\rho)-C_0$ gives
\[
 \mathbb E[M_\gamma^\sigma(B_\rho(z_0))^p]
 \le C\rho^{(2+\gamma^2/2)p-\gamma^2p^2/2}.
\]
Indeed this constant covariance is a lower bound on the ball, and the
smooth normalization factor is uniformly bounded there. The same comparison
can be made before taking the limit using mollifier scales smaller than $\rho$.
Summing the dyadic annuli by subadditivity of the $p$th power bounds the
$p$th moment of the contribution inside $B_\rho$ by $C\rho^\eta$ for some
$\eta>0$. We may choose $p$ small enough locally since
\[
 (2+\gamma^2/2-|\alpha|\gamma)p-\gamma^2p^2/2
 =\gamma (Q-|\alpha|)p-\gamma^2p^2/2>0 .
\]
Away from this ball use a smooth cutoff and the free chaos continuity
already proved. This proves the claimed convergence in probability.
The last exponential in the insertion formula is bounded by one. Combining
its convergence with the $L^1$ convergence of the endpoint product completes
the proof.
\end{proof}

\subsection{Interior analyticity in the insertion charge}
\label{sec:localalpha}

\begin{proposition}\label{prop:localalpha}
Fix $R,\mu>0$ and $0<\gamma<2$.  Then $U_G(\alpha;R,\mu)$
is even and real analytic for $|\alpha|<Q$.  More precisely,
for $0<p<1$ it has a holomorphic extension to
\[
 \frac{(\Im\alpha)^2}{2}
 <p\gamma(Q-|\Re\alpha|)-\frac{p^2\gamma^2}{2}.
\]
\end{proposition}

\begin{proof}
Work at unit radius with $u=\mu r^{2+\gamma^2/2}$.
The physical factor $r^{\alpha^2/2}$ is entire.  Use the free slab
$D_T$ of Appendix~\ref{sec:ggvenergy}, writing $X=c+Y$ with
$Y_t=B_t+\varphi_t$. Let
\[
 H=e^{T\lambda}\psi(X_0)\psi(X_T),\qquad
 I(A)=u\sum_{\sigma=\pm1}e^{\sigma\gamma c}M_\gamma^\sigma(A).
\]
Here the masses exclude $c$, and $\lambda,\psi$ are the unit-radius
ground eigenvalue and vector.  The stationary weight is
$H e^{-I(D_T)}dc\,d\mathbb P$.  Under the finite measure
$e^{-|c|}dc\,d\mathbb P$, the variable $e^{K|c|}H$ belongs to
every finite $L^q$, for every $K>0$.  Indeed put the entire weight
on the first endpoint and use Cauchy--Schwarz, free stationarity
and GGV Lemma~3.10.

Fix a closed disk of radius $\rho$ about an interior point $z_0$,
small enough to lie in a flat chart in the slab interior. Write
$D(s)$ for the concentric open disk of radius $\rho e^{-s}$,
$A_s$ for the circle mean of $Y$ on its boundary, and $b_s=A_s-A_0$.
For $s\ge0$ one has, as a covariance against test functions,
\begin{equation}\label{eq:localalpha-cov}
 \E[b_s Y(z)]=
 \begin{cases}
 \min\{s,\log(\rho/|z-z_0|)\},&z\in D(0),\\
 0,&z\notin D(0).
 \end{cases}
\end{equation}
Indeed $-\log|e^{-z}-e^{-w}|$ is harmonic in $w$ away from $z$
and its difference from $-\log|z-w|$ is harmonic throughout the
disk when $z$ is in it.  The circle mean formula proves
\eqref{eq:localalpha-cov}.  Circle means are defined by transverse
smoothing in Gaussian $L^2$, since the restricted logarithm is
locally integrable.  Averaging once more gives
$\E b_s b_t=\min(s,t)$ and $\E b_s A_0=0$, so $b$ has a standard
Brownian version.  The increment $b_t-b_s$ for $t>s$ is independent
of the entire field outside $D(s)$, including both time endpoints
and the boundary circle mean.  This follows from joint Gaussianity
by testing against smooth functions, then taking the Gaussian
limits on the boundary and at the endpoints.  The exterior masses
are measurable there by local regularization and exhaustion.
All deterministic circles have zero mass by the free first moment.

For complex $\alpha$ set $Z_s(\alpha)=e^{\alpha b_s-\alpha^2s/2}$
and for integer $N\ge0$ put
\[
 F_N(\alpha)=\rho^{\alpha^2/2}\int_\R
 \E\!\left[H e^{\alpha(c+A_0)} Z_N(\alpha)
                 e^{-I(D_T\setminus D(N))}\right]dc .
\]
These functions are entire by the weighted endpoint bounds and
Gaussian exponential moments at each fixed $N$.  In $F_N$ one
may replace $Z_N$ by $Z_{N+1}$ by the independence just proved.

We record a moment bound which retains the exact Brownian variance.
For each sign let
\[
 W_{N,\sigma}=e^{\gamma QN-\sigma\gamma b_N}
                         M_\gamma^\sigma(D(N)).
\]
It is a function of $Y-b_N$ inside $D(N)$, since subtracting a
constant multiplies the chaos by the corresponding exponential.
To use the full field in this assertion, the Brownian component
of the circle approximation can be averaged as well.  Its
difference from the centered value tends to zero uniformly on
compact subslabs by path continuity, and the chaos masses there
are tight. By \eqref{eq:localalpha-cov} the residual field on
$D(N)$, $A_0$, and the two endpoints are jointly independent of
$b_N$.  Consequently
\[
 \E W_{N,\sigma}
   =e^{(\gamma Q-\gamma^2/2)N}\E M_\gamma^\sigma(D(N))
   \le C ,
\]
since the free first moment density is bounded on the disk.
No bound on the transition density of a prescribed angular
boundary field is needed.

Write $\alpha=x+iy$. For $m=N$ or $N+1$ we have
$|Z_m(\alpha)|=e^{y^2m/2}Z_m(x)$.  Tilting by $Z_m(x)$ adds
$x\,\E[b_m Y(\cdot)]$ to the field, leaving $H$ and $A_0$
unchanged.  This continuous shift acts on the chaos by
multiplication, directly from the regularization.  Using
$1-e^{-v}\le v^p$ and subadditivity of the power, the integral
of $H e^{x(c+A_0)} |Z_m(\alpha)|(1-e^{-I(D(N))})$ against the
free slab measure is bounded, locally uniformly in $\alpha$, by
\begin{align*}
 C e^{y^2m/2+p\gamma|x|m-p\gamma QN}
 \sum_{\sigma=\pm1}\int_\R
 \E\!\left[H e^{x(c+A_0)+p\sigma\gamma c}
      e^{p\sigma\gamma b_N} W_{N,\sigma}^p\right]dc
 &\le C' e^{y^2m/2+p\gamma|x|m-p\gamma QN+p^2\gamma^2N/2}.
\end{align*}
For the last inequality integrate the independent Brownian factor
first, then apply H\"older with exponents $1/p$ and $1/(1-p)$
under $e^{-|c|}dc\,d\mathbb P$.  The preceding first moment and
the weighted endpoint bounds absorb the remaining factors.

With $m=N+1$ this bounds $|F_{N+1}-F_N|$ up to the locally bounded
factor $|\rho^{\alpha^2/2}|$, since the additional interaction is
on a subset of $D(N)$.  The series of differences converges
normally on the displayed region.  For real $\alpha$ in that
region the same estimate with $m=N$ shows that restoring the full
interaction in $F_N$ changes the limit by zero.  The restored
integral is precisely the stationary full circle insertion at
$\epsilon=\rho e^{-N}$, because
\[
 \rho^{\alpha^2/2} e^{\alpha(c+A_0)}Z_N(\alpha)
   =\epsilon^{\alpha^2/2}e^{\alpha(c+A_N)}.
\]
For comparison with the GGV prescription, let $D_\epsilon$ be
the difference caused by taking the original time Brownian motion
at the center. It is Gaussian with variance $O(\epsilon)$, so
$\|e^{\alpha D_\epsilon}-1\|_q=O(\sqrt\epsilon)$ for fixed real
$\alpha$ and finite $q$.  The $L^a$ norm of
$\epsilon^{\alpha^2/2}e^{\alpha A_N}$ is
$O(\epsilon^{-(a-1)\alpha^2/2})$ since
$\operatorname{Var} A_N=N+\operatorname{Var} A_0$.
Take $a>1$ close enough to one and apply H\"older with these two
bounds and the weighted endpoints, dropping the damping.
The error tends to zero, giving the real identification by GGV
Theorem~1.3.  Every real $|\alpha|<Q$ admits a sufficiently small
$p$ above. Evenness follows by reversing the field and using
uniqueness of the positive ground state.
\end{proof}

\subsection{Local reflection for the cylinder one-point function}
\label{sec:localreflection}

The plane reflection argument of \cite[Thm.~17.6]{Toda} is closely related. Here we need the cylinder with its GGV ground states on the exterior. This subsection proves a symmetry of the unknown finite-volume factor. It uses
the primary-state reflection theorem for Liouville theory. Applying that
theorem to the full sinh-Gordon Hamiltonian would be unjustified. Instead,
we remove just one exponential from an inner disk, apply the theorem in
that disk, and prove locally uniform convergence as the disk shrinks.

We use the conventions $0<\gamma=2\beta<2$,
$Q=2/\gamma+\gamma/2$, $\alpha=2a$, circumference $R=2\pi r$,
and coupling $\mu$ per signed exponential in physical flat coordinates.
Write $U_G(\alpha)$ for the GGV one-point function in circle-average
normalization and put
\begin{align}
 \mathcal R_\mu(\alpha)
 &=-B_\mu^{(Q-\alpha)/\beta}
 \frac{\Gamma(1-\beta(Q-\alpha))\Gamma(1-(Q-\alpha)/\beta)}
 {\Gamma(1+\beta(Q-\alpha))\Gamma(1+(Q-\alpha)/\beta)},
 \label{eq:lref-coef}\\
 B_\mu&=\pi\mu\frac{\Gamma(\beta^2)}{\Gamma(1-\beta^2)}.\nonumber
\end{align}
Here GGV denotes Guillarmou--Gunaratnam--Vargas,
\emph{2d Sinh-Gordon model on the infinite cylinder},
\cite{GGV}. BGKRV denotes Baverez--Guillarmou--Kupiainen--Rhodes--Vargas,
\emph{The Virasoro structure and the scattering matrix for Liouville
conformal field theory}, \cite{BGKRV}.

\begin{proposition}\label{prop:lref}
For fixed $\mu,r>0$, $U_G$ is even and real analytic on $(-Q,Q)$.
It extends holomorphically across $Q$, has a simple zero there, and satisfies
\begin{equation}\label{eq:lref}
 U_G(\alpha)=\mathcal R_\mu(\alpha)U_G(2Q-\alpha)
 \qquad (|\alpha-Q|\ \text{small}).
\end{equation}
With the mass--coupling convention of the comparison, the quotient
$U_G(\alpha)/g(\alpha)$, $g(\alpha)=\mathcal G_{\alpha/2}$,
continues to a strictly positive, even, real-analytic, $2Q$-periodic
function on the real axis.
\end{proposition}

All values outside $(-Q,Q)$ in this statement refer to analytic
continuation. In the GGV definition with a real insertion outside the
admissible range the vertex expectation vanishes. Neither the critical
interaction $\gamma=2$ nor a complex-valued Gibbs measure is used here.

\begin{proof}
\textbf{The exterior measure.}
Choose a finite cylinder segment $[0,T]\times(\R/2\pi r\mathbb Z)$
containing an embedded Euclidean disk $D$ of radius $\rho$ centered at
the insertion $z_0$, with $\overline D$ in the interior. By GGV,
Theorem~1.2 and Lemma~4.7, the law on this segment is obtained from
$\mathrm dc_0$ times the free path law of $Y$ by weighting with
\[
 e^{\lambda_0T/r}\psi_0(c_0+Y_0)\psi_0(c_0+Y_T)
 \exp(-I),\qquad
 I=\mu\sum_{\sigma=\pm1}M^\sigma_\gamma(c_0+Y,\text{segment}).
\]
The ground state is normalized and corresponds to the unit-radius coupling
$\mu r^{\gamma Q}$. The free path starts with stationary mean-zero angular
field and zero initial constant mode. In physical flat coordinates
$z=t+i\theta$ its covariance is
\[
 C(z,w)=-\log|e^{-z/r}-e^{-w/r}|.
\]
Indeed the Brownian covariance $\min(t,t')/r$ cancels the corresponding
term in the logarithmic Fourier series of the angular process. This
covariance has the fundamental logarithmic singularity and is harmonic
off the diagonal. The symbol $M^\sigma_\gamma$ means the positive
measure with sign $\sigma$ in its exponential, using the factor
$\epsilon^{\gamma^2/2}$ with physical circle radius $\epsilon$.

We can average the entire field over a small circle for the vertex.
GGV (4.10) leaves the Brownian term at its center. To check equivalence,
write $A_\epsilon$ for the full average of $Y$ and
$D_\epsilon$ for the difference of the two averages. Then
$\mathrm{Var}(A_\epsilon)=\log(1/\epsilon)+O(1)$ and
$\mathrm{Var}(D_\epsilon)=O(\epsilon)$.
Against the probability measure proportional to
$e^{-|c_0|}\mathrm dc_0$ times the free path law, the product
$e^{|c_0|+\alpha c_0}\psi_0(c_0+Y_0)\psi_0(c_0+Y_T)$
has every finite positive moment of order at least one, by GGV
Lemma~3.10, H\"older's inequality and translation of $c_0$ by the final
Brownian increment. For real $\alpha$, the $L^p$ norm of
$\epsilon^{\alpha^2/2}e^{\alpha A_\epsilon}$ is
$O(\epsilon^{-(p-1)\alpha^2/2})$ and all finite $L^q$ norms of
$e^{\alpha D_\epsilon}-1$ are $O(\sqrt\epsilon)$.
Use H\"older with $p>1$ sufficiently close to one and $e^{-I}\leq1$.

Retain only the exterior part of $I$ in the preceding weight and push
this measure forward to the boundary mean $c$ and the remaining
mean-zero field $\eta$ on $\partial D$. Denote this finite nonzero
measure by $\nu$. For every $A>0$ there exists $\epsilon_0>0$ such that
\begin{equation}\label{eq:lref-fernique}
 \int e^{A|c|+\epsilon_0\|\eta\|_{H^{-1}}^2}\,\mathrm d\nu(c,\eta)<\infty.
\end{equation}
In fact $c-c_0$ and $\eta$ are Gaussian under the free path law,
with $\eta\in H^{-1}$ since the restricted covariance is a circle
logarithm plus a smooth kernel. Thus the same weighted eigenfunction
estimate and Fernique's theorem apply. The boundary restrictions are
defined by testing against smooth functions on the circle, equivalently
by transverse smoothing and passage to the Gaussian $L^2$ limit.
Deterministic circles have zero chaos mass, by the locally finite
absolutely continuous mean of the free chaos.

\medskip
\textbf{Radial coordinates and the vertex.}
Conditionally on the exterior, the free field inside $D$ is the harmonic
extension of its boundary value plus an independent Dirichlet GFF. This
also follows by subtracting the Poisson extension and computing
covariances from $C$. The residual has zero covariance with every
exterior test function, and its covariance is the Dirichlet Green kernel.
Consequently in $z=z_0+\rho e^{-s+i\theta}$ the interior field is
$c+B_s+\varphi_s$. Here $B$ is a fresh standard Brownian motion, independent
of the angular Ornstein--Uhlenbeck process $\varphi$ started at $\eta$.
In the normalized real Fourier coordinates of GGV (3.1), each mode of
frequency $j\geq1$ has rate $j$ and stationary variance one.
Write $\pi_0$ for the stationary probability measure of the angular
process and $Z_\sigma$ for the two-dimensional chaos of
$\sigma\varphi_s$ in $(s,\theta)$ coordinates, without the Brownian
factor. Under stationary initial data,
$\mathbb E_{\pi_0} Z_\sigma(\mathrm ds\,\mathrm d\theta)
=\mathrm ds\,\mathrm d\theta$. These are space-time measures even
when the chaos on a single time slice would be degenerate.
The polar change of variables of GGV (2.16), with the dilation by
$\rho$, gives the interaction in $D$ as
\[
 \lambda\sum_{\sigma=\pm1}\int_0^\infty
 e^{\sigma\gamma(c+B_s)-\gamma Qs}\,\mathrm dZ_\sigma,
 \qquad \lambda=\mu\rho^{\gamma Q}.
\]
Integrals in $s$ include the full angular circle. The factor
$\gamma Q=2+\gamma^2/2$ includes the Jacobian and the vertex
renormalization. To justify this change with the actual boundary
law, first use subannuli $s_1\le s\le s_2$ with $0<s_1<s_2<\infty$.
At $s_1$ the Mehler density relative to $\pi_0$ exists for every
$\eta\in H^{-1}$, by the estimate below. The change of coordinates
therefore applies conditionally as well. Exhaust by these subannuli,
using zero mass of the outer circle and center under the free
measure. The mass of $Z_\sigma$ is finite on each interval $[0,L]$ with $L<\infty$ for $\nu$-almost all boundary data, as follows
also from the finite mass of the original chaos on the closed annulus.

For $|\alpha|<Q$ real and $0\leq N\leq\infty$, define
\begin{align}
 F_N(\alpha)&=\rho^{\alpha^2/2}\int e^{\alpha c}
 \mathbb E_\eta\big[\exp(-I_+^\alpha(\infty)-I_-^\alpha(N))\big]
 \,\mathrm d\nu(c,\eta),\label{eq:lref-fn}\\
 I_\sigma^\alpha(L)&=\lambda\int_0^L
 e^{\sigma\gamma(c+B_s)-\gamma(Q-\sigma\alpha)s}\,\mathrm dZ_\sigma.
 \nonumber
\end{align}
Then $U_G(\alpha)=F_\infty(\alpha)$ and $F_N(\alpha)\to U_G(\alpha)$.
Indeed a vertex on the circle of radius $\rho e^{-t}$ contributes
$\rho^{\alpha^2/2} e^{\alpha c} e^{\alpha B_t-\alpha^2t/2}$.
Girsanov translates $B_s$ by $\alpha\min(s,t)$. On taking
$t\to\infty$, almost sure convergence of the interaction follows from
$B_s/s\to0$ and subexponential growth of unit-shell $Z_\sigma$
masses. For the latter, after any positive time the angular law is
absolutely continuous relative to $\pi_0$ by the Mehler density
estimated below. The stationary first moment and Borel--Cantelli give
the assertion. Dominated convergence applies with
$\rho^{\alpha^2/2}e^{\alpha c}$ as majorant.

\medskip
\textbf{One exponential in the inner disk.}
For the Liouville primary $\Psi^\lambda_\alpha$ we use BGKRV,
Proposition~4.1, (4.4)--(4.5), and Theorem~4.4 with both diagrams
empty. Their hypotheses allow $0<\gamma<2$, $\lambda>0$.
The primary, with angular law $\pi_0$, satisfies
\begin{align}
 \Psi^\lambda_\alpha(c,\eta)
 &=e^{(\alpha-Q)c}\mathbb E_\eta
       [\exp(-I_+^\alpha(\infty))]\qquad(\alpha<Q\ \text{real}),
 \label{eq:lref-psi}\\
 \Psi^\lambda_\alpha
 &=\mathcal R_\lambda(\alpha)\Psi^\lambda_{2Q-\alpha}.
 \label{eq:lref-psi-reflect}
\end{align}
In the first identity the integral in BGKRV (4.5) is in the
unit disk, with multiplier $|z|^{-\gamma\alpha}$. This is precisely
the displayed radial integral after the same transformation (2.16).
Moreover
\begin{equation}\label{eq:lref-weight}
 \alpha\longmapsto e^{-\tau|u|}\Psi^\lambda_\alpha(u,\xi)
 \quad\text{is holomorphic in }L^2(\mathrm du\,\pi_0(\mathrm d\xi))
 \quad\text{on }|\Re\alpha-Q|<\tau.
\end{equation}
This is a weaker weight estimate than BGKRV Theorem~4.4, whose form
domain embeds in $L^2$ and whose weight allows growth on the negative
half-line.

Set
\[
 J_+(L)=\lambda\int_0^L e^{\gamma(c+B_s)}\,\mathrm dZ_+,
 \qquad
 J_-(L)=\lambda\int_0^L e^{-\gamma(c+B_s)-2\gamma Qs}\,\mathrm dZ_-.
\]
For positive integers $N$, condition at $N$ in \eqref{eq:lref-fn}.
The positive exponential beyond $N$ contributes the conditional factor
\[
 e^{-(\alpha-Q)v}\Psi^\lambda_\alpha(v,\varphi_N),
 \qquad v=c+B_N+(\alpha-Q)N.
\]
Translating $B_s$ by $(Q-\alpha)s$ on
$[0,N]$ by the Cameron--Martin formula now yields
\begin{equation}\label{eq:lref-lift}
 F_N(\alpha)=\rho^{\alpha^2/2}e^{-(\alpha-Q)^2 N/2}
 \int e^{Qc}\mathbb E_\eta\!
 \left[e^{-J_+(N)-J_-(N)}
 \Psi^\lambda_\alpha(c+B_N,\varphi_N)\right]\mathrm d\nu.
\end{equation}
The same identity with $N+1$ in place of $N$ and $J_-(N)$
unchanged represents $F_N$ as well. Both identities are first obtained
for real $|\alpha|<Q$. The endpoint at positive time has a density
relative to $\mathrm du\,\pi_0(\mathrm d\xi)$, so the almost-everywhere
form of \eqref{eq:lref-psi} suffices.

\medskip
\textbf{Uniform holomorphic convergence.}
For $N\geq1$ let $K_N(\eta,\xi)$ be the density of $\varphi_N$ with
respect to $\pi_0$. The Mehler product gives
\begin{equation}\label{eq:lref-mehler}
 \|K_N(\eta,\cdot)\|_{L^6(\pi_0)}
 \leq C\exp(C e^{-2N}\|\eta\|_{H^{-1}}^2).
\end{equation}
Indeed the density of $\mathcal N(qx,1-q^2)$ relative to
$\mathcal N(0,1)$ has sixth moment
\[
 (1-q^2)^{-5/2}(1+5q^2)^{-1/2}
 \exp\left(\frac{15q^2x^2}{1+5q^2}\right).
\]
Multiply over both real coordinates with $q=e^{-jN}$ and use
$\sum_{j\geq1}e^{-2jN}(x_j^2+y_j^2)
\leq C e^{-2N}\|\eta\|_{H^{-1}}^2$ in the normalized coordinates.
Uniform boundedness of the finite products in $L^6$ gives the density
by martingale convergence. The same proof gives absolute continuity
for every positive time with a time-dependent constant.
For $N$ large, \eqref{eq:lref-fernique}, \eqref{eq:lref-mehler},
and Gaussian integration in $B_N$ make the integral in
\eqref{eq:lref-lift} a bounded linear functional of the weighted
vector in \eqref{eq:lref-weight}. Explicitly one can use
Cauchy--Schwarz with the stationary angular measure and the Gaussian
law of $B_N$, absorbing $e^{\tau|c+B_N|}$ into the density factor.
Thus \eqref{eq:lref-lift} and its variant at $N+1$ are holomorphic
on each fixed bounded neighborhood of $[0,Q]$ for all sufficiently
large $N$. The two representations agree there by the identity theorem.
By \eqref{eq:lref-psi-reflect} the first satisfies
$F_N(\alpha)=\mathcal R_\mu(\alpha)F_N(2Q-\alpha)$ near $Q$.
In fact
$\rho^{(\alpha^2-(2Q-\alpha)^2)/2}\mathcal R_\lambda(\alpha)
=\mathcal R_\mu(\alpha)$.

To bound the difference $F_{N+1}-F_N$, use the common terminal time
$N+1$. Write $p=1/6$, $u=c+B_N$, $W_t=B_{N+t}-B_N$,
and $Z=Z_-([N,N+1]\times\mathbb S^1)$. Dropping the damping on
the preceding shells and on the positive exponential, we use
\[
 1-e^{-(J_-(N+1)-J_-(N))}
 \leq \lambda^p e^{-2p\gamma QN-p\gamma u}
              e^{p\gamma\sup_{0\leq t\leq1}|W_t|}Z^p .
\]
For each $u$, start the last shell with stationary angular law and
insert its density $K_N(\eta,\varphi_N)$. Apply H\"older with
exponents $(6,6,6,2)$ to that density, the Brownian exponential
multiplied by $e^{\tau |W_1|}$, $Z^p$, and
\[
 e^{-\tau|u+W_1|}\big|\Psi^\lambda_\alpha(u+W_1,\varphi_{N+1})\big|.
\]
The last $L^2$ norm is locally uniformly bounded in $\alpha$,
independently of $u$, by \eqref{eq:lref-weight} and the bounded
Gaussian density. This costs a further factor $e^{\tau|u|}$.
Since $\mathbb E e^{A|c+B_N|}\leq 2e^{A|c|+A^2N/2}$, integrating
over $B_N$ and the exterior gives
\begin{equation}\label{eq:lref-increment}
 |F_{N+1}(\alpha)-F_N(\alpha)|\leq C
 \exp\!\left(N\left[-2p\gamma Q+
 \tfrac12(p\gamma+\tau)^2-
 \tfrac12\Re((\alpha-Q)^2)\right]\right)
\end{equation}
on compact subsets of $|\Re\alpha-Q|<\tau$, for all large $N$.
At every $\alpha_0\in[0,Q]$, as $\tau\downarrow Q-\alpha_0$
the exponent per shell tends to
$-p\gamma(Q+\alpha_0)+p^2\gamma^2/2<0$.
We may therefore fix $\tau>Q-\alpha_0$ with strictly negative
exponent in a neighborhood of $\alpha_0$. Local uniform convergence,
the real identification \eqref{eq:lref-fn}, and the reflection
identities of $F_N$ prove analyticity and \eqref{eq:lref}. The field
inversion $X\mapsto-X$ preserves the GGV law by the two signed
interactions and uniqueness of the positive ground state. This proves
evenness and the corresponding assertion at the other endpoint.

\medskip
\textbf{Order of the zero.}
Since $\mathcal R_\mu(Q)=-1$, we have $U_G(Q)=0$.
To see that the order is one, let $0<d<\min(1,\gamma/4)$ and
$\alpha=Q-d$. Under the free radial Brownian law the event
$E_d=\{1-B_s+ds>0\ \text{for all }s\geq0\}$ has probability
$1-e^{-2d}$. On conditioning on $E_d$, the variable
$Y_s^*=1-B_s+ds$ has density on $y>0$ given by
\[
 e^{-d^2s/2}\frac{\sinh(dy)}{\sinh d}
 \big[p_s(y-1)-p_s(y+1)\big],
 \qquad p_s(x)=\frac{e^{-x^2/(2s)}}{\sqrt{2\pi s}}.
\]
This follows from the absorbing Brownian kernel by tilting by drift
$d$ and multiplying by the survival probability from $y$.
Using $\sinh(dy)/\sinh d\leq y e^{dy}$ and
$p_s(y-1)-p_s(y+1)\leq Cys^{-3/2}$ yields
\begin{align*}
 \mathbb E[e^{-\gamma Y_s^*}\mid E_d]&\leq C(1+s)^{-3/2},\\
 \mathbb E[e^{\gamma Y_s^*}\mid E_d]&\leq C(1+s)e^{(\gamma+d)^2s/2}.
\end{align*}
For the second estimate use just $p_s(y-1)$ and complete the square.
The two Brownian weights in \eqref{eq:lref-fn} are proportional to
$e^{-\gamma Y_s^*}$ and $e^{\gamma Y_s^*-2\gamma Qs}$, respectively.
Both conditional means are thus bounded by integrable functions of
$s$ uniformly in $d$, since $(5\gamma/4)^2/2<2\gamma Q$.

Restrict the joint exterior and angular measure
$\nu(\mathrm dc,\mathrm d\eta)\mathbb P_\eta(\mathrm d\varphi)$
to an event of positive measure where $|c|$, $\|\eta\|_{H^{-1}}$,
and $Z_\pm([0,1]\times\mathbb S^1)$ are bounded by a fixed constant.
This event is independent of $B$. For $s\geq1$ the conditional
mean density of $Z_\sigma$ given $\eta$ is
\[
 \exp\!\left(\sigma\gamma P_s\eta(\theta)
       -\tfrac{\gamma^2}{2}\sum_{j\geq1}\frac{e^{-2js}}j\right),
\]
by the OU covariance and subcritical chaos normalization, with $P_s$
the Poisson semigroup. It is bounded for the specified $\eta$.
In estimating the integral for $s\geq1$ from above we may drop
the restriction on the first-shell masses. It follows that the
conditional mean of $I_+^\alpha(\infty)+I_-^\alpha(\infty)$ on
this fixed event and $E_d$ is bounded independently of $d$.
Jensen's inequality in \eqref{eq:lref-fn} gives
$U_G(Q-d)\geq C'(1-e^{-2d})$ for some $C'>0$.
This proves the simple zero.

\medskip
\textbf{Cancellation against the proposed bulk factor.}
For completeness write $k=\beta^2$ and $C_*=c_\beta$ at $m=1$,
so the mass--coupling convention is $C_*^{2(1+k)}=k^2 B_\mu$.
In the integral
\[
 \log g(\alpha)=-\tfrac{\alpha^2}2\log C_*+
 \int_0^\infty\left[
  \tfrac{\alpha^2}2e^{-2t}-
  \frac{\sinh^2(\beta\alpha t)}
  {2\sinh(kt)\sinh t\cosh((1+k)t)}\right]\frac{\mathrm dt}{t}
\]
put $\alpha=Q-d$ and add $e^{-2\beta dt}-e^{-2\beta t}$ inside
the brackets. By Frullani's formula this gives
$h(d)=\log(g(Q-d)/d)$ for small $d>0$.
The modified integral is holomorphic near $d=0$ since the added
term cancels the leading large-$t$ exponential and preserves
integrability at zero. Hence $g$ has a simple zero at $Q$.
Subtraction gives
\[
 h(d)-h(-d)=2Qd\log C_*+
 \int_0^\infty\left[
 (\coth t+\coth(kt)-2)\sinh(2\beta dt)-2Qd e^{-2t}
 \right]\frac{\mathrm dt}{t}.
\]
Use
$\log(\Gamma(1-z)/\Gamma(1+z))
=\int_0^\infty[2\sinh(zs)/(e^s-1)-2ze^{-s}]\,\mathrm ds/s$
with $s=2t,2kt$ and $z=\beta d,d/\beta$ respectively.
The remaining subtraction contributes $-2(d/\beta)\log k$.
Consequently $g(Q-d)/g(Q+d)=-\exp(h(d)-h(-d))
=\mathcal R_\mu(Q-d)$. This computation uses the proposed bulk
formula as a function, without assuming it equals any probabilistic
infinite-volume limit.

Thus $U_G/g$ extends positively across $Q$ and is symmetric about
$Q$ there. It is even on $(-Q,Q)$. The matching germs at $-Q$
and $Q$ therefore yield its real-analytic $2Q$-periodic extension.
\end{proof}

\subsection{An exact equivalence at the interaction parameter}
\label{sec:bridge-interaction}

This comparison uses neither the Baxter operator nor Liouville
reflection. It separates a consequence of the two definitions from
the proposed identification of their values. Take $0<\beta<1$ and
$m=1$. Set $d=2+2\beta^2$, $\gamma=2\beta$, $r=R/(2\pi)$ and write
\[
 \Lambda_G(R)=\lambda_\gamma(\mu_\beta r^d),\qquad
 \Lambda_L(R)=\frac1{12}+\frac{R^2}{16\pi\sin\phi}
                          -\frac{R I(R)}{4\pi^2}.
\]
These are dimensionless energies in the convention where the free
oscillators have lowest energy zero. All expectations here use the
fixed physical coupling $\mu_\beta$.

\begin{proposition}[Interaction and energy]\label{prop:bridge-int}
For every $R>0$,
\begin{equation}\label{eq:bridge-defect}
 \boxed{\displaystyle
 \Lambda_G(R)-\Lambda_L(R)=
 \frac{d\mu_\beta}{\pi}\int_0^R s
    \left[U_G(\gamma;s)-g(\gamma)D_s(\gamma)\right]\,ds .}
\end{equation}
In particular equality of the energies at every circumference is
equivalent to equality of the one-point functions at $a=\beta$ at
every circumference. The proposition does not assert that either
difference vanishes.
\end{proposition}

\begin{proof}
Differentiate in $R$. Equation~\eqref{eq:ggv-energy} and the chain
rule give $\Lambda_G'(R)=d\mu_\beta R\,U_G(\gamma;R)/\pi$
because $d-\gamma^2/2=2$. Equations~\eqref{eq:de-interaction}
and \eqref{eq:de-bulk} give exactly the same relation for
$\Lambda_L'$ with $g(\gamma)D_R(\gamma)$. The GGV limit at
zero is zero by Proposition~\ref{prop:ggvenergy}.

Here is a direct proof of the constant needed at the other endpoint,
$\lim_{R\downarrow0} R I(R)=\pi^2/3$. Write $M=L(0)$ and $G=S*L$
at circumference $R$. Iterating the fixed point equation from zero
shows $L$ is even and nonincreasing on the positive half-line. Indeed
$S$ has these properties, and convolution preserves them by writing
the factors as integrals of indicators of centered intervals.
Moreover $M\le-\log(1-e^{-R})$, while $M\to\infty$. For the latter,
the $j$th iterate of the equation for $L$ tends pointwise to
$\log(1+j)$ by bounded convergence at each fixed $j$ and $\int S=1$.

Since $\varepsilon=-L-\log(1-e^{-L})$, we obtain
\[
 \int_0^\infty R\sinh t\,L(t)\,dt
 =\frac{M^2}2+\int_0^M\frac{v\,dv}{e^v-1}
    +\int_0^\infty\!\!\int_0^\infty S'(t+s)L(t)L(s)\,dt\,ds .
\]
Indeed $R\sinh t=\varepsilon'(t)+G'(t)$, and the term with
$S'(t-s)$ cancels by antisymmetry. The double integral with
$L(t)L(s)$ replaced by $M^2$ is $-M^2/2$. The error is nonnegative
and at most
\[
 2M\int_0^\infty S(t)(M-L(t))\,dt
  =M(M-G(0))=M[-\log(1-e^{-M})-R]=o(1).
\]
Thus the left side tends to $\sum_{j\ge1}j^{-2}=\pi^2/6$.
Replacing $\sinh$ by $\cosh$ costs at most $RM=o(1)$.
Evenness proves the claimed limit, so $\Lambda_L(0+)=0$.
Integration gives \eqref{eq:bridge-defect}, with separate convergence
of both improper integrals. Differentiation proves the converse.
\end{proof}

\section{Holomorphic continuation at the reflection point}
\label{sec:reflection-collar}

We record a uniform version of the convergence argument in
Appendix~\ref{sec:localreflection}. It also gives the periodic
quotient needed for comparing two circumferences without using
a lower bound at the endpoint.

\begin{lemma}\label{lem:reflection-collar}
Let $0<\gamma=2\beta<2$ and $r,\mu>0$. On the closed set
\[
 K=\{\alpha\in\C:\operatorname{dist}(\alpha,[0,Q])\le\gamma/48\}
\]
the functions $F_N$ of~\eqref{eq:lref-lift} satisfy, for all
sufficiently large $N$,
\[
 \sup_K|F_{N+1}-F_N|\le D_{r,\mu,\gamma} e^{-5N/24}.
\]
With the prescribed mass--coupling relation, $U_G/g$ extends
holomorphically to $|\Im\alpha|<\gamma/48$ as an even
$2Q$-periodic function. The assertion about the quotient
requires only the vanishing $U_G(Q)=0$.
\end{lemma}

\begin{proof}
We specify the weight used in the transfer from Liouville theory.
In BGKRV, p.~26, the weight function, denoted here by $\rho_0$,
equals $u$ on $u\le-1$ and vanishes on $u>0$. For
$\tau>|\Re\alpha-Q|$, Theorem~4.4 there with both diagrams empty
places $e^{\tau\rho_0}\Psi^\lambda_\alpha$ holomorphically in the
form domain. Multiplication by $e^{-\tau(|u|+\rho_0(u))}$ is
bounded on $L^2$, giving~\eqref{eq:lref-weight}. This use of the
primary state concerns only the disk inside the last retained
negative shell.

For $N\ge1$ the functional on the right of~\eqref{eq:lref-lift}
before the two explicit scalar factors, applied to
$\Psi=e^{\tau|u|}f(u,\xi)$, has absolute value at most
\[
 \|f\|_2
 \left(\int_{\R}p_N(v)^2 e^{2\tau|v|}\,dv\right)^{1/2}
 \int e^{(Q+\tau)|c|}
       \|K_N(\eta,\cdot)\|_{L^2(\pi_0)}\,d\nu(c,\eta),
\]
where $p_N$ is the centered Gaussian density of variance $N$.
Indeed one can discard the real damping for this estimate and
use independence of the free Brownian and angular processes.
The last integral is finite by~\eqref{eq:lref-fernique}
and~\eqref{eq:lref-mehler} for large $N$. Taking $\tau>Q+\gamma$
here gives holomorphy on a neighborhood of $K$. Thus the two
representations at common terminal time $N+1$ agree on that
neighborhood by their equality for real $0<\alpha<Q$.
The smaller weights used next represent the same vector under
the continuous inclusions of the weighted spaces.

For the difference estimate take $a=Q-\alpha_0$,
$0\le\alpha_0\le Q$, and $\tau=a+\gamma/24$.
On $|\alpha-\alpha_0|\le\gamma/48$ one has
\[
 \Re((\alpha-Q)^2)\ge a^2-2a\gamma/48-(\gamma/48)^2.
\]
Since $p=1/6$ in~\eqref{eq:lref-increment}, its exponent per
unit time is at most
\begin{align*}
 -\gamma Q/3+11a\gamma/48+101\gamma^2/4608
 &\le -5\gamma Q/48+\gamma^2/32\\
 &=-5/24-\gamma^2/48 .
\end{align*}
The strip inequality $|\Re\alpha-Q|<\tau$ and the exponent
bound with $-5/24$ are both strict on this closed disk.
Slightly enlarge the disks with their respective weights and
choose a finite subcover of $K$. This gives the claimed uniform
bound and a holomorphic limit on a neighborhood of $K$.

For $|\alpha-Q|<\gamma/48$ the reflection coefficient is regular,
and the factor from changing the disk radius cancels exactly,
since for $d=Q-\alpha$,
\[
 \rho^{(\alpha^2-(2Q-\alpha)^2)/2}
 \frac{\mathcal R_{\mu\rho^{\gamma Q}}(\alpha)}
      {\mathcal R_\mu(\alpha)}
   =\rho^{-2Qd+\gamma Qd/\beta}=1 .
\]
Thus reflection passes to the holomorphic limit and forces
$U_G(Q)=0$. The subtraction defining $h(d)$ in
Appendix~\ref{sec:localreflection} is valid throughout this disk.
Indeed for $k=\beta^2$ the hyperbolic term in $\log g(Q-d)$ is
\[
 e^{-2\beta d t}
 \frac{(1-e^{-2(1+k-\beta d)t})^2}
 {(1-e^{-2kt})(1-e^{-2t})(1+e^{-2(1+k)t})}.
\]
The fraction is $1+O_k(e^{-2kt})$ for $t\ge1$ uniformly there,
and $|\beta d|<k/24$. Consequently $g(Q-d)=d\,e^{h(d)}$ has
a single simple zero in this disk. It has no zeros for
$|\Re\alpha|<Q$ by its defining exponential integral.
The quotient therefore has a removable singularity at $Q$.
Equality of the two reflection coefficients makes its germ
symmetric about $Q$. Evenness gives the same extension at $-Q$.
Translates by $2Q$ agree on their overlaps, because reflection
at $Q$ followed by reflection at zero gives translation by
$-2Q$. This proves the assertion on the entire strip.
\end{proof}

In particular the ratio at two circumferences is meromorphic
on this strip even without the simple-zero estimate for $U_G$.
An additional period $2\beta$ obtained on any open real interval
extends meromorphically by the identity theorem. For irrational
$\beta^2$ a pole would have a nondiscrete set of translates in the
strip, which is impossible. The function then has a dense group
of real periods and is constant. Its value at zero fixes that
constant.

\clearpage
\section{The joint law of the two opposite circle masses}
\label{sec:circle-law}

This and the next section give an exact calculation for the vacuum
matrix element at a single edge. They are independent of any claims
about the continuum Baxter operator. We first need a joint version of
the Fyodorov--Bouchaud formula. A Young diagram formula for this law
was proposed by X.~Cao and P.~Le Doussal,
\emph{Joint min-max distribution and Edwards-Anderson's order parameter
of the circular $1/f$-noise model}, \cite{CLD},
(11), (23) and (25). The continuation in the number of particles is
explicitly left nonrigorous there. We use a correlation parameter
between the two fields to reduce that continuation to a sequence of
finite rational identities. This proves the subcritical formula used
below. No freezing assumption is needed.

Write $m_0(d\theta)=d\theta/(2\pi)$ on $\mathbb T=\mathbb R/(2\pi\mathbb Z)$.
Let $X$ denote the centered real circle field with zero constant mode and
covariance
\[
 C(\theta,\theta')=-2\log|e^{i\theta}-e^{i\theta'}|.
\]
Thus $X=\sqrt 2\,\varphi$ in the convention with unit logarithmic
coefficient for $\varphi$. For $0<\beta<1$ put $x=\beta^2$ and define
\[
 dM_\pm(\theta)={:}e^{\pm\beta X(\theta)}{:}\,dm_0(\theta),
 \qquad M_\pm=M_\pm(\mathbb T).
\]
Wick ordering means subtraction of half the variance of the exponent.
We use the standard subcritical Gaussian multiplicative chaos on the
circle. It is positive and nonatomic. With $\gamma=2\beta$,
R\'emy's Theorem~1.1 in \cite{Remy} gives
\begin{equation}\label{eq:circle-marg}
 m(w):=\mathbb E[M_\pm^w]=
 \frac{\Gamma(1-xw)}{\Gamma(1-x)^w},\qquad w<1/x.
\end{equation}
This determines each marginal separately. The dependence comes from
using the same $X$ in both signs.

For a partition $\lambda$, index its boxes starting at zero,
with column $i$ and row $j$. Put
\[
 B_\lambda(w)=
 \prod_{(i,j)\in\lambda}\frac{i+xj-xw}{i+1+x(j+1)-xw},
 \qquad B_\varnothing(w)=1 .
\]

\begin{theorem}\label{th:circle-joint}
For $w_1,w_2<0$,
\begin{equation}\label{eq:circle-joint}
 \frac{\mathbb E[M_+^{w_1}M_-^{w_2}]}{m(w_1)m(w_2)}
  =\sum_{\lambda}B_\lambda(w_1)B_\lambda(w_2).
\end{equation}
The sum is finite in value and has nonnegative terms. More generally
if the two fields before changing the sign in the second have
correlation $r^k$ on each Fourier mode of frequency $k\ge1$, with
$0\le r\le1$, the summand is multiplied by $r^{2|\lambda|}$.
\end{theorem}

\subsection{A loop equation for one mass}

Write $M=M_+$ for now. For a smooth real function $f$ and fixed $w<0$
define
\[
 Z_w(f)=m(w)^{-1}
     \mathbb E\left[\left(\int_{\mathbb T}e^f\,dM\right)^w\right].
\]
Use $D_j$ for differentiation in the direction $e^{ij\theta}$, by
complex linearity from real derivatives. Define a linear functional
on formal power sums by
\[
 [p_{j_1}\cdots p_{j_l}]_w
   =(D_{j_1}\cdots D_{j_l} Z_w)(0).
\]
In particular $p_0$ acts as the scalar $w$. The derivatives exist by
the negative moments and the bound on the absolute values of the
directions. Rotation invariance gives zero unless $\sum j_a=0$.

\begin{lemma}\label{lem:circle-loop}
For each $n\ge1$ and $P=\prod_a p_{k_a}$,
\begin{equation}\label{eq:circle-loop}
 \big(n(1+x)-xw\big)[p_n P]_w
 -x\sum_{j=1}^{n-1}[p_j p_{n-j}P]_w
 +\sum_a k_a [p_{n+k_a}\prod_{b\ne a}p_{k_b}]_w=0.
\end{equation}
At each fixed total positive degree, the brackets are rational in
$x,w$ away from the zero set of a polynomial. For fixed $x>0$ the
exceptional set of $w$ is finite at each degree.
\end{lemma}

\begin{proof}
Use a regularization $X_\rho$ with covariance
$C_\rho=-2\log|1-\rho e^{i(\theta-\theta')}|$, $0<\rho<1$,
by damping the real Fourier coefficients by $\rho^{k/2}$. Write $M_\rho$
for the smoothed Wick measure. We record why the convergence and
moment bounds for these regularizations hold. With $X'$ an independent copy,
replace each Gaussian Fourier coordinate of $X$ by
$\rho^{k/2}X_k+\sqrt{1-\rho^k}\,X_k'$. The chaos of this mixed field
has the original law. Its conditional expectation given $X$ is
$M_\rho$, by conditioning finite Fourier martingales first and passing
in $L^1$ by subcriticality. As $\rho\uparrow1$ these conditional
expectations converge to $M$ in $L^1$ on continuous tests. Indeed the
conditional operators are contractions and converge to the identity
on bounded continuous cylinder functions, a dense class.
Jensen's inequality gives uniform negative moments of every order
for the regularized total mass. This also justifies convergence of
the expectations and their fixed directional derivatives below.

Let $V$ be a smooth real periodic function and make the change of
variables $\theta\mapsto\theta+h V(\theta)$ in the regularized mass
integral. Its first variation in $Z_w$ is zero. The change of the
test weight contributes the direction $V f'+V'$. The change of
Gaussian law contributes the derivative of the covariance
\[
 \dot C_\rho=(V(\theta)\partial_\theta+
                         V(\theta')\partial_{\theta'})C_\rho .
\]
With $N_\rho=e^f M_\rho$ and $N_\rho(1)$ its total mass, the covariance
contribution, before division by $m(w)$, is
\[
 \frac{x}{2} w(w-1)\,
 \mathbb E\left[
 N_\rho(1)^{w-2}\iint\dot C_\rho(\theta,\theta')\,
                    N_\rho(d\theta)N_\rho(d\theta')\right].
\]
Indeed the Gaussian covariance differentiation rule gives half of
the contracted second derivatives, and the diagonal derivative of
$C_\rho$ is zero. At fixed $\rho$ one can first apply this rule to
finite quadratures in the transformed variable. Smooth Gaussian
sample paths and exponential moments of the supremum of the field
and its first derivative justify passage from quadrature, including
differentiation.

The functions $\dot C_\rho$ are bounded uniformly as $\rho\uparrow1$,
since $V(\theta)-V(\theta')$ cancels the first-order singularity.
They converge uniformly away from the diagonal. Since $M$ is
nonatomic, the integral of the diagonal neighborhood against the
normalized product measure becomes negligible in probability, by
weak convergence and then shrinking the neighborhood. Uniform
integrability follows from the negative moments. We may therefore
use the limiting covariance variation off the diagonal.

Take $V(\theta)=e^{in\theta}$ by linearity and write $z=e^{i\theta}$,
$z'=e^{i\theta'}$. The variation is
\[
 \dot C=-i(z+z')\frac{z^n-z'^n}{z-z'}
     =-i\left(z^n+z'^n+2\sum_{j=1}^{n-1} z^j z'^{\,n-j}\right).
\]
The contribution of $z^j z'^{n-j}$ to the double integral with
factor $w(w-1)$, normalized by $m(w)$, equals
$(D_jD_{n-j}-D_n) Z_w(f)$. This includes $j=0,n$. Thus for
$f=\sum_k f_k e^{ik\theta}$ a trigonometric polynomial, after division
by $i$ the identity is
\[
 \left[\big(n(1+x)-xw\big)D_n
      -x\sum_{j=1}^{n-1}D_jD_{n-j}
      +\sum_k k f_k D_{n+k}\right] Z_w(f)=0 .
\]
Differentiation at $f=0$ gives \eqref{eq:circle-loop}.

At total positive degree $N$ the nonzero candidates are indexed
by pairs of partitions of $N$, for the positive and the absolute
negative indices. Choose one positive part $n$ deterministically
in each unknown bracket, and use \eqref{eq:circle-loop} for that
part. Terms in the last sum with $k_a<0$ have strictly smaller
positive degree. After eliminating these terms by induction, the
square matrix at level $N$ is $-xw I$ plus a matrix independent of
$w$. Its determinant is a nonzero polynomial for every fixed $x>0$.
The initial bracket $[1]_w$ is one. This proves the claim.
\end{proof}

\subsection{A rational comparison with circular ensembles}

Let $\mathcal D_N(w,x)$ denote the resulting rational brackets,
with the same notation $[\,\cdot\,]_w$ when no confusion is possible.
For $w=d$ a positive integer and $x<0$, these are, at generic $x$,
expectations of the ordinary power sums $p_j=\sum_{a=1}^d z_a^j$
under the probability law proportional to
\[
 \prod_{a<b}|z_a-z_b|^{-2x}\prod_a dm_0(\theta_a),
 \qquad z_a=e^{i\theta_a}.
\]
In fact the same loop equation follows from the same change of
variables in the $d$ angles. The variation of the interaction is
$x\sum_{a<b}\dot C(\theta_a,\theta_b)$, and the Jacobian gives
$in p_n$. All derivatives are legitimate since the logarithmic
variation is bounded. The coefficient matrices used in
Lemma~\ref{lem:circle-loop} are invertible at generic $x$ for this
fixed $d$. At $x=0$ the matrix has positive diagonal entries $n$,
and all other terms at level $N$ merge two positive parts and thus
decrease the number of positive parts. This makes the system triangular.
No direct interpretation by a circular ensemble at negative particle
number is required.

\begin{proof}[Proof of Theorem~\ref{th:circle-joint}]
Write $X^{(1)},X^{(2)}$ for the two fields with mode correlations
$r^k$. The desired normalized expectation has an absolutely convergent
power series on $0\le r\le1$. Indeed expand the two normalized
functions $M_+^{w_1}/m(w_1)$ and $M_-^{w_2}/m(w_2)$ of their respective
fields in orthonormal Hermite products of the real Fourier
coordinates. Each is in $L^2$. Matching multi-indices contribute
$r^{\sum_{k,a} k l_{k,a}}$ for Hermite degrees $l_{k,a}$,
$a=1,2$, by the Mehler identity. Cauchy--Schwarz gives the absolute
summability, and only finitely many products occur at any fixed degree.

For clarity the resulting coefficients are obtained by applying the
two bracket functionals, separately on formal variables $p$ and $p'$,
to the formal series
\begin{equation}\label{eq:circle-Cauchy}
 \exp\left(-x\sum_{k\ge1}\frac{r^k}{k}
                  (p_k p'_{-k}+p_{-k}p'_k)\right).
\end{equation}
To verify this, the $l$th Hermite coefficient of a function of one
standard Gaussian, multiplied by $\sqrt{l!}$, equals the $l$th derivative
of its mean after translation of that coordinate. This follows from
the density of the translated Gaussian. Here the translations multiply
the mass measure by exponentials of the corresponding Fourier modes,
with coefficients $\pm\beta\sqrt{2/k}$ for cosine and sine. Summing
the two coordinate contractions at frequency $k$ gives
$-x(p_k p'_{-k}+p_{-k}p'_k)/k$, as asserted. Derivatives are justified
by bounded smooth shifts and the negative moments. Each coefficient
is rational in $(x,w_1,w_2)$ by the loop equations, and odd powers
vanish by rotation invariance.

Evaluate such a coefficient at $w_1=d_1,w_2=d_2$ positive integers
and generic $x<0$, using the two independent circular ensembles
just described. Write $\xi=-1/x>0$ for the Jack parameter. For the
integral normalization $J_\lambda$ of Jack functions and their ordinary
Jack squared norms $C_\lambda$, the Jack Cauchy identity gives
\[
 \exp\left(\frac1\xi\sum_{k\ge1}\frac{r^k}{k}p_k p'_{-k}\right)
 =\sum_\lambda r^{|\lambda|}
   \frac{J_\lambda(z)\,J_\lambda(\overline{z'})}{C_\lambda}.
\]
The circular orthogonality formula in T.~Jiang and S.~Matsumoto,
\emph{Moments of traces of circular beta-ensembles}, \cite{JM},
Lemma~4.2, gives, at $d$ particles,
\[
 \mathbb E_d[J_\lambda(z)J_\mu(\bar z)]
   =\mathbf1_{\lambda=\mu}\, C_\lambda
       \prod_{(i,j)\in\lambda}
       \frac{d+\xi i-j}{d+\xi(i+1)-(j+1)}
   =\mathbf1_{\lambda=\mu}\,C_\lambda B_\lambda(d).
\]
For diagrams with more than $d$ rows the value is zero at generic
$\xi$. Multiply the Cauchy identity by its conjugate for real $r$
and take expectations coefficient by coefficient. The coefficient of
$r^{2N}$ is exactly
\[
 \sum_{|\lambda|=N} B_\lambda(d_1)B_\lambda(d_2).
\]
Clearing denominators gives a polynomial identity in $(x,w_1,w_2)$,
since for all positive integers $d_1,d_2$ it holds on an interval
of generic negative $x$. Thus the coefficients agree as rational
functions. For fixed $0<x<1$ any exceptional negative $w_i$ in the
loop calculation are handled by continuity of the original finite
Hermite coefficients, since the explicit ratios $B_\lambda(w_i)$
are regular there. This proves equality for each coefficient and
hence also at $r=1$ by the absolute convergence already proved.
\end{proof}

\section{The exact circle transform and a Schr\"odinger Wronskian}
\label{sec:circle-ode}

Let $0<\beta<1$, $a>0$ and $p\in\mathbb C$. With the same circle masses
as in Appendix~\ref{sec:circle-law}, set
\[
 \mathcal J(p,a)=\frac1\beta\int_{\mathbb R} e^{ipv/\beta}
     \mathbb E\left[e^{-a(e^v M_++e^{-v}M_-)}\right]dv .
\]
For $\lambda>0$ let $y_\pm$ solve
\begin{equation}\label{eq:circle-ODE}
 -y''+\lambda^2(e^{2\beta s}+e^{-2s/\beta})y=p^2 y
\end{equation}
with the respective end normalizations
\[
 y_\pm(s)\sim (a_\pm z_\pm)^{-1/2}e^{-z_\pm},\qquad
 a_+=\beta,\quad a_-=\beta^{-1},\quad
 z_\pm=\frac{\lambda}{a_\pm}e^{\pm a_\pm s},
 \qquad s\to\pm\infty .
\]
Use $\mathcal X_p(\lambda)=(y_+ y'_--y'_+y_-)/2$.
The Wronskian does not depend on $s$.
For a related differential-equation approach to integrability
see \cite{FG}.

\begin{theorem}\label{th:circle-ode}
For all the parameters indicated above,
\begin{equation}\label{eq:circle-identity}
 \boxed{\quad
 \mathcal J(p,\Gamma(1-\beta^2)h)=2\pi\mathcal X_p(\lambda),
 \qquad h=\beta^{\beta^2-1}(\lambda/2)^{1+\beta^2}.
 \quad}
\end{equation}
\end{theorem}

\begin{proof}
It suffices to take $p=i\kappa$ for $\kappa\ge0$. Both sides are
entire functions of $p$. On the probabilistic side this follows
from \eqref{eq:circle-marg}, since $e^{-z}\le C_N z^{-N}$ for
$z>0$ and $N>0$. On the ODE side, write
$y_\pm=(a_\pm z_\pm)^{-1/2}e^{-z_\pm}D(z_\pm)$ near each end.
The equation for $D$ is $D''-2D'=b(z)D$, where
\[
 b(z)=-(1/4+p^2/a_\pm^2)z^{-2}
          +(\lambda/a_\pm)^{2+2/a_\pm^2} z^{-2-2/a_\pm^2}.
\]
The equation
\[
 D(z)=1+\tfrac12\int_z^\infty(1-e^{-2(t-z)})b(t)D(t)\,dt
\]
is a contraction on bounded functions sufficiently far out, uniformly
on each compact set of $p$. This proves existence, the differentiated
asymptotics, and analytic dependence after solving on finite intervals.
The other independent solution grows by reduction of order, giving
uniqueness.

\smallskip\noindent\textbf{The Mellin transform of the random expression.}
Take $t>\kappa/2$ and put $s_\pm=t\pm\kappa/2$. With
$D(t)=4t^2-\kappa^2$ in the rest of this proof, define
\[
 S_n(t)=\sum_{\lambda':\,\ell(\lambda')\le n}
       \prod_{(i,j)\in\lambda'}
        \frac{D(t+i/\beta+j\beta)}
             {D(t+(i+1)/\beta+(j+1)\beta)} .
\]
Here $\ell(\lambda')$ denotes the number of rows. Write $S(t)$
for the unrestricted sum, finite by Theorem~\ref{th:circle-joint}
applied at $w_\pm=-s_\pm/\beta$.
By Tonelli and the substitution $u=h e^v$, $w=h e^{-v}$,
\begin{align}
 &\int_0^\infty \mathcal J(i\kappa,\Gamma(1-\beta^2)h)
                       h^{2t/\beta}\frac{dh}{h}\notag\\
 &\quad=\frac{S(t)}{2\beta}
       \prod_{\pm}\Gamma(s_\pm/\beta)\Gamma(1+\beta s_\pm)
  =\frac{\beta^3}{2} S(t)
       \prod_{\pm}\Gamma(\beta s_\pm)\Gamma(1+s_\pm/\beta).
 \label{eq:circle-mellin}
\end{align}
Indeed the Jacobian in logarithmic variables gives $1/2$.
The two ordinary gamma integrals leave the mixed moment at $w_\pm$,
and their scale factors cancel the marginal denominators
in \eqref{eq:circle-marg}.

\smallskip\noindent\textbf{The left solution and a sum over partitions.}
Translate the independent variable by writing
$s=y+\beta\log(\beta\lambda/2)$. The equation is now
\[
 U''=\left(\kappa^2+\frac4{\beta^2}e^{-2y/\beta}
                   +(2\beta h)^2e^{2\beta y}\right)U.
\]
Write $U(h,y)$ for the left solution. In the translated coordinates,
$z_-=2e^{-y/\beta}$ and $z_+=2h e^{\beta y}$. At $h=0$ the left solution is
\[
 u_0(y)=\sqrt{2\beta/\pi}\,K_{\beta\kappa}(2 e^{-y/\beta}).
\]
It is strictly positive and increasing. Expand the full left solution as
\[
 U(h,y)=\sum_{n=0}^\infty(2\beta h)^{2n} u_n(y),\qquad
 u_n(y)=u_0(y)v_n(y),\qquad v_0=1.
\]
Indeed for $n\ge1$ the equation for the ratio gives
\[
 v_n(y)=\int_{-\infty}^y \int_v^y
       \frac{u_0(v)^2}{u_0(s)^2}\,ds\,
                 e^{2\beta v}v_{n-1}(v)\,dv .
\]
The ratio in the inner integral is at most one. Thus
$0\le v_n(y)\le e^{2n\beta y}/((2\beta)^{2n}(n!)^2)$ by induction.
This justifies the expansion on every left half-line. The integral
equation gives the differential equation and the required asymptotic
at the left end.

Use the shifted bilateral Laplace transforms
\[
 F_n(t)=\int_{\mathbb R}e^{-2(t+n\beta)y}u_n(y)\,dy.
\]
These are finite since $u_0$ decays faster than every exponential on
the left and is $O((1+y)e^{\kappa y})$ on the right. The Bessel Mellin
integral gives
\begin{equation}\label{eq:circle-F0}
 F_0(t)=\frac{\beta}4\sqrt{\frac{2\beta}{\pi}}
                    \Gamma(\beta s_+)\Gamma(\beta s_-).
\end{equation}
Integration by parts twice gives, for $n\ge0$ and $F_{-1}=0$,
\begin{equation}\label{eq:circle-rec}
 D(t+n\beta)F_n(t)=\frac4{\beta^2} F_n(t+1/\beta)+F_{n-1}(t).
\end{equation}
For instance the integration by parts can be done with smooth compact
cutoffs increasing to one. The error terms use just integrability of
$e^{-2(t+n\beta)y}u_n$, by taking both derivatives of the test function.

We claim the exact formula
\begin{equation}\label{eq:circle-path}
 F_n(t)= F_0(t)\prod_{k=1}^n D(t+k\beta)^{-1}\, S_n(t).
\end{equation}
Denote the quotient of the left side by the prefactor on the right
by $G_n(t)$. By \eqref{eq:circle-rec} and its $n=0$ case,
\[
 G_0=1,\qquad
 G_n(t)=G_{n-1}(t)+
   \left(\prod_{k=0}^{n-1}\frac{D(t+k\beta)}
                           {D(t+1/\beta+(k+1)\beta)}\right)G_n(t+1/\beta).
\]
The first term corresponds to diagrams with fewer than $n$ rows.
The second adds a first column of height $n$ and shifts the remaining
diagram by one column. To justify iteration, the bound on $v_n$ gives
$G_n(t+m/\beta)=O_{n,t}((1+m)^{2n})$. The product of the first $m$
column factors is $O_{n,t}((1+m)^{-2n(1+\beta^2)})$ by the gamma
quotient formula or by summing the logarithms. Hence the remainder
tends to zero for $n\ge1$. Induction proves \eqref{eq:circle-path}.

\smallskip\noindent\textbf{Extracting the Wronskian.}
For $Z>0$ form the integral
\[
 I(Z)=\int_{\mathbb R}e^{-2ty} U(Z e^{-\beta y},y)\,dy.
\]
Expansion by nonnegativity and \eqref{eq:circle-path} give
\begin{equation}\label{eq:circle-extract}
 I(Z)=F_0(t)\prod_{\pm}\Gamma(1+s_\pm/\beta)
       \sum_{n\ge0}\frac{ Z^{2n} S_n(t)}
                 {\Gamma(n+1+s_+/\beta)\Gamma(n+1+s_-/\beta)} .
\end{equation}
The series is finite in value since $S_n(t)\le S(t)$.
Set $\nu=\kappa/\beta$. We have
\begin{equation}\label{eq:circle-Bessel-limit}
 \lim_{Z\to\infty}\frac{Z^{2t/\beta} I(Z)}{I_\nu(2Z)}
     = F_0(t) S(t)\prod_{\pm}\Gamma(1+s_\pm/\beta),
\end{equation}
where $I_\nu$ is the modified Bessel function. To see this let
$b_n= Z^{2n+\nu}/(n!\Gamma(n+1+\nu))$, so $\sum b_n=I_\nu(2Z)$.
Under the probability weights proportional to $b_n$, $n/Z\to1$ in
probability with exponentially small tails outside each fixed relative
neighborhood. This follows from $b_{n+1}/b_n=Z^2/((n+1)(n+1+\nu))$
by multiplying over intervals of length proportional to $Z$.
The factor multiplying $b_n$ in the scaled series, apart from
$S_n$ and the constant prefactor, is
\[
 Z^{2t/\beta-\nu}
 \frac{\Gamma(n+1)\Gamma(n+1+\nu)}
      {\Gamma(n+1+s_+/\beta)\Gamma(n+1+s_-/\beta)}.
\]
It tends to one when $n/Z\to1$ and is bounded by
$C(Z/(n+1))^{2t/\beta-\nu}$. The exponent is positive.
The tails are therefore negligible, proving \eqref{eq:circle-Bessel-limit}.

On the other hand, at each fixed $h>0$, set
$B(y)=I_\nu(2h e^{\beta y})$. The function $U(h,y)/B(y)$
is increasing in $y$. Indeed
\[
 \big(B U'-B' U\big)'=4\beta^{-2}e^{-2y/\beta}B U>0
\]
and the Wronskian tends to zero on the left. On the right the ratio
tends to $\sqrt{2\pi/\beta}\,\mathcal X_{i\kappa}(\lambda(h))$.
For the last normalization the growing solution
$g=(\beta z_+)^{-1/2} e^{z_+}(1+o(1))$ satisfies $y_+g'-y'_+g=2$.
It can be constructed as twice the decaying solution times the
primitive of its reciprocal square. Thus the growing coefficient of
$U$ is exactly $\mathcal X_{i\kappa}$. Use also
$I_\nu(z)\sim e^z/\sqrt{2\pi z}$.

In the definition of $I(Z)$ change variables from $y$ to
$h=Z e^{-\beta y}$. This gives
\[
 \frac{Z^{2t/\beta}I(Z)}{I_\nu(2Z)}
 =\frac1\beta\int_0^\infty h^{2t/\beta}
       \frac{U(h,\beta^{-1}\log(Z/h))}{I_\nu(2Z)}\,\frac{dh}{h}.
\]
The ratio in this integrand is precisely the increasing ratio above.
Monotone convergence and \eqref{eq:circle-Bessel-limit},
\eqref{eq:circle-F0} imply
\[
 \int_0^\infty h^{2t/\beta}\mathcal X_{i\kappa}(\lambda(h))\,\frac{dh}{h}
 =\frac{\beta^3}{4\pi}S(t)
    \prod_{\pm}\Gamma(\beta s_\pm)\Gamma(1+s_\pm/\beta).
\]
This agrees with \eqref{eq:circle-mellin} divided by $2\pi$.
Uniqueness of the bilateral Laplace transform on any open interval
$t>\kappa/2$ gives \eqref{eq:circle-identity} almost everywhere in
$h$, hence everywhere by continuity. Analytic continuation in $p$
finishes the proof.
\end{proof}

\begin{corollary}\label{cor:circle-edge}
In the mass-one convention set
\[
 c_\beta=\frac{\Gamma(1/(2+2\beta^2))
           \Gamma(1+\beta^2/(2+2\beta^2))}{4\sqrt\pi},
 \qquad
 \mu_\beta=-\frac{\Gamma(-\beta^2)c_\beta^{2+2\beta^2}}
                   {\pi\Gamma(1+\beta^2)},\quad
 c_*=\frac{c_\beta}{\pi\beta}.
\]
For $w\in\mathbb R$ let
\[
 a(w)=\pi\sqrt{\mu_\beta/\sin(\pi\beta^2)}\,
                   (2\pi)^{-1-\beta^2} e^{(1+\beta^2)w}.
\]
Then $\mathcal J(p,a(w))=2\pi\mathcal X_p(c_* e^w)$.
\end{corollary}
\begin{proof}
Euler reflection gives
$\mu_\beta=c_\beta^{2+2\beta^2}/(\sin(\pi\beta^2)\Gamma(1+\beta^2)^2)$.
With $\lambda=c_*e^w$, the argument
$\Gamma(1-\beta^2)\beta^{\beta^2-1}(\lambda/2)^{1+\beta^2}$
is exactly $a(w)$.
\end{proof}

\section{The circle transform solves the massless edge TBA}
\label{sec:circle-edge}

The scale in Corollary~\ref{cor:circle-edge} is important for the
driving term. Put
\[
  Q=\beta+\beta^{-1},\qquad \phi=\frac{\pi\beta}{Q},\qquad
  \sigma=\frac\pi2-\phi,\qquad
  K(s)=\frac{1}{2\pi\cosh s},\qquad
  S(s)=K(s+i\sigma)+K(s-i\sigma).
\]
In particular $S$ is an even probability density. It is positive by
the explicit formula, and its mass is one by shifting the contour.
For real $w$ define
\[
  j_p(w)=\frac{\mathcal J(p,a(w))}{2\pi}=\mathcal X_p(c_* e^w).
\]

\begin{proposition}\label{prop:circle-strip}
The functions $j_p$ are holomorphic for $|\Im w|<\pi/2$ with
continuous boundary values. For all complex $p$ and real $w$,
\begin{equation}\label{eq:circle-QQ}
 j_p(w+i\pi/2)j_p(w-i\pi/2)
       -j_p(w+i\sigma)j_p(w-i\sigma)=1 .
\end{equation}
In this closed strip $j_p$ has no zeros for $p=0$ or $p$ purely
imaginary. For real $p\ne 0$ the zeros are a real sequence tending
to $-\infty$. If $0<|p|<1$ each such zero satisfies
\begin{equation}\label{eq:circle-zeros}
 w\le -\log c_*+\frac{\pi}{Q}(1-|p|^{-1}).
\end{equation}
Consequently, if $P\sim\pi/(2QT)$ and $T\to\infty$, the region
$\Re w\ge -(2-\epsilon)T$ of the closed strip is zero-free for
$j_P$ for every fixed $\epsilon>0$ and all sufficiently large $T$.
\end{proposition}

\begin{proof}
Use the ODE in \eqref{eq:circle-ODE}. For $\lambda\ne 0$ in the
closed right half-plane, solve the same equation for $D$ as in the
proof of Theorem~\ref{th:circle-ode}, now integrating from $z$ to
$z+\infty$ on a horizontal ray. Use principal powers. Since
$|z+r|\ge (|z|+r)/\sqrt2$ for $r\ge0$, the integral operator is a
contraction on the closed right sector at large radius. The fixed
point is holomorphic inside and continuous up to the two rays.
It satisfies $D=1+O(1/|z|)$ and $D'=O(1/|z|^2)$ by the integral
equation, differentiating using the lower endpoint. This gives the
canonical solutions on the entire sector. The asymptotic data
including the derivative fix them uniquely by the Wronskian.
Continue in the spatial variable $s$ by the entire ODE, keeping
the normalizations on any rotated ray in the sector.

Fix $\lambda=c_*e^w>0$ and use superscripts $0,1$ for $-i\lambda$,
$i\lambda$, respectively. Both sets of solutions solve the same
equation. For $W(f,g)=fg'-f'g$ the end asymptotics give
\[
 W(y_+^0,y_+^1)=-2i,\qquad W(y_-^0,y_-^1)=2i.
\]
Let $d=\pi/Q$. Replacing $(-i\lambda,s)$ by
$(\lambda e^{i\sigma},s+id)$ rotates $z_+$ from argument
$-\pi/2$ to $\pi/2$ and leaves $z_-$ unchanged, and the ODE is
unchanged. Likewise $(\lambda e^{-i\sigma},s-id)$ rotates only
$z_-$. Thus
\[
 j_p(w+i\sigma)=\tfrac12 W(y_+^1,y_-^0),\qquad
 j_p(w-i\sigma)=\tfrac12 W(y_+^0,y_-^1).
\]
The determinant identity for four two-component vectors gives
\eqref{eq:circle-QQ}.

For real $p^2$ the lower edge values are the conjugates of the upper
ones, so \eqref{eq:circle-QQ} excludes zeros on the boundary. If
$\Re\lambda>0$ a zero yields a common decaying solution $y$. Therefore
\[
 \int |y'|^2+\lambda^2\int V |y|^2=p^2\int|y|^2,
 \qquad V(s)=e^{2\beta s}+e^{-2s/\beta}.
\]
For real $p^2$ this forces $\lambda>0$ and $p^2>0$. Conversely, for
real $\lambda>0$ the zeros correspond exactly to $p^2$ in the
spectrum of $-\partial_s^2+\lambda^2V$. The form has compact embedding
into $L^2$ by the growth of $V$ and compactness on bounded intervals.
Each ordered eigenvalue increases strictly and continuously from zero
to infinity as $\lambda$ increases. Indeed, use the min--max principle,
$V\ge1$, comparison of the forms at nearby $\lambda$, and, as
$\lambda\downarrow0$, Dirichlet tests on arbitrarily long fixed
intervals. This proves the description of the zero set.

If $|p|<1$ a zero has $\lambda<1$. Outside the interval
$[\beta\log\lambda,-\beta^{-1}\log\lambda]$ the potential is at
least $1$. Bound it below by zero inside, giving a square well of
length $L=Q\log(1/\lambda)$. Matching the positive even ground
state about its center to the two decaying exponentials gives the
ground energy $k^2$, $0<k<1$, where
$k L+2\arcsin k=\pi$. Hence $|p|\ge k\ge\pi/(L+\pi)$.
This proves \eqref{eq:circle-zeros}.
\end{proof}

\begin{lemma}\label{lem:circle-end}
Uniformly for $|\arg\lambda|\le\pi/2$, one has
\begin{align}
 \mathcal X_0(\lambda)
    &=\frac Q\pi\log(1/\lambda)+O(1) && (|\lambda|\to0),\label{eq:circle-small}\\
 \mathcal X_p(\lambda)
    &=\exp\!\left[-\frac{\lambda}{4c_*\sin\phi}
      +\frac{4\pi c_*}{\lambda}
             \left(\frac1{12}-\frac{p^2}{2}\right)
      +O(|\lambda|^{-2})\right] && (|\lambda|\to\infty).
 \label{eq:circle-large}
\end{align}
The second estimate is locally uniform in complex $p$.
\end{lemma}

\begin{proof}
At either end write $a=a_\pm$, $z=z_\pm$, $\tau=-\log z$.
For $p=0$, the function $f=\sqrt{\pi a/2}\,y_\pm$ solves
\[
 f''(\tau)=\left(e^{-2\tau}
           +(\lambda/a)^{2+2/a^2}e^{2\tau/a^2}\right) f(\tau).
\]
The initial data at $\tau=0$ differ from those of $K_0(e^{-\tau})$
by $O(|\lambda|^{2+2/a^2})$, by the contraction at large positive $z$
and finite-interval propagation to $z=1$. Put $L=\log(a/|\lambda|)$.
On $0\le\tau\le L$ the integral of $1+\tau$ times the absolute value
of the coefficient is bounded, and the last term alone contributes
$O((1+L)e^{-2L})$. Apply Gronwall to
$|f(\tau)|/(1+\tau)+|f'(\tau)|$ using the free integral kernel
$\tau-v$. The weighted norm is bounded, and the difference from
$K_0(e^{-\tau})$ has weighted norm $O((1+L)e^{-2L})$ by the same
estimate. The bounds persist at $L-i\arg\lambda$ by propagation
over a bounded vertical segment. Thus at $s=0$,
\[
 y_\pm=\sqrt{2/(\pi a)}\big(\log(1/\lambda)+O(1)\big),\qquad
 y'_\pm=\mp\sqrt{2a/\pi}\big(1+O((1+L)^2 e^{-2L})\big).
\]
Here we used the small argument expansion of $K_0$ and its derivative.
This gives \eqref{eq:circle-small}.

For large $|\lambda|$ introduce $r=\int_0^s\sqrt{V(v)}\,dv$ and let
$c_\pm$ be the limits of $r\mp e^{\pm a_\pm s}/a_\pm$ at the respective
ends. The transformed solutions $Y=V^{1/4}y$ preserve Wronskians and
satisfy $Y''=(\lambda^2+q)Y$, where
\[
 q(r)=\frac{V''}{4V^2}-\frac{5(V')^2}{16V^3}-\frac{p^2}{V}.
\]
Here derivatives of $V$ are in $s$, and $q,q'$ are integrable in $r$,
with decay $O((1+|r|)^{-2})$ and $O((1+|r|)^{-3})$.
Writing $Y_\pm=\lambda^{-1/2} e^{\mp\lambda(r-c_\pm)}D_\pm(r)$ gives
\[
 D_\pm(r)=1+\int_0^\infty
     \frac{1-e^{-2\lambda v}}{2\lambda}\,
                  (qD_\pm)(r\pm v)\,dv .
\]
Consequently $D_\pm-1=O(|\lambda|^{-1})$ uniformly. Integration by
parts in $\int_0^\infty e^{-2\lambda v}q(\pm v)\,dv$ gives
$O(|\lambda|^{-1})$, so
\[
 D_\pm(0)=1+\frac1{2\lambda}\int_0^\infty q(\pm v)\,dv+
                         O(|\lambda|^{-2}),\qquad
 D_\pm'(0)=O(|\lambda|^{-1}).
\]
Use the derivative of the integral kernel in the second equality.
In the resulting half-Wronskian the exponent is
$\lambda(c_+-c_-)+(2\lambda)^{-1}\int q\,dr+O(|\lambda|^{-2})$.
For clarity the two constants follow from
\begin{align*}
 c_+-c_-&=\frac{\Gamma(-1/(2\beta Q))\Gamma(-\beta/(2Q))}
                   {2Q\Gamma(-1/2)}
          =-\frac1{4c_*\sin\phi},\\
 \int\frac{ds}{\sqrt V}
    &=\frac{\Gamma(1/(2\beta Q))\Gamma(\beta/(2Q))}
               {2Q\sqrt\pi}=4\pi c_*,\\
 \tfrac12\int q\,dr
    &=\frac1{32}\int\frac{(V')^2}{V^{5/2}}\,ds
         -\frac{p^2}2\int\frac{ds}{\sqrt V}
      =\left(\frac1{12}-\frac{p^2}2\right)\int\frac{ds}{\sqrt V}.
\end{align*}
For the first two lines substitute $e^{2Qs}$ in the beta integral
and use gamma reflection. For the first line subtract the two leading
endpoint powers of the integral of $\sqrt V$ as in the definitions
of $c_\pm$. This is the continued beta integral, as seen by splitting
at one and integrating the subtracted powers explicitly.
The last line follows by integration by parts and
$V''=2(\beta-\beta^{-1})V'+4V$.
\end{proof}

\begin{theorem}\label{th:circle-edgeTBA}
Define
\[
 F(w)=\log j_0(w),\qquad
 L(w)=\log|j_0(w+i\pi/2)|^2 \quad(w\in\mathbb R),
\]
using the logarithm real on the real axis for $F$. Then
\begin{align}
 F(w)&=-\frac{e^w}{4\sin\phi}+(K*L)(w),\label{eq:circle-reconst}\\
 L(w)&=\log\!\left(1+\exp\big((S*L)(w)-e^w/2\big)\right).
 \label{eq:circle-edgeTBA}
\end{align}
This is the unique continuous real solution $L$ of
\eqref{eq:circle-edgeTBA} of sublinear growth at both ends.
If $L_R$ solves the massive equation with $R\cosh w$ in place of
$e^w/2$, in the bounded nonnegative class, then
\[
  L_R(\log(1/R)+w)\longrightarrow L(w)\qquad(R\downarrow0)
\]
locally uniformly. The corresponding shifted massive Baxter function
defined by the TBA converges to $j_0(w)$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:circle-strip} the branch of $F$ exists on
the entire closed strip. By Lemma~\ref{lem:circle-end},
$G(w)=F(w)+e^w/(4\sin\phi)$ tends to zero as $\Re w\to+\infty$ and
is $O(1+\log(1+|w|))$ as $\Re w\to-\infty$ there. For the first
estimate choose the logarithm by continuity from the positive real
$\lambda$ axis. Integrating $G(v)/\sinh(v-w)$ around the strip at
real $w$ gives $G(w)=(K*L)(w)$ since the sum of the two boundary
values of $G$ is $L$. The vertical integrals vanish by these bounds.
Continue \eqref{eq:circle-reconst} to the interior, add at
$w\pm i\sigma$, and use \eqref{eq:circle-QQ} at $p=0$. This proves
\eqref{eq:circle-edgeTBA}. In particular $L\ge0$, with
$L(w)=2\log(Q|w|/\pi)+o(1)$ at $-\infty$ and $L(w)\to0$ at $+\infty$.

For uniqueness, the absolute difference $u$ of two solutions satisfies
$u\le S*u$, strictly wherever $u>0$, by the derivative of
$y\mapsto\log(1+e^y)$. Test this inequality against
$f_N(s)=(1-|s|/N)_+$. Put $h(s)=(S*|\cdot|)(s)-|s|$, which is
nonnegative with exponential decay by evenness and the tail of $S$.
Then
\[
 0\le \int f_N(S*u-u)=\int u(S*f_N-f_N)
 \le \frac1{2N}\int u(s)\big(h(s-N)+h(s+N)\big)\,ds
 \longrightarrow0
\]
by sublinear growth. This forces $u=0$.

For the last statement, at each $R>0$ monotone iteration from zero
converges to the bounded solution of the massive equation. A constant
upper bound is $-\log(1-e^{-R})$ and uniqueness in the bounded
class follows by strict contraction on bounded ranges.
The shifted driving term is $(e^w+R^2e^{-w})/2$. Comparison of the
iterations shows that the shifted solutions increase as $R$ decreases
and are bounded above by $L$. Their pointwise limit solves
\eqref{eq:circle-edgeTBA} by domination and is continuous by
convolution. Hence it is $L$, with local uniform convergence by
monotonicity. The shifted massive expression
\[
 \exp\!\left[-\frac{e^w+R^2e^{-w}}{4\sin\phi}
       +\int_{\mathbb R}K(w-v)L_R(\log(1/R)+v)\,dv\right]
\]
converges to $j_0(w)$ by the same domination and
\eqref{eq:circle-reconst}.
\end{proof}

\subsection{A formula directly in terms of the two Gaussian masses}

There is a concrete probabilistic expression for the solution above.
It also specifies a critical limit of this part of the argument.

\begin{corollary}\label{cor:bridge-masses}
Use the mean-zero circle Gaussian field of Appendix~\ref{sec:circle-law},
$0<\beta<1$, and let
\[
 \widehat M_\pm=\Gamma(1-\beta^2)M_\pm,\qquad
 h=\beta^{\beta^2-1}(c_* e^w/2)^{1+\beta^2}.
\]
With $K_0$ the modified Bessel function of the second kind, the
real Baxter function in Theorem~\ref{th:circle-edgeTBA} is
\begin{equation}\label{eq:bridge-bessel}
 \boxed{\displaystyle
 j_0(w)=\frac1{\pi\beta}\,
       \E K_0\!\left(2h\sqrt{\widehat M_+\widehat M_-}\right).}
\end{equation}
The same formula holds at $\beta=1$ if the two normalized masses
are replaced by twice the two critical derivative masses in
R\'emy's convention, formed from opposite signs of the same field.
At this point $L(w)=\log(1+j_0(w)^2)$ and $S=2K$.
\end{corollary}

\begin{proof}
In Theorem~\ref{th:circle-ode} take $p=0$. Translate $v$ by
half the logarithm of the ratio of the two masses in the real
integral. The identity $\int_\R e^{-x\cosh v}\,dv=2K_0(x)$
gives \eqref{eq:bridge-bessel}.

For the endpoint take $\gamma=2\beta$ in R\'emy,
\cite{Remy}, (1.11)--(1.13), using normalized angular
measure. Since $(2-2\beta)\Gamma(1-\beta^2)\to1$, each normalized
mass converges in probability, hence the pair converges jointly.
For each $r>0$ the negative moments
$\E\widehat M_\pm^{-r}=\Gamma(1+\beta^2r)$ stay bounded.
In the integral in $v$ this gives an integrable bound
$C_r e^{-r|v|}$ at fixed $w$ by retaining just the growing sign.
Thus one may pass to the limit in the expectation and integral.
The decaying ODE solutions and their Wronskian are continuous at
$\beta=1$ by the end integral equations in Appendix~\ref{sec:circle-ode}
and continuous dependence on a finite interval. The proof of
Theorem~\ref{th:circle-edgeTBA} by the ODE works at $\beta=1$ as
well. In particular the rotated solutions in
\eqref{eq:circle-QQ} now have $\sigma=0$ and the two interior
values coincide. This proves the assertion.
\end{proof}

Formula \eqref{eq:bridge-bessel} is a circle calculation. The
random field is the Gaussian angular field used to build the GGV
Hilbert space, multiplied by $\sqrt2$.
Its law here is free. The formula gives
the limit of the shifted massive TBA, and it requires no construction
of a massive Baxter operator at the endpoint.

\section{A weak B\"acklund identity on the cylinder}
\label{sec:weak-backlund}

The construction below overlaps with \cite[Def.~29.3 and Thm.~29.10]{Cyl}.
We give the calculation with angular averages to keep the
contact term and the normalization of the two later insertions
in the same convention.
The proposed Baxter operator starts with a B\"acklund kernel.
The classical kernel can be found in the table on p.~7 of
T.~Curtright, \emph{Schr\"odinger's Cataplex}, \cite{Curtright}.
Here we give a weak identity with a specified regularization. We address the analytic issues in the following sections.

Write $m_0(d\theta)=d\theta/(2\pi)$ for Haar probability and set
$u=\mu r^{\gamma Q}$. Let $X=(c_X,(X_n)_{n\ge1})$, where $X_n$ is a pair
of standard real Gaussian variables. Write $e_n(\theta)=(\cos n\theta,\sin n\theta)^t$.
We use the regularization
\[
 X_s(\theta)=c_X+\sum_{n\ge1}e^{-ns}X_n\cdot e_n(\theta)/\sqrt n,
 \qquad C_s(t)=\sum_{n\ge1}e^{-ns}\cos(nt)/n.
\]
Thus $:e^{p X_s}:=\exp(pX_s-p^2C_{2s}(0)/2)$. Define
\[
 H_0^X=-\tfrac12\partial_{c_X}^2+
 \sum_{n\ge1} n(X_n\cdot\nabla_{X_n}-\Delta_{X_n}),\qquad
 V_s^X=\int :\cosh(\gamma X_s(\theta)):\,m_0(d\theta).
\]
The corresponding regularized unit-radius Hamiltonian is $H_0^X+4\pi uV_s^X$.
Use the same conventions for $Y$. Our test functions $P(X,Y)$ are finite sums
of polynomials in finitely many nonzero modes, with smooth compactly supported
coefficients in the two zero modes.

\subsection*{Construction of the pairing}
Set $U=(X+Y)/\sqrt2$, $V=(X-Y)/\sqrt2$, $\eta=\sqrt2\beta$.
In this section $V$ is a field, whereas $V_s^X$ above is a potential.
Integrate the zero modes against $dc_U\,dc_V$. For the other modes
use a complex Gaussian pairing $\mathcal C$ with independent blocks
$(U_n,V_n)$ of covariance
\[
 \Sigma=\begin{pmatrix}I&iJ\\-iJ&I\end{pmatrix},\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
This is a bilinear pairing on products, with
\begin{equation}\label{eq:backlund-L2}
 |\mathcal C[F(U)G(V)]|\le \|F\|_{L^2}\|G\|_{L^2}
\end{equation}
for fixed zero modes and the ordinary Gaussian marginal laws. Indeed,
the generating function of two Wick exponentials with coefficient vectors
$h,k$ is $\exp(h^t iJ k)$, with $J$ acting blockwise. Consequently, the
pairing of different homogeneous Hermite degrees vanishes and on degree $j$
the map on symmetric tensors is $(iJ)^{\otimes j}$. This proves the bound
and defines the infinite-dimensional pairing. In finite dimension it agrees,
on polynomials times bounded functions of the separate fields, with integration
against the normalized complex density of covariance $\Sigma$. To see this,
$\Sigma^{-1}=\tfrac12\left(\begin{smallmatrix}I&-iJ\\ iJ&I\end{smallmatrix}\right)$,
so the pairing becomes a rescaled unitary Fourier transform after absorbing
the square roots of the two Gaussian densities. Equality follows first for
polynomials and then by density.

Let $A,B>0$ and put
$W_s=F_s(U)G_s(V)$, where
\begin{align*}
 F_s(U)&=\exp\left(-A\int :\cosh(\eta U_s):\,dm_0\right),\\
 G_s(V)&=\exp\left(-B\int :\cosh(\eta V_s):\,dm_0\right).
\end{align*}
Denote the pairing including zero-mode integration by $\mathfrak C$.
For $0<\beta^2<1/2$ each of the two marginal integrated Wick exponentials
converges in $L^2$ at fixed zero mode. This follows by the Gaussian
second-moment formula and
$\exp(\eta^2 C_s(t))\le C|2\sin(t/2)|^{-\eta^2}$ for $0<s\le1$.
The limits define positive finite random measures of mean
$e^{\pm\eta c_U}m_0$ or $e^{\pm\eta c_V}m_0$ by the same argument for
bounded test functions. We obtain $0<W_0\le1$ and a functional
\[
 \mathfrak B_{A,B}(P)=\lim_{s\downarrow0}\mathfrak C[PW_s]
                       =\mathfrak C[PW_0].
\]
The last equality follows by expanding $P$ into separate factors, using
bounded convergence in probability with Gaussian polynomial weights,
then applying \eqref{eq:backlund-L2}. The functional is nonzero.
In each variable, a bounded strictly positive multiplier times the Gaussian
polynomials spans a dense subspace of $L^2$, by truncation of its reciprocal.
One can apply this argument with compactly supported zero-mode factors,
using $L^2$ in zero mode on a compact interval. Approximating two nonzero
nonnegative zero-mode functions, constant in all nonzero modes, then gives
a nonzero pairing.

\begin{proposition}[Weak intertwining with a fixed prescription]
\label{prop:backlund}
Suppose $0<\beta^2<1/2$ and $AB=4\pi^2u/\sin(\pi\beta^2)$.
Then for each test function $P$,
\begin{equation}\label{eq:backlund}
 \mathfrak B_{A,B}((H_0^X-H_0^Y)P)
 +4\pi u\lim_{h\downarrow0}
      \mathfrak B_{A,B}((V_h^X-V_h^Y)P)=0 .
\end{equation}
For fixed $h>0$ the second pairing is defined by expanding the two hyperbolic
cosines in signed exponentials and using \eqref{eq:backlund-L2} before
angular integration. The two limits for $V_h^X$ and $V_h^Y$ exist separately.
\end{proposition}

\begin{proof}
First work with modes $1,\ldots,M$ and $s>0$, using the corresponding
truncations throughout. In the $U,V$ variables the free difference is
\[
 -\partial_{c_U}\partial_{c_V}
 +\sum_n n\big(V_n\cdot\nabla_{U_n}+U_n\cdot\nabla_{V_n}
                         -2\nabla_{U_n}\cdot\nabla_{V_n}\big).
\]
Transposing in the complex Gaussian pairing changes the first-order part of
the summand into $-iU_n^tJ\nabla_{U_n}+iV_n^tJ\nabla_{V_n}$, keeping the
mixed second derivative. This follows by using the displayed inverse
covariance. Summed with weights $n$, these first derivatives annihilate
$W_s$ by the separate rotation invariances of the two angular integrals.
Differentiating both factors and letting $M\to\infty$ gives
\begin{align}
 &\mathfrak B_s((H_0^X-H_0^Y)P) \nonumber\\
 &\quad=-AB\eta^2\iint p_{2s}(x-y)\,
  \mathfrak C\big[P W_s :\sinh(\eta U_s(x)):\,
                          :\sinh(\eta V_s(y)):\big]\,dm_0(x)dm_0(y),
 \label{eq:backlund-contact}
\end{align}
where $\mathfrak B_s(P)=\mathfrak C[PW_s]$ and
$p_t(z)=1+2\sum_{n\ge1} e^{-nt}\cos(nz)$ is the Poisson kernel.
At fixed $s$ the limit follows by \eqref{eq:backlund-L2}, since the smooth
marginal fields have bounded exponential moments uniformly in $M$.

To evaluate the contact term set $S_t(z)=\sum_{n\ge1}e^{-nt}\sin(nz)/n$.
For $\sigma,\tau\in\{-1,1\}$ and $s,h>0$, Gaussian translation gives
\begin{align*}
 &\mathcal C\big[P W_s :e^{\sigma\eta U_h(x)}:
                            :e^{\tau\eta V_h(y)}:\big]\\
 &\quad=e^{\eta(\sigma c_U+\tau c_V)}
    e^{i\sigma\tau\eta^2 S_{2h}(x-y)}
    \mathcal C\big[(P W_s)(U+d_U,V+d_V)\big]
\end{align*}
at fixed zero modes. The shifts of the nonzero modes are the covariances
with $\eta(\sigma U_h(x)+\tau V_h(y))$. In the smoothed fields in $W_s$
these give the additions
\begin{align*}
 d_{U,s}(w)&=\eta\big(\sigma C_{s+h}(w-x)+i\tau S_{s+h}(w-y)\big),\\
 d_{V,s}(w)&=\eta\big(\tau C_{s+h}(w-y)-i\sigma S_{s+h}(w-x)\big).
\end{align*}
To justify translation, truncate the modes at $M$ and translate the contours
by the common interpolation parameter from zero to the indicated shifts.
Since $|S_t|\le\pi/2$ and $\eta^2<1$, throughout the deformation the shifted
factors of $W_s$ have absolute value at most one, for all sufficiently large
$M$ at fixed $s,h$. This uses uniform convergence of the truncated sine
series for positive $s+h$. Gaussian decay justifies the contour translation.
Pass to the limit using \eqref{eq:backlund-L2}.

After removing the displayed phase, the result, integrated in the zero modes,
is bounded uniformly for small $s,h$ and all $x,y$. It has a joint limit
$D_{\sigma\tau}(x_0)$ whenever $s,h\to0$ and $x,y\to x_0$. Indeed, each
shifted signed exponential measure in $W_s$ acquires a deterministic
weight of modulus at most
$C(1+|2\sin((w-x)/2)|^{-\eta^2})$ for $U$, and the analogous bound
with $y$ for $V$. Their expected masses near $x_0$ are therefore uniformly
small as the neighborhood shrinks. Outside the neighborhood the weights
converge uniformly. The marginal integrated exponentials thus converge
in probability. The bounded shifted factors and the finitely many
polynomial shifts converge in the required marginal $L^2$ norms. This
also works for $s=0$ by first sending $s\downarrow0$ at fixed $h>0$.
The convergence on approach to the diagonal is uniform by compactness,
with continuous limiting functions of $x_0$.

The diagonal value at $x=y$ has no phase. Hence
\[
 \lim_{h\downarrow0}\mathfrak B_{A,B}((V_h^X-V_h^Y)P)
   =\tfrac12\sum_{\sigma,\tau=\pm1}\sigma\tau
                          \int D_{\sigma\tau}(x)\,dm_0(x).
\]
For the double integral in \eqref{eq:backlund-contact} one must also
retain the phase. For $k=\sigma\tau\eta^2$,
\[
 \lim_{t\downarrow0}\int p_t(z)e^{ik S_t(z)}\,dm_0(z)
 =\lim_{t\downarrow0}\int e^{ik S_t(z)}\,dm_0(z)
 =\frac{\sin(\pi\beta^2)}{\pi\beta^2}.
\]
The first equality uses $p_t=1+2 S_t'$ and periodicity. The second uses
$S_0(z)=(\pi-z)/2$ on $(0,2\pi)$. Since $p_t\,dm_0$ concentrates at
zero and the phase has unit modulus, one may replace the remaining
factor by its diagonal limit in each signed term. Expanding both hyperbolic
sines in \eqref{eq:backlund-contact} now gives the coefficient
$-AB\eta^2\sin(\pi\beta^2)/(2\pi\beta^2)=-4\pi u$
multiplying the potential difference. This proves \eqref{eq:backlund}.
\end{proof}

\par\medskip\noindent\textbf{Scope.}
The pairing estimate \eqref{eq:backlund-L2} applies to products in the
rotated variables $U,V$. It gives no direct operator-norm bound for the
kernel in $X,Y$. In particular, \eqref{eq:backlund} alone does not justify
applying this kernel to the GGV ground state, composing two such kernels,
or identifying their eigenvalues with Lukyanov's Baxter function.
These would be additional steps even before identifying the vertex observable.

\subsection*{Trace-class bounds with free smoothing}
Write $\mathcal P=H_0+\tfrac12\partial_c^2$ for the oscillator part of
the Hamiltonian. For $t>0$ let $B_t$ be the matrix obtained by testing
$\mathfrak B_{A,B}$ against $(e^{-t\mathcal P}\bar f)(X)
(e^{-t\mathcal P}g)(Y)$. Use $B_{t,h}^X$ and $B_{t,h}^Y$ for the
same matrices with $V_h^X$ and $V_h^Y$ inserted inside the pairing.

\begin{proposition}\label{prop:backlund-trace}
In the range of Proposition~\ref{prop:backlund}, $B_t$ is trace class
on the full Hilbert space, including the real zero mode. Both $B_{t,h}^X$
and $B_{t,h}^Y$ converge in trace norm as $h\downarrow0$, to matrices
$B_{t,0}^X$ and $B_{t,0}^Y$. In particular the commutator on the test
domain extends to a trace-class identity
\[
 [H_0,B_t]=-4\pi u(B_{t,0}^X-B_{t,0}^Y).
\]
With $A=A_0e^z$ and $B=B_0e^{-z}$, $A_0,B_0$ positive, $B_t$ is
holomorphic in trace norm for $|\operatorname{Im} z|<\pi/2$. The
insertion estimates and commutator hold for
$|\operatorname{Im} z|<\pi(1/2-\beta^2)$.
\end{proposition}

\begin{proof}
Let $H_k$ be a normalized product of real Hermite polynomials for the
oscillators. Denote its degree by $|k|$ and its energy by
$E_k=\sum_{n,j}n k_{nj}$, where $j=1,2$ indexes the components of each pair.
For fixed $\ell,m$ expand $H_\ell(X)H_m(Y)$ in $H_k(U)H_{k'}(V)$.
The coefficients have squared sum one, since the rotation is orthogonal
for two independent standard real Gaussian vectors. Moreover
$k+k'=\ell+m$ componentwise. For every $\varepsilon>0$ the number of
terms is at most
\[
 \prod_{n,j}(1+\ell_{nj}+m_{nj})
 \le C_\varepsilon e^{\varepsilon(E_\ell+E_m)}.
\]
Indeed $1+d\le2^d$ suffices for large $n$, and the finitely many
remaining modes satisfy $1+d\le C_{n,\varepsilon}e^{\varepsilon nd}$.

We give uniform bounds on the resulting kernels in $(c_X,c_Y)$.
Use Gaussian translation as in the preceding proof for a signed insertion
at a point, with $s=0$ in $W_s$ and $h>0$ in the insertion.
The shifts on each mode obey $|d_{nj}|\le C/\sqrt n$. The Hermite
translation formula and Gaussian hypercontractivity imply, for $p>1$,
\[
 \|H_k(U+d)\|_{2p}
 \le (2p-1)^{|k|/2}
        \exp\Big(\sum_{n,j}\sqrt{k_{nj}}\,|d_{nj}|\Big)
 \le (2p-1)^{|k|/2}e^{C'\sqrt{E_k}} .
\]
The first inequality follows by expanding the translate in normalized
Hermite polynomials and bounding each term. The last uses
$\sum n^{-2}<\infty$.

For a signed $U$ insertion let
$M_\sigma=\int :e^{\sigma\eta (U-c_U)}:\,dm_0$.
These masses have all negative moments by G.~R\'emy,
\cite{Remy}, Theorem~1.1 (his parameter is $2\beta$).
Write $F_0(U+d_U)=\exp(-T_+-T_-)$ for the shifted first factor of
$W_0$. On compact subsets of the narrower strip, the phase estimate
in the preceding proof gives
$\operatorname{Re}T_\pm\ge c_*|T_\pm|$ for a constant $c_*>0$.
Also $|T_\sigma|\ge c_* e^{\sigma\eta c_U} M_\sigma$ after reducing
$c_*$ if necessary, since $C_h(w-x)\ge-\log 2$.
For $j=0,1,2$ we therefore have
\[
 \left|\partial_{c_U}^j\left(e^{\sigma\eta c_U}F_0(U+d_U)\right)\right|
 \le C e^{\sigma\eta c_U}\exp(-c' e^{\sigma\eta c_U}M_\sigma).
\]
For $\sigma c_U\ge0$ the right side is bounded by
$C e^{-\eta |c_U|}M_\sigma^{-2}$, and for $\sigma c_U<0$ by
$C e^{-\eta|c_U|}$. Without an insertion the same exponential decay
holds with $C(1+M_+^{-1}+M_-^{-1})$ using the term growing on each
half-line. This latter estimate holds throughout the wider strip on
compact subsets. All of these estimates apply also to the $V$ factor.

Apply H\"older with $p$ close to one to each marginal $L^2$ norm
in \eqref{eq:backlund-L2}, then use the preceding estimates and sum
the Hermite expansion. Thus the unsmoothed $(\ell,m)$ kernel
$K_{\ell m}$, with zero or one insertion, satisfies for every
$\varepsilon>0$
\[
 \big\|(1+c_X^2-\partial_{c_X}^2)K_{\ell m}\big\|_{L^2(\mathbb R^2)}
    \le C_\varepsilon e^{\varepsilon(E_\ell+E_m)} .
\]
Indeed the pointwise bounds decay as $e^{-\eta(|c_U|+|c_V|)}$.
The analogous estimate holds in $c_Y$. For fixed indices these
kernels and their indicated weighted derivatives converge in $L^2$
as $h\downarrow0$ by the diagonal convergence argument above,
since the derivatives only introduce polynomials in $T_\pm$.

The inverse of $1+c_X^2-\partial_{c_X}^2$ is Hilbert--Schmidt on the real
line, so the same bound and convergence hold for the trace norms of the
blocks. Multiply by $e^{-t(E_\ell+E_m)}$ and sum, taking
$\varepsilon<t$. The sum is finite since
$\sum_\ell e^{-vE_\ell}=\prod_{n\ge1}(1-e^{-vn})^{-2}$ for $v>0$.
The commutator identity follows by testing \eqref{eq:backlund}, and
holomorphy follows from the locally uniform bounds and scalar holomorphy
of each pairing. For the latter one may differentiate the bounded
exponentials under the integrals on smaller compact subsets.
\end{proof}

In this result $B_{t,0}^X$ incorporates the insertion \emph{before}
free smoothing. In general it cannot be replaced by multiplication of
$B_t$ by the potential. The bounds deteriorate as $t\downarrow0$.

\section{Angular quantization of interacting matrix elements}
\label{sec:qthermal}

Take $\gamma=2\beta$, $\eta=\sqrt2\beta$. We describe the finite
radial regularization first. We will only use logarithmic covariance
bounds and magnetic heat trace comparison, with additional point
insertions treated separately where needed.

\subsection{A magnetic oscillator regularization}
\label{sec:qthermal-lattice}
Use $x$ for Euclidean distance from the interface and $\theta$ for
the circle coordinate. Discretize $0\le x\le L$ at step $0<h\le1$,
$L/h\in\mathbb N$, $L\ge2$, and write $Z_j=(U_j,V_j)$ at $x=jh$,
fixing $Z_{L/h}=0$. For these two-component fields the complex free
action is
\begin{equation}\label{eq:qthermal-action}
 \frac12\int\!\left(\sum_{0\le j<L/h} h_j|\dot Z_j|^2+
             \sum_{0\le j<L/h} h^{-1}|Z_{j+1}-Z_j|^2\right)dm_0
       +i\int U_0\dot V_0\,dm_0 .
\end{equation}
Here $h_0=h/2$, $h_j=h$ for $j>0$, dots denote angular differentiation and $dm_0=d\theta/(2\pi)$.
Use the Gaussian expectation with the real part of this action,
weighted by the exponential of minus the imaginary term and divided
by its mean. Multiply this normalized complex expectation by $2\pi L$,
so the two zero modes at the interface have joint measure
$e^{-(c_U^2+c_V^2)/(2L)}dc_Udc_V$. Call the resulting functional
$\mathcal T_{h,L}$. The area integral uses the Stratonovich convention.
It can equivalently be taken by symmetric Fourier truncation, since
the two real Gaussian coordinate families are independent and the
mode variances at fixed $h,L$ are $O(n^{-2})$ in ordinary Fourier
coordinates. Indeed the polygonal integrals and the Fourier integrals
both give the same bilinear stochastic integral by $L^2$ approximation
after conditioning on the first coordinate family. The covariance
of the derivative of the second is a bounded operator on $L^2$ by
the same Fourier estimate.

Here are two descriptions of the functional. First, the real
quadratic part gives the periodic Gaussian of a finite collection
of harmonic oscillators. In ordinary angular time the masses are
$h_j/(2\pi)$, and the confining quadratic potential is
$\sum_j |Z_{j+1}-Z_j|^2/(4\pi h)$. The imaginary term introduces
a real magnetic vector potential linear in $U_0$ with component
of magnitude $|U_0|/(2\pi)$ in the $V_0$ direction. By the magnetic
Feynman--Kac formula on loops, for any nonnegative continuous local
potential $P(Z)$,
\[
 \mathcal T_{h,L}\big[e^{-\int P\,dm_0}\big]
   =2\pi L\,
     \frac{\operatorname{Tr} e^{-2\pi H-P}}
          {\operatorname{Tr} e^{-2\pi H}},
\]
where $H$ is this magnetic oscillator Hamiltonian. In particular
the normalizing factor is nonzero. The formula here is the heat
kernel representation with a magnetic phase integrated along
a Brownian bridge, integrated on the diagonal. It follows also
by It\^o's formula for the stochastic phase, giving the covariant
Laplacian as generator, first on bounded domains and then by
exhaustion. Domination by the nonmagnetic oscillator kernel gives
trace integrability. The formula applies piecewise for potentials
depending on angular time. For continuous complex $P_\theta$
with $\Re P_\theta\ge P_\theta^*\ge0$ pointwise, it implies
\begin{equation}\label{eq:qthermal-holder}
 \left|\mathcal T_{h,L}\big[e^{-\int P_\theta\,dm_0}\big]\right|
 \le
 \exp\int\log\mathcal T_{h,L}\big[e^{-\int P_\theta^*(Z(v))\,dm_0(v)}\big]
       \,dm_0(\theta).
\end{equation}
For a time interval of relative length $a$ with fixed coefficients,
alternate evolution by $2\pi H+P^*$ with multiplications by
$\exp[-(a/k)(P-P^*)]$, using $k$ subdivisions. The multiplications
are contractions, and each evolution has Schatten $k/a$ norm
$(\operatorname{Tr}e^{-2\pi H-P^*})^{a/k}$. Trace H\"older gives
the inequality. Convergence of the resulting integrals follows
on continuous paths by bounded convergence under the real oscillator
law, first within the intervals, then as the time mesh vanishes.
We need only continuous coefficients multiplying fixed nonnegative
exponential functions, so the right-hand Riemann sums also converge.

\par\medskip\noindent\textbf{Fourier description.}
For $n\ge1$ use angular coordinates
$(z_{n,1}\cos n\theta+z_{n,2}\sin n\theta)/\sqrt n$ for each field.
Put
\[
 \lambda_n=2h^{-1}\operatorname{arsinh}(nh/2),\quad
 a_n=\sqrt{1+(nh)^2/4},\quad d_n=a_n\coth(\lambda_n L),\;
 b_n(x)=\frac{\sinh(\lambda_n(L-x))}{\sinh(\lambda_n L)} .
\]
Conditionally on the interface, the radial modes are independent
real Gaussian bridges with means $b_n(x)$ times the initial values
and covariances
\[
 \Gamma_n(x,y)=
 \frac{2\sinh(\lambda_n x_<)\sinh(\lambda_n(L-x_>))}
      {a_n\sinh(\lambda_n L)} .
\]
Here $x_<,x_>$ denote the smaller and larger argument. The zero modes
are standard Brownian bridges to zero. Indeed the radial difference
equation has characteristic roots $e^{\pm h\lambda_n}$, and the jump
of its discrete derivative gives the displayed inverse. At the first
node the outgoing derivative of the mean plus the half-cell term is
$(1-b_n(h))/h+hn^2/2=nd_n$. Thus the interface precision in these
coordinates is
$\tfrac12\left(\begin{smallmatrix}d_nI&-iJ\\iJ&d_nI\end{smallmatrix}\right)$,
where the sign follows from $\int U_0\dot V_0\,dm_0=-\sum U_n^t J V_n/2$
with $U_n,V_n$ here the angular mode vectors at the interface.
Its inverse has diagonal blocks $q_n I$ and upper off-diagonal block
$i\rho_n J$ with
\[
 q_n=\frac{2d_n}{1+d_n^2},\qquad \rho_n=\frac{2}{1+d_n^2}.
\]
Since $0<\rho_n\le q_n\le1$, the pairing of separate functions
of the two families has norm at most one in their real marginal
$L^2$ norms at fixed zero modes, by the Hermite proof of
\eqref{eq:backlund-L2}. These calculations apply to the full
Gaussian by taking finite Fourier truncations of the phase.

The nonconstant real covariance has coefficients
$D_n(x,y)=\Gamma_n(x,y)+q_n b_n(x)b_n(y)$ multiplying
$\cos(n(\theta-\theta'))/n$. They are at most one, since
$\Gamma_n(x,x)\le1-e^{-2\lambda_n x}$ and $b_n(x)\le e^{-\lambda_n x}$.
Their total variation in $n$ is uniformly bounded. To see this, write
\[
 \Gamma_n=\frac{e^{-\lambda_n|x-y|}}{a_n}
 \frac{(1-e^{-2\lambda_n x_<})(1-e^{-2\lambda_n(L-x_>)})}
      {1-e^{-2\lambda_n L}} .
\]
Each factor is bounded and monotone, as is $b_n$, and
$d_n^{-1}=\tanh(\lambda_n L)/a_n$ has bounded variation.
Summation by parts therefore bounds the absolute real covariance
of the nonconstant modes by
\begin{equation}\label{eq:qthermal-log}
 C+\log_+\frac1{|2\sin((\theta-\theta')/2)|}.
\end{equation}
Indeed sum absolutely up to the inverse angular distance and
use summation by parts on the tail. The imaginary cross covariance
is a sine sum with coefficients $\rho_n b_n(x)b_n(y)/n$.
Its absolute value is at most $10$. To see this, replacing $\rho_n$
by $2/(1+a_n^2)$ costs at most $\sum_{n\ge1}8e^{-2L\lambda_n}/n<1$
since $\lambda_n\ge\log(1+n)$. The resulting weights before $1/n$
are decreasing from at most one. The partial sums of
$\sum\sin(nt)/n$ are bounded by $1+\pi$ by splitting at $1/|t|$
on $|t|\le\pi$ and summing by parts.

\section{A bound for the continuum operator}
\label{sec:qbounded}

This section obtains the operator norm bound by keeping just the
interaction depending on the sum $X+Y$ at all but one interface of
a closed chain. The sum interaction can be analyzed by an open chain
with an unpinned translation. We give the common estimates first.

Write $S_s^0=e^{-sH_0}$ and
$\mathcal C_\eta(U)=\int{:}\cosh(\eta U){:}\,dm_0$.
For $a>0$, $y\in\R$, define
\[
 J(a,y)=\sqrt2\int e^{y c_U}\mathbb E
        e^{-a\mathcal C_\eta(U)}\,dc_U
       =\mathcal J(-iy/\sqrt2,a/2),\qquad J_a=J(a,0).
\]
The last equality follows by $v=\eta c_U$.
The constant matrix $J$ and this function are distinguished by
their arguments. Take $0<\beta^2<1/2$.
Besides the full kernel $Q_{a,b}$ consider the pairing $K_{a,y}$
with just the factor $\exp(-a\mathcal C_\eta(U)+yc_U)$.
All pairings in this section can first be used between finite
oscillator states and smooth compactly supported functions of the
constant mode. The full kernel with an arbitrary real linear weight
on the two constant modes, smoothed on both sides by $S_\tau^0$,
is trace class by the proof of Proposition~\ref{prop:backlund-trace}.
Alternatively this follows directly from the integrability and
summability estimates below by a rank-one integral over the two
constant modes before smoothing.

\subsection{Chains of interfaces and passage to the limit}
Take $m=2k$, $k\ge1$, and form a ring of $m$ interfaces labelled
$j=1,\dots,m$. The two fields on interface $j$ are $X_j,Y_j$.
Connect $Y_j$ to $X_{j+1}$ by a free interval of length $2\tau$,
with indices read cyclically. Approximate each interval by $N$ equal
steps of length $h=2\tau/N$. As in \eqref{eq:qthermal-action} take
the integral of the squared radial differences and the angular kinetic
term with trapezoidal weights, thus leaving both endpoints free with
half weights. At each interface use the imaginary action
\[
 i\int U_j\dot V_j\,dm_0,\qquad
 U_j=(X_j+Y_j)/\sqrt2,\qquad V_j=(X_j-Y_j)/\sqrt2.
\]
In this proof use the ordering at an interface obtained by replacing
$d_n$ with $a_n=\sqrt{1+(nh)^2/4}$ in the formulas of
Appendix~\ref{sec:qthermal-lattice}, thus subtracting the variance
$\sum_{n\ge1}q_n/n$ with $q_n=2a_n/(1+a_n^2)$.
Let $I_h(F_1,\ldots,F_m)$ denote the resulting integral, with each
$F_j$ either the full two-cosh factor, denoted by $Q$ in the argument
of $I_h$, or the factor of $K_{A,y}$. We also allow an additional real
linear source in the constant modes of a full interface. In angular
time these linear terms are integrals of local linear potentials.
For the rings we keep at least one full interface. The same formulas
apply to an open chain, where we omit the last edge.

The angular trace representation follows from
Appendix~\ref{sec:qthermal-lattice} with one magnetic term per interface.
In a ring add a positive quadratic pin on all radial nodes at first,
splitting it equally between the reference magnetic Hamiltonian
and the comparison potentials. The first half makes the reference
heat trace finite. The second bounds the linear terms from below
after adding a common constant to the potentials, so the nonnegative
comparison in \eqref{eq:qthermal-holder} applies. Such constant
shifts cancel. Use the trace comparison and then let the pin decrease to zero.
The normalization in the next paragraph is positive and common to
all interactions at the same lengths and mesh. Absolute convergence
at fixed mesh after removing the pin follows from the estimates below.

\par\medskip\noindent\textbf{Radial factorization.}
Denote the zero modes at the two endpoints of interface $j$ by
$c_j,y_j$. Use the heat density $p_{2\tau}(y_j,c_{j+1})$ on every
free edge. The nonzero angular modes on an edge have the following
endpoint action after integration over the interior. For either real
component in the normalized mode coordinates of frequency $n$,
with endpoint values $v,w$, it is
\[
 \frac{a_n}4\left[(v^2+w^2)\coth(2\tau\lambda_n)
                       -\frac{2vw}{\sinh(2\tau\lambda_n)}\right],
 \qquad \lambda_n=\frac2h\operatorname{arsinh}(nh/2).
\]
Indeed solve the radial difference equation as in
Appendix~\ref{sec:qthermal-lattice}, adding the reflected solution
to match the other endpoint. Subtracting $a_n(v^2+w^2)/4$ leaves
exactly the exponent in the negative logarithm of the Mehler density
with correlation $e^{-2\tau\lambda_n}$ in the variables
$\sqrt{a_n}v,\sqrt{a_n}w$, up to its constant.
Absorb the two subtracted quadratics at each interface together with
the magnetic phase into the normalized Gaussian pairing there.
The diagonal variances in the $U,V$ frame are just $q_n$, and the
cross covariance is $2iJ/(1+a_n^2)$. We normalize $I_h$ to use these
pairings, the normalized Mehler densities and the stated heat densities.

At fixed sufficiently small $h$ this convention is a positive
multiple of the angular integral of the ring.
For clarity, relative to the product of the real parts of the
interface actions, the complex normalization costs the product
of $1+a_n^{-2}$ over the frequencies of each interface, which is
finite. The Mehler factors also have finite constant products.
After integrating out the interior this construction agrees with
the original Gaussian action by completing squares mode by mode.
Without phases, the real interface coordinates have variances
$2/a_n$. On any sufficiently high tail the product of the Mehler
densities is integrable against these independent Gaussians, since
$\sum_n e^{-2\tau\lambda_n}<\infty$ for small $h$. For the finitely
many low modes the free endpoint quadratic just displayed is strictly
positive definite. Hence there is no undetermined sign or divergent
normalization at fixed mesh. Equivalently these identities follow
first at finite angular cutoff and then by convergence of the
Gaussian quadratic forms and of the magnetic phases as above.

At fixed mesh Jensen in the angle gives arbitrary exponential
decay in $|c_j+y_j|$ from the sum interaction and in
$|c_j|+|y_j|$ from the full interaction. All fixed real linear
weights in the sums or at a full interaction preserve this property.
Starting at a full interface, successively integrate along the
chain with the heat kernels and the integrable functions of
$c_j+y_j$, bounding the last heat density by its supremum.
This proves the required zero-mode integrability at fixed mesh.

\par\medskip\noindent\textbf{Taking the mesh to zero at fixed $\tau,k$.}
We give details to justify factorization of the limiting traces.
Expand each Mehler density in normalized Hermite polynomials of its
two arguments. Its term of angular index $\ell$ has weight
$e^{-2\tau\sum_{n,i}\lambda_n\ell_{ni}}$. Each interface now contributes
a matrix element of its pairing between Hermite polynomials evaluated
at $\sqrt{a_n}X_n,\sqrt{a_n}Y_n$. These formulas hold under the
integral at fixed mesh by absolute convergence. Indeed under the
phase-free interface measure the arguments have variance two, and
for a single edge the absolute Hermite series with correlation $r$
is bounded by
\[
 (1-r^2)^{-1/2}
 \exp\left(\frac{r}{2(1+r)}(z^2+w^2)\right)
\]
in its scaled arguments, by Cauchy--Schwarz and Mehler's formula
on the diagonal. The exponent coefficient is strictly less than
$1/4$ and the resulting Gaussian bounds multiply by the summability
of the correlations. The zero-mode bounds at fixed mesh were
proved above.

For uniform convergence as $h\downarrow0$ we use the complex pairing
at each interface. Its standardized cross correlation has norm
$1/a_n\le1$. Rotation to $U,V$ preserves the total Hermite degree in
each real component and the squared sum of coefficients is one, as in
Proposition~\ref{prop:backlund-trace}. Each resulting polynomial
argument now has marginal variance $v_n=a_nq_n\in[1,2]$, with $v_n\to1$
for fixed $n$. For a normalized Hermite polynomial $H_j$ and a
standard Gaussian $Z$, one has for $p>1$
\[
 \|H_j(\sqrt v Z)\|_{2p}
     \le \big((2p-1)(2v-1)\big)^{j/2},\qquad 1\le v\le2 .
\]
Indeed the squared $L^2$ norm equals $j!$ times the coefficient of
$x^jy^j$ in $\exp(vxy+(v-1)(x^2+y^2)/2)$, and is bounded by
$(v+(v-1))^j$ by the binomial theorem. Apply hypercontractivity.

The two marginal Wick masses have all negative moments uniformly
in the mesh. Indeed $q_n\le1$, so split the standard field into
independent fields of variances $q_n$ and $1-q_n$ on each mode.
The mass with the smaller variance is a conditional expectation of
the standard mass by Wick ordering and $L^2$ convergence, hence
conditional Jensen and \eqref{eq:circle-marg} apply.
Using $e^{-z}\le C_p z^{-p}$ for arbitrary $p>0$ on the growing
exponential in each cosine, H\"older gives uniform bounds
$C_D e^{-D|c_j+y_j|}$ for the sum factor and
$C_D e^{-D(|c_j|+|y_j|)}$ for the full factor with any $D>0$.
The remaining polynomial cost on any fixed set of low modes is
$C_\epsilon e^{\epsilon d}$ for arbitrarily small $\epsilon>0$,
where $d$ is the total degree there, by choosing $p$ close to one,
then $h$ small, and absorbing the polynomial number of terms.
On higher modes the cost is at most $C^d$ with a universal $C$ for
$p\le2$, since the number of terms per coordinate of degree $j$
is at most $1+j\le2^j$. These bounds multiply. For fixed $\tau$
the edge weights absorb these costs twice, once at either endpoint.
Indeed $\lambda_n$ increases as $h$ decreases and for a sufficiently
small fixed upper bound on $h$ grows at least as $(4/\tau)\log n$
for sufficiently large $n$. Use the low-mode argument on the
remaining finite set. This gives a uniform summable majorant
by products of geometric series.

For each fixed Hermite index and zero modes the interface matrix
elements converge to the continuum pairings. Here $q_n\to1$,
$a_n\to1$, and the standardized pairing contractions converge
strongly by testing on polynomials. The marginal masses converge
in $L^2$ by the bound \eqref{eq:qthermal-log} for $q_n$ and
$\sqrt{q_n}$, since $\eta^2<1$. Multiplication of the bounded
exponential factors by a fixed polynomial preserves convergence in
$L^2$ by H\"older. Dominated convergence thus yields the continuum
chain, with $\lambda_n$ replaced by $n$ and ordinary oscillator
smoothing. This argument also applies to fixed extra finite-mode characters
on the open ends, which separate in the rotated variables. Each
has modulus one in the two marginal variables.

\subsection{An operator with only the sum interaction}

\begin{lemma}\label{lem:aq-static}
For real $a>0,y\in\R$, remove the $V$ potential from
$\mathfrak B_{A,B}$, set $A=a$ and add the factor $e^{yc_U}$.
The resulting operator $K_{a,y}$ is self-adjoint with
$\|K_{a,y}\|=J(a,y)$.
\end{lemma}

\begin{proof}
Write $\mathcal P$ for inversion of the entire field.
The operator $K_{a,y}\mathcal P$ is a convolution in the constant
mode, preserving each finite-dimensional oscillator energy space.
Indeed conditional on $U$ the nonconstant parts of $X,-Y$ can be
written, for polynomial tests, as
\[
 \xi+\sqrt2 D_-U,\qquad \xi-\sqrt2 D_+U,\qquad
 D_\pm=(I\pm iJ)/2
\]
with a common standard real Gaussian $\xi$. This follows by Gaussian
contraction, or by using $V=\sqrt2\xi-iJU$.
For Hermite tests, self-contractions of $\xi$ cancel. Cross-contractions
join equal frequencies. Every remaining factor on one side has
angular frequency of one sign, and those on the other side have the
opposite sign, by the projectors $D_\pm$. Rotation invariance in $U$
forces the remaining total frequencies to match. The convolution
displacement is $\sqrt2 c_U$, since $c_{-Y}=c_X-\sqrt2 c_U$.
Each matrix kernel on a fixed oscillator space is integrable there
with arbitrary exponential weights, by the negative moments of either
circle mass and Cauchy--Schwarz. Thus on taking the Fourier transform
$K_{a,y}$ sends momentum $-p$ to $p$ by a matrix $M_p$ on that
space, with $M_{-p}=M_p^*$ by exchange of $X,Y$. On the oscillator
vacuum its multiplier at $p=0$ is $J(a,y)$, giving the lower bound.

Here are details for the upper bound, since the missing potential
leaves a free translation. Use an open chain with $2l$ identical interfaces $K_{a,y}$ and
free gaps $\tau>0$ between successive interfaces. Use the end tests
$\bar F,F$ with $F(X)=\exp(i p c_X+iL\cdot X)$, where $L$ involves
finitely many oscillator coordinates. At fixed radial mesh $h$
attach free Dirichlet tails of length $D$ to the two external
endpoints. Angular trace H\"older bounds the absolute integral by
the one with $F=1$. Indeed both probes are purely imaginary local
linear terms in angular time, and the real linear term $yc_U$ is
included on both sides. Use the same radial normalization on both sides.

Divide both sides by $\sqrt{\pi D}$ and take $D\to\infty$.
The extra nonconstant endpoint factors tend to one by dominated convergence at fixed mesh. In fact in the
$\sqrt{a_n}Z_n$ coordinates, with $Z=X$ or $Y$ at an outer end,
the factor there is
$\exp[-\sum_n(\coth(\lambda_nD)-1)a_n |Z_n|^2/4]$.
Its logarithm tends to zero in absolute Gaussian $L^1$ by
summability of the decaying coefficients.
For the zero modes use as coordinates $c_{X_1}$, all the sums
$c_{X_j}+c_{Y_j}$, and all the differences $c_{X_{j+1}}-c_{Y_j}$.
This change has absolute determinant one. The last endpoint equals
$c_{X_1}+d$ with $d$ independent of $c_{X_1}$ by evenness of the
number of interfaces. Thus the phase from the constants is $e^{ipd}$
and their two exterior Gaussians give $e^{-d^2/(4D)}$ after the
division and integration. All other variables are integrable at
fixed mesh by the gap heat densities and Jensen's inequality in
the angle for each sum. This is precisely the integral per unit
translation, with no residual scalar.

As $h\downarrow0$ the Mehler expansions on the gaps converge by the
preceding estimates. More explicitly, the
interface bound in the constants is now $C_D e^{-D|c_X+c_Y|}$
for any $D>0$, from the same marginal negative moments. In oscillator
degree $j$ the bound is $C_\epsilon e^{\epsilon j}$ for any fixed
finite set of frequencies, and $C^j$ above them. The additional
finite-mode probes do not affect this argument. They separate into
unit-modulus factors in $U,V$ and converge by dominated convergence
on standardized Gaussian marginals. The weights on the gaps absorb
the degree costs, since the mesh frequencies
$\lambda_n=2h^{-1}\operatorname{arsinh}(nh/2)$ increase to $n$ and
dominate any prescribed multiple of $\log n$ eventually by reducing
the allowed mesh. In the limit the probes can equivalently be
expanded in Hermites, since their coefficients have factorial decay
in the finite set of modes.

The limiting comparison with $F=1$ therefore reads
\[
 \sum_{N\ge0} e^{-(2l-1)\tau(N+p^2/2)}
 \langle v_N,(M_pM_p^*)^l v_N\rangle\le J(a,y)^{2l},
\]
where $v_N$ is the oscillator energy $N$ projection of $e^{iL\cdot X}$
and the matrices in each summand act at that energy.
This identity on the left follows by successive Fourier integration
in the sums and gap differences. Keep a single nonnegative term,
send $\tau\downarrow0$, and let $l\to\infty$. The $v_N$ span that
energy space by Fourier uniqueness. Hence $\|M_p\|\le J(a,y)$
for every $p,N$. This proves the norm assertion by Plancherel.

\end{proof}

\subsection{The two-sided operator}
\begin{theorem}\label{prop:qbounded}
For $0<\beta^2<1/2$ and any $A,B>0$ the original pairing defines
a bounded self-adjoint operator $Q_{A,B}$ by
$\langle f,Q_{A,B}g\rangle=\mathfrak B_{A,B}(\bar f(X)g(Y))$.
For $E_\delta$ multiplication by $e^{\delta c}$, $\delta\in\R$,
\begin{equation}\label{eq:qbounded}
 \|E_\delta Q_{A,B} E_\delta\|\le J(A,\sqrt2\delta),\qquad
 \|E_\delta Q_{A,B} E_{-\delta}\|\le J(B,\sqrt2\delta).
\end{equation}
Multiplication by $e^{D|c|}$ on both sides still gives a bounded
operator for every $D>0$. For complex parameters with positive
real parts, use $\Re A,\Re B$ on the right. The operators are
holomorphic there and $Q_{A,B}^*=Q_{\bar A,\bar B}$.
\end{theorem}

\begin{proof}
The adjoint identity follows by swapping $X,Y$, which negates $V$
and conjugates the magnetic term. First use real parameters.
Let $K_\tau=S_\tau^0 E_\delta Q_{A,B} E_\delta S_\tau^0$.
Its even power trace is the limit of a ring of $m=2k$ interfaces,
each weighted by $e^{\delta(c_j+y_j)}$. Drop the $V$ term on
all but the first interface by magnetic eigenvalue monotonicity.
Indeed on the pinned system the nonnegative potential removed
can only decrease the ordered eigenvalues by the min--max principle,
increasing the heat trace. Keep the linear weights. The limiting
bound, by the estimates above, is
\begin{equation}\label{eq:qbounded-ring}
 0\le\operatorname{Tr} K_\tau^{2k}
 \le\operatorname{Tr}\big[K_\tau
          (S_\tau^0 K_{A,\sqrt2\delta} S_\tau^0)^{2k-1}\big]
 \le \|K_\tau\|_1 J(A,\sqrt2\delta)^{2k-1}.
\end{equation}
The exceptional block is trace class by the rank-one integration
noted above. To identify the traces one can first restrict the
constants to compact intervals and the oscillator indices to
finite sets. Remove these projections by the summable bounds
for the integrals and strong convergence on bounded blocks, with
trace-norm convergence on the exceptional block. More explicitly,
a projected exceptional kernel before heat convolution is integrable
in both constant variables with summable bounds after oscillator
smoothing. Convolution on both sides expresses the result as an
integral of rank-one kernels with two uniformly bounded $L^2$ heat
norms. The same representation bounds the discarded tails by their
integrated majorant.
Take $2k$th roots and then $k\to\infty$, followed by
$\tau\downarrow0$ on the original tests. This gives the first
inequality of \eqref{eq:qbounded} and the bounded extension.
Inverting $Y$ exchanges $U,V$ and conjugates the covariance,
giving the second. Split both constant variables into their two
half-lines for the assertion with $e^{D|c|}$. For $D>0$ and
$0<d\le1$ the bound for $E_{\pm D} Q_{dA,dB}E_{\pm D}$ is
$C_D d^{-D/\beta}$ by retaining just the sign growing in the
direction of the tilt in the definition of $J$. Indeed the
constant-mode integral becomes a Gamma integral times a negative
moment of order $D/\beta$. The mixed signs obey the same estimate.

For complex parameters use the ring for
$\operatorname{Tr}[(K_\tau^*K_\tau)^k]$. The alternating conjugate
coefficients have the same real parts. By \eqref{eq:qthermal-holder}
this trace is bounded by the comparison with both coefficients
replaced by their real parts, already proved. All mesh estimates
hold with these real parts by taking absolute values of the
marginal weights. Holomorphy on polynomial tests follows by
differentiating with bounded exponential damping locally.
The local bounds and Cauchy's formula give operator-norm holomorphy.
\end{proof}

\subsection{From the weak identity to commutation with the semigroup}
\label{sec:qstrong}

We apply Theorem~\ref{prop:qbounded} in the range $0<\gamma<1$,
$u>0$, $\beta=\gamma/2$ and $AB=4\pi^2 u/\sin(\pi\beta^2)$.

\begin{proposition}\label{prop:qstrong}
The bounded operator $Q_{A,B}$ commutes with the interacting semigroup $S_t$ for
every $t>0$, and hence with every spectral projection of its
generator $H$. In particular it maps the GGV ground state to a
scalar multiple of itself.
\end{proposition}

\begin{proof}
Put $\kappa=4\pi u$, $\nu=dc\otimes\mathbb P_{\mathbb T}$ and write
$\mathcal V=\int{:}\cosh(\gamma X){:}\,dm_0$ for the potential on
one time slice. Since $\gamma^2<1$, the Wick second-moment formula
gives $V_h\to\mathcal V$ in angular $L^2$ at fixed $c$, locally
uniformly in $c$, and
$\|\mathcal V(c,\cdot)\|_2\le C e^{\gamma|c|}$. The same convergence
holds after multiplication by any fixed exponential
$\exp(K|X^{(M)}|)$ of the first $M$ oscillator coordinates in norm.
Indeed it suffices to insert finitely many exponentials of real
linear forms in the second moments. Gaussian translation changes the
pair density by bounded factors with pointwise limits, and the
majorant $C|2\sin((\theta-\theta')/2)|^{-\gamma^2}$ remains integrable.
Integrating in time along free paths gives the GGV spacetime
potential with coefficient $\kappa$. This follows by convergence
of the time integrals in $L^2$ at each initial constant mode,
using Brownian exponential moments. Equivalently one can use the
angular Fourier cutoff of GGV throughout by the mixed second moments
and summation by parts for the partial cosine series.

At fixed $h>0$ the prescription for a $V_h$ insertion in
Proposition~\ref{prop:backlund} agrees with bounded operator
pairing against $V_h f$ or $V_h g$. To check this, first truncate
the smoothed field to finitely many modes and then approximate
its signed exponentials by Taylor polynomials in the inserted
variable alone, $X$ or $Y$. These approximations retain the
product form, with ordinary $L^2$ convergence of the affected
factor by Gaussian exponential integrability and the smoothing.
They also converge in the rotated pairing. Indeed the Taylor
truncation in $X$ or $Y$ corresponds to a truncation by total
degree in the two exponential series in $U,V$. After inclusion of
any fixed polynomial the two series converge absolutely in their
respective marginal $L^2$ norms by Cauchy's estimate for the
entire Gaussian exponential as an $L^2$ vector. Apply
\eqref{eq:backlund-L2} to the resulting double series.
The limit in the mode cutoff follows from ordinary marginal
Gaussian convergence at fixed $h$. Bounds are uniform in the angle at fixed $h$.
Passing to $h=0$ in the bounded pairing thus proves
\begin{equation}\label{eq:qstrong-form}
 \langle (H_0+\kappa\mathcal V)f,Q_{A,B}g\rangle
 =\langle f,Q_{A,B}(H_0+\kappa\mathcal V)g\rangle
\end{equation}
for all product tests in the two variables.

\smallskip\noindent\emph{Interacting vectors.}
Let $f$ be bounded with compact support in the constant coordinate
and put $f_t=S_t f$. Then
\begin{equation}\label{eq:qstrong-domain}
 f_t\in\operatorname{Dom}(H_0),\qquad
 Hf_t=H_0 f_t+\kappa\mathcal V f_t \qquad(t>0).
\end{equation}
Indeed $|f_t|\le S_t^0|f|\le C e^{-b c^2}$ for $t$ in any compact
subinterval of $(0,\infty)$, by the Brownian heat kernel, with
$S_t^0=e^{-tH_0}$. Hence $\mathcal V f_t$ is in $L^2(\nu)$ and
continuous there in $t$. For continuity combine strong continuity
of $f_t$ with the common square-integrable majorant after multiplication
by $\mathcal V$, using almost everywhere convergent subsequences.
Here we use GGV, Lemma~3.2, to identify the time integral of the
circle potential with the interaction in the Feynman--Kac formula.
The path identity for $1-\exp(-\kappa\int_0^h\mathcal V(X_s)\,ds)$,
integrated from the terminal time backwards and conditioned at $s$,
gives
\[
 S_h^0 f_t-f_{t+h}
   =\kappa\int_0^h S_s^0(\mathcal V f_{t+h-s})\,ds .
\]
Divide by $h$ and send $h\downarrow0$. Since $S_t f$ belongs to the
generator domain by the spectral theorem, this proves
\eqref{eq:qstrong-domain}.

These vectors admit approximation by the original tests in the norm
\[
 \|v\|_2+\|H_0v\|_2+\|\mathcal Vv\|_2 .
\]
First cut off $c$ smoothly, then condition on $c$ and the first
$M$ angular modes. The cutoff converges in the free graph norm by
the product rule, since $\partial_c v\in L^2$ by the free energy
form. The conditional projections commute with $H_0$ and converge
strongly. They preserve boundedness and the support in $c$, so
martingale convergence and domination give the potential norm as
well. In these finitely many variables cut off the angular coordinates
at radius $L$ with a smooth cutoff at scale $L$. The first derivatives
of the vector are square integrable by the free form. The derivative
of the cutoff multiplied by a coordinate is uniformly bounded and
supported in the tail, so the same graph convergence holds for the
Ornstein--Uhlenbeck generator. Now mollify on the compact set.
On compact sets the Gaussian density is equivalent to Lebesgue
measure with bounded density ratios, and the constant-coefficient
second-order part applied to the cutoff vector lies in $L^2$ since
the first-order term does. Thus convolution gives graph convergence.
The mollifications stay bounded and converge almost everywhere, so
the potential norm converges too.

Finally Fourier invert each smooth compactly supported function in
the angular variables. Truncating the frequency integral to a ball
gives uniform convergence including two derivatives in all variables
by rapid decay, with compact support retained in $c$. This implies
convergence in the required norm, including the linear drift term.
On a fixed frequency ball replace the Fourier exponential by its
Taylor polynomials. The functions and derivatives up to order two
are bounded by $C e^{K|X^{(M)}|}$, so the weighted second moments
proved above give convergence also in the potential norm. This
constructs precisely the required polynomial tests.

\smallskip\noindent\emph{Commutation.}
Equation \eqref{eq:qstrong-form} extends to $f_s,g_{t-s}$ for
$0<s<t$ and bounded $f,g$ supported on compact constant-mode
intervals by the preceding approximation. By \eqref{eq:qstrong-domain}
the derivative of $\langle S_s f,Q_{A,B} S_{t-s}g\rangle$ in
$s$ vanishes. Taking the two endpoint limits by strong continuity
and then using density proves $S_tQ_{A,B}=Q_{A,B} S_t$.
The spectral theorem and the simplicity of the ground state finish
the proof.
\end{proof}

\subsection{The ground-state eigenvalue and the operator norm}
\label{sec:qnorm}\label{sec:qpositive}

Let $0<\gamma=2\beta<1$, $\kappa=4\pi u>0$, and let $E,\psi$ be
the unit-radius GGV ground energy and normalized positive ground state.
For $T\in\mathbb N$ put $g_T=S_T1$, defined by the path integral.
Write $Q=Q_{A,B}$ with $A,B>0$.

\begin{proposition}\label{prop:qpositive}
One has $g_T\in L^2$ and
$e^{ET}g_T\to c_\psi\psi$ in $L^2$, where
$c_\psi=\int\psi\,d\nu\in(0,\infty)$. If
$AB=4\pi^2u/\sin(\pi\beta^2)$, then
$\langle\psi,Q\psi\rangle>0$.
\end{proposition}
\begin{theorem}\label{th:qnorm}
Under the same tuning of $A,B$,
$Q\psi=\|Q\|\psi$ and $\|Q\|>0$.
\end{theorem}

\begin{proof}[Proof of the proposition and theorem]
We first record the estimates needed on the two free ends of an
open chain. A circle field whose independent frequency pairs have
variance coefficients $0\le v_n\le1$ can be completed to the
standard circle field by adding independent Gaussian modes of
variance $1-v_n$. For the signed angular Wick mass $M_v$ of parameter
$\gamma$ or $\eta=\gamma/\sqrt2$, without its constant, this gives
\begin{equation}\label{eq:qthermal-pin}
 \mathbb E M_v^{-p}\le\mathbb E M_{\boldsymbol1}^{-p}<\infty,
 \qquad p>0.
\end{equation}
Indeed $M_v$ is the conditional expectation of the standard mass
by Wick ordering, first at finite cutoff and then by $L^2$
convergence for the standard mass. Use conditional Jensen and
the circle mass law. In particular this works for $v_n=q_n$
at an interface and $v_n=1/a_n$ on a free rod in the notation
of Theorem~\ref{prop:qbounded}.

On each free end approximate $S_T1$ by free evolution with weights
$\exp(-\kappa T\mathcal V/b)$ at the $b$ midpoint times
$(j-\frac12)T/b$, $1\le j\le b$. Denote this vector by $g_{b,T}$.
At mesh $h$ use instead $g_{h,b,T}$, with the same Brownian constant,
standardized stationary oscillators of rates $\lambda_n$ and
angular fields formed by dividing these oscillators by $\sqrt{a_n}$
before Fourier synthesis. Here
$\lambda_n=2h^{-1}\operatorname{arsinh}(nh/2)$ and
$a_n=\sqrt{1+(nh)^2/4}$. The Wick subtraction uses $1/a_n$.
The vectors are functions of the initial constant and standardized
oscillators. They lie between zero and one. Uniformly in $h,b$ their
squared angular norms decay faster than any fixed exponential in
the initial $|c|$ at fixed $T$. Indeed for the sign of $c$ keep
only that sign in the interaction. Its integrated mass dominates
\[
 \frac T2 e^{\gamma |c|-\gamma\sup_{0\le s\le T}|B_s|}
               \frac1b\sum_{j=1}^b M_{v,j},
\]
where $M_{v,j}$ is the corresponding angular mass at the midpoint.
The average has uniformly bounded inverse moments by Jensen and
\eqref{eq:qthermal-pin}. The Brownian maximum has all exponential
moments. Apply $e^{-x}\le C_p x^{-p}$ and average in the initial
oscillators. The same argument applies to an integral in time.

For fixed $b$, $g_{h,b,T}\to g_{b,T}$ in $L^2$ as $h\downarrow0$,
then $g_{b,T}\to g_T$ in $L^2$ as $b\to\infty$.
In fact deleting all oscillator frequencies above $N$ changes each
angular mass by $o(1)$ in $L^2$ uniformly in mesh and time at fixed
initial constant, with the stationary oscillator law. In the second
moments the mixed covariance is the truncated one. The coefficients
$1/a_n$ are decreasing and at most one. Summation by parts gives
\eqref{eq:qthermal-log} for both covariances and a tail bounded by
$C/(N|2\sin(\theta/2)|)$ off coincidence.
The exponential majorant is integrable since $\gamma^2<1$.
The Brownian factor has bounded second moment on this interval.
Minkowski's inequality gives the same approximation for the time
sums and integrals. For finitely many modes one can couple the
processes by taking common initial variables and rescaling the
times of standard rate-one stationary Ornstein--Uhlenbeck processes.
The paths then converge uniformly on compact time intervals, so
the finite sums converge, as do the midpoint approximations to the
time integral. Bounded damping, conditional Jensen and the preceding
tail bound in $c$ prove the assertions. This proof also gives the
joint limit if the time sums run over radial mesh cells of vanishing
width with sample points in the cells.

\smallskip\noindent\textbf{A magnetic trace comparison.}
For $F(X)=\exp(i p c_X+i\sum_n l_n\cdot X_n)$ with real coefficients
of finite support, and every positive integer $m$, we claim
\begin{equation}\label{eq:qnorm-open}
 \big|\langle Fg_T,Q^m Fg_T\rangle\big|
       \le \langle g_T,Q^m g_T\rangle .
\end{equation}
Fix a positive rational $\tau$. Use $m$ interfaces in order, with
a free interval of length $2\tau$ between consecutive interfaces.
At each exterior end put a free interval of length $\tau$, then
the midpoint interactions for time $T$. Insert $\bar F,F$ at the
two ends of the chain at distance $\tau$ from their respective
outer interfaces. Discretize the radial direction with a common
mesh dividing all indicated lengths and midpoint locations. First
terminate each exterior rod at distance $D>T+\tau$ by a zero
Dirichlet value. At the interfaces use precisely the ordering and
magnetic term of Theorem~\ref{prop:qbounded}. In actual unscaled
field coordinates, the two phases are imaginary linear potentials
in angular time, since each coordinate is a Fourier coefficient.
All other potentials are real, nonnegative and independent of angular
time. Thus \eqref{eq:qthermal-holder} compares the absolute integral
with the integral with the two phases omitted. The latter is
nonnegative by its magnetic heat trace representation. The same
argument with a quadratic pin and its removal works if free
translations of the quadratic part are present, since both signs
at each interface give integrable decay in the endpoint constants
by Jensen at fixed mesh.

Use the common positive radial normalization of
Theorem~\ref{prop:qbounded}, normalizing each exterior conditional
bridge to probability. As $D\to\infty$ at fixed mesh, the extra
endpoint factors on the two exterior fields $Z$ are
\[
 e^{-c_Z^2/(2D)}
  \exp\!\left(-\frac14\sum_n a_n(\coth(\lambda_n D)-1)|Z_n|^2\right)
   \ \longrightarrow\ 1 .
\]
Indeed the series is finite almost surely for large $D$ by the
summable tail of $\coth(\lambda_n D)-1$ under the absolute free
endpoint bases of variance $2/a_n$. By the bridge formulas of
Appendix~\ref{sec:qthermal-lattice} the conditional constant becomes
Brownian motion and the oscillator means and covariances on each
tail become
\[
 e^{-\lambda_n x} Z_n,\qquad
 a_n^{-1}\big(e^{-\lambda_n|x-y|}-e^{-\lambda_n(x+y)}\big)I_2 .
\]
For fixed mesh the finitely many needed slices converge first on
finitely many modes. Higher modes can be removed in mean square at
each angle under the absolute free Gaussian law since
$\sum (n a_n)^{-1}<\infty$, also for exponentials by Gaussian
moments. Thus bounded path weights and phases give the same limit
for the conditional integrals. The real endpoint bases with the
interior gap factors and constant-mode damping are integrable as
in Theorem~\ref{prop:qbounded}, so this limit also holds in the
chain. Equivalently one can use bounded convergence in probability
under these finite weighted measures.

In the standardized coordinates $\sqrt{a_n}Z_n$ let $P_{h,\tau}$
be the free propagator of rates $\lambda_n$ and ordinary constant
heat time $\tau$. Write $Q_h$ for the normalized interface pairing
at mesh $h$. After the tail limit the radial integral is
\[
 \left\langle F_h g_{h,b,T},
       (P_{h,\tau}Q_hP_{h,\tau})^m F_h g_{h,b,T}\right\rangle,
 \qquad F_h(X)=\exp\left(i p c_X+i\sum_n l_n\cdot X_n/\sqrt{a_n}\right).
\]
Only the smoothed pairing is needed here. At fixed sufficiently
small mesh one may integrate the rank-one kernels made from the
two free propagators against the complex interface measure.
The integral is absolutely convergent in trace norm. Indeed the
real standardized endpoint bases have variance two after taking
absolute values. In one coordinate, with $r=e^{-\tau\lambda_n}$,
the $L^2$ norm of the free kernel from $z$ is
$(1-r^4)^{-1/4}\exp(r^2 z^2/(2(1+r^2)))$, integrable against that
base since $r<1$. The products converge since $\sum_n r^2<\infty$
at sufficiently small mesh. The magnetic normalization is finite
at fixed mesh, and the constants have integrable damping.
Composition and Fubini therefore give the stated product, since
the internal free edges are of length $2\tau$.

As $h\downarrow0$ at fixed $\tau$ the smoothed pairings converge in
trace norm to $S_\tau^0 Q S_\tau^0$. For clarity this is the
single full interface estimate in Theorem~\ref{prop:qbounded}:
expand in endpoint Hermites, with weights
$e^{-\tau\sum\lambda_n j_n}$ on either side. The low-mode cost
$C_\epsilon e^{\epsilon j}$ for arbitrary $\epsilon>0$ and high-mode
cost $C^j$ are summable against these weights uniformly at small
mesh. The exponential bounds on both constants allow integration
of the rank-one constant heat kernels in trace norm. Each fixed
coefficient converges by marginal $L^2$ convergence of the Wick
masses and strong convergence of the Gaussian contractions.
This proves the trace-norm limit by domination. Also
$F_hg_{h,b,T}\to Fg_{b,T}$ in $L^2$ by the endpoint estimates.
Now let $b\to\infty$ and then $\tau\downarrow0$, using the strong
continuity of the free contractions and boundedness of $Q$.
The phase comparison becomes \eqref{eq:qnorm-open}.

\smallskip\noindent\textbf{The spectral conclusion.}
For $T\ge1$ we have $g_T=S_{T-1}g_1$, so
$e^{ET}g_T\to e^E\langle\psi,g_1\rangle\psi$ in $L^2$ by the
spectral theorem. The coefficient is $\int\psi\,d\nu>0$ by symmetry
of $S_1$ and monotone approximation of $1$. Under the tuning in the
statement, Proposition~\ref{prop:qstrong} gives $Q\psi=q\psi$
for a real $q$. Multiply \eqref{eq:qnorm-open} by $e^{2ET}$ and
take the limit. The case $m=1$, $F=1$ gives $q\ge0$. Even powers
give $\|Q^j F\psi\|^2\le q^{2j}$, so the spectral measure of $F\psi$
is supported on $[-q,q]$. These vectors span a dense subspace because
orthogonality to all of them forces the finite complex measure
$\bar v\psi\,d\nu$ of an orthogonal vector $v$ to have vanishing Fourier
transform on every finite projection. Since $\psi>0$ almost
everywhere this forces $v=0$. Hence $\|Q\|\le q$ and equality follows.

Finally $Q\ne0$. If its matrix elements vanished on all product
tests, the pairing at almost every fixed pair of constants would
vanish for all polynomials in finitely many angular coordinates,
by testing the two constants separately and using the countable
monomial basis. Rotating to $U,V$ gives every product of angular
polynomials there. Multiplication of the angular polynomials in
each variable by its strictly positive bounded damping has dense
range in the corresponding marginal $L^2$, by orthogonality and
polynomial density. The contraction would then vanish identically,
contrary to $\mathcal C[1]=1$. Thus $q=\|Q\|>0$, proving both
assertions.
\end{proof}

\section{A periodic scalar Baxter equation from a spin insertion}
\label{sec:dtq}

This section works in the range
\[
 k=\beta^2<1/10,\quad \gamma=2\beta,\quad
 \kappa=\pi k,\quad A_*=2\pi\sqrt{u/\sin\kappa},\quad
 A_z=A_*e^z,\quad B_z=A_*e^{-z}.
\]
The spectral parameter here is $z=(1+k)t$ in terms of rapidity $t$.
Write $Q(w)=Q_{A_w,B_w}$, let $\psi$ be the positive normalized unit-radius
ground state at coupling $u$, and put $q(w)=\langle\psi,Q(w)\psi\rangle$.
The assumptions used from the operator construction are
Theorem~\ref{prop:qbounded} with its radial lattice estimates,
Propositions~\ref{prop:qstrong} and~\ref{prop:qpositive}.
Thus $Q(w)\psi=q(w)\psi$ for real $w$ and $q(w)>0$ there. The
eigenrelation then holds on $|\Im w|<\pi/2$ by holomorphy.

\begin{theorem}\label{th:dtq}
There is an entire $i\pi$-periodic function $t_0$ such that
$q$ extends to an entire function satisfying
\begin{equation}\label{eq:dtq-bax}
 q(z+i\kappa)+q(z-i\kappa)=t_0(z)q(z).
\end{equation}
For real $w=\Re z$ and $d=\cos\kappa-\sin\kappa$,
\begin{equation}\label{eq:dtq-bound}
 |t_0(z)|q(w)\le 2\|Q_{d A_w,d B_w}\| .
\end{equation}
In particular the entire function
\begin{align}
 \mathcal W(z)={}&q(z+i(\pi+\kappa)/2)q(z-i(\pi+\kappa)/2)\notag\\
 &-q(z+i(\pi-\kappa)/2)q(z-i(\pi-\kappa)/2)
 \label{eq:dtq-w}
\end{align}
is $i\kappa$-periodic.
\end{theorem}

Periodicity alone does not fix the value of the Wronskian.
The proof constructs a regularized product of a transfer matrix and
a $Q$-operator. It avoids a standalone path expansion for the transfer
matrix. Expanding an undamped exponential interaction to high order
would in general require unavailable positive moments of the chaos.

\subsection{The spin matrix and its exact triangular reduction}

Write $d_+(w)=A_w/2$, $d_-(w)=B_w/2$. At an interface $(X,Y)$
of the radial lattice in the proof of Theorem~\ref{prop:qbounded},
use the notation
\[
 E_{sr}(X,Y)=\exp\{\beta(sX+rY)-k H_h\},\qquad
 H_h=\sum_{n\ge1}\frac{q_n}n,\qquad
 q_n=\frac{2a_n}{1+a_n^2},\quad
 a_n=\sqrt{1+(nh)^2/4},
\]
where $s,r=\pm1$, and the fields are evaluated at angular time
$\theta$. The original scalar factor at the interface is
$\exp\{-\int V_w\,dm_0\}$ with
$V_w=\sum_{s,r}d_{sr}(w)E_{sr}$.
In the subscript of $d$ the product $sr$ is a single sign.
For a bounded piecewise continuous scalar function $j$ of angular time,
define a $2$ by $2$ matrix $G=G_{z,w,j}$ in the spin basis $\sigma=\pm1$,
\begin{align}
 G_{\sigma,\sigma}
    &=-V_w(X+i\pi\beta\sigma,Y)
      =-\sum_{s,r}d_{sr}(w)e^{i\kappa s\sigma}E_{sr},\notag\\
 G_{-r,r}
    &=2i\sin\kappa\, j(\theta)\sum_s sr\,d_{sr}(z)E_{sr}.
 \label{eq:dtq-gen}
\end{align}
The trace of its chronological evolution on the circle,
\[
 \mathcal K(z,w,j)=
 \operatorname{tr}_{2}\overrightarrow{\exp}\!\int G_{z,w,j}(\theta)
                                                        \,dm_0(\theta),
\]
uses the row convention, with earlier factors on the left.
Write $\mathcal K(z,w)$ when $j=1$. Shifting $z$ by $i\pi$ conjugates
$G$ by the constant diagonal matrix with diagonal $(1,-1)$.
For real $w$, the Hermitian part of $G$ is bounded above by
\begin{equation}\label{eq:dtq-herm}
 -(\cos\kappa-\|j\|_\infty\sin\kappa\, e^{|\Re z-w|}) V_w I_2 .
\end{equation}
Indeed each $E_{sr}$ contributes to exactly one off-diagonal entry,
with a factor $2$ canceled in the Hermitian part. If the fields
are shifted by complex quantities, the same bound holds upon
replacing $V_w$ by its value at the real parts of the fields
and $\cos\kappa$ by $\cos(\kappa+b)$, where $b$ bounds the extra
absolute phase in each exponential and $\kappa+b<\pi/2$.

For $z=w$, $j=1$, both column sums are $-V_{w-i\kappa}$.
The trace of $G$ is $-V_{w-i\kappa}-V_{w+i\kappa}$. The common
invariant row and the quotient of the two-dimensional row space
give the pointwise identity
\begin{equation}\label{eq:dtq-tri}
 \mathcal K(w,w)=
 \exp\!\left(-\int V_{w-i\kappa}\,dm_0\right)+
 \exp\!\left(-\int V_{w+i\kappa}\,dm_0\right).
\end{equation}
These formulas concern actual path functionals at fixed radial mesh.
Only after taking matrix elements will the mesh be removed.

\subsection{Radial lattice bounds and weak limits}
\label{sec:dtq-limits}

We recall some details of the regularization to distinguish the
lattice approximants from the continuum operators. All radial lengths
are integral multiples of $h$, or approached along such meshes.
The interface pairing includes Lebesgue measure on the two zero
modes. In each normalized oscillator pair its action is
\[
 \frac{a_n}4(|X_n|^2+|Y_n|^2)+\frac i2 X_n^t JY_n .
\]
This includes the endpoint quadratics removed from the free edges
as in Theorem~\ref{prop:qbounded}. The probability normalization
of the complex Gaussian is used. Its covariance in the $X,Y$ frame
has diagonal blocks $q_n I$ and upper off-diagonal block
$-2iJ/(1+a_n^2)$. Use $\sqrt{a_n}X_n,\sqrt{a_n}Y_n$ as oscillator
arguments of the incoming and outgoing test functions. Thus the
underlying Hilbert space, with standard Gaussian oscillator law,
is independent of $h$.

Denote this pairing with the scalar factor by $Q_h(w)$, and with
the spin factor by $K_h(z,w,j)$. For the reflected spin pairing
use $K_h^\sharp(z,w)=K_h(\bar z,w,1)^*$ when $w$ is real.
This exchanges $X,Y$ and conjugates the entries of $G_{\bar z,w,1}$.
In particular it changes the diagonal shift to $-i\pi\beta\sigma$
on the \emph{second} field and changes the sign of $2i$ in
the off-diagonal entries. The magnetic action keeps its original
sign. Write $K_h(z,w)$ for $j=1$.
These symbols are used with free propagation on both outer legs.
For $s>0$ write $P_{h,s}$ for free propagation, with zero-mode
heat time $s$ and Mehler correlations
$e^{-s\lambda_n}$, $\lambda_n=2h^{-1}\operatorname{arsinh}(nh/2)$.
A subscript $h,s$ on a pairing denotes insertion of $P_{h,s}$ on
both legs. Write $P_s=S_s^0$ for the limit.
Products with smoothed legs give precisely free intervals of
length $2s$ between adjacent interfaces, since
$P_{h,s}P_{h,s}=P_{h,2s}$.

We use two estimates. All bounds in this section for $h\downarrow0$
are at fixed positive free lengths before sending those lengths to zero.

\begin{lemma}\label{lem:dtq-norm}
For real $w$ and $\cos\kappa-\sin\kappa\,e^{|\Re z-w|}\ge d_0>0$,
\begin{equation}\label{eq:dtq-norm}
 \limsup_{h\downarrow0}\|K_{h,s}(z,w)\|
 \le 2\|P_s Q_{d_0A_w,d_0B_w}P_s\|.
\end{equation}
The estimate is locally uniform with the stated common lower bound.
For $\Re A,\Re B>0$ the smoothed scalar pairings converge in
Hilbert--Schmidt norm to $P_sQ_{A,B}P_s$.
\end{lemma}

\begin{proof}
For the scalar assertion, expand in oscillator matrix entries as in
Theorem~\ref{prop:qbounded}. On each side each Hermite index
$\ell$ gains $e^{-s\sum\lambda_n\ell_{n,i}}$. Before smoothing in
the zero modes the absolute majorants are summable in the two indices
and integrable in the two zero modes, with arbitrary exponential
weights there. Indeed the same Hermite estimate with
$v_n=a_nq_n$ gives cost $C_\epsilon e^{\epsilon D}$ on a fixed
finite set of low modes of total degree $D$, and $C^D$ on its
complement, absorbed by the free factors. These estimates use only
the separate marginal $L^2$ bound and negative moments of the
angular masses. The finite entries converge by the same argument
as for the scalar ring. Heat propagation on both sides turns an
integrable zero-mode kernel into a trace-class operator with norm
bounded by the product of the two heat-kernel $L^2$ norms times
that integral. This proves even trace-norm convergence.

For the spin case, at fixed $h$ its smoothed kernel is Hilbert--Schmidt.
To justify the kernel computation directly, the absolute interface
measure at fixed $h$ is a finite multiple of independent Gaussians
with variance $2/a_n$, and the spin factor is bounded by
$2e^{-d_0\int V_w dm_0}$. Jensen in the angle gives integrable
decay of both zero modes. The Mehler absolute summation estimate
in the proof of Theorem~\ref{prop:qbounded} holds with a strictly
positive free length on the internal edge of the squared
Hilbert--Schmidt norm. Equivalently the $L^2$ norm of a smoothed
point-evaluation kernel is the square root of the diagonal Mehler
kernel at doubled time. Its oscillator integrals under the absolute
measure are finite by that estimate. This also proves holomorphy
in $z$ locally in the indicated open domain.

Take the trace of the $l$-th power of $K_{h,s}^*K_{h,s}$, a closed
ring of $2l$ interfaces. The proof of the angular trace inequality
\eqref{eq:qthermal-holder} applies after tensoring with $2l$ spin
spaces. Each potential can be split into the scalar lower bound
and a matrix with nonnegative Hermitian part. Exponentials of the
latter with negative time parameter are contractions. Schatten
H\"older on the product approximation gives the scalar upper bound
with spin dimension $2^{2l}$. Chronological convention can be fixed
by transposing all spin factors in the time product, which preserves
the Hermitian bounds. The limit follows by bounded convergence of
the finite-dimensional spin evolution on continuous oscillator paths.
Use and remove the quadratic pin as for \eqref{eq:qbounded-ring}.
This proves
\[
 \|K_{h,s}\|^{2l}
 \le 2^{2l}\operatorname{Tr}
  \big(P_{h,s}Q_{h;d_0 A_w,d_0B_w} P_{h,s}\big)^{2l},
\]
where the scalar subscript after the semicolon specifies the
two coefficients. Take $h\downarrow0$ and then $l\to\infty$.
\end{proof}

The second estimate concerns an open product of two interfaces
$(X,Y_-)$ and $(Y_+,Z)$ joined by a free interval of length $\tau$.
The outer ends use the vacuum quadratic at each frequency and
Lebesgue measure on the constant mode. Denote the resulting free
functional by $\mathfrak L_{h,\tau}$. This is an integration rule,
without an outer $L^2$ normalization. The inner zero modes are
integrated against $dy_-\,p_\tau(y_+-y_-)\,dy_+$ and the outer
ones against $dc_X\,dc_Z$. Equivalently $c=(y_-+y_+)/2$ has Lebesgue
measure and $y_+-y_-$ has centered Gaussian law of variance $\tau$.
The nonconstant modes have the normalized complex Gaussian
pairing of two interfaces with one Mehler edge in the scaled variables.
The free mass of the oscillator integral is
\[
 N_{h,\tau}=\prod_{n\ge1}
 [1-e^{-2\tau\lambda_n}(a_n q_n-1)^2]^{-1}.
\]
Indeed the two scaled coordinates at the ends of a single Mehler
edge have independent marginal variances $a_nq_n$ before that edge
is inserted. Integrating its density gives one inverse square root of
the displayed factor per real component. At fixed $\tau>0$ the mass
tends to one by summable domination, since $1\le a_nq_n<2$ and
$\lambda_n$ increases to $n$ as $h\downarrow0$.

For fixed real $v,w$ set
\[
 \mathbf X=(X,Y_-,Y_+,Z),\qquad
 V=V_v(X,Y_-)+V_w(Y_+,Z).
\]
The scalar comparison integral is
\[
 Z_{h,\tau}(d,\mathbf a)=\mathfrak L_{h,\tau}
 \left[\exp\int(-dV+\mathbf a\cdot\mathbf X)\,dm_0\right],
 \qquad 0<d\le1,\quad \mathbf a\in\R^4.
\]

\begin{lemma}\label{lem:dtq-open}
Suppose a local matrix generator on an $m$-dimensional space,
with piecewise continuous coefficients, has Hermitian part at most
\[
       (-d(\theta)V+\mathbf a(\theta)\cdot\mathbf X)I_m ,
 \qquad 0<\inf d\le d(\theta)\le1,\quad |\mathbf a(\theta)|\le M .
\]
Take $d,\mathbf a$ piecewise continuous.
Then the absolute value of the open integral of the trace of its
chronological evolution is bounded by
\begin{equation}\label{eq:dtq-holder}
 m\exp\int\log Z_{h,\tau}(d(\theta),\mathbf a(\theta))\,dm_0(\theta).
\end{equation}
The bound permits the insertion at fixed times of finitely many
constant spin matrices of norm at most one.
For $0<\tau\le1$, uniformly for $|\mathbf a|\le M$,
\begin{align}
 0\le Z_{h,\tau}(d,\mathbf a)&\le C_{M,\tau}d^{-C_M},
                      &&h\text{ sufficiently small at fixed }\tau,\notag\\
 \limsup_{h\downarrow0}Z_{h,\tau}(d,\mathbf a)
        &\le C_M d^{-C_M}.
 \label{eq:dtq-frozen}
\end{align}
In the second line the parameters may vary with $h$ and tend to
any point with $d>0$. Constants may depend on $v,w$.
\end{lemma}

\begin{proof}
Attach two free tails of length $L$ to the outer fields and impose
zero Dirichlet data at their far ends. In angular time add the
quadratic pin as in \eqref{eq:qbounded-ring}. With these conventions
the open-chain action is a magnetic oscillator trace up to a common
positive normalization. At fixed mesh the scalar lower potential
$dV-\mathbf a\cdot\mathbf X$ is bounded below by a constant, since
each full interface grows exponentially in the absolute values of
both fields. The proof of \eqref{eq:qthermal-holder} thus applies
after a constant shift and tensoring by the spin space, exactly
as in Lemma~\ref{lem:dtq-norm}. Additional spin contractions at
the specified times preserve the trace estimate by subdivision.
Remove the pin and then let $L\to\infty$. For clarity, the extra
endpoint factors in the radial representation, after the common
normalization, are $e^{-c^2/(2L)}$ and
\[
 \exp\left[-\frac14\sum_{n\ge1}
 a_n(\coth(\lambda_n L)-1)|X_n|^2\right]
\]
on the first outer field, and the same on the other.
They tend to one as in the proof of Theorem~\ref{th:qnorm}.
Absolute domination follows at fixed mesh by reserving half of the
scalar lower potential, applying Jensen in angular time to its
cosines, and absorbing all linear terms into the other half up to
a constant. This supplies domination also for the frozen integrals
on compact parameter sets, which suffice at each fixed mesh.
One may take the limit on the right by the upper Fatou inequality
for the logarithms, with $\log0=-\infty$.

For the first estimate in \eqref{eq:dtq-frozen}, the frozen linear
potential depends only on the constant modes. Expand the middle
edge and integrate the two interface entries as in
Lemma~\ref{lem:dtq-norm}. At fixed zero modes, arbitrary exponential
decay in both variables at each full interface costs only
$C_M d^{-C_M}$. In each of the two rotated variables apply
$e^{-x}\le C_p x^{-p}$ to the exponential of the sign agreeing with
the constant mode, and use the uniform negative moment estimate of
Theorem~\ref{prop:qbounded}, also with the polynomial factors by
Cauchy--Schwarz. Taking $p$ sufficiently large gives the claim.
The middle heat density and Mehler factors are then integrable and
summable respectively at fixed $\tau$. The same majorants and
entrywise convergence identify the continuum limit locally
uniformly on $d>0$.

In that limit the integral is the oscillator vacuum matrix element
of the product of $Q_{dA_v,dB_v}$ and $Q_{dA_w,dB_w}$ with $P_\tau$
between them and multiplication by $e^{a_i c}$ on the four
respective legs. The exterior functions have constant value one
in their zero modes before multiplication. To make this literal
first truncate these variables and then use the exponential
weights in Theorem~\ref{prop:qbounded}. Indeed, with
$D>M+1$ and $E=e^{D|c|}$, the proof there gives
$\|E Q_{d A_v,d B_v} E\|\le C_D d^{-D/\beta}$ and likewise for $w$.
The inverse weights leave bounded multipliers on the internal
legs and $L^2$ functions on the outer legs. The middle free
propagator is a contraction for all $\tau>0$, proving the second
line of \eqref{eq:dtq-frozen}.
\end{proof}

A repeated use of this lemma will involve logarithmic singularities
in a majorant for $|\log d|$ as $h,\tau$ decrease. Define
\[
 \Lambda(t)=1+\log^+\frac1{|2\sin(t/2)|}.
\]
For a fixed number $p$ of marked angles $\xi_j$, assume
\begin{equation}\label{eq:dtq-log}
 0<d\le1,\qquad
 |\log d(\theta)|\le C\left(1+\sum_{j=1}^p\Lambda(\theta-\xi_j)\right).
\end{equation}
One can choose a strictly positive lower bound for $d$ at each
fixed mesh, depending on the mesh. The first line of
\eqref{eq:dtq-frozen} bounds \eqref{eq:dtq-holder} by a constant
depending on $\tau$ and uniform in all the marks. Its upper limit
as $h\downarrow0$ is bounded by a constant independent of $\tau$.
Indeed at almost every $\theta$ the parameters stay in a compact
set with $d>0$. Use the second line of \eqref{eq:dtq-frozen} and
the upper Fatou inequality, noting that the integral of the right
side of \eqref{eq:dtq-log} is independent of the marks. For marks
depending on the mesh, pass to a subsequence along which the marks
converge, then subtract the actual integrable upper envelope in
\eqref{eq:dtq-log} times $C_M$ before applying upper Fatou. The
envelope converges almost everywhere and has constant integral.
The same
argument applies to integrals in the marks with any additional
integrable majorant independent of $h,\tau$, first at fixed $\tau$
and then as $\tau\downarrow0$. Imaginary linear source terms in
the generator cost nothing in \eqref{eq:dtq-holder}.

\subsection{Gaussian shifts on the two interfaces}

Write $C$ for the covariance of the normalized oscillators of
$\mathfrak L_{h,\tau}$ and of the Gaussian relative zero mode
$y_+-y_-$. It vanishes on the three remaining constant components
$c_X,c,c_Z$ by convention. We record the relevant bounds in detail.
In each frequency write $a=a_n$, $b=\coth(\lambda_n\tau)$,
$f=1/\sinh(\lambda_n\tau)$, and put
\[
 P=\frac{2(ab+a^{-1})}{a^2+2b+a^{-2}},\qquad
 U=\frac{2af}{a^2+2b+a^{-2}} .
\]
The middle variances are $P$, the outer variances $2/a-P/a^2$,
and the real off-diagonal blocks are $U$ between the middle
variables and $U/a^2$ between the outer variables. Scalar blocks
multiply $I_2$. The imaginary blocks in the upper triangle are
\[
 C_{X,Y_-}=C_{Y_+,Z}=-iJP/a,\qquad
 C_{X,Y_+}=C_{Y_-,Z}=-iJU/a.
\]
Indeed twice the precision matrix has diagonal blocks $a,ab,ab,a$
and successive upper blocks $iJ,-af I_2,iJ$. Eliminating the two
outer variables gives the formulas.

At fixed $\tau$ the following replacements have errors tending to
zero in $\sum_n|\cdot|/n$ as $h\downarrow0$,
\begin{align*}
 P,\ 2/a-P/a^2 &\longmapsto q_n,\qquad
 P/a\longmapsto 2/(1+a^2),\\
 U,\ U/a,\ U/a^2 &\longmapsto e^{-n\tau}.
\end{align*}
For example subtract the values at $b=1,f=0$. For
$e^{-\tau\lambda_n}\le1/2$ the differences from those values
are bounded by $C e^{-\tau\lambda_n}$ uniformly for $a\ge1$.
The replacements now follow from the fixed-frequency limit.
In the field covariance at angles separated by $t$, the nonzero
real oscillator kernels are therefore, up to $o_{h\downarrow0}(1)$
uniform at fixed $\tau$,
\[
 C_h(t)=\sum_{n\ge1}q_n\frac{\cos nt}{n},
 \qquad C_\tau(t)=-\log|1-e^{-\tau+it}|,
\]
for variances and cross terms respectively. Both are bounded in
absolute value by $C\Lambda(t)$ by summation by parts and tend
to $-\log|2\sin(t/2)|$ off the diagonal in the successive limits.
The relative zero mode adds only $O(\tau)$. The imaginary blocks
are $-i$ times convolutions of
\begin{equation}\label{eq:dtq-saw}
 S(t)=\sum_{n\ge1}\frac{\sin nt}{n}
      =(\pi-t)/2\quad (0<t<2\pi),\qquad S(0)=0,
\end{equation}
again up to the same errors. The evaluation here is in the order
of the upper block, at field times $\theta,\theta'$ with
$t=\theta-\theta'$. The multipliers $e^{-n\tau}$ and
$2/(1+a^2)=1/(1+(nh)^2/8)$ are convolutions by probability kernels
on the circle, respectively Poisson and periodized two-sided
exponential. In particular these imaginary covariances have
absolute value at most $\pi/2+o_{h\downarrow0}(1)$ uniformly
in the angles at fixed $\tau$, vanish at coincidence, and converge
off the diagonal to $-iS(t)$ in the successive limits.

We will use the following form of completion of the square. For
a real linear combination $A$ of point evaluations and a smooth
linear source $L$ agreeing with $A$ on $c_X,c,c_Z$, write
$C(A-L)$ for the field shift given by contraction. Then
\begin{equation}\label{eq:dtq-shift}
 \mathfrak L_{h,\tau}[e^A F(\mathbf X)]
   =e^{(C(A,A)-C(L,L))/2}
       \mathfrak L_{h,\tau}[e^L F(\mathbf X+C(A-L))].
\end{equation}
We use this only with a strict positive scalar damping bound
throughout the straight shift from $0$ to $C(A-L)$, permitting
bounded real displacements at fixed mesh. This identity follows
by ordinary contour translation in finitely many modes and
the relative zero mode. More explicitly, one first transfers
the part of $A-L$ in those coordinates, keeping the other
linear terms unchanged. The induced shifts converge uniformly
at fixed mesh because the covariance series are then absolutely
summable. Hence the same damping margin, slightly reduced, holds
for all large truncations. On the finite-dimensional contours
the real Gaussian decays quadratically up to a linear error and
the evolution norm is bounded by the scalar comparison.
At fixed mesh convergence of the remaining linear exponentials
holds in every finite $L^p$ under the absolute oscillator law.
Jensen in the angle with the uniform damping controls the three
Lebesgue modes. This proves \eqref{eq:dtq-shift}, including the
case of bounded spin insertions and finitely many outer Fourier
phases. After translation the latter contribute bounded scalar
factors for bounded source coefficients and bounded frequencies
in a fixed finite set of modes.

\subsection{Moving the spin across a vanishing free interval}

Choose $a_0>0$ and $J_0>1$ so small and so close to one,
respectively, that
\begin{equation}\label{eq:dtq-margin}
 J_0 e^{a_0}\sin\kappa<\cos(4\kappa).
\end{equation}
This is possible for $0<k<1/10$. Fix real $v,w$ and a complex
$z$ with $|\Re z-v|,|\Re z-w|<a_0$.

\begin{lemma}\label{lem:dtq-cross}
For any two Hilbert-space vectors $f,g$,
\begin{equation}\label{eq:dtq-cross}
 \lim_{s\downarrow0}\limsup_{h\downarrow0}
 \left|\left\langle f,
 \big[Q_{h,s}(v)K_{h,s}(z,w)-
     K_{h,s}^\sharp(z,v)Q_{h,s}(w)\big]g\right\rangle\right|=0 .
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:dtq-norm} it suffices to test on a dense set.
Use products of oscillator Fourier phases on finitely many
coordinates and inverse Fourier transforms of smooth compactly
supported functions in the zero mode. The exterior free propagators
turn these into integrals of bounded multiples of Fourier phases,
with bounded frequencies on the same coordinates. The estimates
below are uniform over these bounded sets, so we work with one
such outer phase $\Phi$ on $X,Z$. It is the exponential of $i$
times a real linear form in the fields, integrated in angular time
against trigonometric polynomials.

Put $\tau=2s$. By the radial representation the first product is
the open integral of $\Phi$ times the scalar factor on $(X,Y_-)$
and the spin factor on $(Y_+,Z)$. Call this expression $R(j)$,
allowing the multiplier $j$ of \eqref{eq:dtq-gen} on the spin
jumps. The second is the open integral with the reflected spin
factor on $(X,Y_-)$ and scalar factor on $(Y_+,Z)$. Call this
$L(j)$, multiplying the reflected jumps by $j$ after conjugation.
The two open-integral representations follow by integrating out
the intermediate Hilbert variable using the free semigroup law.
At fixed mesh absolute convergence follows from the diagonal
Mehler estimate in Lemma~\ref{lem:dtq-norm}. We compare $R(1)$
and $L(1)$ in the successive limits.

\par\medskip\noindent\textbf{Reduction to a separated finite number of jumps.}
On either side the integrals with $\|j\|_\infty\le J_0$ are
bounded in the successive upper limits by a common constant.
This follows from \eqref{eq:dtq-herm}, \eqref{eq:dtq-holder}
and \eqref{eq:dtq-frozen}. They are holomorphic in any finite
number of scalar parameters in $j$ on the open ball, by domination
at fixed mesh. In particular Cauchy's estimate for $j$ constant
shows that we may truncate the Taylor series at any large order
with a geometrically small error at $j=1$, uniformly in the
successive upper limits. The term of degree $n$ is the integral
over $n$ chronologically ordered jumps with diagonal propagation
between them. Equivalently it is $1/n!$ times the integral over
the cube with chronological reordering of the labeled jump times.

To remove near coincidences at fixed $n$, we first bound the
kernel of the second variation in $j$ at distinct marked times
$\xi,\xi'$. The evolution between them still includes all the
unmarked jumps. Each variation inserts a finite sum of constant
spin matrices times $E_{sr}$ on the same interface. For each
summand apply \eqref{eq:dtq-shift} to the two electric exponents
with $L$ just their full zero-mode part, that is, their angular
averages. After the two Wick subtractions the absolute value of
the prefactor is bounded by
\[
            C\,|2\sin((\xi-\xi')/2)|^{-2k}.
\]
In fact one point contributes $2kH_h+O(\tau)+o_{h\downarrow0}(1)$
to its own covariance and the two real cross contractions cost
at most $2k\log^+(1/|2\sin((\xi-\xi')/2)|)+O(1)$.
For the latter estimate with exact coefficient one, split the
cosine series at the integer part of $1/|2\sin(t/2)|$ and use
$q_n\le1$ and summation by parts on the tail.

Each mark adds imaginary part of absolute value at most
$\pi\beta/2+o_{h\downarrow0}(1)$ to each field. Thus the extra
phase in a potential is at most $2\kappa+o_{h\downarrow0}(1)$
for the two marks together. Real displacements are bounded by
$C(\Lambda(\theta-\xi)+\Lambda(\theta-\xi'))$.
By \eqref{eq:dtq-margin} this proves the damping along the
contour and allows \eqref{eq:dtq-holder} after translation with
\eqref{eq:dtq-log}. Indeed take $d$ equal to a fixed small
constant times the exponential of minus $\beta$ times the sum
of the absolute real displacements. It has positive infimum at
each mesh. The residual source $L$ is a bounded linear potential
in the sense of that lemma. The spin units inserted at the two
marks have norm one. Consequently the second-variation kernel
on the whole multiplier ball has the same displayed majorant
in the successive upper limits. At fixed $\tau$ it has that
majorant with $C$ replaced by $C_\tau$ for all small $h$.
All statements hold equally for the reflected interface.

Here is one way to apply this estimate without absolute summation
over the other jumps. Partition the circle into $N$ equal cells.
Exclude configurations when two labels are in the same or adjacent
cells, cyclically. Use inclusion-exclusion over the finitely many
pairs of labels. In each nonempty intersection choose one
constrained pair, and mark it as $\xi,\xi'$. Each remaining
constraint is a sum of at most three equalities of cell indices
up to a cyclic offset. Such an equality has the representation
\[
 \mathbf1_{\{p=q+b\bmod N\}}
    =\E[\epsilon_p\epsilon_{q+b\bmod N}]
\]
with independent symmetric signs indexed by cells. Use an
independent family for each constraint. At fixed signs the integrand
has thus acquired a separate multiplier bounded by one on each
remaining time variable and bounded factors at the two marks.
The integral over the $n-2$ remaining labeled times, with those
multipliers, is the mixed derivative at zero of the marked kernel
in the corresponding $n-2$ multiplier directions. Cauchy's formula
on a polydisc of radius $J_0/(2n)$ bounds it by a constant depending
on $n$ times the same majorant. The first constrained pair has
circular distance at most $4\pi/N$. Integration gives an error
at most $C_n N^{-1+2k}$ in the successive upper limits, by
\eqref{eq:dtq-log} and the paragraph following it. This argument
applies to symmetric labeled integrals, so the jump times need no
extra ordering restrictions in the sign representation.
It remains to compare a fixed finite number of jumps at mutual
distances at least $\delta>0$.

\par\medskip\noindent\textbf{The two ordered terms.}
At times $\xi_1,\ldots,\xi_n$ in increasing order let the spin
$\sigma(\theta)$ jump from $-r_j$ to $r_j$ with $r_j=\pm1$.
Cyclicity makes $n$ even and $\sum_j r_j=0$. Fix the other
electric signs $s_j=\pm1$ in each jump. The scalar coefficients of
the two products agree because the reflected jumps contribute
an extra $(-1)^n$. Omitting this common coefficient, the two
integrands are
\begin{equation}\label{eq:dtq-terms}
 \mathfrak L_{h,\tau}
   \left[\Phi\exp\left(A_D-nkH_h-\int V_D\,dm_0\right)\right],
 \qquad D=R,L,
\end{equation}
where
\begin{align*}
 A_R&=\beta\sum_j(s_jY_+(\xi_j)+r_j Z(\xi_j)),&
 A_L&=\beta\sum_j(s_jY_-(\xi_j)+r_j X(\xi_j)),\\
 V_R&=V_v(X,Y_-)+V_w(Y_++i\pi\beta\sigma,Z),\\
 V_L&=V_v(X,Y_--i\pi\beta\sigma)+V_w(Y_+,Z).
\end{align*}
Write $\bar\sigma=\int\sigma\,dm_0$. The alternating signs obey
\begin{equation}\label{eq:dtq-step}
  \sum_j r_j S(\theta-\xi_j)
       =\frac{\pi}{2}(\sigma(\theta)-\bar\sigma),
\end{equation}
with the midpoint value $\sigma(\xi_j)=0$. Both sides have
mean zero and the same jumps and are constant between them.

Use a \emph{common} smooth source
\[
 L_*=\beta\sum_j s_j
         \left[\frac{Y_-+Y_+}{2}\right]_\epsilon(\xi_j),
\]
where the bracket denotes Poisson smoothing by multipliers
$e^{-n\epsilon}$, including the constant mode unchanged.
Because $\sum r_j=0$, this agrees with both $A_D$ on $c_X,c,c_Z$.
The parameter $\epsilon>0$ will be fixed sufficiently small for
the given $n,\delta$. Complete the square with $L=L_*$ and
write $B_D=C(A_D-L_*)$ for the resulting deterministic field
shifts. In addition, on the $R$ side translate the common middle
zero mode vertically by $-i\pi\beta\bar\sigma$. Write
$\widetilde B_R=B_R-i\pi\beta\bar\sigma(0,1,1,0)$,
$\widetilde B_L=B_L$.

We check the contours, allowing an arbitrarily small fixed error
$\eta>0$ in the bounds after taking $\epsilon$ small, then $\tau$
small, then $h$ small at that $\tau$. The $r_j$ contribute only to
the imaginary parts of the middle fields, by the negative sign of
the upper block on $R$ and the positive sign of the transposed
block on $L$. In each case the contribution is $\mp i\beta$ times
a probability convolution of the left side of \eqref{eq:dtq-step},
up to a uniformly small error. Including any fraction $\ell\in[0,1]$
of the additional zero-mode shift on $R$, the imaginary part has
absolute value at most $\pi\beta+\eta$ since
\[
       \left|\tfrac12(\sigma-\bar\sigma)+\ell\bar\sigma\right|
             \le1 .
\]
The $s_j$ give imaginary shifts only on the outer fields. Each is
a sum of differences of smoothed copies of $S(\theta-\xi_j)$,
with and without the extra Poisson smoothing of width $\epsilon$.
Outside the $\delta/3$ neighborhoods all these differences are
uniformly small. In any one neighborhood there is just one
exceptional summand, of absolute value at most $\pi$ before
multiplication by $\beta$, by the probability convolution bound.
To see the uniform smallness for the other summands, each of
their kernels converges uniformly on compact sets away from zero
to $S$ without the extra smoothing and to $S_\epsilon$ with it.
These last two functions approach one another there as
$\epsilon\downarrow0$. Thus each outer imaginary shift has
absolute value at most $\pi\beta+\eta$ as well.

Every shifted potential now has absolute phase at most
$3\kappa+2\beta\eta$, including its original diagonal phase.
Real displacements are bounded by a constant times
$1+\sum_j\Lambda(\theta-\xi_j)$ with constants allowed to depend
on $n,\delta,\epsilon$. The exponentials of their negatives
provide \eqref{eq:dtq-log}. The same bounds hold throughout the
straight Gaussian shift and the subsequent vertical translation
of $c$ on $R$. The latter is justified by exponential decay at
both infinities from the full potentials at fixed mesh, also on
the vertical edges. The residual $L_*$ is a smooth bounded-coefficient
linear potential. This proves the contour claims for
\eqref{eq:dtq-terms} and a uniform integral bound by
Lemma~\ref{lem:dtq-open}.

\par\medskip\noindent\textbf{Comparison of the translated terms.}
The scalar factors contributed by \eqref{eq:dtq-shift} and Wick
ordering are
\[
     \exp\{(C(A_D,A_D)-C(L_*,L_*))/2-nkH_h\}.
\]
They stay bounded on separated configurations. The diagonal real
terms cancel the subtractions up to $O_n(\tau)+o_{h\downarrow0}(1)$
and each off-diagonal real contraction is bounded there. The
real parts agree on both sides. The logarithmic difference of the
two exponents, in the order $R$ minus $L$, tends to
\[
  -2ik\sum_{i,j}s_i r_j S(\xi_i-\xi_j)
       =i\pi k\bar\sigma\sum_i s_i
\]
by the midpoint convention of \eqref{eq:dtq-step}. This phase
is canceled exactly in the limit by the change of $L_*$ under
the translation of $c$. The extra factors from the outer Fourier
phase on the two sides also have difference tending to zero,
since in each fixed frequency the outer components of
$\widetilde B_R-\widetilde B_L$ tend to zero.

It remains to compare the shifted potentials in the open integrals.
Off the marked times the real shifts on the two sides have
difference tending to zero, and so do the imaginary shifts of
the outer fields. On either middle field the difference
$B_R-B_L$ in the limit is
\[
        -2i\beta\sum_j r_j S(\theta-\xi_j)
              =-i\pi\beta(\sigma(\theta)-\bar\sigma).
\]
Consequently the difference $\widetilde B_R-\widetilde B_L$ there
tends to $-i\pi\beta\sigma(\theta)$. This precisely cancels the
difference of the diagonal shifts in $V_R,V_L$ on both interfaces.
In other words, write
\[
  V_D(\mathbf X+\widetilde B_D)
      =\sum_\nu b_{D,\nu}(\theta) E_\nu(\mathbf X)
\]
with the eight unshifted Wick exponentials at the two interfaces.
For almost every $\theta$ the differences of the deterministic
coefficients tend to zero, in the successive limits. Moreover,
\begin{equation}\label{eq:dtq-last}
  |b_{D,\nu}(\theta)|\le
        C_{n,\delta,\epsilon}\prod_j
                   |2\sin((\theta-\xi_j)/2)|^{-2k}.
\end{equation}
Indeed on each of the two fields at a given interface just one
real contraction per mark occurs, of size at most $\beta$ times
the absolute logarithm up to a bounded error. The smoothed source
adds only bounded real shifts.

Since the absolute variation of the magnetic Gaussian need not
be uniformly bounded, pointwise comparison alone would not justify
passing to the limit. Instead interpolate linearly between the two
sets of coefficients, and differentiate the integral. Each derivative
term is an integral in $\theta$ of a coefficient difference times
an open integral with \emph{one} extra Wick exponential $E_\nu$
at $\theta$. The latter is bounded uniformly in the marks,
$\theta$ and the interpolation parameter in the successive upper
limits. To prove this, transfer the extra point source by
\eqref{eq:dtq-shift}, leaving its zero-mode part unchanged. Its
self-contraction cancels its Wick subtraction up to bounded terms.
Its contraction with $L_*$ and with the outer phases is bounded
by smoothing. It adds an imaginary part of size at most
$\pi\beta/2+o_{h\downarrow0}(1)$ on each field. Both sets of
potentials thus have phases bounded by $4\kappa+2\beta\eta+
o_{h\downarrow0}(1)$ along this last contour, which is strictly
less than $\pi/2$ for small $\eta$. Their convex combinations
have the same common positive lower bound on the real part with
\eqref{eq:dtq-log}, now including one extra mark. This gives
the asserted bound by Lemma~\ref{lem:dtq-open}, with a possibly
$\tau$-dependent bound before the first limit.
The right side of \eqref{eq:dtq-last} is integrable in the extra
time and the separated marks since $2k<1$ and the marks stay
apart. The upper Fatou argument following \eqref{eq:dtq-log}
therefore proves convergence of the difference of the shifted
integrals to zero. This also justifies all the comparisons of
bounded scalar prefactors above.

For $n=0$ the same proof uses constant spin, $A_D=L_*=0$ and
only the translation of $c$. Summing the finitely many signs for
each fixed $n$, then removing the cell exclusion and the order
truncation, proves \eqref{eq:dtq-cross}.
\end{proof}

\subsection{Extraction of the scalar transfer function}

\begin{proof}[Proof of Theorem~\ref{th:dtq}]
Use rational real $w$ and the vertical strips
$D_w=\{z:|\Re z-w|<a_0\}$. At any fixed $s>0$ take a common
subsequence $h\downarrow0$ for which all $K_{h,s}(z,w)$ converge
weakly, locally uniformly in $z\in D_w$, to $K_s(z,w)$. This
is possible by Lemma~\ref{lem:dtq-norm}, scalar normal families
on a countable dense set of vector pairs and a diagonal argument.
The scalar operators converge in norm, so products in
\eqref{eq:dtq-cross} have the corresponding weak limits at fixed
$s$. Next take a common subsequence $s\downarrow0$ along which
$K_s(z,w)$ converge weakly in the same sense to $K(z,w)$. The
left and right scalar factors $P_s Q(v)P_s$, $P_s Q(w)P_s$
converge strongly and are self-adjoint. Thus Lemma~\ref{lem:dtq-cross}
gives the bounded operator identity
\begin{equation}\label{eq:dtq-operator}
      Q(v)K(z,w)=K(\bar z,v)^* Q(w),\qquad z\in D_v\cap D_w.
\end{equation}
The limits are holomorphic and $i\pi$-periodic in $z$, and
\eqref{eq:dtq-tri} gives $K(w,w)=Q(w-i\kappa)+Q(w+i\kappa)$.

Write $p(z,w)=\langle\psi,K(z,w)\psi\rangle$. The choice $v=w$
in \eqref{eq:dtq-operator} gives
$p(z,w)=\overline{p(\bar z,w)}$ since $q(w)>0$.
Using general $v,w$ now gives
\[
    \frac{p(z,w)}{q(w)}=\frac{p(z,v)}{q(v)}
                     \qquad (z\in D_v\cap D_w).
\]
These quotients define an entire periodic function $t_0$.
Taking rational $w$ tending to $\Re z$ and using
Lemma~\ref{lem:dtq-norm} and continuity gives
\eqref{eq:dtq-bound}. At $z=w$ rational the triangular reduction
gives \eqref{eq:dtq-bax}. Analyticity extends the identity to
$|\Im z|<\pi/2-\kappa$, and solving the recurrence successively
for the top or bottom value extends $q$ to the plane without
division. These conclusions do not depend on the subsequences.
Finally subtract $\mathcal W(z-i\kappa/2)$ from
$\mathcal W(z+i\kappa/2)$ and apply \eqref{eq:dtq-bax}. The
result is
\[
    q(z+i\pi/2)q(z-i\pi/2)
      \big[t_0(z+i\pi/2)-t_0(z-i\pi/2)\big]=0,
\]
which proves the asserted periodicity.
\end{proof}

\section{A sharp bound at complex rapidity}
\label{sec:aq-angle}

Here and in Appendix~\ref{sec:aq-real} we write $\widehat q_R=2\pi q_R$ for the unnormalized ground eigenvalue and assume $0<\gamma=2\beta<1$.
We use the operator construction in Appendices~\ref{sec:weak-backlund}--\ref{sec:qbounded}. For clarity we recall the inputs. Write $k=\beta^2$,
$\eta=\sqrt2\beta$, $dm_0=d\theta/(2\pi)$, and use real fields
\[
 X(\theta)=c_X+\sum_{n\ge1}n^{-1/2}e_n(\theta)^t X_n,\qquad
 e_n(\theta)=(\cos n\theta,\sin n\theta)^t.
\]
The Hilbert space uses $dc_X$ times standard Gaussian measure in the
independent two-vectors $X_n$. Write
$U=(X+Y)/\sqrt2$, $V=(X-Y)/\sqrt2$ and
$\mathcal C_\eta(U)=\int{:}\cosh(\eta U){:}\,dm_0$. Wick ordering
always omits the constant mode. For $\Re A,\Re B>0$ use
\begin{equation}\label{eq:aq-kernel}
 \langle f,Q_{A,B}g\rangle=
 \int dc_U\,dc_V\,\mathcal C\big[
 \bar f(X)g(Y)e^{-A\mathcal C_\eta(U)-B\mathcal C_\eta(V)}\big].
\end{equation}
Here $\mathcal C$ on the nonconstant modes is the Gaussian contraction
with independent blocks in $U,V$ of covariance
$\left(\begin{smallmatrix}I&iJ\\-iJ&I\end{smallmatrix}\right)$,
$J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
It has norm one on products of separate $L^2$ functions.
The operator is bounded and holomorphic, also after multiplication on
both sides by $e^{D|c|}$ for any fixed $D>0$. For
$AB=4\pi^2u/\sin(\pi k)$ it commutes with
\[
 S_s=e^{-sH},\qquad H=H_0+4\pi u\mathcal V,\qquad
 \mathcal V=\mathcal C_\gamma(X).
\]
The free $H_0$ acts by $-\partial_c^2/2$ plus Hermite degree weighted
by frequency. Denote $e^{-sH_0}$ by $S_s^0$.
For real parameters the eigenvalue of $Q_{A,B}$ on the positive
GGV ground state is its norm. Commutation and the ground eigenrelation
for nonreal parameters follow by holomorphy with the product fixed.

For $a>0$, $y\in\R$, define
\[
 J(a,y)=\sqrt2\int e^{y c_U}\mathbb E
        e^{-a\mathcal C_\eta(U)}\,dc_U
       =\mathcal J(-iy/\sqrt2,a/2),\qquad J_a=J(a,0).
\]
The constant matrix $J$ and this scalar function are distinguished
by their arguments. The following estimate has the angular factor
$\cos^{1+k}\vartheta$. Keeping the usual real circle and taking real
parts of the coefficients would give $\cos((1+k)\vartheta)$ instead.

\begin{theorem}\label{th:aq-angle}
Let $A,B>0$, $AB=4\pi^2u/\sin(\pi k)$, and
$|\vartheta|<\pi/(2+4k)$. Set $\zeta=e^{i\vartheta}$, $c=\Re\zeta$,
\[
 Q^\zeta=Q_{A\zeta^{1+k},B\zeta^{-1-k}},\qquad
 Q^+=Q_{Ac^{1+k},\,B c^k\Re(\zeta^{-1-2k})}.
\]
Every eigenvalue $q$ of $Q^\zeta$ on any fixed energy space of $H$
satisfies
\begin{equation}\label{eq:aq-sharp}
 |q|\le\|Q^+\|\le J_{A c^{1+k}} .
\end{equation}
In particular, take $A=2\pi\sqrt{u/\sin(\pi k)}e^{(1+k)t}$,
$u=\mu_\beta(mR/(2\pi))^{2+2k}$ and $x=mR e^t$.
For the unnormalized ground eigenvalue $\widehat q_R$,
\[
 \frac{|\widehat q_R(t+i\vartheta)|}{2\pi}\le
 \mathcal X_0(c_* x\cos\vartheta)
  =\exp\left[-\frac{x\cos\vartheta}{4\sin\phi}+O(x^{-1})\right]
 \quad (x\to\infty).
\]
In this formula $c_*=c_\beta/(\pi\beta)$ and the error is uniform
on closed subsectors. The bound at $t\to-\infty$ follows by symmetry.
\end{theorem}

\subsection{Changing the angular period}

We give the normalization calculation explicitly. A discrepancy
exponential in the number of interfaces would matter here.
Use a closed chain of $l$ interfaces $Q$ with free rods from $Y_j$
to $X_{j+1}$ of lengths $L_j=N_jh$ (indices modulo $l$).
Each rod is discretized radially as in Appendix~\ref{sec:qbounded}.
In angular time of period $2\pi\zeta$, initially $\zeta>0$, the real
part of the Gaussian action of one rod is
\[
 \frac1{4\pi}\int_0^{2\pi\zeta}
 \left(\sum_{r=0}^{N_j} h_r |\dot Z_r|^2+
       \sum_{r=0}^{N_j-1}h^{-1}|Z_{r+1}-Z_r|^2\right)d\theta ,
\]
where $h_r=h$ except for half weights at the ends. Add
$i(2\pi)^{-1}\int U_j\dot V_j\,d\theta$ at each interface.
Call the resulting free magnetic Hamiltonian $\mathcal H_h$.
The angular modes are normalized as above using $\theta/\zeta$
as angle. Set
\[
 a_n=\sqrt{1+(nh/(2\zeta))^2},\quad
 \lambda_n=2h^{-1}\operatorname{arsinh}(nh/(2\zeta)),\quad
 q_n=\frac{2a_n}{1+a_n^2},\quad r_{j,n}=e^{-L_j\lambda_n}.
\]
The radial normalization uses the heat density of time $L_j/\zeta$
in the constant mode. Use the Mehler density of correlation $r_{j,n}$
in the arguments $\sqrt{a_n}Z_n$ at the two ends for each
nonconstant coordinate. On an interface the two marginal variances
are $q_n$ with cross covariance $2iJ/(1+a_n^2)$.
All these formulas are those for mesh $h/\zeta$ in Appendices~\ref{sec:weak-backlund}--\ref{sec:qbounded},
by rescaling the action. An extra slice on a rod simply splits its
Mehler density and uses standard Gaussian measure in the arguments
$\sqrt{a_n}Z_n$, and Lebesgue measure for the split heat kernel.

For local potentials with convergent integral let $I_h$ be the
radially normalized integral. The physical angular heat trace with
these potentials equals $D_h(\zeta)I_h$, where
\begin{align}
 D_h(\zeta)
 &=
 \prod_{j=1}^l\left[
 \frac{\sqrt{L_j}}{(2\pi)^{3/2}\sqrt\zeta}
 \prod_{d=1}^{N_j}\frac1{2\sinh(\pi\zeta\omega_{j,d})}
 \prod_{n\ge1}(1-r_{j,n}^2)\right]
 \prod_{n\ge1}(1+a_n^{-2})^{-l},
 \label{eq:aq-normalization}\\
 &\hspace{18mm}
 \omega_{j,d}=\frac2h\sin\left(\frac{\pi d}{2N_j}\right).
 \notag
\end{align}
Indeed first remove the magnetic phases. The Neumann modes
$\cos(\pi dr/N_j)$ on a rod of nodes $r$ give the frequencies
$\omega_{j,d}$. The common translation has mass $L_j/(2\pi)$
and time $2\pi\zeta$, hence free trace per unit displacement
\[
 \sqrt{\frac{L_j/(2\pi)}{2\pi(2\pi\zeta)}}
   =\frac{\sqrt{L_j}}{(2\pi)^{3/2}\sqrt\zeta}.
\]
This gives the first two factors, using the harmonic oscillator
trace. Equivalently, one may constrain the angular mean of the
first endpoint to an interval of length one to compute this
normalization. Integrating the common translation then gives one
regardless of the other modes. The remaining angular means on
the rod have exactly the normalized radial heat laws above.

Before the magnetic phases, the two external variables of one
nonconstant real component have independent base variances $2/a_n$
with the Mehler density inserted. The integral of that density
against this base is $(1-r_{j,n}^2)^{-1/2}$, by the two-variable
Gaussian determinant. Both components therefore require the factor
$1-r_{j,n}^2$ in \eqref{eq:aq-normalization}. Restoring the magnetic
phase against the independent endpoint bases gives the interface
pairing times $(1+a_n^{-2})^{-1}$ per frequency. These operations
can first be made at finite angular cutoff. At fixed mesh the factors
converge absolutely, the real paths are continuous and the magnetic
area converges in mean square as in Appendix~\ref{sec:qthermal-lattice}.
For rods of unequal lengths the two boundary combinations at an
interface need not be independent. At fixed mesh they are linear
combinations of finitely many independent real Neumann oscillators,
with coefficients independent of angular frequency. The area is
a sum of mixed areas for distinct oscillators, as the self terms
vanish by periodicity. The same approximation applies term by term.
The translation integrals with full interfaces are finite by Jensen's
inequality. This proves the identity.

For $\Re\zeta>0$ the expression $D_h$ extends holomorphically without
zeros, using the branches positive on the positive axis. Put $c=\Re\zeta$.
Locally uniformly in this half-plane, for fixed positive rod lengths,
\begin{equation}\label{eq:aq-ratio}
 \lim_{h\downarrow0}\frac{D_h(c)}{|D_h(\zeta)|}
 =\exp\left\{\frac{c^{-1}-\Re(\zeta^{-1})}{12}
                                \sum_j L_j\right\}.
\end{equation}
To see this, the last frequency product before the power $-l$ is
$\sinh(2\sqrt2\pi\zeta/h)/(\sqrt2\sinh(2\pi\zeta/h))$.
It contributes one to the limiting ratio. The zero-point exponentials
in the oscillator traces cancel in modulus. Let
$P(v)=\prod_{n\ge1}(1-e^{-nv})$. A rod of length $L$ contributes
\[
 \sqrt{|\zeta|/c}\,
 \frac{|P(2\pi^2\zeta/L)|}{P(2\pi^2c/L)}
 \frac{P(2L/c)}{|P(2L/\zeta)|}.
\]
Convergence follows from $\omega_d\ge2d/L$ and
$\Re\operatorname{arsinh}(w)\ge\operatorname{arsinh}(\Re w)$ for
$\Re w>0$, which gives uniform summable tails for the Mehler factors
at small mesh. The Dedekind eta transformation
$P(v)=\sqrt{2\pi/v}\exp(v/24-\pi^2/(6v))P(4\pi^2/v)$
gives \eqref{eq:aq-ratio}.

\subsection{Comparison of traces and isolation of the eigenvalue}

\begin{proof}[Proof of Theorem~\ref{th:aq-angle}]
Work first throughout the sector
$|\arg\zeta|<\pi/(2+4k)$, with $Q^\zeta,Q^+$ defined as in the
theorem. Write $S_s=e^{-sH}$ also for $\Re s>0$.
We will prove for each positive integer $l$ and each $T>0$ the bound
\begin{equation}\label{eq:aq-moment}
 \left|\operatorname{Tr}\big[(Q^\zeta)^l S_{T/\zeta}\big]\right|
 \le
 e^{T(c^{-1}-\Re(\zeta^{-1}))/12}
 \|Q^+ S^0_{T/c}\|_1\|Q^+\|^{l-1}.
\end{equation}
In particular all constants outside the power are controlled
when $l$ is varied.

\par\medskip\noindent\textbf{The angular trace.}
Use a free gap $\tau$ after each interface and add an extra length
$T$ in the middle of the last gap. In the extra interval take
$b$ equally spaced midpoint slices. We take $\tau=T/N$ and choose
meshes dividing all these lengths and half lengths. In angular
Hamiltonian notation use the trace of the exponential of minus
\begin{equation}\label{eq:aq-mag}
 2\pi\zeta\mathcal H_h+\zeta A\sum_j W_h(U_j)
 +\zeta^{-1-2k}\left[B\sum_j W_h(V_j)
       +\frac{4\pi uT}{b}\sum_{d=1}^b W'_h(Z_d)\right].
\end{equation}
Here $Z_d$ is the position on the selected slice. The multiplication
operators $W_h,W'_h$ are respectively $\cosh(\eta\,\cdot)$ and
$\cosh(\gamma\,\cdot)$ times Wick factors. The subtracted variances
are $\sum q_n(1)/n$ and $\sum a_n(1)^{-1}/n$, where the argument
$1$ means that these subtractions are made at $\zeta=1$
\emph{independently} of the actual angular period.

The trace for real $\zeta$ has a holomorphic continuation to the
sector. Its modulus there is bounded by the trace at the real part
of \eqref{eq:aq-mag}, even after removal of all the $W'_h$ terms
from that real part. One proof takes increasing finite-dimensional
form compressions on a common form core. For a matrix $M$,
$|\operatorname{Tr}e^{-M}|\le\operatorname{Tr}e^{-\Re M}$
by the product formula and Schatten H\"older applied to the unitary
imaginary factors. The real coefficients of all potentials are
positive. After removal of the indicated terms, the real form still
has compact resolvent and finite heat trace. Indeed the endpoint
cosines and rod differences dominate a positive definite quadratic
form, up to constants, and the magnetic operator with quadratic
confinement has finite heat trace by diamagnetic domination.
Smooth compactly supported functions are a common form core by
cutoff and mollification. The min--max principle thus bounds the
compressed traces and gives convergence at real $\zeta$ by summation
of their eigenvalues. The bounds are locally uniform in the sector
at fixed mesh. Vitali's theorem proves the assertion.

Divide this holomorphic function by $D_h(\zeta)$. The comparison is
now against $D_h(c)/|D_h(\zeta)|$ times a \emph{real} radial integral
at period $2\pi c$, without any extra slice interaction. This use of
analytic continuation avoids integrating a complex Gaussian measure
in the limit of vanishing mesh.

\par\medskip\noindent\textbf{Real period and the mesh limit.}
For real $\zeta>0$, at either type of slice the actual radial
subtraction minus the one used in \eqref{eq:aq-mag} tends to
$\log\zeta$. Indeed for $f(v)=1/\sqrt{1+v^2/4}$ or
$f(v)=2\sqrt{1+v^2/4}/(2+v^2/4)$ the difference is
\[
 \sum_{n\ge1}\frac{f(nh/\zeta)-f(nh)}n
 \longrightarrow
 \int_0^\infty [f(v/\zeta)-f(v)]\,\frac{dv}v=\log\zeta .
\]
These Riemann sums converge locally uniformly on the positive axis.
Consequently the multipliers in the limit gain $\zeta^k$
at an interface and $\zeta^{2k}$ on a midpoint slice. The gap times
are divided by $\zeta$. The normalized trace therefore tends to
\begin{align}
 &\operatorname{Tr}\left[
 \left(S^0_{\tau/(2\zeta)} Q^\zeta S^0_{\tau/(2\zeta)}\right)^l
        P_b(T/\zeta)\right],\label{eq:aq-realmesh}\\
 &P_b(v)=
  \left(S^0_{v/(2b)} e^{-4\pi u v\mathcal V/b}
                      S^0_{v/(2b)}\right)^b .\notag
\end{align}
For the real comparison integral at $c$ the limit uses $Q^+$
and $S^0_{T/c}$ instead of $Q^\zeta$ and $P_b$.

To justify this mesh limit use the closed-chain Hermite expansion
of Appendix~\ref{sec:qbounded}. At each added slice the multipliers
have absolute value at most one. Their matrix elements between
normalized Hermites in the split Mehler expansion are thus bounded
by one and converge for each index. In fact the standardized modes
there have covariance one, and the field has variance coefficients
$a_n^{-1}$. Their monotonicity and summation by parts bound the
covariance by $C+\log_+(1/|2\sin(\theta/2)|)$, also for the mixed
coefficients $a_n^{-1/2}$. Hence the angular masses converge in
$L^2$ because $\gamma^2<1$. At fixed mesh the interior Mehler
expansion is absolutely integrable. Its Gaussian majorant uses
$r/(2(1+r))<1/4$ on each end of a split edge, where $r$ is its
correlation. An interior variable has standard Gaussian base and
at most two such terms. The earlier proof for full interfaces is
unchanged, with the low and high frequency estimates of Appendix~\ref{sec:qbounded}. Full interfaces control all endpoint
constants exponentially, and the additional heat integrations use
normalized densities. This also shows local uniformity of the
comparison on compact subsets of the sector, since its radial
period and effective coefficients range over compact positive
intervals.

Together with \eqref{eq:aq-ratio} the comparison gives local uniform
bounds. Vitali's theorem and \eqref{eq:aq-realmesh} identify the limit
throughout the sector by holomorphic continuation. In particular its
modulus is bounded by
\begin{equation}\label{eq:aq-compare}
 e^{(T+l\tau)(c^{-1}-\Re(\zeta^{-1}))/12}
 \|Q^+S^0_{T/c}\|_1\|Q^+\|^{l-1}.
\end{equation}
Indeed one can group the last smoothed $Q^+$ with $S^0_{T/c}$ and
use contractivity of the free real heat factors. The trace norm
is finite and locally bounded, since $Q^+e^{D|c_X|}$ is bounded and
$e^{-D|c_X|}S^0_s$ is trace class for $s>0$. For the last fact
split the heat time in half and insert
$e^{D|c_X|/2}e^{-D|c_X|/2}$ there. Both factors so obtained are
Hilbert--Schmidt by the ordinary Gaussian kernel and oscillator
trace. This also proves trace-norm holomorphy of the smoothed
products at positive real parts of the times, by factoring off
a fixed smaller real time.

\par\medskip\noindent\textbf{Removal of the auxiliary slices and gaps.}
For real $v>0$, $P_b(v)$ converges strongly to $S_v$ by the
nonnegative form product formula, or directly by the real
Feynman--Kac representation in Appendix~\ref{sec:qstrong}.
In the latter proof the angular potential is continuous in $L^2$
along the free process on compact time intervals at bounded initial
constant modes. Approximate by finite modes, using the same second
moments and Brownian exponential moments. This gives convergence
of the midpoint sums. Bounded path weights and free heat domination
give strong convergence on bounded compactly supported tests, then
on all vectors by contraction.

For completeness $S_v$ is trace class. The positive approximants
$P_b(v)$ have trace bounded by the free loop integral with a single
factor $e^{-4\pi u v\mathcal V}$, by pointwise convexity and cyclic
symmetry. This follows by multiplying the nonnegative heat kernels
around the loop, using the Hilbert--Schmidt square for the trace.
In detail, cutting the loop into two reflected halves with half
weights at any cut insertion gives a symmetric product $C^*C$.
Its kernel square integral is the loop integral by Tonelli. On one
slice the loop has constant density $(2\pi v)^{-1/2}dc_X$ times
the finite oscillator trace and independent Gaussian modes of
variance $\coth(nv/2)$. These are standard modes plus an independent
smooth field with all exponential moments of its supremum (sum the
absolute Fourier coefficients). The usual inverse moments of the
signed angular masses thus still give integrable decay in $c_X$.
The uniform trace bound passes to $S_v$ by finite-rank testing.

For fixed $\tau$ the left side of \eqref{eq:aq-realmesh} converges
as $b\to\infty$ at real $\zeta$, by the trace-class smoothed factor.
Then $\tau\downarrow0$ gives
$\operatorname{Tr}[(Q^\zeta)^l S_{T/\zeta}]$ there by trace class
of $S_{T/\zeta}$. At each step the uniform bound
\eqref{eq:aq-compare} permits the same identification throughout
the sector by Vitali's theorem. This proves \eqref{eq:aq-moment}.

Finally put $T=\delta l$ with $\delta>0$. Since $Q^\zeta$ commutes
with $H$, the left side in \eqref{eq:aq-moment} is the absolute
value of the trace of the $l$-th power of the trace-class operator
$Q^\zeta S_{\delta/\zeta}$. The limsup of its $l$-th roots is
the spectral radius. Indeed the contributions away from the
outer eigenvalue circle are exponentially smaller by absolute
summability, and the finitely many leading phases have simultaneous
returns arbitrarily close to one. Equivalently take the trace on each
finite energy space, where algebraic multiplicities are sufficient.
The trace norm on the right stays bounded when $T\ge1$ by the
semigroup property. For an eigenvalue $q$ at energy $E$ this gives
\[
 |q|e^{-\delta E\Re(\zeta^{-1})}
 \le e^{\delta(c^{-1}-\Re(\zeta^{-1}))/12}\|Q^+\|.
\]
Let $\delta\downarrow0$ and apply Theorem~\ref{prop:qbounded}.
The final formula follows from Theorem~\ref{th:circle-ode} and
\eqref{eq:circle-large}, since
$A/2=\Gamma(1-k)\beta^{k-1}(c_*x/2)^{1+k}$.
Inverting $Y$ exchanges the two couplings and conjugates the
Gaussian pairing on real tests. The positive ground state is real
and even. This gives the stated symmetry first on the real axis
and hence by analytic continuation.
\end{proof}

\section{The leading asymptotic at large real rapidity}
\label{sec:aq-real}
\label{sec:matrix-tilt}

We first prove a norm bound, then show how to discard the smaller
of the two interactions on fixed test vectors. We include a
displacement of the fields for later use in Appendix~\ref{app:points}. For the
unmarked Baxter eigenvalue all displacements and sources are zero.
Use the unit-radius conventions of Appendix~\ref{sec:aq-angle}, in
particular $k=\beta^2$, $\gamma=2\beta<1$, $\eta=\sqrt2\beta$,
$U=(X+Y)/\sqrt2$, $V=(X-Y)/\sqrt2$ and $J_A=\mathcal J(0,A/2)$.
We allow $A,B>0$ in the operator estimates. When a normalized GGV
ground state $\psi$ occurs it is for a fixed positive unit-radius
coupling. Constants may depend on that coupling and $\beta$.
Write $[f,Tg]=\langle\bar f,Tg\rangle$ for the bilinear pairing.
The unshifted operator is $Q_{A,B}$. The following device retains
the full leading decay in $J_A$ when $A$ is large.

\subsection{Angular sources and displacements}
For smooth complex functions $u,v,L$ of angle, write
$T_{A,B}(u,v;L)$ for the operator with the same pairing and with
interface factor
\[
 \exp\left(\int LU\,dm_0
             -A\mathcal C_\eta(U+u)-B\mathcal C_\eta(V+v)\right).
\]
The displacements are deterministic. For example the two Wick
exponentials of $U$ are multiplied by $e^{\pm\eta u}$, without changing
the Wick subtraction. In this section $u$ used as a displacement
is distinct from the scalar coupling. The operator also makes sense
with an extra source $\int M V\,dm_0$ for smooth complex $M$.

\begin{theorem}\label{th:matrix-tilt}
Suppose $|\eta\Im u|,|\eta\Im v|<\pi/2$ pointwise.
The operator just defined is bounded and varies holomorphically in
the sources and displacements on this open set. When $M=0$, put
$y=\Re L$ and $a=A\cos(\eta\Im u)$. Then
\begin{equation}\label{eq:matrix-tilt}
 \boxed{\quad \|T_{A,B}(u,v;L)\|
 \le \exp\int \big\{\log J(a(\theta),y(\theta))
                         -y(\theta)\Re u(\theta)\big\}\,dm_0(\theta).
 \quad}
\end{equation}
In particular let $N=\max(1,A^{1/(1+k)})$, $A\ge A_0>0$.
If $|\eta\Im u|\le\pi/2-\epsilon_0$ and
\[
 \int |u|^2\,dm_0\le C_0/N,\qquad
 \int |\Re L|^2\,dm_0\le C_0 N ,
\]
then $\|T_{A,B}(u,v;L)\|\le C J_A$,
with $C$ independent of $B>0$, $v$ and $\Im L$.
\end{theorem}

\begin{proof}
We detail how to use the closed chain in the proof of boundedness
of the two-sided kernel. First smooth the interface by free lengths
$\tau>0$ on both sides, getting $K_\tau$. Form the magnetic ring
for $\operatorname{Tr}[(K_\tau^*K_\tau)^l]$ with radial lattice
mesh $h$ and the same Wick prescription as for the ordinary kernel.
On alternate interfaces the coefficients are conjugated, the
$V$ displacement is negated after conjugation, and the magnetic
term has the same sign. Apply trace H\"older in angular time.
At each frozen angle the real potential, on a non-adjoint interface,
is
\[
 a{:}\cosh(\eta(U+\Re u)){:}
   +a'{:}\cosh(\eta(V+\Re v)){:}
             -yU-(\Re M)V,\qquad
 a'=B\cos(\eta\Im v).
\]
On the adjoint interface reverse $V$. All coefficients in this
display are frozen. The potential at fixed mesh is bounded below,
so a scalar shift suffices in the magnetic trace estimate. The
auxiliary quadratic pin can be removed as in the closed chain
argument. The right side of trace H\"older is the geometric mean in
$\theta$ of these frozen real rings.

For precision, the same radial factorization and limiting trace
argument apply to these modified rings. At fixed coefficients the
two positive real exponential weights in each field are bounded below
by positive multiples of the unshifted ones. The additional linear
sources on the nonconstant modes have Gaussian exponential moments
of every fixed order, uniformly on the radial lattice as its mesh
decreases. Indeed the standardized marginal variances
$q_n=2a_n/(1+a_n^2)$, $a_n=\sqrt{1+(nh)^2/4}$, are at most one, and
the mode coefficients of a smooth source are square summable.
The constants have arbitrary exponential decay by the negative
moments of the two masses. In the Hermite expansion on the free
edges the marginal H\"older bound therefore still costs at most
$C_\epsilon e^{\epsilon j}$ in total degree $j$ on any fixed finite
set of frequencies, and $C^j$ on the remaining ones, exactly as
in the closed chain proof. The free factors
$e^{-2\tau\lambda_n j}$, $\lambda_n=2h^{-1}\operatorname{arsinh}(nh/2)$,
absorb these bounds by first taking a sufficiently small maximum
mesh. Marginal convergence follows from $L^2$ convergence of the
two Wick masses with smooth deterministic weights, bounded damping
and Gaussian moments of the sources. All bounds here are uniform in
the frozen angle for fixed data since the coefficients vary in a
compact set with strictly positive real damping. Thus the traces
converge, and the smoothed frozen kernels have trace norms bounded
uniformly in the angle for fixed $\tau$. This also justifies passage
in the angular geometric mean for the upper estimate, by applying
the upper Fatou bound to logarithms bounded above.

For $M=0$ translate the constants on a frozen interface so that
the new fields have constants $c_U+\Re u,c_V+\Re v$. These are
unitary translations separately on the two endpoints. What remains
is the scalar $e^{-y\Re u}$ and the static operator with coefficients
$a,a'$ and factor $e^{yc_U}$. The latter has norm at most $J(a,y)$.
Indeed retain the full factor on one interface in the ring of its
even powers and remove the nonnegative $V$ potential on every other
interface by the min--max principle in angular time. The linear tilt
is unchanged. The exceptional smoothed factor is trace class by the
preceding estimates, and all other factors have norm at most
$J(a,y)$ by Lemma~\ref{lem:aq-static}. Taking roots and removing
free smoothing proves the stated static bound. For the frozen
products in the original estimate one can now use
$\operatorname{Tr}[(K^*K)^l]\le\|K\|_2^2\|K\|^{2l-2}$, where the
subscript denotes Hilbert--Schmidt norm. Taking $2l$-th roots, then
$l\to\infty$ and $\tau\downarrow0$, gives
\eqref{eq:matrix-tilt}. If $M\ne0$ the frozen static kernels are
still locally bounded in operator norm by the exponential constant
weights in the two-sided boundedness theorem, since the two linear
tilts involve only $c_X,c_Y$ after freezing. This proves local
boundedness in all cases. On polynomial tests holomorphy follows
by the marginal estimates, and on the full space by these local
bounds and Cauchy's formula.

Here is the scalar estimate needed for the last assertion. For
$d_0\le d'\le1$, $d_0>0$, one has uniformly for all real $z$,
\begin{equation}\label{eq:matrix-J}
 \log\frac{J(d'A,z)}{J_A}
       \le C\big(N(1-d')+z^2/N\big).
\end{equation}
At $z=0$ this follows by log convexity in $A$ and the large-argument
Wronskian estimate at $A,d_0 A$. To see the quadratic term, use
Theorem~\ref{th:circle-ode} with the spectral point $p=-iz/\sqrt2$
and $\lambda$ a fixed multiple of $(d'A)^{1/(1+k)}$.
For $\mathcal H_\lambda=-\partial_s^2+
\lambda^2(e^{2\beta s}+e^{-2s/\beta})$, the Wronskian derivative is
\[
 \partial_w\log\mathcal X_{i\sqrt w}(\lambda)
     =\operatorname{Tr}(\mathcal H_\lambda+w)^{-1},\qquad w\ge0 .
\]
Indeed differentiate the decaying end solutions, integrate their
Wronskian identities from the corresponding ends, and divide by
their Wronskian. The two integrals give the diagonal Green function
integrated on the line, with zero end terms by the fixed normalizations
and differentiated end asymptotics. The trace is at most $C/N$.
For example impose Neumann cuts at every integer. On each unit
interval where the potential is bounded below by $\lambda^2 v_j$,
the trace of the comparison resolvent is at most
$\sum_{n\ge0}(\pi^2 n^2+\lambda^2 v_j)^{-1}\le
 C/(\lambda\sqrt{v_j})$ since $\lambda$ is bounded away from zero
and $v_j$ has a strictly positive lower bound. One can take the
$v_j$ to grow exponentially at both ends. The variational principle
then gives the trace estimate. Integration up to $w=z^2/2$ proves
\eqref{eq:matrix-J}. Now $1-\cos(\eta\Im u)\le \eta^2|\Im u|^2/2$.
Integrating \eqref{eq:matrix-J} and using Cauchy--Schwarz on
$\int y\Re u$ finishes the proof.
\end{proof}

\subsection{Normalization in the constant mode}
\label{sec:gauss-vacuum}

Here is the precise Fourier transform needed when only the sum
interaction is present.  Write $k=\beta^2$, $0<\beta<1$ and put
\[
 A=2a(w),\qquad \lambda=c_*e^w,\qquad
 H_A(v)=\E\exp\!\left[-\tfrac A2
       (e^{\beta v}M_++e^{-\beta v}M_-)\right].
\]
For a function of the constant mode define
$C_A f(c)=\int_{\R} H_A(c+y) f(y)\,dy$ and
$\mathcal P f(c)=f(-c)$.  Use the Fourier convention
$\widehat f(p)=\int e^{-ipc}f(c)\,dc$.

\begin{proposition}\label{prop:gauss-vacuum}
The Fourier multiplier of $C_A\mathcal P$ and its value at zero
are respectively
\begin{equation}\label{eq:gauss-multiplier}
 \widehat H_A(p)=2\pi\mathcal X_p(\lambda),
 \qquad J_A=2\pi\mathcal X_0(\lambda).
\end{equation}
The multiplier extends to all complex $p$.  For any $f$ with
$f,f''\in L^2(\R)$ in the distributional sense,
\begin{equation}\label{eq:gauss-strong}
 \lambda(I-J_A^{-1}C_A\mathcal P) f
       \longrightarrow 4\pi c_*\left(-\tfrac12 f''\right)
       \quad\text{in }L^2(\R)\qquad(\lambda\to\infty).
\end{equation}
\end{proposition}

\begin{proof}
The field with the constant removed in the sum variable
$U=(X+Y)/\sqrt2$ of Appendix~\ref{sec:weak-backlund}
has covariance $-\log|e^{i\theta}-e^{i\theta'}|$.
Multiplication by $\sqrt2$ gives the field of
Appendix~\ref{sec:circle-law}.  Hence the parameter
$\eta=\sqrt2\beta$ on $U$ gives $\beta$ on that field,
and $\eta c_U=\beta(c+y)$ at fixed endpoint constants $c,y$.
On the two oscillator vacua the remaining Gaussian pairing against
the constant one is just expectation.  The Jacobian from
$(c,y)$ to $(c_U,c_V)$ has absolute value one.  Thus $H_A(c+y)$
is precisely this matrix kernel.  Reflection in the input variable
turns it into convolution.

For any $N>0$, keeping the growing sign and using
\eqref{eq:circle-marg} gives $H_A(v)\le C_{A,N}e^{-N|v|}$.
Also $H_A$ is even by inversion of the circle field.
Substitution of $\beta v$ in its Fourier integral gives
$\widehat H_A(p)=\mathcal J(-p,A/2)$.
Corollary~\ref{cor:circle-edge} and evenness in $p$ give
\eqref{eq:gauss-multiplier}.  In particular
$\|C_A\|=J_A$ by positivity of $H_A$ and continuity of its
transform at zero.

With $d\rho_A(v)=H_A(v)\,dv/J_A$, Lemma~\ref{lem:circle-end}
implies, locally uniformly for $p\in\C$,
\[
 \log\widehat\rho_A(p)=-2\pi c_*p^2/\lambda+O(\lambda^{-2}).
\]
On each fixed disk the logarithm vanishing at zero exists for
large $\lambda$ by uniform convergence to one.  Cauchy's formula
gives $\int v^2\,d\rho_A=4\pi c_*/\lambda+O(\lambda^{-2})$.
For all real $p$,
\[
 0\le\lambda(1-\widehat\rho_A(p))
  =\lambda\int(1-\cos(pv))\,d\rho_A(v)\le C p^2
\]
for large $\lambda$.  Plancherel and dominated convergence now
give \eqref{eq:gauss-strong}.
\end{proof}

Setting $e^w=mR e^t$ gives
$A=2\pi\sqrt{u/\sin(\pi k)}\,e^{(1+k)t}$ for
$u=\mu_\beta(mR/(2\pi))^{2+2k}$.  Thus both the factor $2\pi$
and the coefficient of the free kinetic energy are fixed before
the difference interaction is introduced.  We next treat the full operator.

\subsection{Removing the small interaction and taking the weak limit}
\label{sec:circle-drop}

Here $k=\beta^2$, $\eta=\sqrt2\beta$, $N=A^{1/(1+k)}\ge1$ and
$0<B\le K/A$ with $K$ fixed. We use the shifted operators
$T_{A,B}(u,v;L)$ of Theorem~\ref{th:matrix-tilt}, with the factor
\[
 \exp\left(\int LU\,dm_0
                  -A\mathcal C_\eta(U+u)-B\mathcal C_\eta(V+v)\right)
\]
in the Gaussian pairing. The constants in $U,V$ are integrated
against $dc_U\,dc_V$. We write $J_A=\mathcal J(0,A/2)$ as in
Appendix~\ref{sec:aq-angle}. Take $0<k<1/4$, $|C|,|D|\le\beta$, $d=(C-D)/\sqrt2$ and $b=(C+D)/\sqrt2$.
Use $s>0$ for the insertion cutoff.

To specify notation, let $h_{s,\theta}$ have two-vector coefficients
$e^{-ns}(\cos n\theta,\sin n\theta)^t/\sqrt n$ on the nonconstant
modes. For any such source vector $h$ its associated deterministic
angular field is given by the same Fourier synthesis as for $U$,
with zero constant term. The notation $h$ for an angular field
means this synthesis, and $J$ rotates each two-vector by $\pi/2$.
Put $h=h_{s,0}$, $h_<=h_{s+1/N,0}$ and $h_>=h-h_<$. Here and in \eqref{eq:matrix-split} we use
\[
 u=d h_>+ib J h_>,\qquad v=b(h+h_<)-i d J h_>,\qquad
 \int LU\,dm_0=d c_U+(d h_<+ib J h_<)\cdot U_{\rm osc}.
\]
Let $\mathcal P$ invert the whole field. Use the scalar
\begin{equation}\label{eq:circle-drop-H}
 H(A,s)=\frac{\sqrt2}{J_A}\int_{\mathbb R}
      \mathbb E\exp\left(\int LU\,dm_0
                    -A\mathcal C_\eta(U+u)\right)dc_U .
\end{equation}

\begin{proposition}\label{prop:circle-drop}
For every fixed pair of Hilbert space vectors $f,g$,
\begin{equation}\label{eq:circle-drop}
 \frac{\langle f,T_{A,B}(u,v;L)g\rangle}{J_A}
       -H(A,s)\langle f,\mathcal P g\rangle
          \longrightarrow 0\qquad(A\to\infty)
\end{equation}
uniformly in $s>0$ and $0<B\le K/A$. For finite sums of products of
smooth compactly supported zero-mode functions and finite oscillator
Fourier phases, the error is $O_{f,g}(BN^k+N^{-1/2})$.
The same statements hold with the complex conjugate covariance
and all deterministic imaginary shifts and sources conjugated.
\end{proposition}

\begin{proof}
We first record the instances of \eqref{eq:matrix-tilt} used here.
In addition to $u,v,L$ above we can add
\begin{equation}\label{eq:circle-drop-extra}
 i\epsilon\eta J q_> \text{ to }u,\qquad
 \epsilon\eta(q+q_<) \text{ to }v,\qquad
 i\epsilon\eta (Jq_<)\cdot U_{\rm osc}
                     \text{ to }\int LU\,dm_0,
\end{equation}
where $q=h_{r,\theta}$, $q_<=h_{r+1/N,\theta}$, $q_>=q-q_<$,
$r>0$ and $\epsilon=\pm1$. The operator norm is still $O(J_A)$
independently of all cutoffs and the marked angle. We may also add
to $L$ any trigonometric polynomial of fixed degree, real part
bounded by $O(\sqrt N)$, with a constant in the estimate allowed
to depend on the degree and the implied bound. To check the
estimates, the absolute real part of $L$ is initially
$|d|$ times the Poisson kernel at width $s+1/N$, with supremum
$O(N)$ and squared integral $O(N)$. The additional source in
\eqref{eq:circle-drop-extra} has zero real part. The synthesized
sine differences $Jh_>,Jq_>$ are bounded by $\pi/2$ with squared
integrals $O(1/N)$. Indeed the smoothed sine sum
$\sum e^{-rn}\sin(nt)/n$ is monotone in $r$ for fixed $t$ and
lies between zero and its unsmoothed value. Parseval and
$1-e^{-n/N}\le\min(1,n/N)$ give the integral bound.
The cosine difference $h_>$ has absolute integral $O(1/N)$.
It equals $\frac12\int_s^{s+1/N}(P_v-1)\,dv$, with $P_v$ the
Poisson kernel. Thus the real part of each shifted $U$ exponential
dominates its unshifted value times
\[
  e^{-\eta |\Re u|}\cos(\eta\Im u),
\]
where $u$ includes any extra shift. The integral of the negative
logarithm of this factor is $O(1/N)$. The phases have absolute
value at most $\eta(|b|+\eta)\pi/2\le 4k\pi/2$ for $U$ and
$\eta |d|\pi/2\le 2k\pi/2$ for $V$. The extra $V$ displacement
is real, so the $V$ damping remains nonnegative. Also
$\int |u|^2dm_0=O(1/N)$ including the extra shift, by the same
Parseval estimate as for $Jh_>$. Thus the last assertion of
Theorem~\ref{th:matrix-tilt} applies directly.

\smallskip\noindent\textbf{Dropping the $V$ interaction.}
Use the stated dense set of probes and differentiate the matrix
element with respect to $B$ at $B'>0$. Each term inserts
$-\frac12 e^{\epsilon\eta v(\theta)}
{:}e^{\epsilon\eta V(\theta)}{:}$ integrated in $\theta$.
First smooth the inserted random field at width $r>0$, keeping
$e^{\epsilon\eta v(\theta)}$ unchanged. The corresponding zero-mode
factor $e^{\epsilon\eta c_V}=e^{\epsilon\beta(c_X-c_Y)}$ is absorbed
in the two compactly supported test functions, at a fixed norm cost.

Complete the square in the nonconstant modes. The inserted real
source $a=(0,\epsilon\eta q)$ is replaced by the source
$l=(i\epsilon\eta J q_<,0)$. For the covariance
$\Sigma=\left(\begin{smallmatrix}I&iJ\\-iJ&I\end{smallmatrix}\right)$,
the field shift is
\[
 \Sigma(a-l)=(i\epsilon\eta J q_>,\,\epsilon\eta(q+q_<)),
\]
as in \eqref{eq:circle-drop-extra}. Including the Wick subtraction,
the scalar factor is
\[
 \exp\left(\frac{a^t\Sigma a-l^t\Sigma l-\eta^2\|q\|^2}{2}\right)
    =\exp\left(\frac{\eta^2}2\|q_<\|^2\right)\le C N^k.
\]
Translation of the original $U$ source costs at most a constant,
since
\[
 \left|(d h_<+ibJh_<)\cdot Jq_>\right|
 \le (|d|+|b|)\sum_{n\ge1}e^{-n/N}(1-e^{-n/N})/n=O(1).
\]
Translation of the exterior oscillator phases also costs only a
constant, as each fixed Fourier coefficient of the shifts is bounded.

For precision, completion of the square with a complex residual
source is the Gaussian identity
$\mathbb E[e^{a^t Z}F(Z)]
=e^{(a^t\Sigma a-l^t\Sigma l)/2}
\mathbb E[e^{l^t Z}F(Z+\Sigma(a-l))]$. Apply it first on finitely
many modes with the complex density of the pairing, translating
by the indicated vector along the straight segment. For fixed
$s,r,N$ the deterministic Fourier shifts converge uniformly, so
the damping margins above persist for all large truncations,
also along that segment. Gaussian decay times at most linear
exponentials justifies the translations. The marginal chaos
convergence, Gaussian exponential moments of the linear sources
and the contraction of the pairing then allow removing the
cutoffs in the two separate marginal factors. This works for
the specified probes since their oscillator phases separate in
$U,V$ and their two constant modes range over compact sets.

By the operator bound the absolute derivative, with the random
insertion smoothed, is therefore at most
\[
 C_{f,g} J_A N^k
       \sum_{\epsilon=\pm1}\int e^{\epsilon\eta\Re v(\theta)}\,dm_0(\theta)
       \le C'_{f,g} J_A N^k .
\]
Indeed $|\Re v(\theta)|\le 2|b|\log^+(1/|2\sin(\theta/2)|)+O(1)$
uniformly, and $2\eta|b|\le4k<1$.
The integrated insertion converges in marginal $L^2$ as $r\downarrow0$
at each fixed $s,N$ since $\eta^2<1$. The derivative itself is
justified directly in that space by boundedness of the shifted
damping exponentials and the same second moment. The estimate
is uniform in $B'>0$. By continuity down to $B'=0$ on these
probes and integration in $B'$, removing this potential thus
costs at most $C_{f,g}BN^kJ_A$.

\smallskip\noindent\textbf{A bound on tilted Fourier transforms.}
For a fixed finite complex oscillator vector $p$ and $\xi\in\R$ put
\[
 Z(p,\xi)=\int_{\mathbb R}\mathbb E\exp\left(
   \int LU\,dm_0+p\cdot U_{\rm osc}+i\xi c_U
                  -A\mathcal C_\eta(U+u)\right)dc_U .
\]
Then, uniformly in real $\xi$,
\[
 |Z(p,\xi)|\le C_p J_A,\qquad
 |Z(p,\xi)-Z(0,0)|\le C_p(1+|\xi|)J_A N^{-1/2}.
\]
Indeed the angular vacuum kernel of the operator with the same
additional sources at $B=0$ depends only on
$c_U=(c_X+c_Y)/\sqrt2$. Its integral in $c_U$ times $\sqrt2$ is
bounded in absolute value by the operator norm, by testing on
normalized indicators of $[-M,M]$ and sending $M\to\infty$.
The kernel is integrable for each fixed $s,N$ by the strict
positive angular damping, Gaussian exponential moments and
negative moments of either circle mass. This operator norm bound
at $B=0$ follows by taking $B\downarrow0$ in the bounds above on
compact zero-mode probes. The same reasoning applies after adding
$zp$ to $p$ or $z c_U$ to the exponent, for $|z|\le\sqrt N$.
The integral depends holomorphically on $z$, again by the negative
moments, and the uniform bound costs only a larger $C_p$.
Cauchy's derivative estimate along the segments from $0$ to $p$
and $0$ to $i\xi$ proves the second assertion. In particular
$|H(A,s)|$ is uniformly bounded.

\smallskip\noindent\textbf{The limit on finite probes.}
Take $f=f_0(c_X)e^{iP\cdot X_{\rm osc}}$ and
$g=g_0(c_Y)e^{iQ\cdot Y_{\rm osc}}$ in the dense set.
At $B=0$, contraction in the nonconstant $V$ variables is
equivalent to setting $V_{\rm osc}=\sqrt2\,\zeta-iJU_{\rm osc}$
inside these phases, with $\zeta$ an independent standard real
Gaussian. This follows on finite modes by Gaussian integration
and extends to the remaining $U$ factor by the marginal pairing
bound. The resulting factor is
$e^{-\|P+Q\|^2/2}e^{p\cdot U_{\rm osc}}$ for the fixed finite
complex vector determined by
\[
 p^t=\frac{-i}{\sqrt2}
        \left(P^t(I-iJ)-Q^t(I+iJ)\right).
\]
The integration in $c_V$ produces the compactly supported smooth
function
\[
 G(c_U)=\int_{\mathbb R}
   \overline{f_0((c_U+c_V)/\sqrt2)}\,
            g_0((c_U-c_V)/\sqrt2)\,dc_V.
\]
Fourier invert $G$ and use the estimates on $Z(p,\xi)$.
Replacing $Z(p,\xi)$ by $Z(0,0)$ costs $O_{f,g}(J_A N^{-1/2})$
because $\int(1+|\xi|)|\widehat G(\xi)|\,d\xi<\infty$.
The remaining expression is
\[
 e^{-\|P+Q\|^2/2}G(0)Z(0,0)
     =J_A H(A,s)\langle f,\mathcal P g\rangle.
\]
Combining the two error estimates proves the quantitative assertion.
The uniform norm bound and boundedness of $H(A,s)$ extend the
limit by density, since $BN^k\le K/N$. Conjugation proves the
last statement.
\end{proof}

\subsection{The uniform real estimate}

For reference the probability on the sum field is
\[
 d\nu_A=(\sqrt2/J_A)e^{-A\mathcal C_\eta(U)}\,dc_U\,d\mathbb P(U),
\]
where $\mathbb P$ denotes the nonconstant oscillator law.

\begin{theorem}\label{th:aq-real}
For $0<k<1/4$ let $\widehat q_R$ denote the unnormalized GGV eigenvalue
of Appendix~\ref{sec:aq-angle}. Put $x=mR e^{|t|}$ with
$u=\mu_\beta (mR/(2\pi))^{2+2k}>0$.
Uniformly for $0<u\le u_*$, including the limit of small
circumference, one has
\begin{equation}\label{eq:aq-uniform}
 1-O_{u_*}(x^{-1})\le
 \frac{\widehat q_R(t)}{2\pi\mathcal X_0(c_* x)}
 \le 1 \qquad (x\to\infty).
\end{equation}
\end{theorem}

\begin{proof}
Inverting $Y$ interchanges the two interactions and conjugates the
pairing. Since the ground state is real and even, we can take $t\ge0$.
Write
\[
 \lambda=c_*x,\qquad
 A=2\Gamma(1-k)\beta^{k-1}(\lambda/2)^{1+k},\quad
 s=A^{1/(1+k)},\qquad B=\frac{4\pi^2u}{A\sin(\pi k)} .
\]
Thus $s$ is a fixed positive multiple of $\lambda$ and
$B s^k=O_{u_*}(s^{-1})$. In the estimates below take $s\ge1$.

In the estimates of Proposition~\ref{prop:circle-drop}
take $C=D=0$, so $H(A,s_{\rm cut})=1$ for every cutoff.
Take a fixed smooth compactly supported real even function $f(c)$
of norm one, times the oscillator vacuum. The estimate for
dropping the $V$ interaction, before taking any Fourier limit,
gives
\[
 \big|\langle f,Q_{A,B}f\rangle-\langle f,C_A f\rangle\big|
       \le C_f B s^k J_A.
\]
Here $s$ is the concentration scale called $N$ in that proof.
By Proposition~\ref{prop:gauss-vacuum} and evenness,
$\langle f,C_A f\rangle/J_A=1+O(\lambda^{-1})$.
Theorem~\ref{th:qnorm} gives the lower bound for $\widehat q_R$ from
this test, while Theorem~\ref{prop:qbounded} gives
$\widehat q_R\le J_A$. Equation~\eqref{eq:gauss-multiplier} finishes the proof.
\end{proof}

\section{Translation of the endpoint vectors}
\label{sec:insertions}
We use the displaced operators and the concentration estimate of
Appendix~\ref{sec:aq-real}, with $J_A=\mathcal J(0,A/2)$,
$[f,Tg]=\langle\bar f,Tg\rangle$ and the normalized GGV vector
$\psi$ at a fixed positive coupling.
\subsection{Complex displacements of the GGV endpoints}

For $s>0$, let $h_{s,\theta}$ have coefficient vectors
$e^{-ns}(\cos n\theta,\sin n\theta)^t/\sqrt n$, $n\ge1$.
We identify any deterministic displacement with its zero-mean
angular synthesis in the same coordinates as the random field.
Thus, with $h_s=h_{s,0}$,
\[
 h_s(v)=-\log|1-e^{-s+iv}|,\qquad
 Jh_s(v)=\sum_{n\ge1}\frac{e^{-ns}\sin(nv)}n .
\]
The second function has absolute value at most $\pi/2$ and is
monotone in $s$ for each fixed $v$. Both definitions have the
natural boundary values at $s=0$ off the singular angle.
Write $P_t$ for harmonic extension by multiplication of the
nonconstant mode $n$ by $e^{-nt}$.

For real smooth mean-zero displacements $g$ put $\psi_g(X)=\psi(X+g)$.
We need its analytic continuation to certain complex displacements
and a limit with logarithmic singularities. The following construction
does not presume pointwise analyticity of an infinite-dimensional
eigenfunction. In the estimates, weights $e^{D_0|c|}$ for any fixed
$D_0>0$ are allowed in each $L^2$ norm.

\begin{lemma}\label{lem:matrix-shiftstate}
The map $g\mapsto\psi_g$ continues holomorphically on each
finite-dimensional complex affine family of smooth mean-zero
displacements in the region
$\gamma\|\Im g\|_\infty<\pi/2$. Suppose $\Re g$ is a sum of at most
a fixed number of real multiples of $h_{s,\theta}$,
with sum of absolute coefficients at most $4\beta$.
Suppose $\Im g$ is a sum of translates of $Jh_s$ with bounded
coefficients and number of terms, satisfying the same strict phase
bound. Then the continued vectors are bounded in weighted $L^2$
uniformly in the angles and widths. The formula has weighted $L^2$
limits when the widths decrease to zero or when terms with
opposite coefficients at the same angle coalesce, provided the phase
bound holds throughout.
\end{lemma}

\begin{proof}
Fix a positive unit-radius time $T$ and choose a smooth real
$0\le\chi\le1$, equal to one near zero and zero near $T$.
On a free path $X_t$ started at $X$ let
\[
 b_t=\chi(t)P_tg,\qquad
 d_n(t)=\frac{\chi'(t)e^{-nt}g_n}{\sqrt{2n}},\qquad
 Z_g=\exp\left(-\sum_n\int_0^T d_n\cdot dW_n
                     -\frac12\sum_n\int_0^T d_n\cdot d_n\,dt\right),
\]
where $dW_n$ are the independent Brownian differentials driving
$dX_n=-n X_n\,dt+\sqrt{2n}\,dW_n$. All products of deterministic
vectors here are bilinear. The cutoff away from $t=0$ in the drift
makes all fixed moments of $|Z_g|$ uniformly bounded. Let
$M_\gamma^\pm$ be the unshifted spacetime masses including the starting
constant, and let $u_{\rm G}$ denote the unit-radius coupling.
With $E$ the ground energy, use the expression
\begin{equation}\label{eq:matrix-complexpsi}
 \psi_g(X)=e^{TE}\mathbb E_X\left[
 Z_g\,\psi(X_T)
  \exp\left\{-u_{\rm G}\sum_{\sigma=\pm1}
       \int e^{\sigma\gamma b_t(\theta)}M_\gamma^\sigma(dt\,d\theta)
       \right\}\right].
\end{equation}
For smooth real $g$ the path $X_t+b_t$ starts at $X+g$ and has
additional drift $\chi' P_tg$. Cameron--Martin with the factor $Z_g$
removes that drift, leaving the genuine ground-state equation.
No shift of the terminal state occurs. For complex $g$ the
exponential has modulus at most one by harmonic extension of the
phase bound. Conditional Jensen and H\"older, using the Gaussian
moments of the constant-mode increments and the GGV weighted $L^p$
bounds on $\psi$ for every finite $p\ge2$, give the weighted $L^2$
bound. For example $e^{D_0|c|}\le
e^{D_0|c_T|}e^{D_0|c_T-c|}$, and an extra $e^{|c|}$ can be absorbed
the same way when applying H\"older under the finite base measure
$e^{-|c|}dc$ times the free path probability. The same domination
proves holomorphy by testing against vectors and using Morera's
theorem. In particular a further smooth real displacement of the
argument of $\psi_g$ adds to $g$ in this formula. This holds first
for smooth real $g$ and then by analytic continuation, tested against
bounded compact constant-mode probes after Cameron--Martin translation.

For the limiting assertion, the deterministic weights in
\eqref{eq:matrix-complexpsi} converge in $L^1(dt\,d\theta)$.
Indeed each absolute value is bounded by a fixed sum of translates
of $C(1+|t+i\theta|^{-4\beta\gamma})$, using the periodic angle
distance and the weighted arithmetic-geometric mean inequality.
Here $4\beta\gamma=8\beta^2<2$. The base first moment of the
spacetime mass for fixed starting constant is bounded by
$C e^{\gamma|c|}dt\,d\theta$ after averaging the initial free
angular field. Thus the dampings converge in probability and their
moduli are at most one. The drifts converge in their Gaussian norm.
The preceding weighted estimates give convergence in $L^2$.
For a real limiting logarithmic displacement this agrees with
the shifted GGV ground state. One way to see the identification
in the norm is to apply the real formula first at positive width.
Integration against the free angular Gaussian with the corresponding
regularized vertex then gives the squared norm after the real
Cameron--Martin shift. Passing to the singular displacement gives the
GGV insertion in the range needed here, namely displacement
$\alpha h_0$ with $|\alpha|\le 2\beta<1$. In detail, integrate the
one-point function over an interior subslab under the stationary GGV
law. The free spacetime masses obtained by angular Poisson smoothing
with subtraction of the angular variance have the same $L^2$ limit as
the usual ones. For two smoothing widths the nonconstant covariance
is $-\log|1-e^{-|t-t'|-s-s'+i(\theta-\theta')}|$. It is bounded
above locally by the logarithmic singularity plus a fixed constant,
also for the mixed covariance with circle averaging by averaging the
same upper bound on a circle. The constant-mode covariance is smooth
near an interior insertion up to a bounded continuous term.
The second-moment formula and $|\alpha|<1$ give the common limit.
The free $L^2$ convergence persists in $L^1$ with the two ground
endpoints and the interaction by the weighted endpoint bounds above.
Translation invariance and the GGV spacetime insertion formula give
the asserted equality of norms.
\end{proof}

We record a quantitative version used below. For $|C|\le\beta$,
$D=\pm\beta$ and $N\ge1$ define
\begin{align}
 g_X(s)&=C h_s+D h_{s+1/N}+iD J(h_s-h_{s+1/N}),\nonumber\\
 g_Y(s)&=-D h_s-C h_{s+1/N}+iC J(h_s-h_{s+1/N}).
 \label{eq:matrix-endg}
\end{align}
For $0\le s'\le s\le1$ either vector satisfies
\begin{equation}\label{eq:matrix-state-rate}
 \|e^{D_0|c|}(\psi_{g(s)}-\psi_{g(s')})\|_2\le C_{D_0}s^{1/8},
\end{equation}
uniformly in $N$. Indeed differentiating the logarithm and argument
of $1-e^{-t+iv}$ and integrating in the width bounds each change
after harmonic extension by
$C\log(1+s/|t+iv|)\le C s^{1/2}|t+iv|^{-1/2}$ near the origin.
The difference of the deterministic exponential weights is therefore
bounded by
$C s^{1/2}(1+|t+iv|^{-2\beta\gamma-1/2})$,
integrable since $2\beta\gamma<1$. The drifts differ by $O(s)$
in their Gaussian norm. For two exponents $z,z'$ with nonnegative
real part one has $|e^{-z}-e^{-z'}|^4\le8|z-z'|$.
Apply conditional Jensen to the squared difference, then
Cauchy--Schwarz to the two endpoint and density factors and the
squared damping difference, with the finite base weight $e^{-|c|}$.
The mass first moment is integrable with this weight since
$\gamma<1$. Taking a square root gives \eqref{eq:matrix-state-rate}.

\subsection{Splitting the vertex at the concentration scale}

Let $V_C^s(X)=\exp(C X_s(0)-C^2\|h_s\|^2/2)$, with $X_s$ the
Poisson smoothing, including its constant. Put
\[
 F_s(C,D;A,B)=[V_C^s\psi,Q_{A,B}V_{-D}^s\psi],\qquad
 d=(C-D)/\sqrt2,\quad b=(C+D)/\sqrt2.
\]
Take $A\ge A_0>0$, $N=\max(1,A^{1/(1+k)})$ and the soft
decomposition
$h=h_s$, $h_<=h_{s+1/N}$, $h_>=h-h_<$.
The deterministic data used below are
\begin{equation}\label{eq:matrix-split}
 \begin{gathered}
 u=d h_>+ib J h_>,\qquad
 v=b(h+h_<)-id J h_>,\\
 \int LU\,dm_0=d c_U+\ell\cdot U_{\rm osc},
 \qquad \ell=d h_<+ib J h_< .
 \end{gathered}
\end{equation}
For real $|C|\le\beta$, $D=\pm\beta$,
$|\eta\Im u|,|\eta\Im v|\le2\beta^2\pi/2$, and Parseval gives
\[
 \|u\|_{L^2(dm_0)}^2=O(1/N),\qquad
 \|L\|_{L^2(dm_0)}^2=O(N).
\]
For the first estimate sum $n^{-2}\min(1,n/N)^2$, and for the
second sum $e^{-2n/N}$. Thus \eqref{eq:matrix-tilt} bounds the
operator by $C_*J_A$, uniformly in $s>0$. The same bounds apply to
convex combinations of the data at different widths.

\begin{proposition}\label{prop:matrix-translate}
With
\[
 f_s(X)=e^{(C+D)c_X/2}\psi_{g_X(s)}(X),\qquad
 l_s(Y)=e^{-(C+D)c_Y/2}\psi_{g_Y(s)}(Y)
\]
and \eqref{eq:matrix-endg}, one has the exact identity
\begin{equation}\label{eq:matrix-shift}
 F_s(C,D;A,B)=e^{CD\|h_<\|^2}
          [f_s,T_{A,B}(u,v;L)l_s].
\end{equation}
In particular $|F_s|\le C_*J_A e^{CD\|h_<\|^2}$.
\end{proposition}

\begin{proof}
The zero-mode vertex factors are $e^{dc_U+bc_V}$.
Absorb the $c_V$ factor in the endpoint states and keep $dc_U$
in the source. On nonzero modes the original source is
$a=(d h,b h)$ in the variables $(U,V)$. Replace it by
$l=(\ell,0)$ and complete the square with
$\Sigma=\left(\begin{smallmatrix} I&iJ\\-iJ&I\end{smallmatrix}\right)$.
The required displacement is $\Sigma(a-l)=(u,v)$. The shifts on
$X,Y$ are $(u+v)/\sqrt2,(u-v)/\sqrt2$, exactly
\eqref{eq:matrix-endg}. The scalar exponent, including the original
Wick subtractions, is
\[
 \frac12\left(a^t\Sigma a-l^t\Sigma l-(C^2+D^2)\|h\|^2\right)
    =CD\|h_<\|^2 .
\]
All transposes in this calculation are bilinear.

Here are details for the square completion with these endpoints.
For any real smooth displacement $w$ on $(U,V)_{\rm osc}$ the
complex Gaussian change of variables replaces an initial source
$a$ by $a-\Sigma^{-1}w$, translates the two interface potentials
and endpoints by $w$, and contributes the factor
$\exp(a^tw-w^t\Sigma^{-1}w/2)$. For $w$ of finite mode support
this follows from the ordinary real change of variables in the
finite complex density, first for finite oscillator Fourier phases
with compactly supported constant-mode coefficients. The functions
of the remaining modes separate into the two marginal factors,
so the identity passes by their $L^2$ convergence and the pairing
contraction. For real smooth $w$ use Fourier approximation of the
deterministic shifts. The local operator bounds in
Theorem~\ref{th:matrix-tilt} give the identity with general endpoints
having all finite weighted $L^p$ bounds, by approximating them in
weighted $L^4$. Indeed a real smooth translation is bounded from
$L^4$ to $L^2$ by the Gaussian density of the translation, and
the compact constant-mode functions times Fourier phases are dense.
Equivalently the initial linear source can be placed on either
endpoint when it separates there, by the same approximation and
Gaussian exponential moments.

Now take $w=\Re\Sigma(a-l)+z\Im\Sigma(a-l)$. The two sides are
holomorphic in $z$ near the segment from $0$ to $i$ by
Theorem~\ref{th:matrix-tilt} and Lemma~\ref{lem:matrix-shiftstate}.
The phase margins hold along the segment for both interface and
endpoint displacements. Equality near zero for real $z$ therefore
gives equality at $z=i$. This argument also applies with already
shifted endpoints $\psi_g$ and displaced interface potentials,
provided the full segments satisfy the same margins. The norm
bounds now give the last assertion.
\end{proof}

\section{A criterion giving the massive TBA}
\label{sec:bridge-analytic}

Here the spectral variable is rapidity $t$. The argument in this
section is a scalar analytic result. We state every input explicitly.
Use mass units $m=1$, so $R$ can equivalently denote $mR_{\rm phys}$,
and write
\[
 \delta=\pi/2,\qquad 0<\phi<\pi/3,\qquad
 P=\pi-\phi,\qquad \sigma=\delta-\phi,\qquad
 h_R(t)=\frac{R\cosh t}{2\sin\phi}.
\]
For the application $\phi=\pi k/(1+k)$, and we use the normalization
$q_R(t)=\langle\psi,Q_{A,B}\psi\rangle/(2\pi)$, where
$A=A_*e^{(1+k)t}$, $B=A_*e^{-(1+k)t}$.

\begin{proposition}[From a periodic transfer function to the Wronskian]
\label{prop:bridge-pl}
Fix $R>0$. Suppose the following conditions hold.
\begin{enumerate}
\item $q=q_R$ is entire, real and strictly positive on $\R$, and
$T=T_R$ is entire and $iP$-periodic, with
\begin{equation}\label{eq:bridge-baxter}
 q(t+i\phi)+q(t-i\phi)=T(t)q(t).
\end{equation}
Both functions are bounded in every fixed horizontal strip by
$C\exp(C e^{|\Re t|})$.
\item $e^{h_R(x)}q(x)\to1$ as $x\to\pm\infty$ on the real line.
\item For some $y_0\in[\phi,\delta]$ and every real $x$,
\begin{equation}\label{eq:bridge-sector}
 |q(x+i y_0)|\le C_R\exp(-h_R(x)\cos y_0).
\end{equation}
\end{enumerate}
Then
\begin{equation}\label{eq:bridge-w}
 q(t+i\delta)q(t-i\delta)-q(t+i\sigma)q(t-i\sigma)=1
 \qquad(t\in\C).
\end{equation}
Moreover $e^{h_R(t)}q(t)\to1$ at both horizontal ends, uniformly for
$|\Im t|\le\delta$.
\end{proposition}

\begin{proof}
In a strip of width $d<\pi$ the growth bound in part 1 allows the
ordinary Phragm\'en--Lindel\"of principle with bounded horizontal
boundary values. For example, damp by
$\exp[-\epsilon\cosh(\nu(t-iy_c))]$ with $y_c$ the central height
and $1<\nu<\pi/d$, apply the rectangle maximum principle and let
$\epsilon\downarrow0$. The same argument works for half-strips
with a bounded vertical side.

Put $H(t)=e^{h_R(t)}q(t)$. By parts 2 and 3, the strip argument
and conjugation, $H$ is bounded on $|\Im t|\le\phi$.
Since $H(x)$ is bounded away from zero, \eqref{eq:bridge-baxter}
gives
\[
 |T(x)|\le C\exp\{h_R(x)(1-\cos\phi)\}.
\]
On the upper edge $x+iP$ the very same estimate holds. The harmonic
function
\[
 \Re\big(h_R(x+iy)-h_R(x+i(y+\phi))\big)
 =2h_R(x)\sin(\phi/2)\cos(y-P/2)
\]
has these two identical boundary exponents. Applying the strip argument
to $T(t)\exp(h_R(t+i\phi)-h_R(t))$ gives
\begin{equation}\label{eq:bridge-T}
 |T(x+iy)|\le C
    \exp\{h_R(x)(\cos y-\cos(y+\phi))\},\qquad 0\le y\le P .
\end{equation}
Using \eqref{eq:bridge-baxter} now yields
\[
 |H(t+i\phi)|\le C|H(t)|+
       e^{-2h_R(x)\sin y\sin\phi}|H(t-i\phi)|,
       \qquad t=x+iy,\quad 0\le y\le P .
\]
Induction in strips and conjugation bound $H$ on $|\Im t|\le\pi$.
Translating by a sequence of real numbers tending to either infinity
and using normal families, every subsequential limit of $H$ on
$|\Im t|<\pi$ is one, by its real values. This gives the asserted
uniform convergence, also on any smaller closed strip.

Write $W(t)$ for the left side of \eqref{eq:bridge-w}. Using $\delta+\sigma=P$ and \eqref{eq:bridge-baxter} gives
\[
 W(t)-W(t-i\phi)
   =q(t+i\sigma)q(t-i\delta)
       \big(T(t+i\sigma)-T(t-i\delta)\big)=0 .
\]
On $|\Im t|\le\phi/2$, the first product in $W$ is bounded since
$h_R(t+i\delta)+h_R(t-i\delta)=0$. The second is
$O(\exp(-R\cosh(\Re t)\cos(\Im t)))$ since
$h_R(t+i\sigma)+h_R(t-i\sigma)=R\cosh t$.
Thus $W$ is bounded and entire. Its real limit at infinity is one.
\end{proof}

\begin{remark}
The bound \eqref{eq:bridge-sector} at $y_0=\delta$ only asks for
boundedness. In particular, an estimate
$|q(t)|\le C_R\exp(-c_R\Re\cosh t)$ on $|\Im t|<\delta$
with \emph{any} $c_R\ge0$ suffices by continuity. This observation
allows a lattice majorant to have a different mass scale.
The coefficient in the final TBA is fixed by the real asymptotic.
\end{remark}

\begin{lemma}[A zero count starting at large circumference]
\label{lem:largezero}
Under Proposition~\ref{prop:bridge-pl}, $q_R$ has no zeros
in $|\Im t|\le\delta$ once $R\ge R_*(\phi)$. The proof uses
only the hypotheses at this one $R$. If positivity on the real
line is dropped, the same argument excludes all nonreal strip
zeros provided the Wronskian, Baxter relation, reality and
$|e^{h_R}q|\to1$ at both ends have already been obtained.
\end{lemma}

\begin{proof}
Put $H=e^{h_R}q$ and $a_R=-\log(1-e^{-R})$. At either
boundary the Wronskian gives
\[
 |H(x+i\delta)|^2=1+e^{-R\cosh x}|H(x+i\sigma)|^2 .
\]
By the end limits and the maximum principle on rectangles,
$M=\sup_{|\Im t|\le\delta}|H(t)|^2$ is finite and
$M\le1+e^{-R}M$. Thus $M\le e^{a_R}$. No zero is on the boundary
and there are finitely many zeros in the strip. Write
\[
 B(t)=\prod_{q(w)=0,\ |\Im w|<\delta}\tanh\frac{t-w}{2},
 \qquad F=\log|H/B|.
\]
Zeros are counted with multiplicity. Conjugation makes this product
equal to $\prod_w \sinh((t-w)/2)/\cosh((t-\bar w)/2)$, with
each factor of unit boundary modulus. The real harmonic function
$F$ extends across the zeros. On both edges it takes values in
$[0,a_R/2]$ and at both ends it tends to zero. These bounds
hold throughout by the maximum principle. Also $F(\bar t)=F(t)$.

Suppose $z=x+iy$ is a highest nonreal zero, with $y>0$.
If $y\ge\sigma$, the Wronskian at $z-i\delta$ gives
$q(z-i\phi)q(z-iP)=-1$. Both arguments are in the closed strip,
so the bound on $M$ implies
\begin{equation}\label{eq:realhigh}
 1\le \exp(-R\cosh x\sin y+a_R).
\end{equation}
This fails for $R\sin\sigma>a_R$.

For $0<y<\sigma$, $q(z+i\phi)$ is nonzero by maximality, and
$q(z-i\phi)$ is its negative by the Baxter equation. Yet each
factor of $B$ has at least as large a modulus at the upper
argument as at the lower, since
\[
 \left|\tanh\frac{u+iv}{2}\right|^2
 =\frac{\cosh u-\cos v}{\cosh u+\cos v},\qquad
 \cos(v+\phi)-\cos(v-\phi)=-2\sin v\sin\phi\le0
\]
for $v=y-\Im w\in[0,\pi]$. In the logarithm of the modulus
ratio the driving term contributes $R\cosh x\sin y$.
For $0\le y\le\sigma/2$, reflection and the interior gradient
estimate for bounded harmonic functions give
$|F(z+i\phi)-F(z-i\phi)|\le C_\phi a_R y$. For
$y\ge\sigma/2$ the trivial bound $a_R/2$ suffices.
Thus for large $R$ the upper modulus is strictly larger, a
contradiction. Finally positivity on the real axis excludes
the remaining possible zeros in the vacuum case.
\end{proof}

\begin{theorem}[Recovery of the massive integral equation]
\label{th:bridge-energy}
Suppose Proposition~\ref{prop:bridge-pl} applies and $q_R$ is
zero-free in $|\Im t|\le\delta$. Then on the real line
\begin{align}
 \log q_R(t)&=-h_R(t)+\int_\R K(t-s)L(s)\,ds,
      &K(s)&=\frac{1}{2\pi\cosh s},\label{eq:bridge-log}\\
 L(t)&=\log(1+e^{-\epsilon(t)}),
 &\epsilon(t)&=R\cosh t-(S*L)(t),\label{eq:bridge-tba}\\
 S(t)&=K(t+i\sigma)+K(t-i\sigma)
      =\frac{\sin\phi\cosh t}{\pi(\sinh^2t+\sin^2\phi)} .
 \notag
\end{align}
If in addition one has the real asymptotic
\begin{equation}\label{eq:bridge-first}
 \log q_R(x)=-\frac{R e^x}{4\sin\phi}
        +\frac{4\pi}{R}\left(\frac1{12}-\lambda\right)e^{-x}
        +o(e^{-x}),\qquad x\to+\infty,
\end{equation}
then
\begin{equation}\label{eq:bridge-result}
 \boxed{\quad\frac{2\pi}{R}\left(\lambda-\frac1{12}\right)
     =\frac{R}{8\sin\phi}
            -\frac1{2\pi}\int_\R \cosh s\,L(s)\,ds .\quad}
\end{equation}
\end{theorem}
\begin{proof}
Define $e^{-\epsilon(t)}=q_R(t+i\sigma)q_R(t-i\sigma)$
for real $t$. This is strictly positive and $O(e^{-R\cosh t})$.
There is an analytic logarithm of $H_R$ in the open strip, real on
the real axis and continuous up to both edges. By the uniform end
limits it is bounded and tends to zero at both ends. Its real part
at heights $\pm\delta$ is $L(t)/2$ by \eqref{eq:bridge-w}.
The bounded Dirichlet solution evaluated at the center is $K*L$.
For instance the harmonic extension of equal boundary data has
midline Fourier multiplier $1/\cosh(\pi\xi/2)$. This proves
\eqref{eq:bridge-log} and analytic continuation gives it everywhere
in the open strip. Add the two shifts by $\pm i\sigma$ to obtain
\eqref{eq:bridge-tba}. The map
$L\mapsto\log(1+\exp(-R\cosh+S*L))$ is strictly contractive on
each fixed bounded nonnegative ball in the sup norm, since
$\int S=1$ and the logistic derivative is bounded strictly below one
on any interval bounded above. A sufficiently large ball is
invariant, for instance with radius $-\log(1-e^{-R})$.
This proves uniqueness and also evenness. Finally
$e^x K(x-s)\to e^s/\pi$ with the latter as an integrable
majorant after multiplication by $L$. Comparing coefficients in
\eqref{eq:bridge-log} and \eqref{eq:bridge-first} proves
\eqref{eq:bridge-result}.
\end{proof}

\section{The Baxter function of the GGV ground state}
\label{sec:bridge-combine}

We identify the function of \cite[Eq.~(16.1)]{Cyl} on the
vacuum with the scalar of our integral kernel for weak coupling.
The argument starts at large circumference and continues in $R$.
Write $k=\beta^2$, $\gamma=2\beta$, $d=2+2k$.
The factor of $2\pi$ in the definition below converts the eigenvalue
of the integral kernel with Lebesgue constant modes to the conventional
normalization of the Baxter function.

\begin{theorem}[Proposed identification for $0<k<1/10$]\label{th:bridge-main}
Take $0<k<1/10$, $R>0$ and $u=\mu_\beta(R/(2\pi))^d$.
Define
\[
 A=2\pi\sqrt{u/\sin(\pi k)}\,e^{(1+k)t},\qquad
 B=2\pi\sqrt{u/\sin(\pi k)}\,e^{-(1+k)t},\qquad
 q_R(t)=\frac{\langle\psi_{\gamma,u},Q_{A,B}\psi_{\gamma,u}\rangle}{2\pi}.
\]
Then $q_R$ has the representation \eqref{eq:bridge-log} with the
massive TBA \eqref{eq:bridge-tba}. In particular its occupation is
\begin{equation}\label{eq:occupied}
 \boxed{\quad n_R(t)=
 \frac{|q_R(t+i(\pi/2-\phi))|^2}{|q_R(t+i\pi/2)|^2}\quad(t\in\R).}
\end{equation}
The denominator is at least one.
\end{theorem}

\begin{proof}
First use mass one. By Theorem~\ref{th:qnorm}, $2\pi q_R$ is the
strictly positive norm of the real operator. It is even in rapidity,
by interchanging the sum and difference fields, using reality and
field-inversion symmetry of the ground state. Theorem~\ref{th:dtq}
gives \eqref{eq:bridge-baxter} with
$T(t)=t_0((1+k)t)$, of period $iP=i\pi/(1+k)$.
Theorems~\ref{th:aq-real} and \ref{th:aq-angle}, at
$\vartheta=\phi$, give parts 2 and 3 of
Proposition~\ref{prop:bridge-pl}. Indeed $\phi<\pi/(2+4k)$
in this range. For the growth in part 1, the norm estimate for
$T$ in \eqref{eq:dtq-bound} and the real asymptotic bound its
modulus by $C_R\exp(C_R e^{|\Re t|})$. The operator bound of
Theorem~\ref{prop:qbounded} applies to $q_R$ on any closed substrip
of $|\Im t|<P/2$, with $P/2>\phi$. A finite number of recurrence
steps gives the same type of bound on any fixed horizontal strip.
We obtain \eqref{eq:bridge-w}.

We finish the proof by varying $R$ at fixed coupling exponent.
This avoids any need to control a moving complex zero close to the
two ends of a widening rectangle.

\medskip\noindent\textbf{First obtain the formula on an open interval.}
Lemma~\ref{lem:largezero} excludes zeros throughout the closed
strip for every sufficiently large $R$. This uses only the
estimates at each individual circumference. Applying
Theorem~\ref{th:bridge-energy} gives the required formula there.

\medskip\noindent\textbf{Continue real matrix elements.}
For each fixed real $t$, the function
\[
 R\longmapsto\frac1{2\pi}\operatorname{Tr}
          \big(\Pi_{\gamma,u(R)} Q_{A(R,t),B(R,t)}\big)
\]
is real analytic on $(0,\infty)$. Here $\Pi$ is the simple
ground projection. Indeed the positive-strength form family has
a common form domain in this range. One can also work directly
with a fixed positive heat time. Its integral kernel is a free
transition density times a conditional expectation of $e^{-uW}$
for $W\ge0$. In a small complex neighborhood of a positive
$u_0$ this is dominated by the Hilbert--Schmidt kernel at $u_0/2$,
so the heat operator is holomorphic in that norm by Cauchy's
formula. Its isolated rank-one projection is locally holomorphic
by a resolvent contour, in trace norm as well since differences
have rank at most two. Theorem~\ref{prop:qbounded} gives
holomorphy of the other factor in both coefficients.

For any real $R>0$, independently solve the TBA by contraction
as in \eqref{eq:TBA}. The solution $G=S*L_R$ is real analytic
in $R$ in the sup norm. The map
$G\mapsto S*\log(1+\exp(G-R\cosh))$ is holomorphic near each
real solution and real $R>0$, using the uniform tail decay for
nearby complex $R$. Its derivative has norm at most $e^{-R}$ at
the solution. The analytic implicit function theorem applies.
Hence $\exp(-h_R(t)+(K*L_R)(t))$ at each fixed real $t$ is also
real analytic in $R$. The two functions agree for large $R$, so
agree for every $R>0$.

At each such $R$ the identity theorem in $t$ now gives
$q_R=\exp(-h_R+K*L_R)$ throughout the open strip. This also
proves zero-freeness there. On the boundary the Wronskian gives
$|q_R(t+i\delta)|^2=1+|q_R(t+i\sigma)|^2$ for real $t$.
The interior formula at $t\pm i\sigma$ gives
$|q_R(t+i\sigma)|^2=\exp(-R\cosh t+(S*L_R)(t))$. Their ratio
is exactly \eqref{eq:occupied}.
\end{proof}

\subsection{Which Baxter function occurs in Lukyanov's integral?}
\label{sec:bridge-dictionary}
There are two spectral coordinates in the integral, and an
additional rescaling in this construction. To avoid a conflict
with the GGV parameter $\gamma$, call Lukyanov's separation
coordinate $\xi$. Let $t$ be the rapidity in his TBA. For the
integral with $b=1/\beta$ the change of variables is
\[
   \xi=bQ\,t=(1+b^2)t,\qquad
   z=\beta Q\,t=(1+\beta^2)t=\beta^2\xi .
\]
This is Wang's convention (Appendix~B, footnote~1, p.~47).
It reads the conversion as $t=\xi/(bQ)$. The products $bQ\xi$
printed in Lukyanov's published (14), (16) would give a different
integral. The interpretation as a typographical inversion has
not been confirmed by the author. The quotient is invariant under
$(b,\xi)\mapsto(b^{-1},\xi/b^2)$, as required by the stated
duality. The TBA and its formula for the Baxter function in the
rapidity variable are unchanged.

The second variable $z$ is the spectral parameter of
Appendix~\ref{sec:dtq}. If $\mathcal Q_R^{\rm Luk}(\xi)$ is the
Baxter function read in the separation coordinate, then
\eqref{eq:bridge-log} gives precisely
\begin{equation}\label{eq:bridge-exactQ}
 \boxed{\displaystyle
    \mathcal Q_R^{\rm Luk}(bQ\,t)
      =q_R(t)=\frac{1}{2\pi}
       \langle\psi,Q_{A_*e^{\beta Q t},\,A_*e^{-\beta Q t}}\psi\rangle .}
\end{equation}
Here $A_*=2\pi\sqrt{u/\sin(\pi k)}$, and the range is the one
in Theorem~\ref{th:bridge-main}. In particular the one-variable
factor of the multiple integral, before the exponential insertion,
is
\[
 q_R(t)^2=\exp\left(-\frac{R}{\sin\phi}\cosh t+H_R(t)\right),
 \qquad H_R(t)=\frac{1}{\pi}\int_{\mathbb R}
                         \frac{L_R(s)}{\cosh(t-s)}\,ds .
\]
Indeed $\sin(\pi b/Q)=\sin\phi$ and Lukyanov's convolution
kernel $\Phi/(2\pi)$ equals $S$ in \eqref{eq:bridge-tba}
by $\cosh(2t)-\cos(2\phi)=2(\sinh^2t+\sin^2\phi)$.
These are the conventions of \cite{Luk},
(2.13)--(2.15), and Wang, Section~2 and Appendix~B.
The use of $\beta Q$ on the right of \eqref{eq:bridge-exactQ}
reflects the reciprocal coupling in the operator. Both formulas
give the same scalar as a function of $t$. Equation
\eqref{eq:bridge-exactQ} concerns the function used in the
integrand. It does not give an isomorphism between two proposed
Hilbert-space realizations of separated variables.

\section{Normality on shifted rapidity lines}
\label{sec:dnormal}

For this section assume $0<k<1/10$. Put
$\kappa=\pi k$, $\phi=\kappa/(1+k)$ and use the parameter
$z=(1+k)t$ of Appendix~\ref{sec:dtq}. The sharp complex-angle
estimate of Theorem~\ref{th:aq-angle} bounds the spectral radius
on each energy eigenspace. To apply it to marked matrix elements
we need the operator norm. Here the equal-parameter case of the
spin identity suffices. For a broader exchange theorem see
\cite[Thm.~150.7]{Cyl}.

\begin{theorem}\label{th:dnormal}
For each integer $m$ with $|m|\kappa<\pi$,
\begin{equation}\label{eq:dnormal-comm}
 [Q(z),Q(z+im\kappa)]=0
 \quad\text{if}\quad
 |\Im z|<\pi/2,\quad |\Im z+m\kappa|<\pi/2 .
\end{equation}
In particular $Q((1+k)(t+iy))$ is normal for real $t$ on the
lines $y=m\phi/2$ in the operator strip.
When also $|y|<\pi/(2+4k)$, one has the uniform bound
\begin{equation}\label{eq:dnormal-sharp}
 \big\|Q((1+k)(t+iy))\big\|
       \le J_{A_*e^{(1+k)|t|}(\cos y)^{1+k}} .
\end{equation}
\end{theorem}

\begin{proof}
For rational real $w$ set $v=z=w$ in \eqref{eq:dtq-operator}.
By \eqref{eq:dtq-tri}, $K(w,w)=Q(w+i\kappa)+Q(w-i\kappa)$
is self-adjoint. Thus
\[
       [Q(w),Q(w+i\kappa)+Q(w-i\kappa)]=0.
\]
Holomorphy extends this equality to $|\Im w|<\pi/2-\kappa$.
Consequently $D(z)=[Q(z),Q(z+i\kappa)]$ satisfies
$D(z)=D(z-i\kappa)$ throughout that overlap. Its original strip
$-\pi/2<\Im z<\pi/2-\kappa$ has width greater than $\kappa$,
so $D$ extends to an entire $i\kappa$-periodic function. On
$-\kappa\le\Im z\le0$ its norm tends to zero as
$|\Re z|\to\infty$ by Theorem~\ref{prop:qbounded}. Applying
Liouville's theorem to each matrix element proves $D=0$.

We spell out why the adjacent commutation implies all the
asserted commutations, including in the presence of multiplicities.
Restrict $Q(z)$ to any fixed $d$-dimensional eigenspace of $H$
and write $B(z)$ for this matrix. These spaces reduce the
operators and span the Hilbert space, by the semigroup commutation
and compact resolvent. Let
\[
    \mathcal A(z)=
        \operatorname{span}\{I,B(z),\ldots,B(z)^{d-1}\},\qquad
    r=\max_z\dim\mathcal A(z)
\]
with the maximum taken in the operator strip. Outside a discrete
set the dimension is $r$, since the columns formed from the
entries of the powers are holomorphic. At $z=x-i\kappa/2$,
$x$ real, the two adjacent matrices are adjoints. They commute by
the first step, so they are normal. Each is a polynomial in the
other by interpolation on the distinct eigenvalues. Thus
$\mathcal A(z)=\mathcal A(z+i\kappa)$ on this line. All minors
of size $r+1$ of the two joined sets of columns vanish there,
hence throughout the adjacent overlap by the identity theorem.
The two spans are therefore equal wherever each has dimension
$r$ in this overlap.

For $m\ge1$ and $z$ in the strip of \eqref{eq:dnormal-comm},
all intermediate arguments remain in the original strip.
Except at a discrete set, all $m+1$ spans agree, proving
commutation because they are polynomial algebras in one matrix.
Continuity removes the exceptional points. This holds on every
energy space and hence on the whole Hilbert space. Negative $m$
follows by translation. Taking $\Im z=-m\kappa/2$ proves
normality on the claimed lines.

On a normal block the norm is the maximum eigenvalue modulus.
Theorem~\ref{th:aq-angle} therefore gives the bound with
$A_*e^{(1+k)t}$ in place of $A_*e^{(1+k)|t|}$, uniformly in the
block. The same estimate with $t$ replaced by $-t$ and the same
norm follows from inversion of the second field, which exchanges
the two potentials and conjugates the magnetic pairing. Explicitly,
if $\mathcal P$ inverts the field and $\mathcal C_0$ denotes
complex conjugation, then
$Q_{A,B}\mathcal P=\mathcal C_0 Q_{\bar B,\bar A}\mathcal C_0$.
Taking the supremum over energy spaces proves
\eqref{eq:dnormal-sharp}.
\end{proof}

For example the admissible lines include $y=2\phi$.
More generally put $Y=\pi/(2+4k)$ and take
$m=\lceil 2Y/\phi\rceil-1$. Then $Y-\phi/2\le m\phi/2<Y$
and $m\kappa<\pi$. Thus the estimate is available to within
one line spacing of the limiting angle of
Theorem~\ref{th:aq-angle}.

\clearpage
\section{Removing the cutoffs on the two Wick exponentials}\label{app:points}
We retain the insertion notation of Appendix~\ref{sec:insertions}.
\subsection{A rate for the removal of the vertex cutoff}

\begin{theorem}\label{th:matrix-cutoff}
For $|C|\le\beta$ and $D=\pm\beta$, the limit
$F(C,D;A,B)=\lim_{s\downarrow0} F_s(C,D;A,B)$ exists for $A,B>0$.
For a fixed ground state the following bounds hold uniformly in
$0<s\le1$, $A\ge A_0>0$, $B>0$ and the stated insertion parameters,
\begin{align}
 |F_s-F|&\le C_* s^{1/8}(1+A+B)^6 J_A,
 \label{eq:matrix-cutoff}\\
 |F|&\le C_* J_A(1-e^{-2/N})^{-CD}.
 \label{eq:matrix-size}
\end{align}
For each fixed $A,B$ the limit is real analytic as a function
of the insertion parameter $C$ on $(-\beta,\beta)$, in the sense of admitting
a holomorphic extension. The same conclusions apply to the
conjugate covariance with all deterministic imaginary shifts
conjugated. In particular, replacing $Y$ by $-Y$ and using
$\psi(-Y)=\psi(Y)$ gives the corresponding estimate for $B\ge A$,
with $A,B$ interchanged and $D$ negated.
For $0<k\le1/20$, $A\ge\max(A_0,B)$, there is the sharper bound
\begin{equation}\label{eq:matrix-cutoff-sharp}
 |F_s-F|\le C_* s^{1/8} J_A\,N^{5/4},
 \qquad N=\max(1,A^{1/(1+k)}).
\end{equation}
Since $A\ge A_0>0$, the maximum with one can be omitted at the
cost of changing $C_*$. The reversed ordering of the coefficients
has the same bound with $B$ in place of $A$.
\end{theorem}

\begin{proof}
We justify differentiation in the displacements carefully, since
an ordinary unweighted Gaussian bound would lose the factor $J_A$.
Take any convex combination of the data \eqref{eq:matrix-split} at
widths $s,s'$ with $0<s'\le s\le1$. Keep endpoints $f,l$ fixed
as in Proposition~\ref{prop:matrix-translate}, at either of these
widths. For smooth deterministic functions $\dot u,\dot v$ the
two derivatives of the matrix element satisfy
\begin{align}
 |[f,\partial_u T[\dot u]l]|
   &\le C_* J_A\, A N^{-k}
                   \int |\dot u|e^{\eta|\Re u|}\,dm_0,\nonumber\\
 |[f,\partial_v T[\dot v]l]|
   &\le C_* J_A\, B N^k
                   \int |\dot v|e^{\eta|\Re v|}\,dm_0 .
 \label{eq:matrix-insert}
\end{align}
In the first line the sharper $N^{-k}$ can be replaced by $1$.
We explain the sharper bound here at the limiting insertion
width. Differentiating the damping inserts a sum over $p=\pm\eta$ of
single Wick exponentials of $U$ or $V$, multiplied respectively by
$-A p\dot u e^{pu}/2$ or $-B p\dot v e^{pv}/2$.
Regularize only the inserted random field at angle $\theta$ by
$q=h_{r,\theta}$ with $r>0$ tending to zero, and use
$q_<=h_{r+1/N,\theta}$, $q_>=q-q_<$.

For a $U$ insertion, replace the added oscillator source $(p q,0)$
by $(p q_<,0)$. For a $V$ insertion replace $(0,p q)$ by
$(ipJq_<,0)$. Completing the square gives the entries in this table.
\[
\begin{array}{c|cc|c}
 &\text{added }u&\text{added }v&\text{Wick scalar}\\ \hline
 U&p q_>&-ip Jq_>&e^{-p^2\|q_<\|^2/2}\\
 V&ip Jq_>&p(q+q_<)&e^{p^2\|q_<\|^2/2}.
\end{array}
\]
The scalar in the table omits the translation of the original
oscillator source on $U$. This costs at most a constant because
$\sum_n e^{-n/N}(1-e^{-n/N})/n$ is bounded. For
$0<r\le1/N$ the displayed scalar factors are $O(N^{-k})$
and $O(N^k)$ respectively. The inserted constant-mode factor
$e^{p c_U}$ adds $p$ to $L$ in the first case. The factor
$e^{p c_V}$ modifies the two real endpoint weights by
$e^{p c_X/\sqrt2}$ and $e^{-p c_Y/\sqrt2}$ in the second.

The norm of the resulting operator is $O(J_A)$ by
Theorem~\ref{th:matrix-tilt}. In fact the added $U$ displacement
has squared integral $O(1/N)$, and the added source has squared
integral $O(N)$. The largest possible interface phase is at most
$4\beta^2\pi/2<\pi/2$. The endpoint displacements are obtained by
taking the sum and difference of the two added shifts and dividing
by $\sqrt2$. Their real logarithmic coefficients cost at most
$2\beta$ in addition to the original $2\beta$. Their imaginary
parts cost at most another $\beta\pi/2$, so the phase bound after
multiplication by $\gamma$ is again $4\beta^2\pi/2$.
This proves the uniform endpoint estimates by
Lemma~\ref{lem:matrix-shiftstate}.

We include a justification that this computation gives bounds
for the actual derivatives. For finite oscillator Fourier probes
the integrated inserted expression converges to the derivative
since the regularized marginal masses converge in $L^2$ against any
smooth angular coefficient. Other factors are bounded damping,
fixed Gaussian linear exponentials and compact constant-mode tests,
so Cauchy--Schwarz suffices for the marginal integrals against
bounded oscillator phases. More explicitly, if the original
$U$ source has positive real part in some directions, use H\"older
with a slightly higher mass moment in the marginal $L^2$ convergence.
Such a moment is available here. The third moment is bounded
uniformly for Poisson regularization since $\eta^2<1/2$.
At three ordered points the singular integrand is bounded locally
by $C(xy(x+y))^{-\eta^2}$ in the two consecutive gaps $x,y>0$.
Splitting at $x=y$ proves integrability. Interpolation gives the
claim.

To pass from these probes to the shifted GGV states, first smooth
both endpoints by the oscillator semigroup $\mathcal S_\epsilon$
which leaves the constants unchanged. For fixed $\epsilon>0$,
translation of $\mathcal S_\epsilon f$ by any one of the extra
complex endpoint displacements $w$ in the table is a bounded
operation from weighted $L^2$ to weighted $L^2$, uniformly in
$r,\theta,N$. In the Mehler integral this translation is a complex
Gaussian density in the auxiliary Gaussian variables with coefficient
vectors
\[
 \frac{e^{-n\epsilon} w_n}{\sqrt{1-e^{-2n\epsilon}}}.
\]
Their squared norms sum to at most $C_\epsilon$ since
$|w_n|\le C/\sqrt n$. Cauchy--Schwarz in the auxiliary variables
followed by Gaussian stationarity proves the claim. Thus for smoothed
endpoints the inserted computation passes by density from finite
Fourier probes, uniformly as $r\downarrow0$. On the derivative
side use boundedness of the derivative operator at the fixed
smooth data by Theorem~\ref{th:matrix-tilt}. On the inserted side
the preceding Mehler estimate controls both endpoint errors,
using the additional constant weights if needed. Smoothing a finite
oscillator Fourier phase gives another such phase times a constant.

Finally the translate of $\mathcal S_\epsilon\psi_g$ by $w$ is
$\mathcal S_\epsilon\psi_{g+P_\epsilon w}$, first by real translation
and then by analytic continuation. Harmonic extension of the extra
shifts only increases the widths in the table, so the endpoint
bounds from Lemma~\ref{lem:matrix-shiftstate} are independent of
$\epsilon$. This proves the estimates for the smoothed endpoints
uniformly in $\epsilon$. Strong convergence of $\mathcal S_\epsilon$
in weighted $L^2$ and boundedness of the derivative at each fixed
data set now give \eqref{eq:matrix-insert}.

It remains to bound the changes along the line joining the two
widths. With $|\theta|$ the periodic distance to the insertion and
a dot denoting the corresponding difference, the elementary
logarithm estimates give
\begin{align*}
 e^{\eta|\Re u|}+e^{\eta|\Re v|}
    &\le C_* N^{2k}|\theta|^{-2k},\\
 |\dot u|+|\dot v|&\le C_* s^{1/4}|\theta|^{-1/4},\\
 \|\dot L\|_{L^2(dm_0)}&\le C_* s N^{3/2}.
\end{align*}
For the first line, one logarithm can be evaluated using its
positive width at least $1/N$, the other using $|\theta|$.
The second uses $\log(1+s/|\theta|)\le C(s/|\theta|)^{1/4}$.
The last follows by Parseval. Since $2k+1/4<1$, the first two
lines give an integrated change bounded by
$C_*J_A(A+B)s^{1/4}N^{3k}$ using \eqref{eq:matrix-insert}.
For the source derivative use Cauchy's formula, varying $L$ on
a complex disk of radius $\sqrt N/\|\dot L\|_2$ times the direction
$\dot L$ in Theorem~\ref{th:matrix-tilt}. Its cost is at most
$C_* J_A s N$. The endpoint change costs $O(J_A s^{1/8})$
by \eqref{eq:matrix-state-rate}. The scalar in
\eqref{eq:matrix-shift} is bounded by $C_*N^k$ and its change
by $C_* N^k s N$, since
$\|h_<\|^2=-\log(1-e^{-2s-2/N})$. Combining these estimates
proves the Cauchy bound \eqref{eq:matrix-cutoff}, and taking
$s\downarrow0$ in Proposition~\ref{prop:matrix-translate}
gives \eqref{eq:matrix-size}.
In detail, when $A\ge B$ we have $A+B\le2N^{1+k}$, so all the
costs including the scalar are bounded by
\[
 C_* J_A\big(s^{1/8}N^k+s N^{1+k}
                          +s^{1/4}N^{1+5k}\big).
\]
Now $1+5k\le5/4$ in the stated range, proving
\eqref{eq:matrix-cutoff-sharp}.

For the analytic assertion $F_s$ is entire in $C$ at each
positive $s$, by the weighted $L^p$ bounds and Gaussian exponential
moments. On any fixed compact complex disk one has
$|F_s|\le C s^{-M}$ for some finite $M$, by Cauchy--Schwarz on the
original endpoint multipliers and $\|h_s\|^2=O(1+|\log s|)$.
On a disk centered at an interior real insertion parameter with real diameter
contained in $(-\beta,\beta)$, the dyadic differences
$F_{2^{-j}}-F_{2^{-j-1}}$ are $O(2^{-j/8})$ on the diameter and
$O(2^{Mj})$ on the two semicircles. The two-constants theorem
on each half disk gives geometric summability on a smaller disk,
since harmonic measure of the circular arc tends to zero near
the center. Uniform convergence there proves the claim.
\end{proof}

\subsection{Factorization with a universal scalar}
\label{sec:matrix-factor}

Take $|C|\le\beta$, $D=\pm\beta$ in the range where
Proposition~\ref{prop:circle-drop} applies. Set $\alpha=C+D$ and
$N=A^{1/(1+k)}$. The one-point function at unit radius with the
ground state $\psi$ is denoted by $U_{\rm unit}(\alpha)$. With the
data of \eqref{eq:matrix-split} define
\begin{equation}\label{eq:matrix-H}
 H_{C,D}(A)=\lim_{s\downarrow0}H(A,s)
\end{equation}
using \eqref{eq:circle-drop-H}. It depends on the charges, $\beta$
and $A$, independently of the GGV ground state or the coefficient
$B$. It is real by angular reflection, and bounded for $A\ge1$.

\begin{proposition}\label{prop:matrix-factor}
For a fixed unit coupling, as $A\to\infty$, $0<B\le K/A$,
\begin{equation}\label{eq:matrix-factor}
 \boxed{\quad
 \frac{F(C,D;A,B)}{J_A (N/2)^{CD}}
      =H_{C,D}(A)U_{\rm unit}(C+D)+o(1).
 \quad}
\end{equation}
In particular for $r=R/(2\pi)$, $u_{\rm G}=\mu r^{2+2k}$,
$A=2\pi\sqrt{u_{\rm G}/\sin(\pi k)}\,e^{(1+k)t}$ and
$B=2\pi\sqrt{u_{\rm G}/\sin(\pi k)}\,e^{-(1+k)t}$, set
\[
 L_\mu=\tfrac12\left(2\pi\sqrt{\mu/\sin(\pi k)}\right)^{1/(1+k)} .
\]
Then as $t\to+\infty$,
\begin{equation}\label{eq:matrix-factorR}
 \frac{F(C,D;A,B)}
  {J_A e^{CD t} L_\mu^{CD} r^{-(C^2+D^2)/2}}
    =H_{C,D}(A) U_G(C+D;R,\mu)+o(1).
\end{equation}
For $t\to-\infty$ one can interchange $A,B$ and negate $D$
in the positive-rapidity result with $t$ replaced by $-t$.
\end{proposition}

\begin{proof}
We first verify the limit defining $H_{C,D}$. For fixed $A$ the
smooth source $\ell$ on $U$ has a Gaussian limit with uniformly
bounded exponential moments. For either sign, the complex
displacement weights $e^{\pm\eta u}$ converge almost everywhere
and are bounded by $C_A|\theta|^{-2k}$. Hence their integrals
against the mean-zero Wick measures converge in $L^1$ by the
first moment. To bound the constant integral uniformly, denote
the total mean-zero Wick measure of either sign by $M$, also
writing $M(w)$ for its integral against a weight $w$.
The positive weight $w=e^{\pm\eta\Re u}$ satisfies
$M(1)^2\le M(w)M(1/w)$. The quantities $M(1/w)$ have uniformly
bounded second moments at fixed $A$, since the integrand is
bounded by a constant times
$|\theta|^{-2k}|\theta'|^{-2k}|\theta-\theta'|^{-2k}$ locally
with periodic distances. This is integrable for $k<1/4$, as follows
by ordering the points and splitting according to the larger gap.
The full mass $M(1)$ has all negative moments, so $M(w)$ has bounded
inverse moments of orders $p<2$. The cosine of the imaginary
displacement is uniformly positive. Choosing $|d|/\eta<p<2$
and applying $e^{-x}\le C_p x^{-p}$ to the growing sign at each
end gives integrable exponential decay in $|c_U|$ after H\"older
with the Gaussian linear source. This proves the limit by dominated
convergence. Boundedness uniform in $A$ follows from the scalar
bound in Proposition~\ref{prop:circle-drop}.

In \eqref{eq:matrix-shift}, take the cutoffs to zero at each
$N$, and then let $N\to\infty$. In this order the two endpoints
converge in $L^2$ to
\[
 f_\infty=e^{\alpha c/2}\psi_{\alpha h_0},
 \qquad l_\infty=e^{-\alpha c/2}\psi_{-\alpha h_0}
\]
by Lemma~\ref{lem:matrix-shiftstate}. More precisely, by the
uniform bound on $T/J_A$ their replacement costs an error which
tends to zero in the iterated limit, regardless of the values of
$0<B\le K/A$. For the fixed vectors $f_\infty,l_\infty$ the weak
limit in Proposition~\ref{prop:circle-drop} applies with an error
uniform in the positive cutoff. These limiting vectors are real,
and inversion of the field preserves $\psi$, so
\[
 [f_\infty,\mathcal P l_\infty]
   =\|e^{\alpha c/2}\psi_{\alpha h_0}\|^2=U_{\rm unit}(\alpha).
\]
The prefactor at zero cutoff is
$(1-e^{-2/N})^{-CD}=(N/2)^{CD}(1+O(N^{-1}))$.
This proves \eqref{eq:matrix-factor} without division by
$H_{C,D}(A)$. Finally $N/2=L_\mu r e^t$ and
$U_{\rm unit}(\alpha)=r^{-\alpha^2/2}U_G(\alpha;R,\mu)$.
Their radius powers combine to $r^{-(C^2+D^2)/2}$, giving
\eqref{eq:matrix-factorR}. Negating the whole field $Y$ exchanges
the two interactions and conjugates the covariance. The scalar
is unchanged under conjugation because it is real, which proves
the last assertion.
\end{proof}

\section{The spin calculation at a point insertion}\label{app:spin}
We give the argument for Theorem~\ref{th:dtwist}, using $z,\kappa$
and $M_a^\delta$ as in Section~\ref{sec:dtwist}.
The proof keeps the two auxiliary spin indices at the position of
the Wick exponential. The estimates in
Appendix~\ref{sec:spin-supplement} detail the order of limits.
\subsection{Spin components and fixed smooth marks}

Denote by $K_{pq}(z,w)$ the component of the spin pairing of
Appendix~\ref{sec:dtq} with spin $p=\pm1$ just after the cut
$\theta=0$ and $q=\pm1$ just before returning to it.
The symbol $q$ as a subscript here is a sign.
Use the same limits as there, passing to further common subsequences
when necessary. Each component is obtained by taking the spin trace
with a matrix unit inserted at the cut. Thus
Lemma~\ref{lem:dtq-norm} applies with no change.
Use
\[
 K^\natural_{pq}(z,w)=
   (-1)^{\mathbf1_{\{p\ne q\}}}K_{pq}(\bar z,w)^* .
\]
It is the reflected component with the sign of the jumps restored,
since the parity of the number of jumps is $\mathbf1_{\{p\ne q\}}$.
Its diagonal sum is $K(\bar z,w)^*$.
Throughout use a fixed strip width $a_0>0$ and multiplier radius
$J_0>1$ with
\begin{equation}\label{eq:dtwist-margin}
        J_0 e^{a_0}\sin\kappa <\cos(6\kappa)
\end{equation}
and take $z\in D_w$ for the spin components with rational real $w$.
Such strips still cover the plane. This keeps the extraction of the
initial subsequences countable.

Here are details on smoothed products with $M_a^\delta$.
At radial mesh $h$ put the marks directly at the interface before
the exterior free propagators. Use the actual field there with
the multiplier $e^{-n\delta}$ in its oscillator series, subtracting
$a^2\sum q_n e^{-2n\delta}/(2n)$. Denote this multiplication by
$M_a^{\delta,h}$, so in the fixed Hilbert coordinates the oscillator
arguments in it have a further factor $a_n^{-1/2}$. Products of
two interfaces with a mark on one side of the middle free gap use
exactly the same convention. We will freely use the following
fixed-$\delta$ facts.

\begin{lemma}\label{lem:dtwist-smooth}
For $B=Q(z)$ on its operator strip, or $B=K_{pq}(z,w)$ or
$K^\natural_{pq}(z,w)$ on $D_w$, and fixed
real $a,b$, the pairing $M_a^\delta B M_b^\delta$ extends to a
bounded operator. The smoothed lattice pairings converge weakly
to it in the same successive limits as in Appendix~\ref{sec:dtq}.
For the scalar pairing the first limit at fixed $s$ is in trace
norm, and the second is strong, also for adjoints. In particular a
product of two such smoothed pairings, one scalar, has the expected
weak limit. The ground-state tests are actual matrix elements with
the marked vectors in $L^2$.
\end{lemma}

\begin{proof}
The bounds may depend arbitrarily on $\delta$. For the scalar case
the two marks together are a product of real linear exponentials
in the $U,V$ variables times a constant. In the marginal Gaussian
estimates of Lemma~\ref{lem:dtq-norm} they have every finite moment
uniformly in $h$ at fixed zero modes. The extra exponential growth
of the zero modes is absorbed by the two full walls. More explicitly
H\"older with exponent $p>1$ arbitrarily close to one on the
polynomial norm costs an extra $(2p-1)^{j/2}$ for degree at most
$j$ by Gaussian hypercontractivity. The summability argument there
therefore applies for fixed $s>0$ and gives trace-norm convergence.

For both types of pairing the marks add local linear potentials
with bounded coefficients, since they are angular integrals against
the Poisson kernel of width $\delta$. In the closed ring of the
proof of Lemma~\ref{lem:dtq-norm}, apply the angular trace estimate
with the linear coefficients frozen at each angle. After $h\downarrow0$
the scalar comparison at that angle has the form
\[
 \operatorname{Tr}\left[(B_s^*B_s)^l\right],\qquad
 B_s=P_s e^{a' c} Q_{A',B'} e^{b' c}P_s ,
\]
up to bounded scalar factors per interface. Here $|a'|,|b'|$
are bounded in terms of the marks and $\delta$ and $A',B'>0$
are the lower comparison coefficients. The convergence is uniform
on the compact set of frozen linear coefficients by the preceding
scalar estimate. The trace is bounded by
$\|B_s\|^{2l-2}\|B_s\|_{\rm HS}^2$. The operator norm in this
bound is uniform in $s$ by Theorem~\ref{prop:qbounded}, and the
last factor is bounded at each fixed $s$. Taking $2l$-th roots
and then $l\to\infty$ gives the required uniform operator bounds.

We give the identification of the weak limits to avoid an implicit
interchange of a weak limit and unbounded multiplication.
For a test vector $f$ equal to a Gaussian in the zero mode times
a Fourier phase in finitely many oscillators, write
\[
   M_a^{\delta,h}P_{h,s} f = P_{h,s} f_{a,h,s} .
\]
For all sufficiently small $s$ one can do this with
$f_{a,h,s}\to f_{a,s}$ in $L^2$ as $h\downarrow0$ and
$f_{a,s}\to M_a^\delta f$ as $s\downarrow0$. Indeed a real
linear exponential times the propagated zero-mode Gaussian is a
translated Gaussian of the same width up to a scalar. On a Gaussian
oscillator the Wick exponential of a linear coefficient $v$ is sent
to the Wick exponential of $e^{-\lambda_n s}v$. Inverting on the
new coefficients therefore costs $e^{\lambda_n s}\le e^{ns}$,
absorbed by $e^{-n\delta}$ for $s<\delta/2$. These facts also
apply to complex coefficients from Fourier phases.
For precision, the identity is used on the support of the absolute
interface law, whose endpoint variance is two. At fixed mesh put
$r_n=e^{-s\lambda_n}$. We have $\sum r_n^2<\infty$ and thus
$\sum r_n^2 |X_n|^2<\infty$ almost surely also under this law.
For such an endpoint the Mehler kernel is in the Gaussian
$L^2$ space of the other variable, with squared norm
\[
 \prod_{n,j}(1-r_n^4)^{-1/2}
     \exp\!\left(\frac{r_n^2 X_{nj}^2}{1+r_n^2}\right)
\]
where $j=1,2$ is included in the product. Its norm is integrable
under variance two since $r_n^2/(2(1+r_n^2))<1/4$ and
$\sum r_n^2<\infty$. The displayed identity for $P_{h,s} f$
with the multiplier follows on this support by the explicit
Gaussian formulas, first in finitely many coordinates and then
by convergence of the linear series. Thus it can be inserted
in the fixed-mesh integral without transferring a null set
between singular Gaussian laws. The tests and their finite sums are dense, and give
a core for the multipliers. For example Gaussian translates in
the zero mode and finite oscillator Fourier phases are total
also with the graph norm by Fourier uniqueness, after multiplying
by a fixed Gaussian in the zero mode.
This proves the weak identification on the multiplier domains.
Indeed the bounded extended pairing agrees with
$\langle M_a^\delta f,B M_b^\delta g\rangle$ there by graph-norm
approximation. For $g\in\operatorname{Dom}(M_b^\delta)$ its
boundedness in $\|f\|_2$ gives
$B M_b^\delta g\in\operatorname{Dom}(M_a^\delta)$ by
self-adjointness of the multiplication operator. In particular the
identity also applies to products when the adjacent vectors are
in these domains.

For the scalar case at fixed $s<\delta/2$ the same calculation gives
$P_s(M_a^\delta Q M_b^\delta)P_s$. For arbitrary fixed $s>0$
choose $0<s'<\min(s,\delta/2)$, and factor off $P_{h,s-s'}$
on both sides. These self-adjoint contractions converge strongly,
so sandwiching the trace-class limit at $s'$ gives trace-norm
convergence by finite-rank approximation. This proves the identity
for every fixed $s$ and strong convergence as $s\downarrow0$.
Finally the boundedness of $M_a^\delta Q(0)$ implies
$Q(0)\psi\in\operatorname{Dom}(M_a^\delta)$ by closedness. This
is $q(0)\psi$ with $q(0)>0$. The last assertion follows.
\end{proof}

\subsection{Thermal estimates uniform in the projection length}
\label{sec:dtwist-thermal}

For the singular-mark limit we test the open chains by
$e^{ET}g_T$ at the two ends, with $E$ the ground energy and
$g_T=S_T1$. Take $T$ to be a positive integer. By
Proposition~\ref{prop:qpositive} the vector tends to
$c_\psi\psi$ with $c_\psi=\int\psi\,d\nu>0$. By
Lemma~\ref{lem:dtwist-smooth} we may first pass through the
operator limits and then project, for each fixed smoothing of
the marks.

Equivalently, attach free half-cylinders to the two outer fields,
putting the bulk interactions on the interval $[s,s+T]$ of each
tail, and multiply the whole integral by $e^{2ET}$. Discretize
these interactions on the radial mesh, using the angular kinetic
and magnetic action of Appendix~\ref{sec:dtq}. As in the proof of
Theorem~\ref{th:qnorm}, in the absence of the interactions the
conditional tail at distance $x$ from the interface has oscillator
mean $e^{-\lambda_n x}X_n$ and covariance
\[
 a_n^{-1}\left(e^{-\lambda_n|x-y|}-e^{-\lambda_n(x+y)}\right) I_2
\]
at distances $x,y$, with standard Brownian zero mode started at the
boundary. Use Wick subtraction with coefficients $1/a_n$ for the
bulk potentials on these tails, the stationary variances of the
free scaled oscillators before scaling. Thus the lattice tail
past $s$ represents a vector $g_{h,T}$ in the fixed scaled Hilbert
space and the first interval is exactly $P_{h,s}$.
For each fixed $T$, $g_{h,T}\to g_T$ strongly. Indeed the stationary
real oscillator covariance on a tail has coefficients
$a_n^{-1}e^{-\lambda_n|x-y|}\le1$, decreasing in $n$, so the
second-moment proof of Proposition~\ref{prop:qpositive}
applies to the time integrals for $\gamma^2<1$.
Finite modes converge by coupling the stationary processes with
the same initial standardized variables. Their exponentials of
negative interactions are bounded by one and converge in $L^2$
on compact zero-mode sets by conditional Jensen. Arbitrary
exponential decay in the initial zero mode follows by the negative
moments of the integrated masses, by Jensen in time and the
Brownian maximum as in Appendix~\ref{sec:qnorm}. The single-slice
negative moments are uniform by conditional Jensen as in
\eqref{eq:qthermal-pin}, since $1/a_n\le1$. This proves the
identification also for chains involving the spin components, by
the uniform operator bounds just proved. One can take rational $s\downarrow0$
and choose the meshes to divide $s$ and the integer projection time
$T$. This realizes the products on the same subsequences.

We need the following extension of \eqref{eq:dtq-holder} for
one interface or two interfaces separated by $\tau=2s$.
We take $0<s\le 1/2$ so that $\tau\le1$ as in
Lemma~\ref{lem:dtq-open}. Only the limit $s\downarrow0$ will be used.
At the interfaces allow the same lower bound and local linear
terms as in Lemma~\ref{lem:dtq-open}, or the analogous bound for
one interface. Their coefficients may be bounded piecewise
continuous functions of angle before freezing. A constant
coefficient left after freezing couples only to the zero mode. On either tail allow a scalar lower comparison given
by the original nonnegative bulk interactions multiplied by
$\chi(x)\in[0,1]$, with $x$ distance from the corresponding outer
interface. We may set this multiplier to zero within distance
$D_0$ of the interface or of one extra distinguished radius $x_0\in[s,s+T]$
on a tail. Away from those regions we require only
\begin{equation}\label{eq:dtwist-chi}
  1-\chi(x)\le D_0(e^{-x/2}+e^{-|x-x_0|/2}).
\end{equation}
We take piecewise constant lower comparisons on unit intervals
with the same properties up to increasing $D_0$. Allow one
additional bounded-coefficient zero-mode exponential
$e^{b c(x_0)}$, $|b|\le D_0$, on one tail. A term of this type
is the exponential of an angular integral of a local linear
potential.

\begin{lemma}\label{lem:dtwist-thermal}
With these lower bounds the angular trace estimate
\eqref{eq:dtq-holder} holds with the frozen scalar integrals
including the tails and the factor $e^{2ET}$. The upper bound
on each frozen integral after $h\downarrow0$ is
\begin{equation}\label{eq:dtwist-frozen}
  D\, d^{-D}
       \prod_{\rm interfaces}
              (2+A+B+A^{-1}+B^{-1})^D ,
\end{equation}
where $A,B$ are the positive scalar comparison parameters before
multiplying by $d$. Here $D$ is uniform in $T\ge1$, $0<s\le1/2$,
the location of the extra radius, and the parameters $A,B$.
It may depend on $D_0$, the bound on the linear coefficients,
and the physical parameters. Before the first limit the constant
can depend on $T,s$. In particular \eqref{eq:dtq-log} and the
successive upper Fatou arguments continue to apply.
\end{lemma}

\begin{proof}
Use the same angular trace argument with a quadratic pin at fixed
mesh. The linear term at $x_0$ is then harmless by a constant shift.
When removing the pin and any outer Dirichlet endpoints the
zero-mode path integrals have absolute domination by the Gaussian
Brownian exponential moments at fixed $T$ and the two walls at
each interface. This proves the comparison. To dominate frozen
integrals before the first limit one can drop the nonnegative
bulk interactions by trace monotonicity. Then the linear term
at $x_0$ only adds the corresponding boundary tilt and a Brownian
exponential moment. Lemma~\ref{lem:dtq-open} or its single-interface
proof gives the desired majorant, with constants depending on
$T,s$. The same reasoning allows a bounded number of simultaneous
boundary tilts.

For the bound after the mesh limit, the frozen integrals converge
to scalar radial products. This follows by the preceding strong
tail convergence, Lemma~\ref{lem:dtq-norm} and the weighted version
of its scalar assertion in Lemma~\ref{lem:dtwist-smooth}.
For completeness, if there is inadequate bulk damping to give an
$L^2$ terminal vector, first multiply the tail vector at its
initial radius by $e^{-D'|c|}$ for $D'>D_0+1$. The angular factors
of the tail are bounded by one and the Brownian exponential moment
then gives strong convergence by dominated convergence at fixed
$T$. In the scalar convergence argument put the compensating
positive weight on the exterior leg of the heat kernel. For
fixed $s>0$ its zero-mode $L^2$ estimate becomes
\[
 \big\|p_s(c'-c)e^{D'|c'|}\big\|_{L^2(dc')}
 \le e^{D'|c|}\big\|p_s(v)e^{D'|v|}\big\|_{L^2(dv)} .
\]
The right side is absorbed by the exponential decay in the
interface zero mode, so the same Hermite majorant argument gives
trace-norm convergence of the smoothed operators with this weight.
A zero-mode insertion at a varying radius is covered by continuity
of Brownian paths.

We detail uniformity in the length. By decreasing the comparisons
we may take $\chi$ constant on intervals of length one measured from
$s$, with
\[
                 \sum_{j=1}^T (1-\chi_j)\le D_1 .
\]
Here and below $D_i$ are independent of the insertion position
and length. The norm of a full unit interval at strength
$4\pi u\chi_j$ is $e^{-E(\chi_j)}$, where $E(1)=E$ and
$E(\rho)\ge\rho E$ for $0\le\rho\le1$ by the variational principle.
Thus the loss against $e^{-ET}$ is bounded uniformly except
for finitely many end or insertion factors. On any unit interval
with $\chi_j\ge1/2$, the operators of evolution preceded or
followed by a zero-mode weight $e^{D'|c|}$ are bounded uniformly
for each fixed $D'$. One verification uses the real free
transition kernel. The oscillator Mehler kernel of time one is
in $L^3$ of the two Gaussian marginals since the largest
correlation is $e^{-1}<1/2$ and the squared correlations are
summable. Indeed for the Mehler density $m_r$ of a single real
coordinate of correlation $r$ relative to the two standard
Gaussian measures one has
\[
 \int m_r^3\,d\pi\,d\pi=\frac{1}{(1-r^2)\sqrt{1-4r^2}},
                    \qquad 0\le r<1/2 ,
\]
by the two-dimensional Gaussian determinant. The product for
$r=e^{-n}$ with two real coordinates per frequency converges.
By Cauchy--Schwarz
under the free path law the square of the interacting endpoint
kernel is bounded by the free density times the endpoint density
with twice the interaction. Integrating in the terminal point
and then in the initial oscillator, H\"older with the free
Mehler moment just stated and the negative-moment zero-mode
decay of the path weight bounds the weighted Hilbert--Schmidt
norm. To spell out the use of H\"older, under the stationary
free path law the square of its endpoint density in the oscillator
variables has expectation equal to the $L^3$ integral of the
Mehler kernel against independent marginals. The zero-mode heat
density is bounded. This leaves the square root of an expectation
of the exponential of minus four times the interaction, decaying
faster than any fixed exponential of the initial zero mode.
Symmetry gives the other endpoint.

There are at most $2D_1$ exceptional unit intervals. Over bounded
lengths the free evolution, and hence any smaller positive kernel,
is bounded between identical exponential weights by the Brownian
increment moment. A terminal constant function, or an insertion
of $e^{b c(x_0)}$, may therefore be propagated across the adjacent
exceptional intervals using inverse exponential weights, up to the
nearest full unit interval with $\chi_j\ge1/2$. Such an interval
absorbs the weight by the estimate just proved. More explicitly,
propagate backwards from the terminal constant with an inverse
weight, removing it at the first good interval. At the insertion
add an inverse weight of rate $|b|$ and again remove it at the
next good interval. If either weight reaches the initial radius
it is absorbed by the interface. Splitting an interval containing
the mark costs at most one further exceptional interval.
Consequently the normalized tail vectors at the interfaces,
after multiplication by $e^{-D'|c|}$ for a sufficiently large
fixed $D'$, have bounded $L^2$ norms. The same holds after the
short outer free intervals. The weighted bounds in
Theorem~\ref{prop:qbounded} with fixed powers now give
\eqref{eq:dtwist-frozen}.
\end{proof}

\subsection{Removing the smoothing at a fixed cut}

We specify the estimates for the Markov tails when the contour
argument of Appendix~\ref{sec:dtq} is applied. The Gaussian translations
below use the nonconstant oscillators and, in the two-interface
case, the Gaussian relative middle zero mode. All Brownian zero-mode
increments on the two tails are left in place, so a point source
on a tail can leave a linear potential at its own radius. In
particular there is no factor growing exponentially in its radius
from a Gaussian self-contraction.

For an endpoint oscillator and a tail point the covariance is
the endpoint covariance times $e^{-\lambda_n x}$. Between two
tail points on different sides it has both such factors, and
on the same side it has also the conditional covariance given
in Appendix~\ref{sec:dtwist-thermal}. At a lattice distance $x$ the
multipliers $e^{-\lambda_n x}$ are convolutions by probability
kernels in the angle. Indeed on the half-line of mesh points
the function $b_j=e^{-\lambda_n jh}$ solves
$b_{j+1}+b_{j-1}=(2+n^2 h^2)b_j$, $b_0=1$. It is the Laplace
transform at $n^2$ of the first hitting time of zero of a continuous
time symmetric nearest-neighbor walk with jump rate $h^{-2}$ in
each direction, started at $j$. The angular kernel is thus a
mixture of heat kernels. This preserves the imaginary bound
$\pi/2+o_{h\downarrow0}(1)$ of \eqref{eq:dtq-saw}. For two
points on the same tail the real cosine coefficients are
\[
 a_n^{-1}e^{-\lambda_n|x-y|}
     +(q_n-a_n^{-1})e^{-\lambda_n(x+y)}
\]
up to errors tending to zero in $\sum_n|\cdot|/n$ at fixed $s$.
They are at most one and have uniformly bounded variation in $n$.
In particular their cosine series satisfies \eqref{eq:qthermal-log}.
The difference of a tail self-variance from the bulk Wick subtraction
is uniformly bounded because
\[
       \sum_n\frac{|q_n-a_n^{-1}|}{n}=O(1),
\]
as follows by splitting at $n=1/h$.
All kernels linking a point to a distant part of a tail are
bounded by a constant times $e^{-d/2}$ for distance $d\ge1$,
by absolute summation and $\lambda_n\ge 2\operatorname{arsinh}(n/2)$.
The same estimates hold with the extra Poisson smoothing of any
of the sources. Off the marked angles the successive limits agree
with the unsmoothed continuum kernels as $\delta\downarrow0$,
by summation by parts or convolution.

For the rest of the proof all bounds in successive upper limits
are taken first in $h$, then $s$, then $T$, and last in $\delta$
when it varies. A fixed number of marked points on the interfaces
produce at most logarithmic real displacements of each field, and
these displacements and their imaginary counterparts decay
exponentially along the tails. Wherever the absolute phases of
the shifted exponentials stay strictly below $\pi/2$, we can
therefore use the comparison of Lemma~\ref{lem:dtwist-thermal}.
For a spin sum we require the strengthened phase margin in
\eqref{eq:dtq-herm}. At an interface take $d$ to be a small
constant times the exponential of minus $\beta$ times the sum
of the absolute real displacements. This satisfies
\eqref{eq:dtq-log}. On the tails use the lower bound zero
within a fixed distance of any sources, and \eqref{eq:dtwist-chi}
farther away, taking the minimum over angles there. This works
also with one extra point source on a tail. The angular integral
of the logarithmic majorant is uniform in the marks. If the
marks depend on the mesh, one may pass to a subsequence along
which their angles converge and subtract the actual upper
envelope in \eqref{eq:dtq-log} before applying upper Fatou.
The envelope has constant integral and converges almost everywhere.
In the proof below the integrations in extra bulk points are
radial Riemann sums with the angular variable continuous. For
domination one can view each sum as a Lebesgue integral with
the radius rounded to a mesh point. At fixed $T,s$ the bounds
before the first limit are uniform in the marks and their radii,
as are the estimates after the first limit also in $T,s$.

\begin{lemma}\label{lem:dtwist-removal}
For $B=Q(z)$ with $|\Im z|<2\kappa$, or a spin component with
$z\in D_w$, the limits
\[
    [B]_{a,b}:=\lim_{\delta\downarrow0}
       \langle M_a^\delta\psi,B M_b^\delta\psi\rangle
\]
exist locally uniformly in $z$ when $(a,b)=(C,-\beta)$ or
$(-\beta,C)$. They are holomorphic, and bounded by
$D e^{D|\Re z|}$ with constants uniform in the stated strips.
\end{lemma}

\begin{proof}
Use the thermal tests and lattice limits just described.
At one interface translate the nonconstant part of the two
sources by \eqref{eq:dtq-shift}, leaving their zero modes in place.
The scalar prefactor cancels the two Wick subtractions exactly,
because the imaginary contraction at a common angle is zero.
The imaginary part added to a field is at most $\pi/2$ times
the absolute value of the insertion parameter on the other field. Thus
each extra interface phase is at most $2\kappa$ and the
extra phase in the bulk at most $3\kappa$. This proves the
bound by Lemma~\ref{lem:dtwist-thermal},
\eqref{eq:dtq-herm} and \eqref{eq:dtwist-margin}, including
the entire spin evolution. In this application the zero-mode
coefficients are fixed and bounded. Any dependence on the
comparison parameters from \eqref{eq:dtwist-frozen} is bounded
by $D e^{D|\Re z|}$.

To prove the Cauchy property compare two smoothing widths
$\delta,\delta'$ after translation. Interpolate their shifted
coefficients linearly in the scalar potentials and the spin
generators, and differentiate the open integral. At the interface
every difference of coefficients tends to zero off the mark in
the successive limits with $\delta,\delta'\downarrow0$, and
is bounded by $D e^{|\Re z|}|2\sin(\theta/2)|^{-4k}$.
On a tail it is bounded by
$D e^{-x/2}(1+|2\sin(\theta/2)|^{-6k})$ after increasing $D$
on $x\le1$. These bounds follow from the real contraction
estimates. The derivative inserts one extra Wick exponential,
possibly with a spin matrix unit at its angle. Transfer its
nonconstant part by \eqref{eq:dtq-shift}. The self-contraction
after Wick subtraction stays bounded as shown above. The
additional imaginary phase in any interface exponential is at
most $\kappa$ because either an interface point adds at most
$\pi\beta/2$ to each field or a bulk point contributes only
to the opposite field, at most $\pi\beta$. In a bulk
exponential it is at most $2\kappa$. This leaves a strict
margin for the convex combinations of the two spin generators
and for the scalar terms. The real shifts add at most one more
logarithmic singularity. Lemma~\ref{lem:dtwist-thermal} now
bounds the remaining integral uniformly after the first limit.
The zero mode of a bulk point is exactly the additional linear
term permitted in that lemma. Since $6k<1$ the difference
majorants are integrable in angle and radius, uniformly in $T$.
Dominated convergence in successive upper limits proves the
Cauchy assertion, first on compact $z$ sets. This proves also
holomorphy by Lemma~\ref{lem:dtwist-smooth} and the local
operator holomorphy.
\end{proof}

\subsection{Moving the cut through two interfaces}

Fix rational real $v,w$ and $z\in D_v\cap D_w$. Let either
$p=q$ or $(p,q)=(-1,+1)$, and set
\[
     r=(q-p)/2,\qquad m=(p+q)/2,\qquad B_o=-\beta(1-r).
\]
For each fixed $\delta$ define
\begin{align*}
 R_\delta
  &=\langle\psi,Q(v) M_C^\delta K_{pq}(z,w)
                                  M_{-\beta}^\delta\psi\rangle ,\\
 L_\delta
  &=\langle\psi,M_{-\beta r}^\delta K^\natural_{pq}(z,v)
                     M_C^\delta Q(w)M_{B_o}^\delta\psi\rangle .
\end{align*}
These are products in the sense of Lemma~\ref{lem:dtwist-smooth},
grouping $M_C^\delta$ with the spin component on both sides.

\begin{lemma}\label{lem:dtwist-cut}
One has
\begin{equation}\label{eq:dtwist-cut}
        \lim_{\delta\downarrow0}
          \big(R_\delta-e^{-i\vartheta m}L_\delta\big)=0 .
\end{equation}
\end{lemma}

\begin{proof}
We detail the changes in the proof of Lemma~\ref{lem:dtq-cross}.
Use thermal tails and project as above. In particular the
formula with an off-diagonal spin component uses a matrix unit
at time zero, and the signs of its jumps on the two sides agree
by the definition of $K^\natural$. The bare right-hand spin
factor in $R_\delta$ and left-hand one in $L_\delta$ have the
same diagonal phases as in \eqref{eq:dtq-terms}.

First transfer the cut charges alone by \eqref{eq:dtq-shift},
leaving the three unrestricted constant modes in place.
Their Wick subtractions cancel their self-contractions up to
uniformly bounded terms with limits as $h\downarrow0$, then
$s\downarrow0$. Their mutual contraction has zero imaginary
part, since the angles coincide. These charges add at most
$2\kappa+o(1)$ to the phase on either interface and at most
$3\kappa+o(1)$ on the tails. Thus the power series in the jump
multiplier can again be truncated with a geometrically small
error in the successive upper limits. For the estimate of the
kernel of its second variation transfer the cut charges and
two additional jump sources together. With the spin diagonal
phase, the interface phases are at most $5\kappa+o(1)$ and the
bulk phases at most $5\kappa+o(1)$. These estimates use that
a jump, whether on the first or second interface, adds at most
$\pi\beta/2+o(1)$ to the imaginary part of each field.
By \eqref{eq:dtwist-margin} and
Lemma~\ref{lem:dtwist-thermal}, the majorant for the two-mark
variation at $\xi,\xi'$ is a constant times
\[
 |2\sin((\xi-\xi')/2)|^{-2k}
        |2\sin(\xi/2)|^{-4k} |2\sin(\xi'/2)|^{-4k}.
\]
For one mark use just $|2\sin(\xi/2)|^{-4k}$. The displayed
powers bound the real cross contractions of the new charges.
These functions are integrable, for instance by H\"older with
three equal exponents in the two-mark bound since $12k<1$.
The multiplier and cell argument of Lemma~\ref{lem:dtq-cross}
therefore removes near coincidences of two jump times and,
using the one-mark version, also neighborhoods of the cut.
All estimates allow a fixed number of bounded test multipliers
on the unmarked jumps. It suffices to compare finite paths
at a fixed positive separation from one another and from zero.

For such a path let $\sigma$ have initial and final spins $p,q$
and let $r_j,s_j$ label the jumps as before. Thus
$\sum r_j=r$. The identity \eqref{eq:dtq-step} now reads
\begin{equation}\label{eq:dtwist-step}
     \sum_j r_j S(\theta-\xi_j)-rS(\theta)
        =\frac\pi2(\sigma(\theta)-\bar\sigma),\qquad
             \sigma(0)=m,\quad \sigma(\xi_j)=0 .
\end{equation}
The insertion $-\beta r$ at the cut supplies the additional jump
required by periodicity. In \eqref{eq:dtq-terms} replace $A_R,A_L$
by
\begin{align*}
 A_R^\delta&=A_R+C(Y_+)_{\delta}(0)
                    -\beta r Z_{\delta}(0)+B_o Z_\delta(0),\\
 A_L^\delta&=A_L+C(Y_-)_{\delta}(0)
                    -\beta r X_{\delta}(0)+B_o Z_\delta(0),
\end{align*}
including their prescribed extra Wick subtractions. The common
smooth source for completing the square is now
$L_*+C c+B_o c_Z$, where $L_*$ is the Poisson smoothing of
the $s_j$ sources from the proof of Lemma~\ref{lem:dtq-cross}.
It agrees with both displayed sources on $c_X,c,c_Z$.

The same translation of the middle zero mode by
$-i\pi\beta\bar\sigma$ is made on $R$. We give conservative phase
bounds for this argument. After convolution in
\eqref{eq:dtwist-step}, the $r_j$ and $-r$ terms, including
the vertical shift, add at most $\pi\beta+o(1)$ to the middle
fields when the cut jump is unsmoothed. Its extra Poisson smoothing
costs at most another $\pi\beta$, by the bound on $S$.
The shared $B_o$ term adds at most $\pi\beta/2$ there.
On the outer fields the $s_j$ high-frequency differences cost
at most $\pi\beta$ plus an arbitrarily small error by separation,
exactly as in Lemma~\ref{lem:dtq-cross}, and the $C$ term costs
at most $3\pi\beta/2$. These bounds persist on the tails by
probability convolution. Thus the absolute phases of the shifted
interface potentials, now scalar between fixed jumps, are at
most $6\kappa$ plus an arbitrarily small error, and the bulk
phases at most $5\kappa$ plus that error. This verifies the
contours. The estimates include interpolation to the shifted
fields. For a derivative comparing the two shifted scalar
integrals one extra point on an interface or in the bulk
costs at most a further $2\kappa$ in any potential. The strict
margin follows from $8\kappa<\pi/2$.

The scalar prefactors after the translations stay bounded at
fixed separation. The real diagonal terms cancel their Wick
subtractions up to errors tending to zero, and the real
off-diagonal terms on the two sides have the same limit.
This includes the shared $B_o$ terms, since $r B_o=0$ and
the real covariance of the two outer fields converges off the
diagonal to the common marginal covariance. The logarithmic
difference of the imaginary contraction factors tends by
\eqref{eq:dtwist-step} to
\[
     i\pi k\bar\sigma\sum_j s_j-i\pi\beta C(m-\bar\sigma).
\]
Indeed for each middle insertion the difference of the two
contractions with the switching outer charges is $-2i\beta$
times that parameter times the left side of
\eqref{eq:dtwist-step} at its angle. At coincidence the sine
kernels vanish, also for the Poisson-smoothed cut charges.
The shared outer insertion has identical limiting contractions
with the middle insertions on the two sides. The vertical shift
of the common smooth source adds
$-i\pi\beta\bar\sigma(\beta\sum s_j+C)$, leaving exactly
$-i\vartheta m$.

Off the marks the total differences of field shifts on the two
outer fields tend to zero, and on the middle fields tend to
$-i\pi\beta\sigma$ as in Lemma~\ref{lem:dtq-cross}. This remains
true with the cut smoothing removed last. The displacement
differences along the two outer tails tend to zero at every
fixed positive distance, by the conditional mean formula.
As in \eqref{eq:dtq-last}, the differences of coefficients in
the shifted scalar potentials are dominated at fixed separation
by a constant times
\[
 \left(1+|2\sin(\theta/2)|^{-8k}\right)
        \prod_j |2\sin((\theta-\xi_j)/2)|^{-4k},
\]
with an extra $e^{-x/2}$ on the tails after increasing the constant.
These loose exponents allow the bulk parameter $2\beta$. The bounds
are integrable since $8k<1$ and the marks stay separated.
The one-extra-point comparison by differentiation, now with
Lemma~\ref{lem:dtwist-thermal}, proves convergence of the
difference of the remaining integrals. In particular no total
variation estimate on the limiting magnetic measure is needed.
This proves \eqref{eq:dtwist-cut}, since the normalization
$c_\psi^2$ from the two ground-state limits is nonzero.
\end{proof}

\subsection{The two scalar functions}

\begin{proof}[Proof of Theorem~\ref{th:dtwist}]
The first assertion on the base strip and the bound there are
Lemma~\ref{lem:dtwist-removal}. For the off-diagonal path
$p=-1,q=+1$, the phase in \eqref{eq:dtwist-cut} is one and
$B_o=0$. The ground-state relations at the two unmarked ends
give
\begin{equation}\label{eq:dtwist-open}
 q(v)[K_{-+}(z,w)]_{C,-\beta}
      =q(w)[K^\natural_{-+}(z,v)]_{-\beta,C}.
\end{equation}
Thus the quotients $[K_{-+}(z,w)]_{C,-\beta}/q(w)$ agree on the
overlaps of the rational strips, by using also $v=w$.
Call the resulting entire function $O_C(z)$. Each path has
an odd number of jumps, hence the function changes sign under
$z\mapsto z+i\pi$. Taking rational $w$ tending to $\Re z$
in Lemma~\ref{lem:dtwist-removal} proves \eqref{eq:dtwist-bounds}.

Next take $z=v=w$ real rational. In the two diagonal identities
of Lemma~\ref{lem:dtwist-cut} multiply by $e^{i\vartheta p}$ and
sum over $p$. The spin sum on the reflected side is the adjoint
of $Q(z+i\kappa)+Q(z-i\kappa)$, equal to the same operator,
by \eqref{eq:dtq-tri}. Acting on the ground state at the left
end gives the scalar $t_0(z)q(z)$ before taking $\delta\downarrow0$.
After division by $q(z)>0$, we obtain
\[
        t_0(z)F_C(z)
        =e^{i\vartheta}[K_{++}(z,z)]_{C,-\beta}
            +e^{-i\vartheta}[K_{--}(z,z)]_{C,-\beta}.
\]
The first column sum in the triangular reduction and then the
trace give
\begin{align*}
 [K_{++}(z,z)]_{C,-\beta}&=F_C(z-i\kappa)-q(z)O_C(z),\\
 [K_{--}(z,z)]_{C,-\beta}&=F_C(z+i\kappa)+q(z)O_C(z).
\end{align*}
These identities hold first for fixed smooth marks by the
pointwise triangular reduction and then by
Lemma~\ref{lem:dtwist-removal}. Substitution proves
\eqref{eq:dtwist-TQ} for rational real $z$. Analytic continuation
gives it for $|\Im z|<\kappa$. As in Theorem~\ref{th:dtq},
solving successively for the upper or lower translate extends
$F_C$ to the plane without division.
\end{proof}

\section{Uniform estimates for the transfer of a spin at a marked point}
\label{sec:spin-supplement}

We give additional details for the passages to the limit in
Lemmas~\ref{lem:dtq-cross}, \ref{lem:dtwist-removal}
and~\ref{lem:dtwist-cut}. In particular we obtain a modulus of continuity
for the two smoothed insertions and separate the three approximations
in the proof of the cut identity. All angular integrals use $dm_0$.
Put
\[
 d(t)=\min\{1,|2\sin(t/2)|\},\qquad
 \mathcal U(I)=\limsup_{T\to\infty}\limsup_{s\downarrow0}
                         \limsup_{h\downarrow0}|I_{h,s,T}|.
\]
Here the finite integrals include $e^{2ET}$ and the two tails of
Appendix~\ref{sec:dtwist-thermal}. The limits run over the meshes
and integer $T$ used there. For the open chain with Fourier tests
in Appendix~\ref{sec:dtq}, omit the tails, the normalizing factor and
the limit in $T$. All estimates below also apply along subsequences.
The estimates for a single insertion pair hold for the whole range
$0<k<1/20$, $|C|<3\beta$ of Theorem~\ref{th:dtwist}.

\subsection{Estimates before integration over the angles}

We first specify the uniformity in the angular trace comparison.
In the scalar comparison at an interface let $a(\theta)$ denote
the fraction of the unshifted real potential retained there. A common
lower fraction may be used for all interfaces. Write
\[
 P=\prod_{\text{interfaces}}(2+A+B+A^{-1}+B^{-1}).
\]
Here $A,B$ are the two positive coefficients before the reduction.
A factor in a contour translation that is independent of the fields
will always be estimated separately.

\begin{lemma}\label{lem:spin-uniform}
Assume the comparison hypotheses in
Lemma~\ref{lem:dtwist-thermal}, and suppose that for some fixed
$D_0$ and fixed number $l$ of angles, possibly varying with the mesh,
\[
 0<a(\theta)\le1,\qquad
 -\log a(\theta)\le
 D_0\left(1+\sum_{j=1}^{l}|\log d(\theta-\xi_j)|\right).
\]
Assume a strictly positive infimum at each fixed mesh. For the
integral $I$ of the spin evolution, including any fixed number of
constant spin contractions between its factors,
\[
                  \mathcal U(I)\le D P^{D}.
\]
The same estimate holds with the supremum over the allowed angles,
the insertion radius and all bounded auxiliary multipliers
\emph{inside} the successive upper limits. At fixed $s,T$ and all
sufficiently small $h$ the bound holds with a constant depending on
$s,T$. In the case without tails the assertion holds under the
hypotheses of Lemma~\ref{lem:dtq-open}.
\end{lemma}

\begin{proof}
We spell out the bounds for the frozen trace $Z_h$ used on the
right of the angular H\"older inequality. For a constant fraction
$a\in(0,1]$, they have the form
\begin{equation}\label{eq:spin-frozen-rev}
 Z_h\le D_{s,T}P^D a^{-D},\qquad
 \limsup_{h\downarrow0} Z_h\le D P^D a^{-D}.
\end{equation}
The second assertion holds along varying parameters converging to
a positive fraction. In the first, remove the bulk damping by
eigenvalue monotonicity before removing the pin. An extra factor
$e^{b c(x_0)}$ on a resulting free tail contributes
$e^{b c(0)+b^2x_0/2}$. The exponential weights in the constants
and the Hermite expansion of Lemma~\ref{lem:dtq-open} give the
first bound. Each use of a negative moment with exponent $p$ costs
at most a fixed constant times $(aA)^{-p}$ or $(aB)^{-p}$.
The powers can thus be chosen independently of $s,T$.

For the second bound we give the weighted operator argument in
detail. Decrease the tail coefficients to constants $\chi_j$
on the unit intervals as in Lemma~\ref{lem:dtwist-thermal}.
Condition~\eqref{eq:dtwist-chi} gives
$\sum_j(1-\chi_j)\le D_1$ by summing two geometric series.
At fixed $s,T$ pass to convergent subsequences of these finitely
many constants, the extra radius, the tilts and the fraction.
The frozen integrals converge to the corresponding scalar products.
Indeed after multiplication by $e^{-L|c|}$ at the start of a tail,
$L>1+|b|$, the tail vectors are dominated in $L^2$ by the Brownian
exponential moment times $e^{-(L-|b|)|c|}$. Convergence on bounded
sets of $c$ follows by the stationary second-moment argument of
Appendix~\ref{sec:qnorm}, also for time sums with coefficients
$\chi_j$ and a varying Brownian evaluation by path continuity.
One can first truncate the Brownian maximum to justify multiplication
by its exponential, and remove the truncation by its Gaussian tail.
The compensating positive weight preserves trace-norm convergence
on the smoothed scalar interface by the bound
\[
 \|e^{L|v|}p_s(v-c)\|_{L^2(dv)}
 \le e^{L|c|}\|e^{L|v|}p_s(v)\|_{L^2(dv)}.
\]

To bound the limiting products, put $W_l=e^{l|c|}$ and let
$U_t(\chi)$ be the evolution with strength $4\pi u\chi$.
For $t\le1$ and $l\ge0$,
\[
 \| W_{-l} U_t(\chi) W_l\|
 \le \E e^{l|B_t|}\le 2e^{l^2/2}.
\]
Indeed the positive kernel is dominated by free evolution, and
$|c'|-|c|\le |c'-c|$ gives the bound by the Schur test.
For a full unit interval with $\chi\ge1/2$ one also has
$\|U_1(\chi)W_l\|\le D_l$. To see this, by symmetry put the weight
at the initial end. Let $m$ be the free oscillator Mehler density,
and $V$ the integrated interaction including its coefficient.
The square of the interacting endpoint density is bounded by the
free density times the endpoint density with weight $e^{-2V}$,
by conditional Cauchy--Schwarz. Integrating against the two
endpoint measures and bounding the heat density by its supremum
gives
\[
 \|W_l U_1(\chi)\|_{\rm HS}^2
 \le D \int_{\R}e^{2l|c|}
     (\E_{\rm stat} m^2)^{1/2}(\E_c e^{-4V})^{1/2}\,dc .
\]
Here the first expectation uses the stationary joint law of the
two oscillator endpoints. It equals the integral of $m^3$ against
independent marginals and is finite by the Mehler determinant in
Lemma~\ref{lem:dtwist-thermal}. In the second expectation the
oscillators start in stationarity and the Brownian constant starts
at $c$. The estimate~\eqref{eq:qthermal-pin} and Jensen in radial
time give $\E_c e^{-4V}\le D_p e^{-p\gamma |c|}$ for every $p>0$
uniformly for $\chi\ge1/2$.

Propagate backwards with the terminal norm
$\|W_{-1}1\|_2$. At a point insertion increase the inverse weight
rate $l$ by $|b|$, using
$\|W_{-l-|b|} e^{bc} W_l\|\le1$. On each full interval with
$\chi_j\ge1/2$ remove any current weight by the preceding
Hilbert--Schmidt bound. At most two such removals are needed.
There are at most $2D_1$ intervals with $\chi_j<1/2$, and the
interval split by the insertion costs at most two extra pieces.
Use the Schur bound on these and on the final free piece of
length $s$. All other intervals cost at most $e^{-\chi_j E}$
by the variational principle. After multiplying by $e^{ET}$
the tail norm with inverse weight rate $1+|b|$ is therefore
uniformly bounded. At the interfaces choose $L$ larger than
this rate plus the maximum linear tilt. Theorem~\ref{prop:qbounded}
gives
\[
 \|W_L Q_{aA,aB} W_L\|
 \le D_L a^{-L/\beta}(A^{-L/\beta}+B^{-L/\beta}).
\]
The inverse weights bound the inner multipliers by one, and the
middle free evolution is contractive. This proves the second
bound in~\eqref{eq:spin-frozen-rev} uniformly for $s,T$.
For chains without tails use Lemma~\ref{lem:dtq-open} directly.

Finally, for fixed $s,T$ subtract from $\log Z_h(\theta)$ the
function
\[
  D D_0\left(1+\sum_{j=1}^{l}|\log d(\theta-\xi_j)|\right).
\]
Increase $D$ to cover both powers in~\eqref{eq:spin-frozen-rev}.
The remainder is bounded above by $\log D_{s,T}+D\log P$.
Along any sequence take a subsequence on which the angles converge.
Off the finitely many limiting angles the fractions stay away from
zero. The second frozen estimate bounds the pointwise upper limit
of the remainder by $\log D+D\log P$, by compactness at that
angle. The subtracted function has constant integral and converges
almost everywhere. Upper Fatou and the angular trace inequality
give the claim. This proof works for arbitrary sequences of the
allowed parameters, hence also for suprema.
\end{proof}

We will use the lemma after differentiation in a deterministic
coefficient. If two potentials or generators with the same
remaining linear source are interpolated affinely, the derivative
in the interpolation parameter inserts a single Wick exponential
at a time $\theta$, possibly with a matrix unit. For a tail term
it also gives a sum with the radial cell lengths as weights.
At fixed mesh this is Duhamel's formula on continuous field paths.
For the ensuing contour translation, keep the constant part of
the new source, including its Brownian increment on a tail, in
the integral. The oscillator part of its self-contraction cancels
its Wick subtraction up to a bounded amount by
Appendix~\ref{sec:dtq-limits} and the variance estimate preceding
Lemma~\ref{lem:dtwist-removal}. Contraction with any fixed smooth
source is bounded by absolute summation. An interface point adds
at most $\pi\beta/2+o(1)$ to the imaginary part of each field,
and a tail point adds at most $\pi\beta+o(1)$. The latter affects
only the opposite field at a single interface and only the middle
fields for two interfaces. The real shifts add one logarithm in
the hypothesis of Lemma~\ref{lem:spin-uniform}, and the shifts
on a tail decay as $D e^{-|x-x_0|/2}$ outside distance one from
their source. Thus when the phase margins hold on both translates
and along this last contour, the integral left after taking out the
coefficient difference is uniformly bounded by that lemma.
Convex interpolation preserves each common Hermitian upper bound.

For clarity, the contour identity for a point on a tail follows
by using its conditional Gaussian innovations as well as the
endpoint oscillators in~\eqref{eq:dtq-shift}. At fixed $h,s,T$
only finitely many radial sites occur. For every site pair the
oscillator covariance series is absolutely summable, since the
large-frequency variances are $O_h(n^{-1})$ before the Fourier
factor $1/n$. The resulting truncated deterministic shifts converge
uniformly, preserving any strict phase margin. The finite Gaussian
contours can consequently be translated and the truncation removed
by Gaussian exponential integrability and Jensen's bound on the
unrestricted constants. The Brownian increments have never been
translated. In particular a factor $e^{b^2 x_0/2}$ from a free
Brownian tilt occurs only in the preliminary estimate at fixed
$T$.

\subsection{A quantitative comparison at one interface}

\begin{proposition}\label{prop:spin-cutoff-rate}
Let $B$ and $(a,b)$ be as in Lemma~\ref{lem:dtwist-removal}.
For $0<\delta,\delta'\le1$ one has
\begin{align*}
 &\left|\langle M_a^\delta\psi,B M_b^\delta\psi\rangle
       -\langle M_a^{\delta'}\psi,B M_b^{\delta'}\psi\rangle\right|\\
 &\hspace{25mm}\le D e^{D|\Re z|}|\delta-\delta'|^{1-6k}.
\end{align*}
The same bound holds with $\delta'=0$ interpreted as the limit.
\end{proposition}

\begin{proof}
Insert the tails, translate the nonconstant parts of the two marks
and keep $ac_X+bc_Y$. The scalar Wick factors cancel exactly
since the mixed sine contraction at zero vanishes at every mesh.
The initial interface phase is bounded by $2\kappa$ in the scalar
case and $\kappa$ on the spin diagonal. The two cut charges add
at most $2\kappa$ at the interface and $3\kappa$ in the bulk.
The differentiated point adds at most $\kappa$ at the interface
and $2\kappa$ in the bulk, up to a vanishing error.
Thus~\eqref{eq:dtwist-margin} applies, and the differentiated
integrals are bounded as above.

After the mesh limit the deterministic shifts are linear
combinations of the real and imaginary parts of
\[
 H_y(t)=-\log(1-e^{-y+it}),\qquad y=x+\delta,
\]
where $x=0$ on the interface and $x>0$ on a tail. At $y=0$ take
the limit off $t=0$. The estimates
\[
 |\Re H_y(t)|\le D+|\log d(t)|,\qquad
 |\partial_y H_y(t)|\le D e^{-y}/d(t)
\]
follow from $|1-re^{it}|^2=(1-r)^2+4r\sin^2(t/2)$.
In the real part of an interface exponent the total logarithmic
coefficient is at most $\beta(|a|+|b|)\le4k$.
In a bulk exponent it is at most $2\beta\max(|a|,|b|)\le6k$,
since the other contraction is imaginary. Write
$\Delta=|\delta-\delta'|$. The difference of any two corresponding
exponential coefficients, apart from their unshifted constants,
is bounded by
\begin{equation}\label{eq:spin-coeff-rate}
 D e^{-x/2} d(t)^{-6k}\min(1,\Delta/d(t)).
\end{equation}
Indeed use the derivative on $d(t)\ge\Delta$ and the sum of
the moduli elsewhere. On $x\ge1$ use the derivative on both sets,
since the denominator there is bounded away from zero.

For passing to the first limit, the cruder bound
$D e^{-x/2}d(t)^{-6k}$ follows at finite mesh from the cosine
estimates and the decay on the tails. For a radial sum identify
each term with a function constant on its cell. At each fixed
$s,T$ this gives an integrable majorant, including the preliminary
bound of Lemma~\ref{lem:spin-uniform}. After $h\downarrow0$ use
the uniform version of the lemma with~\eqref{eq:spin-coeff-rate}.
The radial integral is bounded independently of $s,T$, and
\[
 \int d(t)^{-p}\min(1,\Delta/d(t))\,dm_0(t)
       \le D_p\Delta^{1-p}\qquad(0<p<1)
\]
by splitting at $d(t)=\Delta$. The scalar coefficients and the
factor $P^D$ cost at most $D e^{D|\Re z|}$ in the indicated
strips. Lemma~\ref{lem:dtwist-smooth} and the ground-state limit
give the two stated matrix elements times $c_\psi^2$. Division by
this positive constant proves the estimate.
\end{proof}

\subsection{A single estimate for the cut identity}

\begin{proposition}\label{prop:spin-cut-error}
Use $R_\delta,L_\delta,r,m$ of Lemma~\ref{lem:dtwist-cut}
and fix $1<\rho<J_0$. For every integer $N\ge1$ and every
$\eta=2\pi/M$ with $M\ge8$ an integer,
\begin{equation}\label{eq:spin-cut-error}
 |R_\delta-e^{-i\vartheta m}L_\delta|
 \le D\rho^{-N}+D_N\eta^{1/3}+D_{N,\eta}\delta^{1-8k}
           \qquad(0<\delta\le1).
\end{equation}
The constants may depend on $v,w,z$ and the fixed physical
parameters. They are independent of the regulating sequences.
For the two open Fourier tests of Lemma~\ref{lem:dtq-cross}
with $k<1/10$, the successive upper limit of the absolute difference
is bounded by $D\rho^{-N}+D_N\eta^{1-2k}$.
\end{proposition}

\begin{proof}
Work with the lattice integrals until all comparisons have been
made. The power series is in the common jump multiplier $j$ of
Appendix~\ref{sec:dtq}. Translate just the cut sources, leaving
their constant parts. Their contractions at coincident angle
have zero imaginary part. Their real self-contractions cancel
the Wick subtractions up to a bounded error, and the mixed
term vanishes because the cut charges occupy different field
families. Lemma~\ref{lem:spin-uniform} and the phase margin give
a uniform estimate on $|j|\le\rho$. Cauchy's estimate makes the
remainder at $j=1$ at most $D\rho^{-N}$ in the successive upper
limits.

For each degree $n\le N$ use labeled angles on the cube with
chronological reordering and weight $1/n!$. Partition the circle
into $M$ cells starting at the cut, and exclude labels in the same
or adjacent cells as one another or the cut. The first and second
variation kernels, prior to any restriction of the other angles,
are bounded respectively by
\begin{align*}
 D d(\xi)^{-4k},\qquad
 D d(\xi-\xi')^{-2k} d(\xi)^{-4k} d(\xi')^{-4k}.
\end{align*}
These estimates hold in the successive upper limits uniformly
for $\|j\|_\infty\le\rho$. At fixed $s,T$ the corresponding
bounds hold with $D_{s,T}$ at all small meshes. Indeed transfer
the indicated one or two point sources together with the cut
sources. The powers are the real contractions, at most $2k$
between two jumps and $\beta(|C|+\beta)\le4k$ from a jump to
the cut. The phases on the spin diagonal and in the bulk are
at most $5\kappa+o(1)$. Lemma~\ref{lem:spin-uniform} applies
to the residual integral including the matrix units.
For the unmarked Fourier tests simply drop the two cut powers.
The spin diagonal phase is then at most $3\kappa+o(1)$.
In that case use $J_0$ of \eqref{eq:dtq-margin}, available for
$k<1/10$.

We justify using these estimates for the excluded part of the
cube. Expand the indicator of the union by inclusion-exclusion.
In each intersection retain one constraint and mark the one or
two variables in it. Each other constraint is a sum of at most
three cyclic equalities of cell labels. Write an equality as
$\mathbf1_{\{i=j+b\bmod M\}}=\E[\epsilon_i\epsilon_{j+b\bmod M}]$
with a fresh family of independent symmetric signs for each
equality. Conditional on the signs, all remaining angle factors
separate and have modulus at most one. Integrating the remaining
$n-l$ variables, $l=1,2$, is the mixed derivative at zero of the
$l$-point variation kernel in their $n-l$ multiplier directions.
This follows by expanding the finite-mesh chronological evolution
on the labeled cube. Cauchy's bound on the polydisc with radii
$\rho/(2n)$ is therefore independent of $M$. The retained
constraint has measure $O(\eta)$ in the marked variables.
The two displayed majorants are in $L^{3/2}$, since H\"older
with three equal exponents requires only $18k<1$.
H\"older on the retained constraint gives $D_N\eta^{1/3}$.
Without the cut, direct integration gives $D_N\eta^{1-2k}$.
This treats the excluded configurations without taking absolute
values separately inside a long ordered product.

On the remaining set the angles and the cut are mutually
separated by at least $\eta$. We compute the scalar factors of
the two translations explicitly. Use the common middle source
$L_*+C c+B_o c_Z$ from Lemma~\ref{lem:dtwist-cut} with a fixed
small smoothing width for $L_*$ depending on $N,\eta$. The
unrestricted constants agree in the two sources since
$\sum_j r_j=r$. Use also the vertical translation
$-i\pi\beta\bar\sigma$ of $c$ on the right. In the following
calculation $S_y=\Im H_y$, with $S_0=S$ and $S_y(0)=0$, and
\[
  \mathcal S_\delta(t)=\sum_j r_j S(t-\xi_j)-r S_\delta(t).
\]
For $t$ away from the cut and jumps, after $h\downarrow0$ and
$s\downarrow0$ the right minus left imaginary field displacement
on either middle field, including the vertical translation, is
\[
 -2i\beta \mathcal S_\delta(t)-i\pi\beta\bar\sigma
   =-i\pi\beta\sigma(t)+2i\beta r(S_\delta(t)-S(t)).
\]
Indeed the upper block from a middle field to $Z$ has sine
kernel $-iS$, and the lower block to $X$ has $+iS$.
The two middle-to-middle and the two outer-to-outer real
kernels have the same respective limits. The shared $B_o$ term
therefore cancels from the difference. The outer displacements
agree, as do the mean displacements along the two attached tails.
These statements are at fixed $\delta>0$ and use the covariance
formulas of Appendix~\ref{sec:dtq}. The diagonal shifts in the two
potentials cancel the term $-i\pi\beta\sigma(t)$ on each interface.

In the scalar factors the real contractions also agree in this
limit. For the cut self-contractions this uses $rB_o=0$, so that
the two contributions to the last cut charge never require a
cross subtraction. The imaginary part of the exponent difference,
written with its factor $i$, is
\begin{align*}
 &-2ik\sum_i s_i \mathcal S_\delta(\xi_i)
 -2i\beta C \sum_j r_j S_\delta(-\xi_j)
 -i\pi\beta\bar\sigma\Big(\beta\sum_i s_i+C\Big).
\end{align*}
The factor two in the first two terms is the difference of the
opposite sine kernels. Each mixed pair occurs once in the
half-variance. In the second term both cut charges are smoothed,
but their mutual sine kernel at zero is identically zero.
By~\eqref{eq:dtwist-step},
$\mathcal S_0(\xi_i)=-\pi\bar\sigma/2$ and
$\sum_j r_j S(-\xi_j)=\pi(m-\bar\sigma)/2$.
Using $|\partial_y H_y(t)|\le D/d(t)$ on the separated set gives
\[
             -i\pi\beta C m + O_{N,\eta}(\delta).
\]
Thus the phase is exactly $e^{-i\vartheta m}$ in the limit.
The jump coefficients have identical signs, since the factor
$(-1)^{\mathbf1_{\{p\ne q\}}}$ in $K^\natural$ cancels
$(-1)^n$ from conjugation. For a trace $n$ is even.

We give the bounds allowing the comparison of these translated
integrals. With the cut jump unsmoothed, the convolution of
\eqref{eq:dtwist-step} and the vertical translation give an
imaginary displacement bounded by $\pi\beta$ on a middle field,
up to a vanishing error. A Poisson smoothing of that jump changes
this bound by at most $\pi\beta$, and the shared outer charge
adds at most $\pi\beta/2$. On an outer field the separated
$s_j$ sources after subtraction of $L_*$ cost at most $\pi\beta$
plus an arbitrarily small error. In fact outside the disjoint
$\eta/3$ neighborhoods each difference of sine kernels is
uniformly small when the width of $L_*$ is small. Inside such a
neighborhood only its own kernel difference can be large, and
both kernels are probability averages of $S$. The middle cut
charge adds at most $3\pi\beta/2$ there. The bounds persist
under the radial probability convolutions on the tails.
Including the spin diagonal, the resulting phases are bounded
by $6\kappa$ at either interface and $5\kappa$ in the bulk up
to arbitrarily small errors. They hold on the straight Gaussian
contour and during the subsequent constant translation, since
$|(\sigma-\bar\sigma)/2+\ell\bar\sigma|\le1$ for $0\le\ell\le1$.
The extra differentiated point costs at most $2\kappa$,
so $8\kappa<\pi/2$ suffices between fixed jumps.

For any coefficient of a shifted potential on either side use
the integrable envelope
\[
 D_{N,\eta}\, d(t)^{-8k}\prod_j d(t-\xi_j)^{-4k}.
\]
Indeed each jump supplies at most $\beta$ times a logarithm
to the real part of a field, the cut charges supply at most
$4\beta$ times a logarithm in total, and the largest bulk
coefficient is $2\beta$. On a tail the \emph{difference} of
coefficients has an extra factor $e^{-x/2}$ for $x\ge1$.
These bounds hold before the mesh limit. After the first two
limits, the difference on each tail is zero and the difference
at each interface is bounded by that same envelope times
\[
                   D\min\{1,\delta/d(t)\},
\]
by the residual sine term above. Interpolate the coefficients
and apply the one-point differentiation estimate after
Lemma~\ref{lem:spin-uniform}. At fixed $s,T$ the preliminary
bounds permit upper Fatou in $h$. The subsequent bounds are
uniform in $s,T$, including the integrable radial factor.
On $|t|<\eta/3$ in circular distance the product over the
jumps is bounded and the integral costs $D_{N,\eta}\delta^{1-8k}$.
Elsewhere the last minimum is at most $D_\eta\delta$ and the
remaining separated singularities are integrable uniformly in
the angles. The scalar prefactor error costs only
$D_{N,\eta}\delta$, since the translated integrals are bounded
by Lemma~\ref{lem:spin-uniform}. When $n=0$ the same calculations
use a constant spin and empty sums.

There are finitely many signs and degrees in this comparison.
Taking the prescribed operator and ground-state limits for each
fixed $\delta$ and dividing by $c_\psi^2>0$ gives
\eqref{eq:spin-cut-error}. Without the cut sources take
$r=C=B_o=0$. The corresponding residual sine term vanishes,
the phase is one, and the outer Fourier phases have identical
limiting displacements in each of their finitely many modes.
Here the phases before and after the extra interface insertion
are bounded by $3\kappa$ and $4\kappa$, respectively, up to
arbitrarily small errors. This gives the asserted bound in the
larger range $k<1/10$.
\end{proof}

Taking first $\delta\downarrow0$, then $\eta\downarrow0$, then
$N\to\infty$ proves~\eqref{eq:dtwist-cut}. In particular the
off-diagonal component has $m=0$ and no residual phase. For the
diagonal sum, multiplication by $e^{i\vartheta p}$ removes the
phase on the reflected side. At $z=w$ the column sums of the
generator~\eqref{eq:dtq-gen} are both $-V_{w-i\kappa}$, since
$-e^{i\kappa sr}+2i sr\sin\kappa=-e^{-i\kappa sr}$.
The trace of the evolution is~\eqref{eq:dtq-tri}. Consequently
the first column sum subtracts $qO_C$ from $F_C(z-i\kappa)$
to give the $++$ entry, and the trace adds $qO_C$ to
$F_C(z+i\kappa)$ to give the $--$ entry. These two signs yield
$+2i\sin\vartheta\,qO_C$ on the right of~\eqref{eq:dtwist-TQ}.

\section{A simultaneous limit for the two insertions}
\label{sec:marked-supplement}

We give a quantitative version of the two limits in
Appendix~\ref{sec:matrix-factor} and Section~\ref{sec:bridge-compare}.
It also gives a direct lower bound for one of the two coefficients.
Fix $0<k=\beta^2<1/20$ and a unit-radius ground state. Use the
notation of \eqref{eq:matrix-split}, with $|C|\le\beta$,
$D=\pm\beta$, $d=(C-D)/\sqrt2$, $b=(C+D)/\sqrt2$ and
$\eta=\sqrt2\beta$. Constants in the estimates may depend on
$\beta$, this ground state and fixed $A_0,K_0>0$.

\subsection{An estimate relative to the leading factor}

\begin{proposition}\label{prop:marked-diagonal}
Let $A\ge A_0$, $0<B\le K_0/A$ and
$N=\max(1,A^{1/(1+k)})$. With $\omega=1-4k$ we have
\begin{equation}\label{eq:marked-diagonal}
 |F_s(C,D;A,B)-F(C,D;A,B)|
 \le C_* J_A N^{CD}(sN)^\omega,\qquad 0<s\le N^{-1}.
\end{equation}
The estimate holds with the conjugate covariance and with the
imaginary displacements conjugated. In particular it applies to
the other rapidity end after interchanging $A,B$ and replacing
$D$ by $-D$.
\end{proposition}

\begin{proof}
We use \eqref{eq:matrix-shift} and the differentiated estimate
\eqref{eq:matrix-insert}. We improve the endpoint estimate and
integrate the displacement derivatives separately on the arc of
length $2/N$ about zero and on its complement.

\smallskip\noindent\textbf{Endpoint vectors.}
For either displacement in \eqref{eq:matrix-endg} and
$0<s'\le s\le1$, we claim
\begin{equation}\label{eq:marked-endpoint}
 \|e^{D_0|c|}(\psi_{g(s)}-\psi_{g(s')})\|_2
           \le C_{D_0}s\qquad(D_0>0).
\end{equation}
Use \eqref{eq:matrix-complexpsi} with the same $T,\chi$ for both
arguments. Write $z=(t,\theta)$, $0\le t\le T$, with periodic
angular distance and
$\rho(z)=\min(1,\sqrt{t^2+|\theta|^2})$.
Let $b_t(s)=\chi(t)P_tg(s)$. The real logarithmic coefficients
have absolute sum at most $2\beta$. The derivative of
$\log(1-e^{-t-s+i\theta})$ in $s$ is bounded by $C_*/\rho(z)$,
also after adding $1/N$ to the width. Thus, for either sign,
\[
 \left|e^{\pm\gamma b_t(s)}-e^{\pm\gamma b_t(s')}\right|
             \le C_* s\,\rho(z)^{-1-4k}.
\]
For fixed starting constant $c$, with the initial oscillators
stationary, we have
\[
 \left\|\int \rho(z)^{-1-4k}M_\gamma^\pm(dz)\right\|_3
                 \le C_* e^{\gamma |c|}.
\]
Indeed the Brownian covariance is bounded on this time interval.
The third moment after removing $e^{3\gamma|c|}$ is bounded by a
constant times
\[
 \int \prod_{j=1}^3 \rho(z_j)^{-1-4k}
          \prod_{i<j}\rho(z_i-z_j)^{-4k}\,dz_1\,dz_2\,dz_3 .
\]
This follows first with angular Poisson smoothing by the
logarithmic covariance bound, then by truncating the weight and
using Fatou's lemma. The first product is in $L^{3/2}$ since
$\tfrac32(1+4k)<2$. The second belongs to $L^3$ by H\"older on
its three pairs since $36k<2$. In particular the difference of
the two damping factors, after division by $e^{\gamma|c|}$, has
$L^3$ norm at most $C_*s$. Here we used
$|e^{-v}-e^{-w}|\le |v-w|$ for $\Re v,\Re w\ge0$.

The drift in \eqref{eq:matrix-complexpsi} changes by $O(s)$ in
its Gaussian norm since $\chi'$ is supported away from zero.
The density $Z_g$ therefore changes by $O(s)$ in every fixed
finite $L^p$, by differentiating the exponential on the segment
of drifts. Apply conditional Jensen and then H\"older under
$e^{-|c|}dc$ times the free path probability. For the damping
difference use the exponents $3,12,12$ in the $L^2$ product bound
for that difference divided by $e^{\gamma|c|}$, $Z_g$, and
$e^{(D_0+\gamma+1/2)|c|}\psi(X_T)$. The last norm is finite by
the weighted ground-state estimates and the Gaussian constant
increment. The density difference uses just the bounded damping.
This proves \eqref{eq:marked-endpoint} uniformly in $N$.

\smallskip\noindent\textbf{The displacements.}
Write $a=1/N$, $\theta\in[-\pi,\pi]$, $x=|\theta|$, and use a
dot for the difference of the data at widths $s,s'$, where
$0<s'\le s\le a$. At every intermediate point of the line
segment joining these data,
\begin{align*}
 e^{\eta|\Re u|}&\le C_*(1+a/x)^{2k},&
 e^{\eta|\Re v|}&\le C_* x^{-4k},\\
 |\dot u|+|\dot v|&\le C_*\log(1+s/x),&
 |\dot u|&\le C_*sa/x^2 .
\end{align*}
For the first inequality use the quotient
$|1-e^{-s-a+i\theta}|/|1-e^{-s+i\theta}|$.
It is at most $1+C_*a/x$ by the triangle inequality and at least
$e^{-a/2}$ by writing the squared denominator as
$2e^{-s}(\cosh s-\cos\theta)$. For the second use the
single-logarithm bound on each term of $h_s+h_{s+a}$.
The difference bounds follow by integrating the first and
second width derivatives of the complex logarithm, bounded by
$C_*/(v+x)$ and $C_*/(v+x)^2$ at width $0<v\le2$.
For the last bound the two integrations have lengths at most $s$
and $a$, because $u$ only contains the difference of the two
logarithms and its harmonic conjugate.

Since $\int_0^\infty t^{-p}\log(1+1/t)\,dt<\infty$ for $0<p<1$,
these estimates give
\begin{align*}
 \int |\dot u|e^{\eta|\Re u|}\,dm_0
  &\le C_*\left(a^{2k}s^{1-2k}
                +sa\int_a^\pi x^{-2}\,dx\right)
        \le C_* a(s/a)^{1-2k},\\
 \int |\dot v|e^{\eta|\Re v|}\,dm_0
  &\le C_* s^{1-4k}.
\end{align*}
In \eqref{eq:matrix-insert} the two coefficients are
$AN^{-k}\le N$ and $BN^k\le C_*/N$. The cost of changing both
displacements is consequently at most $C_* J_A(sN)^\omega$.
This step uses the factor $N^{-k}$ in the first line of
\eqref{eq:matrix-insert}. It comes from the retained Wick
subtraction of the low frequencies in the $U$ insertion.

For the remaining source, Parseval gives
$\|\dot L\|_2\le C_*sN^{3/2}$. The disk of radius
$\sqrt N/\|\dot L\|_2$ in the direction $\dot L$ stays within
the bounds of Theorem~\ref{th:matrix-tilt}. Cauchy's estimate
costs $C_*J_A sN$, with zero cost if $\dot L=0$.
The two endpoint changes cost $C_*J_A s$ by
\eqref{eq:marked-endpoint}. For $0\le v\le 1/N$ the scalar
$(1-e^{-2v-2/N})^{-CD}$ is comparable to $N^{CD}$, also for
$CD<0$, and its logarithmic derivative is bounded by $C_*N$.
This proves the bound in \eqref{eq:marked-diagonal} for
$F_s-F_{s'}$ by \eqref{eq:matrix-shift}. Sending $s'$ to zero
proves the assertion. All estimates are unchanged by conjugation.
\end{proof}

\subsection{Direct convergence inside the rapidity strip}

For fixed circumference $R>0$ use the normalized rapidity
variable of Theorem~\ref{th:bridge-main}. Write $F^{(s)}(t)$ for
\eqref{eq:bridge-fj} with any $s>0$ and put
$\Delta=(C^2+\beta^2)/2$. In particular $|C\beta|\le\Delta\le k$.

\begin{corollary}\label{cor:marked-strip}
The functions $F^{(s)}$ have a locally uniform limit on a
neighborhood of $|\Im t|\le 2\phi$. This limit satisfies
\begin{equation}\label{eq:marked-strip}
  |e^{h_R(t)}F(t)|\le C_R e^{\Delta|\Re t|}
                         \qquad (|\Im t|\le 3\phi).
\end{equation}
More precisely, with $x=\Re t$, on this larger closed strip,
\[
 |e^{h_R(t)}(F^{(s)}(t)-F(t))|
 \le C_R e^{\Delta|x|}(s e^{|x|})^{(\omega-3\Delta)/4}
                       \qquad (0<s\le e^{-|x|}).
\]
\end{corollary}

\begin{proof}
In Theorem~\ref{th:dnormal} we can use $m=8$, since
$8\kappa<\pi$ and $4\phi<\pi/(2+4k)$. Thus
$\|e^{h_R(t)}\mathbf Q_R(t)\|\le C_R$ on the lines of heights
$\pm4\phi$ by \eqref{eq:circle-large}. The same holds in between
by the strip maximum principle of
Proposition~\ref{prop:bridge-pl} applied to scalar matrix elements,
using $8\phi<\pi$ and Theorem~\ref{prop:qbounded} for growth.
For real $|\lambda|\le\beta$, Gaussian translation gives
\[
 \|V_\lambda^{(s)}\psi\|_2^2
  =e^{\lambda^2\|h_s\|^2}
      \|e^{\lambda c}\psi_{2\lambda h_s}\|_2^2\le C_* s^{-\lambda^2}
                \qquad(0<s\le1)
\]
by Lemma~\ref{lem:matrix-shiftstate}. Consequently the smooth
matrix element after multiplication by $e^{h_R}$ is bounded by
$C_Rs^{-\Delta}$ throughout this strip.

For real $x$ choose the larger coefficient and its $N$, so
$1\le N\le C_R e^{|x|}$ and
$e^{h_R(x)}J_{\max(A,B)}\le C_R$.
For $s/2\le s'\le s\le1$ we have
\[
 e^{h_R(x)}|F^{(s')}(x)-F^{(s)}(x)|
       \le C_R e^{\Delta |x|}(s e^{|x|})^\omega .
\]
When $sN\le1$ this is \eqref{eq:marked-diagonal}. Otherwise
use the uniform bound $C_R N^\Delta$ on each real-axis term
from Proposition~\ref{prop:matrix-translate} and $s e^{|x|}\ge
1/C_R$. For fixed $x$ apply three-lines on either side of zero to
\[
 \frac{e^{h_R(t)}(F^{(s')}(t)-F^{(s)}(t))}
      {\cosh^2(t-x)} .
\]
The denominator has no zeros there. The real boundary bound is
$C_R e^{\Delta |x|}(s e^{|x|})^\omega$, since
$\Delta+\omega<2$. On the other boundary the bound is
$C_R e^{\Delta |x|}(s e^{|x|})^{-\Delta}$. At $t=x+iy$,
$|y|\le3\phi$, the interpolation fraction is at most $3/4$.
For $s e^{|x|}\le1$ the resulting exponent of $s e^{|x|}$ is
at least $(\omega-3\Delta)/4\ge(1-7k)/4>0$.
Summation over successive halvings, with an arbitrary final
ratio in $[1/2,1]$, gives the stated error and local uniform
convergence. Starting at $s=e^{-|x|}$ proves
\eqref{eq:marked-strip}.
\end{proof}

This proves the scalar point limit needed in
Theorem~\ref{th:bridge-ratio} directly from the unmarked operator
estimates and the real displacement calculation. The equation
with the open spin still uses the crossing identity of
Section~\ref{sec:dtwist}.

\subsection{A uniform nonzero coefficient and comparison at two radii}

For $A\ge1$ put $N=A^{1/(1+k)}$ and use
$\mathcal H_A(d,b;s)$ to denote the right side of
\eqref{eq:circle-drop-H}, with $d,b$ treated as separate
parameters in \eqref{eq:matrix-split}. Only the displacement $u$
and the source $L$ occur here.

\begin{lemma}\label{lem:marked-positive}
There are $b_*>0$ and $c_{\rm pos}>0$ depending only on $\beta$ such that
\[
 \mathcal H_A(d,b;s)\ge c_{\rm pos}
 \quad\text{for } A\ge1,\ s>0,\ d,b\in\R,\ |d|\le\eta,\
                                       |b|\le b_* .
\]
\end{lemma}
\begin{proof}
At $b=0$ use the probability $\nu_A$ of
Appendix~\ref{sec:aq-real}. The logarithm of the integrand in
the expectation for $\mathcal H_A$ is
\[
 d c_U+d h_<\cdot U_{\rm osc}
       -A\big(\mathcal C_\eta(U+d h_>)-\mathcal C_\eta(U)\big).
\]
The linear terms have mean zero by field inversion. By rotation
invariance and inversion the mean of either signed Wick measure
is $(-\partial_A\log J_A)dm_0$. Differentiation is justified by
the damping at $A/2$. Jensen gives
\[
 \log\mathcal H_A(d,0;s)\ge
 - A(-\partial_A\log J_A)
       \int\big(\cosh(\eta d h_>)-1\big)\,dm_0 .
\]
The first factor $A(-\partial_A\log J_A)$ is at most
$2(\log J_{A/2}-\log J_A)=O(N)$ by convexity and
\eqref{eq:circle-large}. The integral is $O(1/N)$.
Indeed for $|\theta|\le1/N$ the quotient estimate in the proof
of Proposition~\ref{prop:marked-diagonal} bounds the integrand
by $C_*(N|\theta|)^{-2k}$. On the complement
$|h_>|\le C_*/(N|\theta|)$ and one uses the quadratic bound for
$\cosh v-1$ at bounded $v$. This gives a uniform positive lower
bound at $b=0$.

For fixed real $d$ the function of $b$ is holomorphic and
uniformly bounded on $|b|<2\eta$ independently of $A,s,d$
in the stated ranges. In fact
$|\eta\Im u|\le 2\eta^2\pi/2<\pi/2$,
$\int |u|^2\,dm_0=O(1/N)$ and
$\int|\Re L|^2\,dm_0=O(N)$ there. In
Theorem~\ref{th:matrix-tilt} take the unused $V$ displacement
to be zero and let $B\downarrow0$ on compact constant-mode
tests with oscillator vacuum. Testing on normalized indicators
of $[-M,M]$ at the two ends and letting $M\to\infty$ gives the
scalar bound as in Proposition~\ref{prop:circle-drop}.
For fixed $A,s$ the integral is holomorphic by Gaussian
exponential moments and the positive damping margin.
Cauchy's estimate gives a uniform derivative bound on
$|b|\le\eta$. Angular reflection makes the function real at real
$b$. Reducing $b_*$ now proves the lemma.
\end{proof}

For the fusion take just the smooth scalar
\[
 H^\#_{C,D}(A)=\mathcal H_A\big((C-D)/\sqrt2,(C+D)/\sqrt2;N^{-2}\big).
\]
Then, uniformly for $0<B\le K_0/A$ as $A\to\infty$,
\begin{equation}\label{eq:marked-fuse}
 \frac{F(C,D;A,B)}{J_A(N/2)^{CD}}
       = H^\#_{C,D}(A) U_{\rm unit}(C+D)+o(1).
\end{equation}
Indeed \eqref{eq:marked-diagonal} permits replacement of the
point limit by the width $N^{-2}$ at cost $O(N^{-\omega})$
in this quotient. At that width the scalar in
\eqref{eq:matrix-shift} divided by $(N/2)^{CD}$ is
$1+O(N^{-1})$. The two endpoints converge in weighted $L^2$
by Lemma~\ref{lem:matrix-shiftstate} to
$e^{(C+D)c/2}\psi_{(C+D)h_0}$ and
$e^{-(C+D)c/2}\psi_{-(C+D)h_0}$, respectively.
Use the uniform bound for $T/J_A$ to replace them by the limits.
Proposition~\ref{prop:circle-drop} on these fixed vectors then
gives \eqref{eq:marked-fuse}, since inversion carries the second
limit to the first. This argument requires no inverse moments
of a Wick mass with a singular deterministic weight.

Here is the resulting alternative to the nonvanishing argument in
Proposition~\ref{prop:bridge-R}. The proof of
Theorem~\ref{th:bridge-ratio} applies throughout
$\beta/2<C<\beta$. Indeed $CQ>1/2$, $0<c=C\beta\le k$,
$w-w^{-1}\ne0$ and \eqref{eq:marked-strip} gives the required
growth with $\Delta\le k<9/20$. The same Laurent exclusions
therefore hold, and the resolvent estimate applies at every real
charge. Take $C$ in an open interval immediately to the left of
$\beta$ such that $(\beta-C)/\sqrt2<b_*$. For $D=-\beta$ the
lemma gives $H^\#_{C,-\beta}(A)\ge c_{\rm pos}$. Write
$a_\pm(R,C)$ for the two limits of $e^{-C\beta t}F(t)/q_R(t)$.
By \eqref{eq:aq-uniform} and \eqref{eq:marked-fuse},
\[
 a_\pm(R,C)=r^{-\Delta}L_{\mu_\beta}^{\pm C\beta}
    U_G(C\pm\beta;R,\mu_\beta)\lim_{A\to\infty}H^\#_{C,\pm\beta}(A).
\]
In this display $A$ names the larger coefficient at the relevant
end. It runs through a full half-line, so existence of each limit
on the left gives existence of the corresponding scalar limit
on the right at any one fixed radius. The power of $r$ follows
from $\pm C\beta-(C\pm\beta)^2/2=-\Delta$.
Thus $a_-(R,C)>0$ on this interval and
\eqref{eq:bridge-b} gives $a_+(R,C)>0$. Comparing two radii
cancels the common scalar in each sign and gives
\[
 \frac{a_\pm(R,C)}{a_\pm(R_0,C)}
  =\left(\frac{R_0}{R}\right)^\Delta
        \frac{U_G(C\pm\beta;R,\mu_\beta)}
             {U_G(C\pm\beta;R_0,\mu_\beta)} .
\]
Dividing the two equalities and using \eqref{eq:bridge-b}
gives the second period in the proof of
Theorem~\ref{th:comparison} on this interval. For $k<1/20$
the interval just below $\beta$ is admissible in \textup{(M)}.
Only the
real-analytic continuation of the final one-point quotient is
needed to extend that period.

\smallskip\noindent\textbf{Check at the interaction charge.}
For $C=\beta,D=-\beta$ we have $d=\eta$, $b=0$.
The low-frequency square completion, now just in the ordinary
Gaussian $U$, gives
\[
 e^{-k\|h_<\|^2}\mathcal H_A(\eta,0;s)
      =\E_{\nu_A}[{:}e^{\eta U_s(0)}{:}].
\]
Average over the angle and take $s\downarrow0$ at fixed $A$.
The signed Wick mass converges in oscillator $L^2$. In the
constant mode the $L^2$ norm of the damping decays faster than
any given exponential by the negative moments of either signed
mass. Thus the limit on the right is $-\partial_A\log J_A$
by sign symmetry. Consequently
\[
 H_{\beta,-\beta}(A)=(1-e^{-2/N})^{-k}(-\partial_A\log J_A),
 \qquad
 \lim_{A\to\infty} H_{\beta,-\beta}(A)
   =\frac{\pi}{2^{k+2}(1+k)L_{\mu_\beta}\sin\phi}.
\]
Indeed \eqref{eq:circle-large} gives
$\log J_A=-\pi N/(4L_{\mu_\beta}\sin\phi)+O(1)$.
Bounding the derivative by the two secants at $(1\pm\epsilon)A$
and then sending $\epsilon\downarrow0$ justifies the differentiated
leading term. Equation~\eqref{eq:matrix-factor} compared with
\eqref{eq:marked-fuse} gives the same limit for
$H^\#_{\beta,-\beta}$ since $U_{\rm unit}(0)=1$.

\section{The small-circumference coefficient from the GGV field}\label{app:uv}

\subsection{The spectral gap in the ultraviolet limit}
\label{sec:ggvuv}

\begin{proposition}\label{prop:ggvuv}
Take $0<\gamma=2\beta<2$, $\mu>0$, $T=\log(1/R)$, $L=QT$,
$r=R/(2\pi)$ and $u=\mu r^{\gamma Q}$. Conjugate the time-$L^2$
semigroup at unit radius by the unitary dilation
$f(c,\varphi)\mapsto\sqrt L f(Lx,\varphi)$. As $T\to\infty$ it
converges in Hilbert--Schmidt norm to the tensor product of the
time-one killed Brownian semigroup on $(-1,1)$, extended by zero,
and the projection onto angular constants. Hence the lowest two
energies multiplied by $L^2$ tend to $\pi^2/8$ and $\pi^2/2$,
respectively. The dilated normalized positive ground state
converges in $L^2$ to
$\mathbf1_{\{|x|<1\}}\cos(\pi x/2)$.
\end{proposition}

\begin{proof}
Use the free path representation of Appendix~\ref{sec:ggvenergy}.
Put $a_0=\mu(2\pi)^{-\gamma Q}$, so $u=a_0e^{-\gamma L}$.
The spacetime chaos measures
$Z_\sigma(dv\,d\theta)=e^{-\sigma\gamma B_v}M^\sigma_\gamma(dv\,d\theta)$
depend only on the stationary angular field, have mean $dv\,d\theta$,
and their masses on a unit slab have negative moments of every order.
This follows from the Fourier construction and GGV Lemma~2.4,
using finite exponential moments of the Brownian maximum on a fixed slab.

Take $c=Lx$, $B_v=L b_{v/L^2}$ with $b$ standard Brownian motion
on $[0,1]$. The path weight is
\[
 W_L=\exp\left\{-a_0\sum_{\sigma=\pm1}\int_{[0,L^2]\times\mathbb T}
  e^{-\gamma L(1-\sigma(x+b_{v/L^2}))}\,dZ_\sigma\right\}.
\]
For every fixed $x$, $W_L$ converges in probability to
$W_*=\mathbf1_{\{\sup_{0\le t\le1}|x+b_t|<1\}}$. Indeed, condition
on $b$. A path staying inside with positive margin gives conditional
expectation of $-\log W_L$ tending to zero, by the mean measure.
A path crossing outside by a positive margin on some interval
gives a unit slab in $v$ with a coefficient tending exponentially
to infinity. Stationarity and positivity of the mass there suffice.
The event of equality at the boundary is null by the reflection principle.
For $|x|\ge4$ and $L\ge2$ we also have $\mathbb E[W_L]\le Ce^{-|x|}$.
Keep only the sign of $x$ on the first unit slab, where the coefficient
is at least $a_0e^{\gamma L|x|/4}$ if
$\sup_{v\le1}|B_v|\le L|x|/2$. Use negative moments of this slab
mass and the Gaussian tail of the supremum.

The free dilated kernel is
$k_L((x,\eta),(y,\xi))=p_1(y-x)K_{L^2}(\eta,\xi)$, with $p_1$
the standard Gaussian density and $K_{L^2}$ the angular Mehler
kernel. The interacting kernel is $k_L$ times the conditional mean
of $W_L$ given the endpoints. By conditional Jensen, replacing
$W_L$ by $W_*$ has squared Hilbert--Schmidt error at most
\[
 \int_{\mathbb R}\mathbb E\left[
 k_L((x,\varphi_0),(x+b_1,\varphi_{L^2}))|W_L-W_*|^2\right]dx=o(1).
\]
Indeed the kernel has uniformly bounded second moment under the
free path law by the third Mehler moment against independent endpoints
as in Appendix~\ref{sec:ggvenergy}. Use Cauchy--Schwarz and the tail
bound just proved. The replacement gives the killed semigroup times
the angular Mehler semigroup, which tends in Hilbert--Schmidt norm
to projection onto constants. The Dirichlet eigenvalues on $(-1,1)$
and spectral convergence prove the assertions.
\end{proof}

\subsection{The Liouville quantization condition and the ultraviolet coefficient}
\label{sec:ggvwall}

We derive the expansion to all orders in
$1/\log(1/R)$ for a fixed nonzero insertion parameter. The idea is to match two
Liouville primary states across the middle of the zero-mode interval.
The method also determines their normalization, needed for the
one-point function. The Liouville formulas used here apply to each
separate exponential interaction.

Take $0<\gamma=2\beta<2$ and $\mu>0$ fixed. Write
\[
 \ell=\gamma^{-1}\log(1/u)=Q\log(1/r)-\gamma^{-1}\log\mu,\qquad
 \mathcal R_1(Q+iP)=-e^{i\delta(P)},\qquad \delta(0)=0
\]
with $\mathcal R_1$ from \eqref{eq:lref-coef}. The phase is real and
odd for small real $P$, with
\[
 \delta'(0)=-\beta^{-1}\log B_1-2Q\gamma_{\rm E},
\]
where $\gamma_{\rm E}$ is Euler's constant. For large $\ell$ define $P$
and $D$ by
\begin{equation}\label{eq:wall-phase}
 2\ell P+\delta(P)=\pi,\qquad D=\ell+\tfrac12\delta'(P).
\end{equation}
There is a unique small positive root, analytic in $\ell^{-1}$ near
zero, with $P\sim\pi/(2\ell)$.

Use the three-point constant $C_{\gamma,1}$ of Kupiainen--Rhodes--Vargas
(KRV), \emph{Integrability of Liouville theory: proof of the DOZZ formula},
\cite{KRV}, with Liouville cosmological constant one. In the
notation of KRV (1.11)--(1.12), $\Upsilon=\Upsilon_\beta$ and
$A=B_1\beta^{2-2\beta^2}$. For $0<\alpha<Q$,
\begin{equation}\label{eq:wall-DOZZ}
 C_{\gamma,1}(Q+iP,\alpha,Q-iP)=
 A^{-\alpha/\gamma}
 \frac{\Upsilon'(0)\Upsilon(\alpha)|\Upsilon(iP)|^2}
 {\Upsilon(\alpha/2)^2|\Upsilon(\alpha/2+iP)|^2}.
\end{equation}
This uses $\Upsilon(Q-x)=\Upsilon(x)$.

\begin{proposition}\label{prop:ggvwall}
As $R\downarrow0$,
\begin{align}
 \lambda_\gamma(u)&=\tfrac12P^2+O(e^{-\epsilon\ell}),
 \label{eq:wall-energy}\\
 U_G(\alpha)&=r^{\alpha^2/2}e^{|\alpha|\ell}
 \frac{C_{\gamma,1}(Q+iP,|\alpha|,Q-iP)}{8D}
 \left(1+O(e^{-\epsilon\ell})\right)
 \qquad(0<|\alpha|<Q).
 \label{eq:wall-vertex}
\end{align}
Here $\epsilon>0$ may decrease from one estimate to another and may
depend on the fixed insertion parameter. In particular, for $0<\alpha<Q$,
\begin{equation}\label{eq:wall-coeff}
 U_G(\alpha)\sim
 \frac{\pi^2}{32\ell^3}\,
 r^{\alpha^2/2-Q\alpha}(\mu A)^{-\alpha/\gamma}
 \frac{\Upsilon'(0)^3\Upsilon(\alpha)}{\Upsilon(\alpha/2)^4}.
\end{equation}
\end{proposition}

\begin{proof}
Use $\nu=dc\otimes\mathbb P_{\mathbb T}$ as in
Appendix~\ref{sec:ggvenergy}, with $c$ the zero mode, and write
$\|F\|_\tau=\|e^{-\tau|c|}F\|_{L^2(\nu)}$ for $\tau\ge0$.
We fix a time $t=3$ throughout this proof.

\par\medskip\noindent\textbf{A bound for a pair of endpoint functions.}
Let $I$ be any interval of length one centered at $n$. We use the
following estimate for free paths with a nonnegative random variable $Y$
on the path space, independent of the integration variable $c$.
The two endpoint states are
\[
 X_j(c)=(c+b_j,\eta_j+h_j),\qquad j=1,2.
\]
Here $(\eta_1,\eta_2)$ has the law of the stationary angular process at
times separated by $t$ or $2t$, $h_j$ are fixed smooth shifts, and the
Brownian pair $(b_1,b_2)$ is independent of the angular process. We
use either $(0,B_t)$ or two independent copies of $B_t$. Then
\begin{align}
 &\int_I \mathbb E[|F(X_1(c))G(X_2(c))|Y]\,dc \nonumber\\
 &\qquad\le C_\tau e^{2\tau|n|}\|F\|_\tau\|G\|_\tau
 \big\|Y e^{\tau(|b_1|+|b_2|)}\big\|_{L^4(\mathbb P)}.
 \label{eq:wall-end}
\end{align}
To see this, first absorb the exponential weights and apply H\"older
with powers $4$ and $4/3$. The pair of translated angular variables has
a density in $L^3$ relative to two independent stationary laws. This
follows by the Mehler calculation in Appendix~\ref{sec:ggvenergy}.
For a real mode of correlation $q\le e^{-t}$ and shifts $h,k$ in
variance-one coordinates, completing the square multiplies its unshifted
third moment by at most $\exp(C(h^2+k^2))$. These bounds multiply
since the shifts are smooth. After integration in $c\in I$ the Brownian
pair of positions has a bounded density of total mass one.
Thus the joint endpoint density belongs to $L^3(\nu\otimes\nu)$ with
norm bounded independently of $I$. Applying H\"older with powers
$3$ and $3/2$ to the $4/3$ moment proves \eqref{eq:wall-end}.
The same bound holds for any smaller integration set.

\par\medskip\noindent\textbf{An exponential remainder for one Liouville state.}
Let $K_t$ be the free angular semigroup and $H_t$ the free semigroup
on the whole state space. Write $A_t^+$ for the semigroup with only
the positive exponential at coupling one, so its path weight is
$\exp(-e^{\gamma c}M^+_\gamma(D_t))$ in the notation of
Appendix~\ref{sec:ggvenergy}. It is symmetric by free path reversal.
With $\Phi_z=\Psi^1_{Q+z}$ as in \eqref{eq:lref-psi}--\eqref{eq:lref-weight},
\begin{equation}\label{eq:wall-eigen}
 A_t^+\Phi_z=e^{tz^2/2}\Phi_z .
\end{equation}
For real $z<0$ this follows directly by conditioning
\eqref{eq:lref-psi} at $t$ and removing the drift $z$ by the
Cameron--Martin formula. Both sides are holomorphic for $|\Re z|<\tau$
in the norm $\|\cdot\|_\tau$, by BGKRV Theorem~4.4 and free domination.
Indeed $H_t$ is bounded in that norm by convolution with the Gaussian
density times $e^{\tau|B_t|}$.

We need a uniform expansion near $z=0$. There is $\eta>0$ such that
\begin{equation}\label{eq:wall-plane}
 \Phi_z(c,\varphi)=e^{zc}+\mathcal R_1(Q+z)e^{-zc}+G_z(c,\varphi),
 \qquad \|e^{-\eta c}G_z\|_{L^2(\nu)}\le C,
\end{equation}
for all sufficiently small complex $z$. The same bound holds for
$\partial_z G_z$ after reducing the neighborhood.

Here are details of the remainder estimate. Choose $0<\tau\ll\gamma/8$
and temporarily restrict $|z|<\tau/2$. On cells with $n<0$ apply
\eqref{eq:wall-end} with an arbitrary $L^2$ test function supported in
the cell at the starting point, $G=\Phi_z$ and
\[
 Y=C e^{p\gamma n}M^+_\gamma(D_t)^p,\qquad p=1/8 .
\]
This majorizes the loss of free path weight. Its required moment,
including the Brownian exponential, follows by Cauchy--Schwarz and
the first moment of $M^+_\gamma(D_t)$. Thus
$W_z=(H_t-A_t^+)\Phi_z$ has $L^2$ norm on that cell
$O(e^{(p\gamma-2\tau)n})$. For $n>0$ bound the weight of $A_t^+$
by $C_q e^{-q\gamma n}M^+_\gamma(D_t)^{-q}$ for arbitrary $q>0$,
using GGV Lemma~2.4. From \eqref{eq:wall-eigen}, $\Phi_z$ therefore
decays faster than every exponential on positive cells in $L^2$.
So does $H_t\Phi_z$ there by the Gaussian kernel and angular
contractivity. All estimates are locally uniform in $z$. In particular,
for some $\eta>\tau$ chosen small,
$e^{2\eta |c|}W_z$ is holomorphic in $L^2$ by summing the cell bounds.

Use the Fourier transform in $c$ with kernel $e^{-i\xi c}$. On the
line $\Im\xi=\eta$ the identity
\[
 \widehat\Phi_z(\xi)=
 \left(e^{-t\xi^2/2}K_t-e^{tz^2/2}\right)^{-1}\widehat W_z(\xi)
\]
holds by \eqref{eq:wall-eigen} and the preceding bounds. Move inversion
to $\Im\xi=-\eta$. On the complement of the angular constants the
inverse is uniformly bounded in the strip, since $\|K_t\|$ on that
space is $e^{-t}$. On constants the only poles in the strip are
$\xi=\pm iz$ for small enough $\eta$ and $|z|<\tau/2$. The inverse is
uniformly bounded on the two horizontal lines. The contour shift can
be made against smooth compactly supported tests, since
$\widehat W_z$ is bounded in the closed strip. Plancherel on the new
line gives the remainder bound in \eqref{eq:wall-plane}, holomorphically
in $z$. For $z\ne0$ the residues give coefficients of $e^{zc}$ and
$e^{-zc}$ holomorphic on the punctured disk. For real $z<0$ the first
coefficient is one, since $e^{-zc}\Phi_z\to1$ in angular $L^2$ as
$c\to-\infty$ by \eqref{eq:lref-psi} and bounded convergence.
Comparison on successive unit cells suffices here. The identity theorem
fixes that coefficient on the punctured disk. Reflection
\eqref{eq:lref-psi-reflect} then gives the second coefficient, first
by comparison for real $z>0$ and then by continuation. This proves
\eqref{eq:wall-plane}, including $z=0$ by continuity. Cauchy's estimate
gives the derivative bound. The positive-cell decay for $\Phi_z$
likewise holds for its derivative.

\par\medskip\noindent\textbf{Matching and the spectral gap.}
For small real $P$ set
\[
 F_P(c,\varphi)=i e^{-i\delta(P)/2}\Phi_{iP}(c,\varphi).
\]
This state is real by reflection and complex conjugation, and its
plane-wave part is $2\sin(\delta(P)/2-Pc)$. Take $P$ from
\eqref{eq:wall-phase} and define
\[
 f_+(c,\varphi)=F_P(c-\ell,\varphi),\qquad
 f_-(c,\varphi)=f_+(-c,-\varphi),\qquad
 f=\mathbf1_{c\ge0} f_++\mathbf1_{c<0} f_-.
\]
Both plane-wave parts equal $2\cos(Pc)$. The $L^2$ norm of $f$ is
asymptotic to $2\sqrt\ell$, since on $|c|\le\ell$ its difference from
that cosine has bounded $L^2$ norm by \eqref{eq:wall-plane}, and the
outer tails also have bounded norm. Moreover,
\begin{equation}\label{eq:wall-quasi}
 \|(S_t(u)-e^{-tP^2/2})f\|_{L^2(\nu)}=O(e^{-\epsilon\ell}).
\end{equation}
On $c\ge0$ compare with the exact eigenrelation for $f_+$ under the
translated $A_t^+$. Replacing $f_+$ by $f$ at the terminal point costs
$O(e^{-\epsilon\ell})$ in $L^2$ on terminal positions $[-\ell/2,0]$
by \eqref{eq:wall-plane} and free contraction. More negative terminal
positions cost $O(e^{-\epsilon\ell^2})$ by Gaussian separation.
Indeed the $L^2$ norms of $f_\pm$ on all unit cells are uniformly
bounded, and between cells at distance $d$ the free operator norm is
$O(e^{-d^2/(2t)})$ by the heat kernel bound. The cost of adding the
negative exponential on $c\ge0$ is bounded using \eqref{eq:wall-end}
on each initial cell with
\[
 Y=C e^{-p\gamma(\ell+n)}M^-_\gamma(D_t)^p,\qquad p=1/8 .
\]
The terminal function $f_+$ has uniformly bounded $\|\cdot\|_\tau$
by the cell bounds. Summation proves \eqref{eq:wall-quasi} on this
half-line, and symmetry gives the other half.

The Hilbert--Schmidt limit in Proposition~\ref{prop:ggvuv} gives a gap
of order $\ell^{-2}$ between the first two energies. Indeed $L/\ell\to1$
and the first two nonzero eigenvalues of the limiting semigroup are
$e^{-\pi^2/8}$ and $e^{-\pi^2/2}$. Also $\ell^2 P^2/2\to\pi^2/8$.
Applying the spectral theorem at time $t$ to \eqref{eq:wall-quasi}
therefore proves \eqref{eq:wall-energy} and
\begin{equation}\label{eq:wall-state}
 \|\psi_{\gamma,u}-f/\|f\|_{L^2(\nu)}\|_{L^2(\nu)}
     =O(e^{-\epsilon\ell}).
\end{equation}
The sign is fixed by the common rescaled positive cosine limit.

\par\medskip\noindent\textbf{Normalization from the derivative of the phase.}
In this paragraph differentiate $F_P$ in $P$ at fixed $\ell$,
writing $F=F_P$, $\dot F=\partial_P F_P$. For
$E=\{c\ge-\ell\}$, symmetry and the differentiated
\eqref{eq:wall-eigen} give
\begin{align}
 -tP e^{-tP^2/2}\|\mathbf1_E F\|_{L^2(\nu)}^2
 &=\langle\mathbf1_E F,A_t^+(\mathbf1_{E^c}\dot F)\rangle
   -\langle\mathbf1_E\dot F,A_t^+(\mathbf1_{E^c} F)\rangle .
 \label{eq:wall-flux}
\end{align}
Indeed the two terms with both endpoints in $E$ cancel. The pairings
across the boundary converge absolutely by Gaussian separation and
the $O(1+|n|)$ cell bounds for $\dot F$ from \eqref{eq:wall-plane}.
The portion where either endpoint is at distance $>\ell/2$ from the
boundary is $O(e^{-\epsilon\ell^2})$. In the remaining region we can
replace $A_t^+$ by $H_t$ and $F,\dot F$ by their plane-wave parts at
a cost $O(e^{-\epsilon\ell})$. For the operator replacement use
\eqref{eq:wall-end} with $\tau=0$ and
$Y=C e^{-p\gamma\ell/2}M^+_\gamma(D_t)^p$, restricting the functions
to that region, where their $L^2$ norms grow at most polynomially.
For the state replacements use \eqref{eq:wall-plane} and its derivative.
The free plane-wave integral may again be extended to all pairs across
the boundary by Gaussian separation.

At $c=x-\ell$ the plane-wave parts of $F,\dot F$ are
$2\cos(Px)$ and $2(D-x)\sin(Px)$, respectively. Write the two positions
as $x-\ell,-y-\ell$ with $x,y>0$ and denote the time-$t$ heat kernel by
$p_t$. The terms proportional to $x$ and $y$ cancel by interchange.
The right side of \eqref{eq:wall-flux} becomes, up to the error just found,
\[
 -4D\int_{x,y>0}p_t(x+y)\sin(P(x+y))\,dx\,dy
 =-2DtP e^{-tP^2/2}.
\]
Dividing by $-tP e^{-tP^2/2}$ and doubling the half-norm gives
\begin{equation}\label{eq:wall-norm}
 \|f\|_{L^2(\nu)}^2=4D+O(e^{-\epsilon\ell}).
\end{equation}

\par\medskip\noindent\textbf{Keeping the positive exponential at the insertion.}
By symmetry take $0<\alpha<Q$. Center a slab $[-t,t]$ at the insertion
and pin its Brownian part at zero there. Thus $B_s$ on the two halves
consists of independent Brownian motions run away from the center.
Write $\varphi_s$ for a stationary angular process on this slab,
independent of $B$, and put
\[
 d_s(\theta)=|1-e^{-|s|+i\theta}|,\qquad
 h_s(\theta)=-\alpha\log d_s(\theta),\qquad
 J_\sigma=\int_{[-t,t]\times\mathbb T}
 e^{\sigma\gamma B_s}d_s(\theta)^{-\sigma\alpha\gamma}
 Z_\sigma(ds\,d\theta).
\]
The angular chaos $Z_\sigma$ is as in Appendix~\ref{sec:ggvuv}.
Let $X_\pm(y)=(y+B_{\pm t},\varphi_{\pm t}+h_t)$ and
$\psi^\ell(y,\varphi)=\psi_{\gamma,u}(y+\ell,\varphi)$.
The GGV insertion formula is then
\begin{align}
 \frac{U_G(\alpha)}{r^{\alpha^2/2}e^{\alpha\ell}}
 &= e^{2t\lambda_\gamma(u)}\int_{\mathbb R}e^{\alpha y}
 \mathbb E\Big[\psi^\ell(X_-(y))\psi^\ell(X_+(y))
 e^{-e^{\gamma y}J_+-e^{-2\gamma\ell-\gamma y}J_-}\Big]\,dy .
 \label{eq:wall-insert}
\end{align}
To obtain this from the last part of Appendix~\ref{sec:ggvenergy}, undo
the Cameron--Martin shift of the Brownian part of the insertion. This
restores its unnormalized factor $e^{\alpha(c+B_t)}$ at the center of a
slab initially parametrized by $[0,2t]$. Set $c+B_t=y+\ell$ in the
Lebesgue integral and reverse the increments of the first half. Only the
angular shift $h_s$ remains.

Denote by $\mathcal B_\alpha(F,G)$ the integral on the right of
\eqref{eq:wall-insert} with the two endpoint functions replaced by $F,G$
and the $J_-$ term omitted, without the prefactor $e^{2t\lambda_\gamma(u)}$.
For sufficiently small $\tau>0$ the form is bounded by
$C\|F\|_\tau\|G\|_\tau$, and so is the form retaining the $J_-$ term.
Their difference is bounded by
$C e^{-\epsilon\ell}\|F\|_\tau\|G\|_\tau$.
Indeed, for $y$ on a cell centered at $n$, use
\[
 e^{-e^{\gamma y}J_+}
 \le
 \begin{cases}
 1,&n<0,\\
 C_q e^{-q\gamma n}J_+^{-q},&n\ge0.
 \end{cases}
\]
For the difference multiply by $C e^{-2p\gamma\ell-p\gamma n}J_-^p$.
All negative moments of $J_+$ are finite by retaining a ball away
from the center, and $J_-$ has a finite first moment since
$d_s^{\alpha\gamma}$ is bounded. The variable $J_+$ is finite almost
surely by the annular estimate in Appendix~\ref{sec:ggvenergy}.
Choose $0<p<1/8$ and $\tau>0$ with $2\tau+p\gamma<\alpha$, and take
$q$ sufficiently large. H\"older gives the fourth moments required in
\eqref{eq:wall-end}, and the resulting bounds sum over the cells.

By \eqref{eq:wall-state} and \eqref{eq:wall-norm},
\[
 \|\psi^\ell-F_P/(2\sqrt D)\|_\tau=O(e^{-\epsilon\ell}).
\]
In fact the translated matched function coincides with $F_P$ on
$y\ge-\ell$, and the remaining weighted tail is exponentially small by
the cell bounds. Since $F_P$ is real and differs by a unit phase from
$\Phi_{iP}$, the right side of \eqref{eq:wall-insert} is
\begin{equation}\label{eq:wall-form}
 \frac{e^{tP^2}}{4D}\mathcal B_\alpha(\Phi_{iP},\Phi_{-iP})
 +O(e^{-\epsilon\ell}).
\end{equation}

\par\medskip\noindent\textbf{The three-point integral.}
We show for small complex $z,w$ that
\begin{equation}\label{eq:wall-triple}
 \mathcal B_\alpha(\Phi_z,\Phi_w)=
 \tfrac12e^{t(z^2+w^2)/2}C_{\gamma,1}(Q+z,\alpha,Q+w).
\end{equation}
First take $z,w<0$ real with $\alpha+z+w>0$. Continue the stationary
angular process and the two Brownian motions to the whole cylinder.
Inserting \eqref{eq:lref-psi} at the endpoints continues the positive
interaction on both half-lines. On each side the endpoint shift
$h_t$ propagates under the angular process to $h_s$ for $|s|>t$,
as seen from its Fourier series. The endpoint factors include
$e^{(z+w)y+zB_{-t}+wB_t}$. Cameron--Martin therefore inserts drift $z$
on the left half of the slab and $w$ on the right, extending the drifts
already present in \eqref{eq:lref-psi} beyond the slab. Thus, writing
$v_s=z$ for $s<0$ and $v_s=w$ for $s>0$, the left side of
\eqref{eq:wall-triple} equals
\begin{align*}
 e^{t(z^2+w^2)/2}\int_{\mathbb R} e^{(\alpha+z+w)y}
     \mathbb E[e^{-e^{\gamma y}\rho}]\,dy,\qquad
 \rho=\int_{\mathbb R\times\mathbb T}
 e^{\gamma(B_s+v_s|s|)}d_s(\theta)^{-\gamma\alpha}
 Z_+(ds\,d\theta).
\end{align*}
The random mass $\rho$ is precisely KRV (2.17) for the charges in
\eqref{eq:wall-triple}. Indeed, in $x=e^{s+i\theta}$ the GFF of KRV
(2.1) has the law of $B_s+\varphi_s$, by direct comparison of
covariances. The measure in KRV (2.3)--(2.4) becomes
$e^{\gamma B_s-\gamma Q|s|}Z_+$, from the area factor
$|x|_+^{-4}d^2x=e^{-2|s|}ds\,d\theta$ and subtraction of the
Brownian variance. The kernel in (2.17) supplies
$e^{\gamma(Q+v_s)|s|}d_s(\theta)^{-\gamma\alpha}$.
The change of variables follows on compact annuli by the usual
uniqueness of subcritical variance-normalized chaos, then by exhaustion.
Integrating in $y$ gives
$\gamma^{-1}\Gamma((\alpha+z+w)/\gamma)
\mathbb E[\rho^{-(\alpha+z+w)/\gamma}]$.
This is half the structure constant by KRV (2.17) and Theorem~2.4.
The factor two in KRV originates in their (2.5).

The form bound and weighted analyticity of the primary states give
holomorphy of the left side of \eqref{eq:wall-triple} near $(0,0)$.
The DOZZ denominator is nonzero there. Continuation in each variable
proves \eqref{eq:wall-triple}. Substitution in \eqref{eq:wall-form}
cancels the time exponential. By \eqref{eq:wall-DOZZ} and the simple
zero of $\Upsilon$ at zero, the leading expression is a positive
constant times $\ell^{-3}$ asymptotically. The absolute error in
\eqref{eq:wall-form} thus gives the stated relative error after
decreasing $\epsilon$. This proves \eqref{eq:wall-vertex} and
\eqref{eq:wall-coeff}.
\end{proof}

As a check, at $\alpha=\gamma$ the shift formula for $\Upsilon$
(KRV (12.7)) gives $C_{\gamma,1}(Q+iP,\gamma,Q-iP)=2P^2/(\pi\gamma)$.
This agrees with applying \eqref{eq:ggv-energy} to the leading term
$P^2/2$ in \eqref{eq:wall-energy}, since
$\partial_u P=P/(\gamma u D)$. The proof of the vertex asymptotic
above does not differentiate an error term.

\begin{remark}[A direct check of the normalization needed for the shift]
\label{rem:uvpatch}
One may obtain the ratio of the leading terms without differentiating
the scattering phase or estimating $D$.  The following argument also
explains why no Brownian variance factor survives at the midpoint
in \eqref{eq:wall-insert}.

Translate the constant coordinate of the free slab by its Brownian
increment up to the midpoint before applying a Gaussian shift.
Indeed, writing $b$ for the original Brownian motion on $[0,2t]$,
make the change $c+b_t=y+\ell$ in the Lebesgue integral at each
fixed path. The processes $b_{t+v}-b_t$ and $b_{t-v}-b_t$ for
$0\le v\le t$ are independent Brownian motions under the original
path law. The midpoint vertex in GGV's circle regularization is now
$e^{\alpha(y+\ell)}\epsilon^{\alpha^2/2}
 e^{\alpha\varphi_\epsilon(0,0)}$, in centered slab coordinates.
The tilt thus acts only on the stationary angular field. Its covariance
at separation $(s,\theta)$ is $-\log d_s(\theta)$, whose regular
part at the origin in the flat unit-cylinder metric is zero.
Consequently the variance prefactor tends to one. The two endpoint
translations tend to $h_t$ in the Gaussian Cameron--Martin norm,
and the deterministic factors in the two masses tend to
$d_s^{-\sigma\alpha\gamma}$ off the origin.
For completeness, the contribution from a disk of radius $a$ around
the origin to either shifted mass has $q$th moment bounded by
$C a^{\gamma (Q-\alpha)q-\gamma^2q^2/2}$ for small $0<q<1$
with positive exponent. This follows by the annular estimate of
Appendix~\ref{sec:ggvenergy} and the bound
$C(\operatorname{dist}(\cdot,0)\vee\epsilon)^{-\alpha\gamma}$
for the tilt. The Brownian factor has finite moments independently
of the angular measure. The endpoint product with the weight
$e^{\alpha y}$ converges in $L^1$ at each fixed $\ell$ by the
weighted $L^4$ estimate in Appendix~\ref{sec:ggvenergy} and
Cameron--Martin translation. Multiplication by the bounded Gibbs
weight therefore gives \eqref{eq:wall-insert}, since
$u e^{\pm\gamma\ell}$ equals $1$ and $e^{-2\gamma\ell}$,
respectively.

Put $N_\ell=\|f\|_{L^2(\nu)}$, using the matched function of
\eqref{eq:wall-quasi}. For any fixed $0<\alpha<Q$ use the weighted
norm with $\tau$ as in the bound on $\mathcal B_\alpha$.
Equation~\eqref{eq:wall-state} gives
\[
 \|N_\ell\psi^\ell-F_P\|_\tau=O(e^{-\epsilon\ell}).
\]
Indeed $N_\ell=O(\sqrt\ell)$, and the portion of the translated
matched state differing from $F_P$ lies in $y<-\ell$, where the
uniform cell bounds sum with the weight $e^{-2\tau|y|}$.
The bounds for $\mathcal B_\alpha$ and the omitted negative
interaction, followed by \eqref{eq:wall-energy} and
\eqref{eq:wall-triple}, now give
\[
 \frac{2N_\ell^2 U_G(\alpha)}
      {r^{\alpha^2/2}e^{\alpha\ell}}
 = C_{\gamma,1}(Q+iP,\alpha,Q-iP)+O(e^{-\epsilon\ell}).
\]
For each fixed charge the structure constant is asymptotic to a
strictly positive multiple of $P^2$. The zero of $\Upsilon_\beta$
at zero is simple for every allowed $\beta$, since its shift by
$\beta$ gives $\Upsilon_\beta'(0)=\Upsilon_\beta(\beta)>0$.
Thus for the two charges $\alpha$ and $\alpha+2\beta$ in
$(0,Q)$ the absolute errors here are negligible even after division
by $P^2$, and $N_\ell^2$ cancels exactly. This proves the
probabilistic input to Theorem~\ref{th:circle-uv-ratio} using only
the matched state estimate and the three-point integral.
\end{remark}

\section{The torus trace and its normalization}
\label{sec:IRexchange}

Take $0<\gamma=2\beta<2$, $Q=2/\gamma+\gamma/2$,
$d=\gamma Q=2+\gamma^2/2$ and $\mu>0$ per signed exponential.
Let $r=R/(2\pi)$,
$H_R=r^{-1}H_\gamma(\mu r^d)$ in the unit-radius representation of
Guillarmou--Gunaratnam--Vargas \cite{GGV}.
Denote its lowest eigenvalue by $E_G(R,\mu)=r^{-1}\lambda_\gamma(\mu r^d)$.
We include the free scalar Casimir energy in
\[
  F_G(R,\mu)= E_G(R,\mu)-\frac{\pi}{6R}.
\]
In particular no additive counterterm proportional to $R$ enters this
definition. We write $U_G(\alpha;R,\mu)$ for the GGV one-point function
with physical circle normalization $\epsilon^{\alpha^2/2}$.

With $R,L>0$ define
\[
 \mathcal Z_\mu(R,L)= e^{\pi L/(6R)}\operatorname{Tr} e^{-LH_R}.
\]
On the flat rectangular torus with sides $R,L$ take the Gaussian free
field $Y$ of total mean zero and covariance $G=2\pi(-\Delta)^{-1}$
on the orthogonal complement of constants. Write $M_{\sigma\gamma}$,
$\sigma=\pm1$, for its two chaos masses in the physical normalization,
i.e.\ the limits of
$\int \epsilon^{\gamma^2/2}e^{\sigma\gamma Y_\epsilon(z)}\,d^2z$
for circle averages of radius $\epsilon$. With
$\eta(iu)=e^{-\pi u/12}\prod_{j\ge1}(1-e^{-2\pi uj})$ one has
\begin{equation}\label{eq:IRtorus}
 \mathcal Z_\mu(R,L)
 =\frac{\sqrt{R/L}}{2\pi\eta(iL/R)^2}
 \int_{\R}\E\exp\!\left(-\mu\sum_{\sigma=\pm1}
                     e^{\sigma\gamma c}M_{\sigma\gamma}\right)\,dc .
\end{equation}
We give the trace calculation including the free factor, using the
GGV semigroup and its path representation, Theorems~1.1 and~1.2 of
\cite{GGV}.

Rescale time by $r$ and write $T=L/r$. Cut the loop in two halves.
The trace is the integral of the product of the two half-time kernels
against the free slice measures at the cuts, by the Hilbert--Schmidt
identity. Each kernel is the free transition density times the
conditional mean of the GGV weight given its endpoints. Gluing the
free bridges first gives a real Brownian loop with initial value
integrated against $dc/\sqrt{2\pi T}$ and, for each $j\ge1$, two
independent Ornstein--Uhlenbeck loops of rate $j$. For each real
coordinate the free trace is $(1-e^{-jT})^{-1}$ and the normalized
loop covariance is $\sum_{n\in\mathbb Z}e^{-j|s-s'+nT|}$, by the
Gaussian transition density. This calculation extends from finite
products by independence and convergence of the free trace product.
Equivalently, the finite products of the angular half-time densities
converge in $L^2$ of the endpoint laws, by the same trace product.

Subtract the temporal mean of the Brownian bridge and absorb it into
$c$ by translation of Lebesgue measure. The resulting centered periodic
bridge has covariance $(-\partial_s^2)^{-1}$ on the nonconstant time
modes. The angular loops enter with coefficients
$j^{-1/2}\cos(j\theta),j^{-1/2}\sin(j\theta)$. Fourier expansion of the
periodic covariances therefore gives exactly $G$ in physical coordinates.
The interaction weights glue into the masses in \eqref{eq:IRtorus}.
Indeed on the interior of either half the free loop law before
recentering is locally absolutely continuous with respect to the free
slab law. Thus the same limits of local circle approximations apply.
The Brownian part is continuous, each deterministic seam has zero chaos
mass, and dilating by $r$ contributes $r^{2+\gamma^2/2}$ as required.
The trace prefactor follows from
$(2\pi T)^{-1/2}=\sqrt{R/L}/(2\pi)$ and the two angular factors at each
$j$. The identical calculation with a bounded local observable in a
slab gives the corresponding trace insertion.

For clarity, variance-normalized chaos on the torus is multiplied by
$\exp(\gamma^2 g_{R,L}/2)$ in this convention, where
$g_{R,L}=\lim_{z\to0}(G(z)+\log|z|)$. The torus masses have some moment
of order $p>1$ and all negative moments. On small disks these assertions
follow by Kahane comparison with the free cylinder kernel
$-\log|e^{-z}-e^{-w}|$ plus a sufficiently large independent Gaussian
constant, using GGV Lemmas~2.3 and~2.4. A finite cover suffices for the
positive moment and one disk for the negative ones. In particular the
integrand in \eqref{eq:IRtorus} decays faster than any exponential in
$|c|$, by keeping the sign of $c$ and using $e^{-x}\le C_q x^{-q}$
for $q>0$. This also verifies finiteness in the gluing calculation.
Symmetry follows from rotation of the mean-zero torus field and the
Dedekind identity $\eta(i/u)=\sqrt u\,\eta(iu)$.

\par\medskip\noindent\textbf{Lattice approximation of a fixed torus.}
First take sides commensurable and choose $h$ dividing both. Take the covariance $2\pi\Lambda^\dagger$ on the mean-zero subspace
for the combinatorial Laplacian $\Lambda$ of the periodic grid.
This Gaussian field
has covariance
\begin{equation}\label{eq:IRfourier}
 G_h(x)=\frac{2\pi}{RL}
   \sum_{\substack{p\ne0\\ hp\in[-\pi,\pi)^2}}
 \frac{h^2 e^{ip\cdot x}}{4\sum_{\ell=1}^2\sin^2(h p_\ell/2)},
 \qquad p\in 2\pi(R^{-1}\mathbb Z\times L^{-1}\mathbb Z).
\end{equation}
There is a constant $c_{\rm lat}$ independent of the sides such that, with
$\rho$ the periodic Euclidean distance,
\[
 G_h(0)=\log(1/h)+g_{R,L}+c_{\rm lat}+o(1),\qquad
 G_h(x)=\log\frac1{\rho(0,x)\vee h}+O_{R,L}(1),
\]
and $G_h\to G$ uniformly away from the diagonal. To see this, split
the Fourier weight in \eqref{eq:IRfourier} into
$\chi(hp)|p|^{-2}+h^2 W(hp)$, where $\chi$ is smooth with support
inside the Fourier square and is one near zero. The first part is the
convolution of $G$ with the periodized rescaling of a Schwartz kernel
of integral one. The claims for this part follow by inserting the
local expression $-\log|x|+g_{R,L}+O(|x|)$ and rescaling. For the
log bound one uses local integrability of $\log|x|$ and rapid decay
of the kernel to bound the convolution of
$\log(|x|/(|x_0|\vee h))$ at $x_0$.
The second part is a bounded Riemann sum with $W$ bounded and Riemann
integrable. At zero its limit is universal. Away from zero it tends
uniformly to zero by approximating $W$ in $L^1$ by trigonometric
polynomials, using convergence of the error Riemann sums and discrete
orthogonality.

The variance-normalized chaos masses from the step interpolation
of the discrete field converge jointly, on a fixed torus, to the
corresponding continuum masses. Here and below one may take any
finite number of parameters strictly between $-2$ and $2$.
Couple the real Fourier coordinates
for fixed modes in \eqref{eq:IRfourier} to those of $G$, allowing extra
independent Gaussian coordinates at Nyquist frequencies. The maps
from the common $\ell^2$ of Gaussian coordinates into spatial $L^2$
converge strongly, by convergence on fixed modes and a uniform operator
bound from discrete Parseval and the sine lower bound. The adjoints
also converge on smooth test functions, since frequencies above $N$
contribute operator norm $O(1/N)$ for both maps. The covariance kernels
converge in measure and are square integrable. The normalized masses have uniformly bounded moments of every
order $1<p<4/\gamma^2$ for parameter $\pm\gamma$, and uniform
bounds on all negative moments. Indeed, on each small coordinate disk the step covariance is bounded
above by $\log(1/(|z-w|\vee h))+O(1)$. The free unit-cylinder field
$B_s+\varphi_s$ of GGV with angular frequencies up to
$N=\lceil1/h\rceil$ has the same logarithm up to a bounded error
on a fixed interior chart. This follows by summing
$\sum_{j\le N}e^{-j|s-s'|}\cos(j(\theta-\theta'))/j$,
splitting at the inverse distance and using summation by parts.
An independent Gaussian constant now gives pointwise covariance
domination. The normalized cylinder masses are conditional expectations
of the limiting normalized chaos given the Brownian path and the first
$N$ angular modes. This follows by the Gaussian shift formula for GMC.
Jensen, Kahane comparison and GGV Lemmas~2.3 and~2.4 give the assertion, using one disk for negative moments and a finite
cover for positive moments. Thus Shamov's approximation
theorem (\cite{Shamov}, Theorems~3 and~25) applies to each
sign. The circle approximations on the torus give the same
variance-normalized limit by the same theorem and comparison.
The diagonal calculation converts the lattice limit into the physical
normalization by using the factor
$\exp[-\frac{\gamma^2}{2}(\log(1/h)+c_{\rm lat})]$.

\section{Real analyticity in the interaction exponent}
\label{sec:ac}

We prove a continuation result for the spectral comparison. The
parameter varied here is the exponent of the interaction, so the
usual analyticity of a Laplace transform in its positive coupling is
insufficient.

\begin{theorem}\label{th:ac}
For $R>0$ and any positive real-analytic function $\mu(\gamma)$,
$E_G(R,\mu(\gamma))$ is real analytic for $0<\gamma<2$.
The same is true locally of $U_G(\alpha;R,\mu(\gamma))$ for every
fixed real $\alpha$ of sufficiently small absolute value. The permitted
size of $\alpha$ can be taken uniform on compact subintervals.
\end{theorem}

We work locally near a fixed $\gamma_0\in(0,2)$. The essential estimate
is a holomorphic extension of the real torus integrals
\eqref{eq:IRtorus} to a common neighborhood with
\begin{equation}\label{eq:ac-main}
 |\mathcal Z_{\mu(\gamma)}(R,nR)|\le e^{Cn},\qquad n=1,2,\ldots ,
\end{equation}
and the same bound with one insertion. A direct substitution of complex
$\gamma$ into the continuum Gibbs weight is problematic. At small mesh
the phase of the Wick subtraction is unbounded. We deform a
finite-dimensional contour in successive Gaussian increments. When an
exponential becomes large we remove its phase. A strict inequality
for a small fractional power of the local mass controls the cost,
using precisely subcriticality.

Throughout this proof $b$ denotes an integer mesh refinement factor,
unrelated to the inverse interaction exponent. Constants may depend
on the fixed physical circumference and the center of the parameter
disk. We start with the following Gaussian estimates.
\subsection{Uniform ellipticity of the Gaussian increments}
\label{sec:aq-innovation}

Use the unweighted Euclidean norm on a rectangular periodic grid
in two dimensions. Let $\Lambda=-\Delta$ be the combinatorial
Laplacian (nearest neighbor differences, without mesh factors).
On any grid of $D$ points let $C$ have eigenvalues
\[
 \frac{2\pi}{\lambda}-a \quad(\lambda>0), \qquad
 D\sigma^2-a \quad(\lambda=0)
\]
in the Fourier basis of $\Lambda$, where $0<a\le\pi/16$ and
$D\sigma^2>a$ already on the first grid. The variance of the
unweighted mean thus tends to $\sigma^2$. Denote coarse and fine
grids by subscripts $c,f$. Refine each direction by an integer
factor $b\ge8$, using ordinary periodic bilinear interpolation $P$
from coarse to fine grid.

\begin{lemma}\label{lem:aq-innovation}
The covariance $R=C_f-PC_cP^*$ obeys
\[
 aI\le R\le C_b I
\]
with $C_b$ independent of both side lengths and $\sigma$.
Consequently one can realize the fields successively as
$X_f=PX_c+\xi$, where $\xi$ is independent of $X_c$ and has
covariance $R$.
\end{lemma}

\begin{proof}
On constants $P$ takes the normalized constant to $b$ times the
normalized constant. It preserves mean-zero subspaces, so the
constant eigenvalue of $R$ is $(b^2-1)a$.
On the remaining subspaces we use
\begin{equation}\label{eq:aq-P}
 P^*\Lambda_f P\le\Lambda_c,\qquad
 P^*\Lambda_f^2 P\le(2/b)\Lambda_c^2 .
\end{equation}
Indeed in one dimension the interpolation $P_1$ has norm at most
$\sqrt b$ by Jensen. Its first differences on each subdivided edge
are $1/b$ times the coarse difference. Its second differences are
supported at the original nodes, equal there to $1/b$ times the
coarse second differences. Tensoring the first identity with
interpolation in the other coordinate proves the first inequality
of \eqref{eq:aq-P}. For the second, applying the fine horizontal
Laplacian after $P$ has squared norm on any vector at most $1/b$
times the squared norm of its coarse horizontal Laplacian. Use the
same bound in the vertical direction, the inequality
$\|v+w\|^2\le 2(\|v\|^2+\|w\|^2)$ and the fact that the two coarse
Laplacians are commuting nonnegative operators.

Since $\Lambda_f\le8I$, on the mean-zero subspaces
\[
 P^*(C_f-aI)^{-1}P
 \le P^*\left(\frac{\Lambda_f}{2\pi}
                  +\frac{4a\Lambda_f^2}{(2\pi)^2}\right)P
 \le \frac{\Lambda_c}{2\pi}+\frac{a\Lambda_c^2}{(2\pi)^2}
 \le C_c^{-1}.
\]
By the Schur complement this is the lower bound.

For the upper bound split the fine grid Fourier space into blocks
lying over coarse frequencies $\theta\in[-\pi,\pi)^2$. The fine
frequencies in the block are $(\theta+2\pi m)/b$ modulo $2\pi$
with $m\in\{0,\dots,b-1\}^2$. The normalized Fourier multiplier
column of $P$ has entries
\[
 p_m=b\prod_{\ell=1}^2
 \left[\frac{\sin(\theta_\ell/2)}
 {b\sin((\theta_\ell+2\pi m_\ell)/(2b))}\right]^2,
\]
with removable singularities filled by continuity. This follows by
summing the one-dimensional triangular interpolation kernel in each
variable. As $\theta\to0$, $p_0=b+O_b(|\theta|^2)$ and every other
$p_m=O_b(|\theta|^2)$. The Laplacian symbol
$\lambda(\theta)=4\sum_{\ell=1}^2\sin^2(\theta_\ell/2)$ equals
$|\theta|^2+O(|\theta|^4)$. Thus in
$C_f-(2\pi/\lambda(\theta)-a)pp^*$ the two poles of the $(0,0)$
entry cancel and the other entries are bounded, uniformly over
$\theta\ne0$. At $\theta=0$ the nonconstant fine aliases have
eigenvalues bounded in terms of $b$ and the constant was treated
above. The fixed block size $b^2$ proves the assertion.
\end{proof}
\begin{lemma}\label{lem:aq-variance}
Use the covariance in Lemma~\ref{lem:aq-innovation} on a grid of
$M$ by $nM$ points, $M,n$ positive integers, and denote the bilinear
interpolation of the field by $X^{(M)}(x)$. Uniformly in $M,n,x$,
\[
 \operatorname{Var} X^{(M)}(x)=
       \sigma^2+\frac{\pi n}{6}+\log M+O(1).
\]
In particular between scales $M_j=b^j M_0$ and $M_N=b^N M_0$
the difference of variances is $(N-j)\log b+O(1)$.
\end{lemma}

\begin{proof}
At a grid point write $s_p=\sin(\pi p/M)$ and $L=nM$.
The contribution at frequency zero in the short direction, apart
from the constant and the correction $-a/(ML)$, is
\[
 \frac{2\pi}{ML}\sum_{q=1}^{L-1}\frac1{4\sin^2(\pi q/L)}
     =\frac{2\pi(L^2-1)}{12ML}.
\]
The sum follows by differentiating the cotangent multiplication
identity at zero after removing its pole. For $1\le p<M$, replace
the average over $q$ of $(4s_p^2+4\sin^2(\pi q/L))^{-1}$ by its
integral over one period. The error is at most $C/(L s_p^2)$
by monotonicity on each half period, giving a total error
$O(M/L)$ after summing in $p$ and multiplying by $2\pi/M$.
The integral by the tangent substitution is
$1/(4s_p\sqrt{1+s_p^2})$. Its difference from
$M/(4\pi\min(p,M-p))$ is bounded. Thus the sum over nonzero
short frequencies is $\log M+O(1)$. Finally the variance of
each nearest-neighbor difference is bounded by $2\pi$ by the
Fourier symbol, since the squared first-difference multiplier is
at most the Laplacian symbol. For a convex combination of the four
corners, the variance loss relative to a corner is one half the
weighted average of pairwise increment variances, hence bounded.
\end{proof}

\begin{lemma}\label{lem:aq-covariance}
On the torus of aspect $n$, with short side taken as length one
and mesh $h_j=1/M_j$, let $C_j(x,z)$ denote the covariance of the
bilinearly interpolated field at level $j$, with $z$ a common grid
point of all levels. Write $D(x,z)$ for periodic Euclidean distance.
Then uniformly in $n,N,j,x$ with $j\le N$,
\begin{align}
 C_N(x,z)-C_j(x,z)
 &=\log^+\!\left(\frac{h_j}{D(x,z)\vee h_N}\right)+O(1),
 \label{eq:aq-covchange}\\
 |C_{j+1}(x,z)-C_j(x,z)|&\le \log b+C .\notag
\end{align}
Moreover $|C_j(x,z)-C_j(x',z)|\le C$ for $x,x'$ in one
level-$j$ square. Fixed rescaling of both sides of the torus leaves
these estimates unchanged.
\end{lemma}

\begin{proof}
Take a grid of $M$ by $L=nM$ sites. By translation take $z=0$.
First let $x=(a_1/M,a_2/M)$ be a grid point, with representatives
$|a_1|\le M/2$, $0\le a_2\le L/2$ by reflection. We show
\begin{equation}\label{eq:aq-gridgreen}
 C(x,0)=\sigma^2+\pi n\,B_2(a_2/L)
          +\log^+\!\frac1{D(x,0)\vee M^{-1}}+O(1),
 \qquad B_2(v)=v^2-v+1/6 .
\end{equation}
The shift $-aI$ costs $O(1)$. The line of zero short-direction
frequency with the overall constant excluded contributes
$\pi n B_2(a_2/L)-\pi/(6ML)$. Indeed its difference from the
value at $a_2=0$ follows by solving the periodic one-dimensional
second-difference equation, and the value there was computed in
Lemma~\ref{lem:aq-variance}.

For each $1\le p<M$ put
$\omega_p=2\operatorname{arsinh}(\sin(\pi p/M))$.
The remaining Fourier sum is
\[
 \frac{2\pi}{M}\sum_{p=1}^{M-1} e^{2\pi i p a_1/M}
      \frac{e^{-\omega_p a_2}+e^{-\omega_p(L-a_2)}}
           {2\sinh\omega_p\,(1-e^{-L\omega_p})}.
\]
This follows by periodizing the inverse Fourier coefficients
$e^{-\omega_p|d|}/(2\sinh\omega_p)$ of
$[2\cosh\omega_p-2\cos v]^{-1}$ in the long direction.
For $p\le M/2$ we have $\omega_p\ge c p/M$,
$\omega_p=2\pi p/M+O((p/M)^3)$ and
$\pi/(M\sinh\omega_p)=1/(2p)+O(p/M^2)$.
The periodic images beyond the nearest cost at most
$C\sum_{p\ge1}p^{-1}e^{-c n p/2}=O(1)$, including the symmetric
frequencies. Replacing $e^{-\omega_p a_2}$ by
$e^{-2\pi p a_2/M}$ costs at most $C(p/M)^2$ in each exponential
by the mean value theorem and the bound on $v e^{-cv}$.
Combining $p$ with $M-p$ leaves
\[
 \sum_{1\le p\le M/2}
 \frac{e^{-2\pi p a_2/M}\cos(2\pi p a_1/M)}p+O(1),
\]
allowing a bounded error for the unpaired central frequency.
Increasing $a_2$ by one here and extending the sum to infinity
costs $O(1)$, by summing the first differences up to $M/2$ and
an exponential tail thereafter. The new sum is
$-\log|1-e^{-2\pi(a_2+1)/M+2\pi i a_1/M}|$, which gives the
logarithm in \eqref{eq:aq-gridgreen} up to a bounded error.

The periodically extended function $\pi n B_2(x_2/n)$ has a
uniform Lipschitz bound. The logarithm truncated at mesh $M^{-1}$
varies by at most a constant on any one square. Consequently
\eqref{eq:aq-gridgreen} also holds at every interpolated point
and implies the stated oscillation bound. Subtraction at the two
meshes gives \eqref{eq:aq-covchange} because the long-direction
term cancels.
\end{proof}
\subsection{Exponential moments of local Gaussian functions}

\begin{lemma}\label{lem:ac-mgf}
Let $Z$ be a standard Gaussian vector in dimension at most $d$.
Fix $K\ge1$ and $1<p<2$. For a parameter $R>0$, suppose a real
function $Y$ satisfies
\[
 |Y(Z)-Y(0)|\le K\big((1+\sqrt R)|Z|+|Z|^2\big),
 \qquad |Y(Z)|\le K R^{1/p}e^{K|Z|}\quad\text{if }R<1.
\]
There are $t_0>0$ and $C_0<\infty$ depending only on $K,p,d$ such
that for real $|t|\le t_0$,
\begin{equation}\label{eq:ac-mgf}
 \log \E e^{tY}\le t\E Y + C_0 t^2R .
\end{equation}
If instead $0\le S(Z)\le K(1+R+|Z|^2)$ and $S(Z)=0$ whenever
$R<K^{-1}e^{-K|Z|}$, then, for $0\le t\le t_0$,
\begin{equation}\label{eq:ac-mgf-s}
 \log \E e^{t S}\le C_0 tR .
\end{equation}

For a finite, jointly centered Gaussian family of vectors $(Z_j)_j$
with joint covariance $\Sigma$ and individual covariances $\Sigma_j$,
suppose $\Sigma\le C I$ and $\Sigma_j\ge c I$ with $c>0$.
For $q=C/c$ and arbitrary nonnegative measurable $f_j$,
\begin{equation}\label{eq:ac-decouple}
 \E\prod_j f_j(Z_j)\le
 \prod_j \big(\E f_j(Z_j)^q\big)^{1/q}.
\end{equation}
The joint law can be singular. In particular, blocks of coordinates
may overlap when the joint upper bound accounts for multiplicity.
\end{lemma}

\begin{proof}
Put $W=Y-\E Y$. Write $C_1,C_2,\ldots$ for constants depending
only on the indicated data and take $t_0$ sufficiently small.
If $R<1$ we have both
\[
 |W|\le C_1(1+|Z|^2),\qquad |W|\le C_2 R^{1/p}e^{K|Z|}.
\]
Use the first inequality in the exponential and the second in the
prefactor to obtain
$\E[W^2 e^{|tW|}]\le C_3 R^{2/p}\le C_3 R$.
For $R\ge1$ we have
\[
 |W|\le C_4\big(\sqrt R(1+|Z|)+|Z|^2\big).
\]
If $|t|\sqrt R\le1$ this gives $\E[W^2 e^{|tW|}]\le C_5R$ by
Gaussian integration. In both cases Taylor's inequality
$e^x\le1+x+x^2e^{|x|}/2$ gives \eqref{eq:ac-mgf}. In the remaining
case $R\ge1$, $|t|\sqrt R>1$, absorb the linear term in $|Z|$ by
Young's inequality to get $|tW|\le C_6t^2R+|Z|^2/4$.
The logarithm of $\E e^{|Z|^2/4}$ is at most $(d/2)\log 2$,
which can be absorbed into the coefficient of $t^2R$.

For $R<1$, the support condition gives
$S\le K^2 R e^{K|Z|}(2+|Z|^2)$ while $S\le K(2+|Z|^2)$.
Hence $\E[S e^{tS}]\le C_7R$, giving \eqref{eq:ac-mgf-s} by
integration in $t$. For $R\ge1$, simply bound the logarithm by
$tK(1+R)-(d/2)\log(1-2tK)$.

For \eqref{eq:ac-decouple} we have
$\Sigma\le q\,\mathrm{diag}(\Sigma_j)$. First take smooth bounded
$f_j$ with bounded derivatives and a positive lower bound.
Let $B_s=(B_{j,s})_j$ be a Brownian motion with covariance
$s\Sigma$, and let
\[
 h_j(s,x)=\E f_j(x+\sqrt{1-s}\,Z_j)^q,\qquad
 H_s=\prod_j h_j(s,B_{j,s})^{1/q},\qquad 0\le s\le1.
\]
Each $h_j(s,B_{j,s})$ is a martingale. Writing
$v_j=\nabla\log h_j(s,B_{j,s})$ and $v=(v_j)_j$, It\^o's formula
gives the drift of $H_s$ as
\[
 \frac{H_s}{2q^2}
 \bigg(v^\top\Sigma v-q\sum_j v_j^\top\Sigma_jv_j\bigg)\le0 .
\]
Now $\E H_1\le H_0$ is the desired inequality. Approximation in
each marginal $L^q$, with almost sure convergence along a common
subsequence, and Fatou's lemma yield the result for measurable
functions of finite norm. Truncation gives the general case.
\end{proof}
\subsection{The finite torus and the contour}
\label{sec:ac-setup}

Let the torus be $R$ by $nR$. On the grids $j=0,\ldots,N$, use
$M_j=b^j M_0$ points in the short direction, $n M_j$ in the other,
mesh $h_j=R/M_j$, and the covariance $C_j$ of
Lemma~\ref{lem:aq-innovation} with fixed constant-mode variance
parameter, say one. Use $C_j(x,y)$ also for the interpolated
covariance. Take $X_0$ with this covariance plus a free constant
integrated against $dc$, so the resulting law consists of Lebesgue
measure on the mean and the Gaussian law on the mean-zero modes.
Generate $X_{j+1}=P X_j+\zeta$ with independent increments, each
centered and of covariance $C_{j+1}-P C_jP^*$. The real increments
live on the entire fine grid. These conventions apply to each $n,N$.
All deterministic variance calculations omit the Lebesgue variable.

Write
\[
 l_N=\log(1/h_N)+c_{\rm lat}-a,\qquad
 v_j(x)=l_N-C_N(0,0)+C_j(x,x).
\]
Here $c_{\rm lat}$ is the lattice constant following
\eqref{eq:IRfourier} and $a$ the covariance subtraction from
Lemma~\ref{lem:aq-innovation}. The real lattice integral of interest is
\begin{equation}\label{eq:ac-lattice}
 \int \exp\!\left[\alpha X_N(z)-\frac{\alpha^2}2 l_N
       -\mu h_N^2 \sum_{x,\sigma=\pm1}
              e^{\sigma\gamma X_N(x)-\gamma^2 l_N/2}\right],
\end{equation}
with respect to the law just described, where $x$ ranges over the
terminal grid and $z$ is a fixed node on all grids. We include
$\alpha=0$. For real parameters a Gaussian shift in all increments
after level zero changes the prefactor into
\[
 e^{\alpha X_0(z)-\alpha^2 v_0(z)/2}
\]
and adds $\alpha[C_N(x,z)-C_0(x,z)]$ to $X_N(x)$ in the interaction.
We shall continue this shifted integral. The large variance of the
coarsest field does not enter the shift.

Write $\gamma=s+it$, with $s$ in a compact neighborhood of $\gamma_0$
in $(0,2)$, and fix $1<p<\min(2,4/s^2)$ strictly throughout.
Choose the analytic branch of $\log\mu$ real on the real interval.
A small fixed $\tau>0$ will be chosen below.
At each level let $Y_j$ denote the value of $\gamma X_j$ on the
deformed contour and put
\begin{align}
 u_j^\sigma(x)+i\theta_j^\sigma(x)
   =\log(\mu h_j^2/\tau)-\frac{\gamma^2}2 v_j(x)
       +\sigma\{Y_j(x)+\gamma\alpha [C_j(x,z)-C_0(x,z)]\}.
 \label{eq:ac-phase}
\end{align}
The field $Y_j$ is bilinearly interpolated. Hence the actual interaction
at the terminal nodes equals $\tau\sum_{x,\sigma}
\exp(u_N^\sigma(x)+i\theta_N^\sigma(x))$. At each grid node we enforce
\begin{equation}\label{eq:ac-cone}
 |\theta_j^\sigma|\le\delta(-u_j^\sigma)_+,\qquad
 \Re Y_j=s X_j ,
\end{equation}
where $X_j$ on the right is the real field before deformation.
The positive number $\delta$ will be small, with $|t|/\delta$
sufficiently small. We take $\alpha$ real and small.

\par\medskip\noindent\textbf{Choice of phases.}
At a node, write the two logs in \eqref{eq:ac-phase} as
$-D+iE\pm(A+iT)$.
By Lemma~\ref{lem:aq-variance}, $v_j(x)=\log(1/h_j)+O(1)$.
Thus $D\ge1$ and $|E|\le\delta D/4$ for all $j$, by taking $M_0$
large enough after fixing $\tau$ and then $|t|/\delta$ small enough.
The intervals
\[
 |E+T|\le\delta(D-A)_+,\qquad |E-T|\le\delta(D+A)_+
\]
have nonempty intersection because the sum of their half-lengths is
at least $2\delta D$. Project the proposed $T$ onto this intersection
and adjust $\Im Y_j$ by the projection difference. In the event of a
correction, the maximal value of $u^\sigma+|\theta^\sigma|/\delta$
over the two signs cannot increase. Indeed its value before projection
is positive and at least $\max_\sigma u^\sigma$.
For $j=0$ start with $Y_0=sX_0$ and use the same projection.

\par\medskip\noindent\textbf{A refinement.}
Given $Y_j$, propose at the fine nodes
\[
 \widetilde Y_{j+1}=P Y_j+\gamma\zeta .
\]
Let $\Delta_i$ be the real projection difference just prescribed at
a fine node $i$. Use $Y_{j+1}=\widetilde Y_{j+1}+i\Delta$.
The projection changes only the phase. To implement this contour, split
the innovation into independent real Gaussians
$\zeta=\zeta^{(1)}+\zeta^{(2)}$, with the second of covariance
$(a/2)I$ and the first having the remaining covariance. Deform just
the second variable to
$\zeta^{(2)}+i\Delta/\gamma$. This diagonal Gaussian part makes the
modulus cost local. As a function of all increments this is a
triangular deformation by levels, and at each level the derivative
in the second variables is diagonal.

We justify the continuation at fixed $n,N$. In the original
integration variables let the complex coordinates be $\gamma X_0$
and $\gamma\zeta^{(1)},\gamma\zeta^{(2)}$, with the Gaussian densities
and differentials transformed accordingly. On our contour
$\Im Y_j$ is bounded at all nodes by a deterministic constant
depending on $n,N$. In fact the allowable interval is bounded uniformly
in $A$ and reduces to a singleton when $|A|\ge D$.
The imaginary slopes in the scaled increment coordinates at large
values are therefore $t\zeta^{(1)},-t\zeta^{(1)}$, up to bounded
terms, since $\Delta=-t\zeta+O_{n,N}(1)$. On level zero there is no
unbounded imaginary part. For a fixed parameter in the disk we may
keep the contour in the scaled coordinates fixed in a neighborhood
of that parameter. At a terminal node with large $|X_N|$ the dominant
sign has phase zero at the center parameter. In this neighborhood its
phase stays within $\pi/4$, after shrinking by an amount allowed to
depend on $n,N$. Hence the integrand is absolutely integrable there,
with an integrable local majorant. Indeed the nonconstant Gaussian
directions retain a strictly negative quadratic exponent by
Lemma~\ref{lem:aq-innovation}, provided $|t|$ is small depending on
$b$. The free mean is controlled by the terminal exponentials, since
the terminal mean differs from the initial mean by a linear combination
of Gaussian variables. These bounds also allow the linear insertion.

For each nearby parameter, the straight homotopy from the fixed
contour to the prescribed one is admissible. Their real coordinates in
the scaled variables can be matched by a common positive dilation.
The same two endpoint phase bounds hold at infinity and interpolate
linearly, and the small imaginary slopes retain the Gaussian bounds.
Cauchy's theorem therefore identifies the two integrals. More
explicitly one can apply Stokes' theorem on truncated boxes and pass
to infinity, since the preceding bounds give Gaussian decay in the
Gaussian directions and faster decay in the terminal mean. The
projection maps are piecewise affine and Lipschitz at fixed cutoff,
so Stokes applies piece by piece with the common faces cancelling.
For precision use the matched real coordinates
$x=sX_0$, $a_j=s\zeta_j^{(1)}$, $b_j=s\zeta_j^{(2)}$ at each level,
writing $x^\perp$ for the mean-zero part. In the scaled variables
the interpolating contours are $x+iO(1)$,
$a_j+i\lambda a_j$ and $b_j-i\lambda a_j+iO(1)$, respectively,
with $|\lambda|\le\sup |t/s|$ on the small disk. All $O(1)$
constants here may depend on $n,N$. Thus the terminal imaginary
part is bounded. Its real mean is
$\bar x+\sum_j(\bar a_j+\bar b_j)=:m_*$. The bound on the integrand
times the volume or side elements is at most a polynomial in the
real variables times
\[
 C\exp\left\{-c\left(\|x^\perp\|^2+
             \sum_j(\|a_j\|^2+\|b_j\|^2)\right)-c e^{|m_*|}\right\}.
\]
Indeed some terminal node has absolute real part at least $|m_*|$,
and all nodes of bounded real part have bounded interaction cost.
The squares in this display together with $|m_*|^2$ control the full
Euclidean norm squared at fixed cutoff. The polynomial allows the
homotopy derivative as well as the linear factors from the insertion
after absorption into the exponential decay. This proves vanishing of
the side integrals.

This gives a holomorphic integral on a common parameter neighborhood,
equal to \eqref{eq:ac-lattice} at real parameters where there is no
deformation. The task that remains is to bound it uniformly in $N$.

\subsection{Local quantities and the exceptional phases}

Give the terminal nodes mass $h_N^2$ each, denoting this measure by
$\nu_N$. For sums over a closed square of a coarser grid split boundary
weights by the trapezoidal rule, including a quarter at each corner.
Consequently the squares at any level add up exactly. For a square
$Q$ of level $j$, put $\mathcal A_Q F=h_j^{-2}\int_Q F\,d\nu_N$.
It has $\mathcal A_Q 1=1$. We suppress $j$ when the square fixes the
level. Write
\[
 \chi(u)=
 \begin{cases}
  e^{pu},&u\le0,\\
  1+pu+u^2,&u\ge0 .
 \end{cases}
 \qquad
 D_Q=\mathcal A_Q\sum_{\sigma=\pm1}\chi(u^\sigma).
\]
For each sign let $r_Q^\sigma$ be the maximum of $u^\sigma$ at the
four corners and $G_Q^\sigma$ its range there. Define
\begin{align*}
 W_Q^\sigma&=r_Q^\sigma+\eta G_Q^\sigma,\qquad
 V_Q=\max_{\sigma,i\text{ corner of }Q}
       (u_i^\sigma+|\theta_i^\sigma|/\delta),\\
 R_Q&=\chi(V_Q)+B\sum_\sigma\chi(W_Q^\sigma).
\end{align*}
Here $\eta>0$ is small and $B\ge1$ large. The term involving the range
will control sharply localized peaks of the interpolated field.
On $Q$ the actual $u^\sigma$ differs from the bilinear interpolation
of its four corner values by $O(1)$. This follows from
Lemma~\ref{lem:aq-variance}, the bounded variance of neighbor
differences and bilinear interpolation of $C_j(x,z)-C_0(x,z)$.
In particular $D_Q\le C R_Q$.

At the next level the real nodal update for sign $\sigma$ takes the
form
\[
 u'^\sigma=P u^\sigma-2\log b
   -\tfrac12(s^2-t^2)(\log b+O(1))+\sigma s\zeta
   +\sigma\Re(\gamma\alpha)\,(C_{j+1}-C_j)(\cdot,z).
\]
The phase update before projection is
\[
 \widetilde\theta'^\sigma=P\theta^\sigma
      -st(\log b+O(1))+\sigma t\zeta
      +\sigma\Im(\gamma\alpha)\,(C_{j+1}-C_j)(\cdot,z).
\]
The covariance difference here and below uses interpolation to the
indicated point. It is bounded in absolute value by $\log b+O(1)$.
All $O(1)$ bounds are uniform also in the refinement factor.
\begin{lemma}\label{lem:ac-score}
On a compact range of $s$ with $1<p<\min(2,4/s^2)$ strictly,
choose $\eta>0$ sufficiently small, then $b$ sufficiently large
and $B$ sufficiently large depending on $b$. Allow also the additional
complex log-amplitude increment
$\sigma\gamma\alpha(C_{j+1}(x,z)-C_j(x,z))$ at a refined node $x$,
for a real insertion parameter $\alpha$. For sufficiently small
$|t|/\delta$ and $|\alpha|$, with $0<\delta\le1$, the conditional expectation over
one refinement satisfies, for every parent square $Q$,
\[
 \mathbb E\sum_{Q'\subset Q}R_{Q'}
              \ \le\ \frac12 R_Q+K_b D_Q .
\]
The bound is independent of the parent values, grid sizes and
terminal level. The sum is over the $b^2$ immediate children.
\end{lemma}

\begin{proof}
For a child $Q'$ let $Z$ be the largest absolute innovation among
its four corners. The innovation variances there equal
$\log b+O(1)$ uniformly. Indeed the variance of an innovation is the
fine variance minus the variance of the interpolated old field, so
this follows from Lemma~\ref{lem:aq-variance}. Thus
\[
 \mathbb E e^{aZ}\le C b^{a^2/2}
\]
uniformly over $a$ in any fixed bounded positive range, by summing
the Gaussian estimates over four points and both signs. No
independence among those values is used.

Write $d=2+(s^2-t^2)/2$. The nodal refinement and the fact that
clipping cannot increase $\max_\sigma(u^\sigma+|\theta^\sigma|/\delta)$ give
\[
 V_{Q'}\le V_Q-
 [d-|st|/\delta-(s+|t|/\delta)|\alpha|]\log b+C+(s+|t|/\delta)Z.
\]
For a fixed sign suppress its superscript and put
$r=r_Q$, $G=G_Q$, $W=W_Q$. Write $U$ for the bilinear interpolant
of the four parent log amplitudes on $Q$. Its oscillation on $Q'$
is at most $2G/b$, by the slope bound in each coordinate. Hence
\[
 W_{Q'}\le x_{Q'}-[d-s(1+2\eta)|\alpha|]\log b+C+s(1+2\eta)Z,
\]
where
\[
 x_{Q'}=\max_{Q'} U+2\eta G/b\le W .
\]
Here the added deterministic increment in each estimate is bounded
using Lemma~\ref{lem:aq-covariance}. The constants in both bounds
are independent of $b$.
For either right side, written $x-d'\log b+C+a Z$, we have
\begin{equation}\label{eq:aq-score-one}
 \mathbb E\chi(x-d'\log b+C+a Z)
 \le C_1 b^{-2-\nu}\chi(\min(x,0))+C_1(x_+)^2
\end{equation}
for some $\nu>0$ and uniform $C_1$. Indeed
$\chi(x+y)\le C[e^{p\min(x,0)}e^{py}+(x_+)^2]$.
For $x\le1$ use $\chi(v)\le C e^{pv}$, and for $x>1$
use $\chi(x+y)\le C(x^2+(y_+)^2)$. Now
$p d'-p^2 a^2/2>2+\nu$ for small enough $\eta,|t|/\delta,|\alpha|$
since at zero perturbation the excess over two is
$(p-1)(2-ps^2/2)>0$.

The first terms of \eqref{eq:aq-score-one}, summed with their
respective weights, cost at most $C_1 b^{-\nu} R_Q$. For the
second term from $V_Q$, the phase constraint implies
$(V_Q)_+^2\le\sum_\sigma ((r_Q^\sigma)_+)^2$.
Thus this contribution is at most $C_1 b^2 R_Q/B$.

It remains to sum $(x_{Q'})_+^2$ for each sign. If $r\le G/b$,
the case $G=0$ costs zero. Otherwise, for $x_{Q'}>0$,
\[
 x_{Q'}\le (1+2\eta)G/b,\qquad
 W\ge x_{Q'}+\eta(1-2/b)G .
\]
Only $C b(1+\log b)$ children can have $x_{Q'}>0$. To see this,
use coordinates in the unit square such that the bilinear weight
of a corner attaining the minimum is $v_1v_2$. Then
$U\le r-G v_1v_2$, so such a child meets
$v_1v_2\le (1+2\eta)/b$. The child with lower coordinates
$i/b,j/b$ must have $ij\le(1+2\eta)b$. Summing first in $j$
gives the claimed count. Consequently
\[
 \sum_{Q'\subset Q}(x_{Q'})_+^2
       \le C_\eta\,\frac{1+\log b}{b}\chi(W).
\]

If $r>G/b$, every $x_{Q'}$ is at most $(1+2\eta)r$.
In the corner square of relative side $1/(4b)$ at a maximizing
corner one has $U\ge r-G/(2b)\ge r/2$. The actual interpolated
log amplitude differs by a uniformly bounded amount. In particular
its $\chi$ is at least $c(1+r^2)$ there. The normalized terminal
trapezoidal measure assigns this corner square mass at least
$1/(64b^2)$. In one dimension the endpoint receives at least a
half mesh weight and counting the included nodes gives at least
half the relative interval length, even at the last refinement.
Taking the product gives the stated lower bound. Thus
$D_Q\ge c_b(1+r^2)$ and this case costs at most $K_b D_Q$ even
after multiplication by $B$.

Choose $b$ so that
$C_1 b^{-\nu}+C_1 C_\eta (1+\log b)/b\le1/4$, and then choose
$B$ so that $C_1 b^2/B\le1/4$. The preceding estimates prove the
claim.
\end{proof}
\subsection{A local estimate for the Gibbs weight}

Fix $b,\eta,B$ as in Lemma~\ref{lem:ac-score}. We can require $b$
sufficiently large in the estimates below before fixing $B$. In local
estimates write $\zeta_Q$ for the vector consisting of both Gaussian
parts of the innovation at all fine nodes in $Q$, including its
boundary. Its dimension is fixed in terms of $b$ and its covariance
is bounded above and bounded away from zero. A prime denotes the
next level. All expectations in the next estimates are conditional
on the parent level.

\par\medskip\noindent\textbf{Cost of the phase projection.}
At each fine node of $Q$ the projection distance is at most
$\delta$ times the positive part of the largest pre-projection value
of $u'+|\widetilde\theta'|/\delta$. This follows by taking the largest
violation of either interval constraint. The estimate of $V_{Q'}$ in
Lemma~\ref{lem:ac-score} applies before the projection. In particular
\begin{equation}\label{eq:ac-delta}
 |\Delta_i|\le K_b\delta(1+\sqrt{R_Q}+|\zeta_Q|),\qquad
 \Delta_i=0\quad\text{if }R_Q<K_b^{-1}e^{-K_b|\zeta_Q|}.
\end{equation}
Here and below $K_b$ may increase between estimates. The projection
difference is Lipschitz in the current scalar innovation with
constant at most $|t|+\delta s$. Thus the modulus of the diagonal
Jacobian factor is
$|1+(i/\gamma)\partial_i\Delta_i|\le\exp(C\delta^2)$
where a correction is made, and is one elsewhere, up to null sets.
The logarithm of the modulus change of the Gaussian density is
\[
 -a^{-1}\Re\big[(\zeta_i^{(2)}+i\Delta_i/\gamma)^2
                   -(\zeta_i^{(2)})^2\big]
 \le C\big(|t|\,|\zeta_i^{(2)}\Delta_i|+\Delta_i^2\big).
\]
Assign each fine node to one parent square containing it. Consequently
the combined modulus factor is at most $\exp(\delta^2\sum_Q S_Q)$,
where
\begin{equation}\label{eq:ac-cost}
 0\le S_Q\le K_b(1+R_Q+|\zeta_Q|^2)
          \mathbf1_{\{R_Q\ge K_b^{-1}e^{-K_b|\zeta_Q|}\}} .
\end{equation}

\par\medskip\noindent\textbf{A comparison function.}
Let $q=p-1$ and take
\[
 f_0(u)=\frac{e^u}{(1+e^{qu})^{1/q}},\qquad
 f(u)=\int_0^\infty y f_0(u-y)\,dy.
\]
These functions have the following elementary properties,
with two-sided bounds denoted by $\asymp$,
\begin{align*}
 &0<f(u)\le e^u,\qquad |f'(u)|\le C(1+u_+),\\
 &e^u-f(u)\asymp e^{pu}\quad(u\le0),\qquad
 f(u)\asymp1+u^2\quad(u\ge0).
\end{align*}
They follow by splitting the integral at $y=u_+$ and using
$1-(1+x)^{-1/q}\asymp x$ for $0\le x\le1$.
Choose a bounded Lipschitz function $a_0(u)$ equal to $e^u$ for
$u\le0$, zero for $u\ge1$, with $0\le a_0(u)\le e^u$.
We keep the linear term of the conditional future interaction using
\begin{align}
 H_j^\sigma(x)&=\exp\{\sigma\gamma\alpha[C_N(x,z)-C_j(x,z)]\},
   \label{eq:ac-H}\\
 \Phi_j^\sigma(x)&=f(u_j^\sigma(x))
       +a_0(u_j^\sigma(x))\left[
          \Re\big(H_j^\sigma(x)e^{i\theta_j^\sigma(x)}\big)-1
                            \right],\qquad
 P_Q=\mathcal A_Q\sum_\sigma\Phi_j^\sigma .
 \label{eq:ac-P}
\end{align}
The use of the terminal measure in $\mathcal A_Q$ allows exact
conditioning at a fixed point $x$ even though the intermediate fields
are interpolated. For $\alpha=0$ one simply has $H_j^\sigma=1$.
For all $|\alpha|$ sufficiently small,
\begin{equation}\label{eq:ac-Hbounds}
 \mathcal A_Q |H_j^\sigma-1|+
 \mathcal A_Q |H_{j+1}^\sigma-1|\le C|\alpha| .
\end{equation}
Indeed \eqref{eq:aq-covchange} bounds the covariance differences by
$C+\log^+(h_j/(D(x,z)\vee h_N))$. For the probability weights
$\mathcal A_Q$ the logarithm has upper tail at most $C e^{-2v}$ at
height $v\ge0$, by counting terminal nodes in a disk of radius
$h_j e^{-v}$ down to one mesh. Use $|e^w-1|\le |w|e^{|w|}$.
At level $N$ one has $H_N^\sigma=1$ and
\begin{equation}\label{eq:ac-terminal}
 \Phi_N^\sigma\le e^{u_N^\sigma}\cos\theta_N^\sigma
 \quad\text{at terminal nodes}.
\end{equation}
This uses the exact linear term for $u\le0$ and the zero phase for
$u\ge0$.

\begin{lemma}\label{lem:ac-phi}
For $b$ sufficiently large there is $c>0$ such that
\begin{equation}\label{eq:ac-phi}
 \E\sum_{Q'\subset Q} P_{Q'}
    \ge P_Q+c D_Q-K_b(\delta+|\alpha|)R_Q .
\end{equation}
The estimate is uniform in $j,N,n$ and the parent data, for
$\delta,|t|/\delta,|\alpha|$ sufficiently small.
\end{lemma}

\begin{proof}
We work at a fixed terminal point $x$ of $Q$ and with one sign,
omitting the sign and point from the notation. Write $u,\theta$ for
the current values. Before projection the update at $x$ is
\begin{equation}\label{eq:ac-unprojected}
 u'+i\widetilde\theta'
 =u+i\theta-2\log b-\gamma^2 V/2+\sigma\gamma Z
                       +\sigma\gamma\alpha\,d_z ,
\end{equation}
where
\[
 Z=\zeta(x),\quad V=\operatorname{Var} Z
     =C_{j+1}(x,x)-C_j(x,x)=\log b+O(1),\qquad
 d_z=(C_{j+1}-C_j)(x,z).
\]
This uses nested bilinear interpolation and independence.
It gives the exact identity
\begin{equation}\label{eq:ac-mart}
 b^2\E\big[ H_{j+1} e^{u'+i\widetilde\theta'}\big]
       = H_j e^{u+i\theta}.
\end{equation}

First suppose $u\le0$. For any real $v,\omega$ and any $H$, the
difference of $f(v)+a_0(v)(\Re(H e^{i\omega})-1)$ from
$\Re(H e^{v+i\omega})$ is bounded below by
$-C(1+|H|)e^{pv}$. At the parent point this difference is exactly
$f(u)-e^u\le-c_1 e^{pu}$. Moreover
\[
 b^2 \E e^{pu'}\le C b^{-\nu}e^{pu}
\]
for some $\nu>0$, since $|d_z|\le\log b+C$ and
$(p-1)(2-ps^2/2)>0$, retaining a strict margin for small $t,\alpha$.
Thus by \eqref{eq:ac-mart}, with the phase still unprojected,
\[
 b^2\E\widetilde\Phi_{j+1}-\Phi_j
 \ge c_2 e^{pu}
        - C b^{-\nu}|H_{j+1}-1|e^{pu}
\]
for large enough $b$. The last term costs at most $C|\alpha| R_Q$
after averaging since $\sup_{\{u\le0\}\cap Q}e^{pu}\le C\chi(W_Q^\sigma)$
and \eqref{eq:ac-Hbounds} holds.

Next suppose $u\ge0$. For the real update
$u_*'=u-2\log b-s^2 V/2+\sigma s Z$ one has
\begin{equation}\label{eq:ac-drift}
 b^2\E f(u_*')-f(u)\ge c_3(1+u^2).
\end{equation}
Indeed, tilt the Gaussian by $e^{\sigma s Z-s^2V/2}$. Under this tilt
$\E_{\rm tilt}e^{q(u_*'-u)}=b^{-2q}e^{pqs^2 V/2}\le1/2$ for large
$b$. Jensen for the convex function $(1+x)^{-1/q}$ gives
\[
 b^2\E f_0(u_*'-y)
   \ge e^{u-y}(1+\tfrac12 e^{q(u-y)})^{-1/q}.
\]
The difference from $f_0(u-y)$ is at least
$c\min(e^{p(u-y)},1)$, by its limits at the two ends and strict
positivity in between. Integration against $y\,dy$ proves
\eqref{eq:ac-drift}.

Here $|u'-u_*'|\le K_b(t^2+|\alpha|)$, so changing $f$ in the
conditional mean costs at most $K_b(t^2+|\alpha|)(1+u)$.
The phase terms at parent and child are controlled as follows.
As $u(x)\ge0$, we have $r_Q^\sigma\ge-C$ and
$1+G_Q^\sigma\le K_b\chi(W_Q^\sigma)$.
Interpolation of \eqref{eq:ac-cone} gives
$|\theta(x)|\le K_b\delta(1+G_Q^\sigma)$, including the bounded
variance-interpolation correction times $st$. Thus
$\E|\widetilde\theta'|\le K_b\delta(1+G_Q^\sigma)$.
Use boundedness of $a_0$ and
$|\Re(H e^{i\omega})-1|\le |H-1|+|\omega|$.
After averaging on the part with $u\ge0$, these errors cost at most
$K_b(\delta+|\alpha|)R_Q$, by \eqref{eq:ac-Hbounds}
and $\chi(W_Q^\sigma)\ge c$ whenever that part is nonempty.

Finally replacing the proposed phase by its projection changes it
at $x$ by at most the largest $|\Delta_i|$ at the fine corners in
$Q$. The expectation of this maximum is bounded by $K_b\delta R_Q$,
by \eqref{eq:ac-delta} and Gaussian tails, using
$1+\sqrt{R_Q}\le 2R_Q$ for $R_Q\ge1$.
Hence the change in the averaged child term is at most
$K_b\delta R_Q$ by boundedness of $a_0$ and \eqref{eq:ac-Hbounds}.
Now $\sum_{Q'\subset Q}P_{Q'}=b^2\mathcal A_Q\sum_\sigma\Phi_{j+1}^\sigma$.
Combining the two regions proves \eqref{eq:ac-phi}.
\end{proof}
\subsection{The uniform integral bound}

We now combine the inequalities. Choose $b$ sufficiently large for
Lemmas~\ref{lem:ac-score} and~\ref{lem:ac-phi}, and take $\eta,B$
as specified there. Take $A_0>0$ small, depending on these fixed
constants. A further smallness requirement on $A_0$ at level zero
is given below. Set
\[
 B_j^*=\exp\!\left\{\tau\sum_{Q\text{ of level }j}
                   (-P_Q+A_0R_Q)\right\}.
\]
By \eqref{eq:ac-terminal}, $B_N^*$ bounds the modulus of the
terminal Gibbs weight. We claim that at every preceding step
\begin{equation}\label{eq:ac-super}
 \E\left[e^{\delta^2\sum_Q S_Q} B_{j+1}^*
            \,\middle|\,\text{levels through }j\right]\le B_j^*.
\end{equation}

\par\medskip\noindent\textbf{Conditional means and fluctuations.}
For each parent $Q$ put $Y_Q^*=\sum_{Q'\subset Q}(-P_{Q'}+A_0 R_{Q'})$.
From Lemmas~\ref{lem:ac-phi} and~\ref{lem:ac-score}, taking
$A_0 K_b<c/2$ for the constant in the latter, then $\delta,|\alpha|$
sufficiently small,
\begin{equation}\label{eq:ac-localmean}
 \E Y_Q^*\le -P_Q+\tfrac34 A_0 R_Q .
\end{equation}
We check the hypotheses of Lemma~\ref{lem:ac-mgf} with $R_Q$ in
place of its parameter $R$. Each block $\zeta_Q$ can be written as
a linear image of a standard Gaussian of bounded dimension and
operator norm. Uniformly in the past,
\begin{align}
 |Y_Q^*(\zeta_Q)-Y_Q^*(0)|
 &\le K_b\big[(1+\sqrt{R_Q})|\zeta_Q|+|\zeta_Q|^2\big],
     \label{eq:ac-fluct}\\
 |Y_Q^*(\zeta_Q)|
 &\le K_b R_Q^{1/p}e^{K_b|\zeta_Q|}\qquad(R_Q<1).
     \label{eq:ac-small}
\end{align}
For the first bound, the new nodal log amplitudes and the new phases
divided by $\delta$ are Lipschitz in this block with constant $K_b$.
This follows from the interval projection and the bound on $|t|/\delta$.
The same holds for their interpolations, maxima, ranges and the
arguments of $\chi$. At zero innovation the positive parts of the
arguments of $\chi$ and of $f$ at the new level are at most
$K_b(1+\sqrt{R_Q})$, by the update inequalities in
Lemma~\ref{lem:ac-score}. Both functions have derivatives bounded by
$C(1+u_+)$, and the remaining phase terms are Lipschitz with constant
at most $K_b(1+|H_{j+1}|)$ before averaging. This proves
\eqref{eq:ac-fluct} using \eqref{eq:ac-Hbounds}.

For the second bound use $f(u),a_0(u)\le e^u$ and
$\chi(u)\le C e^{pu}$. When $R_Q<1$, both $V_Q$ and every $W_Q^\sigma$
are at most $p^{-1}\log R_Q$. The corresponding child arguments and
the child real log amplitudes at all points are therefore at most
$p^{-1}\log R_Q+K_b(1+|\zeta_Q|)$ by the same update inequalities.
This proves \eqref{eq:ac-small}. The constants in these estimates do
not grow when $\delta,|\alpha|,\tau$ are decreased, provided the stated
constraints on $M_0$ and $|t|/\delta$ hold.

\par\medskip\noindent\textbf{Summing over the cells.}
The joint covariance of all the $\zeta_Q$ has operator norm at most
$K_b$, because the full innovation covariance is bounded and each
coordinate is repeated at most four times. Every individual block
has covariance bounded below by $(a/2)I$.
Use \eqref{eq:ac-decouple} with a fixed exponent $q_b$ and factors
$\exp(\tau Y_Q^*+\delta^2 S_Q)$. In each block use Cauchy--Schwarz,
\eqref{eq:ac-mgf}, \eqref{eq:ac-mgf-s} and \eqref{eq:ac-cost} to get
\[
 \frac1{q_b}\log\E\exp(q_b\tau Y_Q^*+q_b\delta^2 S_Q)
 \le \tau\E Y_Q^*+K_b(\tau^2+\delta^2)R_Q.
\]
Choose $\tau>0$ sufficiently small and then $\delta>0$ sufficiently
small that $K_b(\tau^2+\delta^2)\le \tau A_0/4$. Finally take
$M_0$ large and the parameter neighborhood small enough for all the
previous requirements. Summing and using \eqref{eq:ac-localmean}
gives \eqref{eq:ac-super}. All choices are independent of $n,N$.

\par\medskip\noindent\textbf{The coarsest grid.}
At level zero there is no singular shift in \eqref{eq:ac-phase}.
Let $D_0^{\rm grid}=nM_0^2$ be the number of coarse grid points.
There exist constants $c_*,C_*>0$, independent of $M_0,\tau$, and
a finite $K_{M_0,\tau}$ such that
\begin{align}
 \sum_Q P_Q
 &\ge c_*\sum_i X_0(i)^2-K_{M_0,\tau}D_0^{\rm grid},\nonumber\\
 \sum_Q R_Q
 &\le C_*\sum_i X_0(i)^2+K_{M_0,\tau}D_0^{\rm grid}.
 \label{eq:ac-base}
\end{align}
Indeed the two real arguments have the form
$\pm s X_0(x)+O_{M_0,\tau}(1)$ uniformly in $n,N$.
Since $f(u)\ge c(u_+)^2$ while the other terms of $\Phi$ have
bounded averages, the first bound follows by the uniform lower
bound for the trapezoidal square norm of a bilinear interpolant by
the sum of its four squared corner values. For example, the
trapezoidal norm dominates the integral of its square by convexity
in each coordinate, and the continuous norm is positive definite on
the four-dimensional space. The second bound follows from
\eqref{eq:ac-cone} and $\chi(w)\le C(1+w_+^2)$.
We impose $A_0 C_*<c_*/2$ at the earlier choice of $A_0$.

The integral remaining after \eqref{eq:ac-super} has the factor
$B_0^*$, the coarsest Jacobian and density, and the prefactor of the
shifted insertion. The Jacobian is bounded by $\exp(C D_0^{\rm grid})$
by the Lipschitz projection. On this contour
$Y_0=sX_0+i\Theta_0$ with $|\Theta_0(i)|\le K_{M_0,\tau}$.
The quadratic exponent for the nonconstant coordinates is
$-\langle Y_0^\perp,C_0^{-1}Y_0^\perp\rangle/(2\gamma^2)$
using the bilinear pairing. Its real part is at most
$K_{M_0,\tau}D_0^{\rm grid}$ by completing the square, since
$\Re(1/\gamma^2)>0$ and $C_0^{-1}$ is uniformly bounded.
The Gaussian normalization costs at most another exponential in
$D_0^{\rm grid}$, since every nonconstant eigenvalue of $C_0$ is
bounded below and Lebesgue measure on the mean contributes only a
dimension factor. The insertion contributes at most
$\exp(K_{M_0,\tau}+C|X_0(z)|)$.
Now \eqref{eq:ac-base} leaves a decaying diagonal Gaussian in every
coarse variable, including the free mean. Integrating it proves the
bound $e^{Cn}$ uniformly in the terminal cutoff for
\eqref{eq:ac-lattice}. The prefactor in \eqref{eq:IRtorus} is also
bounded by $e^{Cn}$.
\subsection{Analytic limits of the traces}
\label{sec:aq-continuation}

The following argument passes from finite tori to the leading
eigenvalue. It permits an exponential loss in the length for
complex parameters.

\begin{lemma}\label{lem:aq-continuation}
Suppose for real $x$ near $x_0$ we have $Z_n(x)=\sum_j\rho_j(x)^n$
for $n=1,2,\ldots$, with a nonnegative summable spectrum
$\rho_1\ge\rho_2\ge\cdots$ and
$\rho_1(x_0)>\rho_2(x_0)$. Suppose each $Z_n$ extends
holomorphically to a common disk about $x_0$ with $|Z_n|\le e^{Cn}$.
Then $\rho_1$ and $\log\rho_1$ are real analytic near $x_0$.

The same conclusion holds for a real-axis limit
$F(x)=\lim_{n\to\infty}Y_n(x)/Z_n(x)$ if the $Y_n$ satisfy the
same holomorphy and growth bounds and the real-axis convergence
is locally uniform with exponentially small error.
\end{lemma}

\begin{proof}
Write $\rho_*=\rho_1(x_0)>0$. We first check a local spectral
gap directly from the moments. The measures
$\sum_j\rho_j(x)\delta_{\rho_j(x)}$ are supported in a common
compact interval by the bound on $Z_1$. Their moments are
$Z_{n+1}(x)$ for $n\ge0$, so the measures are weakly continuous
by polynomial approximation. For any positive threshold below
$\rho_*$ and strictly above $\rho_2(x_0)$, integrating $1/t$
above that threshold counts eigenvalues there, and is continuous at
$x_0$ since the limiting measure has no atom at the threshold.
The count is one in a real neighborhood. Integrating $1$ on the
same interval proves continuity of $\rho_1$ at $x_0$.
Consequently on a sufficiently short real interval
\[
 a_n(x):=Z_n(x)/\rho_*^n
     =(\rho_1(x)/\rho_*)^n(1+O(e^{-gn}))
\]
uniformly for some $g>0$, by summability and the uniform gap.
Decrease $g$ if needed to include the assumed convergence rate of
$Y_n/Z_n$ and shrink the interval until
$|\log(\rho_1/\rho_*)|\le g/8$.

The holomorphic differences for $n\ge2$
\[
 D_n=a_{n+1}a_{n-1}-a_n^2,\qquad
 E_n=(Y_{n+1}/\rho_*^{n+1})a_n-(Y_n/\rho_*^n)a_{n+1}
\]
(omit the second when absent) are $O(e^{-gn/2})$ there, and bounded
by $e^{C'n}$ on the complex disk. Thus on a smaller complex disk
about $x_0$ they are at most $e^{-dn}$ for some $d>0$ and all
sufficiently large $n$. Indeed apply the two-constants theorem to
the logarithm of the modulus on both half-disks with diameter
in that interval. The harmonic measure of the semicircle tends
to zero at the interior point $x_0$ of the diameter, so a common
smaller disk suffices.

We next show the normalized traces do not develop zeros on a common
disk for large $n$. Write $r_n=a_{n+1}/a_n$. For fixed sufficiently
large $N$, shrink the disk so that
$|a_N|\ge e^{-dN/8}$ and $|r_N|\ge e^{-d/8}$ there, possible since
both values at $x_0$ tend to one. The recursion
\[
 \frac{r_n}{r_{n-1}}=1+\frac{D_n}{a_n^2}
\]
preserves $|a_n|\ge e^{-dn/4}$ and $|r_n|\ge e^{-d/4}$
by induction. Indeed at each step the relative correction is at
most $e^{-dn/2}$ and $N$ can be chosen with
$\sum_{n>N}2e^{-dn/2}<d/8$. These summable corrections give
locally uniform convergence of $r_n$ to a nonvanishing holomorphic
function, equal to $\rho_1/\rho_*$ on the real axis. Finally the
successive differences of $Y_n/Z_n$ are
$E_n/(a_n a_{n+1})$, uniformly summable on that smaller disk.
\end{proof}

For $Z_n=\operatorname{Tr} e^{-n T H}$ at a fixed time $T>0$,
the lemma gives real analyticity of the ground energy
$-T^{-1}\log\rho_1$ under its stated finite-torus estimates. The
simplicity assumption is exactly simplicity of the GGV ground
state. For a nonnegative insertion with diagonal weights $w_j$ in
the energy basis, $Y_n=\sum_j w_j\rho_j^n$, the required real
convergence follows already from local boundedness of $Y_1$.
Indeed $\sum_{j\ge2}w_j\rho_j^n\le \rho_2^{n-1}Y_1$ and the
leading ratio is $w_1$. The same argument applies if one starts
with traces at a fixed integer multiple of the original time.
\subsection{One insertion in a torus trace}
\label{sec:ac-vertex}

We give the real-axis identification needed to apply
Lemma~\ref{lem:aq-continuation} to a vertex insertion. Fix $R>0$,
$L=nR$, $n\in\mathbb N$, $r=R/(2\pi)$, $0<\gamma<2$, $\mu>0$.
The small real insertion interval $|\alpha|<1$ is sufficient.
Use $H_R=r^{-1}H_\gamma(\mu r^{2+\gamma^2/2})$ and take an
orthonormal eigenbasis $(\psi_j)$ with energies $E_j$ in
nondecreasing order. We include the same scalar factor as in
\eqref{eq:IRtorus} in both traces.

\begin{proposition}\label{prop:ac-vertex}
With $a$ the diagonal covariance subtraction in
Lemma~\ref{lem:aq-innovation}, use
$h_N=R/(M_0 b^N)$ and define
\[
 \mathcal V_{\lambda,N}(x)=
   \exp\left(\lambda X_N(x)-\frac{\lambda^2}2
       \big(\log(1/h_N)+c_{\rm lat}-a\big)\right).
\]
Here $X_N$ includes the Lebesgue constant mode. In the lattice
partition integral with action
$\mu h_N^2\sum_x(\mathcal V_{\gamma,N}(x)+\mathcal V_{-\gamma,N}(x))$,
insert $\mathcal V_{\alpha,N}(0)$ and use the same normalization
$\sqrt{R/L}/(2\pi\eta(iL/R)^2)$ as in \eqref{eq:IRtorus}.
As $N\to\infty$ this integral has limit
\begin{equation}\label{eq:ac-Yn}
 Y_n=\sum_{j\ge1} w_j \rho_j^n,\qquad
 \rho_j=e^{-R E_j+\pi/6},\qquad
 0\le w_j<\infty,\qquad w_1=U_G(\alpha;R,\mu).
\end{equation}
In particular, if $Z_n=\sum_j\rho_j^n$ and the two trace families
have the common holomorphy and exponential bounds of
Lemma~\ref{lem:aq-continuation}, their ratio converges on the real
axis to $U_G(\alpha;R,\mu)$ with locally uniform exponential error.
\end{proposition}

\begin{proof}
\noindent\textbf{Passing from the marked site to the torus.}
Absorb any Gaussian constant component into the Lebesgue coordinate
$c$ by translation. With $D=RL/h_N^2$ sites the covariance of
$Y_N=X_N-c$ on the mean-zero subspace is now
\[
 \widetilde G_{h_N}(x-y)
     =G_{h_N}(x-y)-a(\mathbf1_{\{x=y\}}-1/D),
\]
where $G_h$ is given by \eqref{eq:IRfourier}. Thus the diagonal is
$\log(1/h_N)+c_{\rm lat}+g_{R,L}-a+o(1)$.
The off-diagonal limits and upper logarithmic estimates used in
the torus approximation are unchanged. The Fourier construction
there applies with square roots of the modified nonnegative
eigenvalues. For each fixed nonzero frequency the squared
amplitude in spatial $L^2$ is decreased by $a h_N^2$ and converges
to the same value, while the uniform operator bound is preserved.
Hence the convergence in measure of the kernels and of the
deterministic maps on each Gaussian direction still holds.
The same Kahane upper comparison on small disks yields the
uniform positive moment of order $1<p<4/\gamma^2$ and all
negative moments for each signed total mass. The addition of a
bounded covariance correction is covered by increasing the
independent Gaussian constant in the comparison. Shamov's
Theorem~25 in \cite{Shamov} gives joint convergence in
probability of the masses at the finitely many charges
$\gamma,-\gamma,\alpha$ on the common Fourier space.
The diagonal calculation converts them to the physical
normalization. In particular, writing
\[
 M_{\lambda,N}=h_N^2\sum_x e^{-\lambda c}
                            \mathcal V_{\lambda,N}(x),
\]
their limits $M_\lambda$ are the torus circle-average masses
$\lim_{\epsilon\downarrow0}\int
\epsilon^{\lambda^2/2}e^{\lambda Y_\epsilon(z)}\,d^2z$ of the
mean-zero field $Y$. At $\lambda=\alpha$ the second moment is
uniformly bounded, directly by the logarithmic covariance bound
and $\alpha^2<2$.

By translation invariance, the marked integral is exactly the one
with the mark replaced by $e^{\alpha c} M_{\alpha,N}/(RL)$.
The last moment bound and convergence in probability therefore give
the limiting integrand at each fixed $c$. To justify integration,
use Cauchy--Schwarz on the inserted mass, keep the exponential
wall of the sign of $c$, and apply $e^{-x}\le C_q x^{-q}$ with
$q$ arbitrarily large. The uniform negative moments give an
integrable majorant even after the factor $e^{\alpha c}$.
Consequently the limiting numerator is the torus integral
\eqref{eq:IRtorus} with the extra factor
$e^{\alpha c}M_\alpha/(RL)$.

\noindent\textbf{The physical mark at a time slice.}
Let $\varphi_m(\theta)$ be the first $m$ Fourier frequencies of
the unit-radius angular field with standard Gaussian oscillator
pairs, and $H_m^{\rm harm}=\sum_{\ell=1}^m1/\ell$. Define on the
slice
\begin{equation}\label{eq:ac-slice}
 V_\alpha(c,\varphi)
   =r^{\alpha^2/2} e^{\alpha c}
       \lim_{m\to\infty}\int_\mathbb T
        e^{\alpha\varphi_m(\theta)-\alpha^2 H_m^{\rm harm}/2}
                                      \frac{d\theta}{2\pi}.
\end{equation}
The limit exists in angular $L^2$ since $\alpha^2<1$. To compare
with the torus normalization, gluing the free loops as in
\eqref{eq:IRtorus} gives $T=L/r$ in the unit coordinates.
After recentering the Brownian bridge, its point variance is
$T/12$. The angular covariance at a common time has Fourier
coefficients $\coth(\ell T/2)/\ell$ multiplying the cosines.
Consequently
\[
 g_{R,L}=\log r+\Delta_T,\qquad
 \Delta_T=\frac{T}{12}
       +2\sum_{\ell\ge1}\frac1{\ell(e^{\ell T}-1)}.
\]
Indeed at angular separation $\theta$ the singular part is
$-\log|2\sin(\theta/2)|$, while the physical separation is
$r|\theta|$. Thus $H_m^{\rm harm}+\Delta_T+o(1)$ is the
variance of the mean-zero field cut off in angle, and the
prefactor $r^{\alpha^2/2}$ in \eqref{eq:ac-slice} is exactly the
remaining regular part of the physical ordering. In
\eqref{eq:ac-slice} the slice constant is the sum of the torus
constant and the value of the recentered Brownian bridge.

For precision, the angular-cutoff and circle-average integrals
at each fixed time give the same angular average in $L^2$ at
fixed torus constant. Their mixed second moments converge to
the same limit by the Gaussian exponential formula. Each of
the three covariances, including the mixed covariance, is bounded
above by $C-\log|2\sin((\theta-\theta')/2)|$ and converges
off the diagonal. For the angular cutoff, split the cosine sum at
the inverse separation and sum the decreasing tail by parts.
At unequal nearby times the singular Fourier coefficients have
the extra factor $e^{-\ell |s-s'|}$ in unit time, so splitting
at the inverse of the larger separation gives the upper bound
$C-\log(|s-s'|\vee|\theta-\theta'|_{\mathbb T})$ locally.
Averaging this bound over one or two small circles preserves the
required upper bound by the circle mean formula for $-\log|z|$.
The other images in the loop covariance are smooth near the
diagonal. The variance subtractions agree as just computed.
Dominated convergence is valid since the resulting singular
power has exponent $\alpha^2<1$. Averaging also in time
therefore yields the full torus insertion. After multiplication
by the interaction and integration in $c$ the same passage follows
by the tail estimate above. Translation invariance in time now
permits putting the averaged mark at the cut itself.

\noindent\textbf{Diagonal weights.}
For a bounded nonnegative slice variable $V$, the marked trace
in the radial direction is
$e^{\pi n/6}\operatorname{Tr}(e^{-L H_R/2} V e^{-L H_R/2})$
by the two-bridge gluing formula. Increase $V$ through
$V_\alpha\wedge M$ to $V_\alpha$. Monotone convergence in
the torus integral and the eigenbasis gives \eqref{eq:ac-Yn} with
\[
 w_j=\int V_\alpha(c,\varphi)|\psi_j(c,\varphi)|^2\,
                  dc\,d\mathbb P_{\mathbb T}(\varphi).
\]
Finiteness follows already from the finite marked trace at $n=1$.

For the ground state this is the stationary GGV expectation of the
angular average \eqref{eq:ac-slice}. To identify it directly with
their point prescription, place the insertion in the interior of a
fixed slab under the ground-state path law. At fixed initial
constant, the free slab has the same local logarithmic singularity
and a continuous Brownian part. At unit time $s$ from its initial
cut, the regular part in physical coordinates is $\log r+s$,
and the angular-cutoff variance including the Brownian part is
$H_m^{\rm harm}+s$. The same mixed second-moment argument proves
the equality of limits under the free slab law. Taking the
Brownian value at the center of the averaging circle gives this
same limit since its covariance is continuous.
The Gibbs weight is at most one. Let $\mathbb M$ be the free
slab measure with Lebesgue initial constant $c$, and write $X,Y$
for the endpoint fields. Free stationarity, Cauchy--Schwarz and
GGV Lemma~3.10 give for every $K>0$
\[
 \|e^{K|c|}\psi_1(X)\psi_1(Y)\|_{L^2(\mathbb M)}
 \le \|e^{K|c|}\psi_1\|_4\,\|\psi_1\|_4 <\infty .
\]
Thus the free $L^2$ convergence after an integrable exponential
weight in the initial constant suffices also under the ground-state
law. By rotation invariance, angular averaging does not change
the expected regularized vertex. GGV Theorem~1.3 now gives
$w_1=U_G(\alpha;R,\mu)$.

Finally $\sum_{j\ge2} w_j\rho_j^n\le \rho_2^{n-1}Y_1$
and likewise for $Z_n$. Simplicity and the local gap argument
of Lemma~\ref{lem:aq-continuation}, together with local boundedness
of $Z_1,Y_1$, imply the asserted uniform rate. The proof also
allows $\mu$ to vary positively on the real parameter interval
where these assumptions hold.
\end{proof}
\subsection{Conclusion of the continuation argument}

\begin{proof}[Proof of Theorem~\ref{th:ac}]
By Proposition~\ref{prop:ac-vertex}, the normalized lattice integrals
converge at each real parameter, both for $\alpha=0$ and for fixed
sufficiently small real $\alpha$. At each fixed $n$ they form a
locally bounded holomorphic family on a common disk by the contour
estimates, so Vitali's theorem gives holomorphic limits there with
the same exponential bounds. Thus \eqref{eq:ac-main} and its
one-insertion analogue hold. Apply Lemma~\ref{lem:aq-continuation}
to \eqref{eq:ac-Yn}, including the unmarked case. This proves the
analyticity of the energy and of the one-point function on the stated
interval. A finite cover gives a common interval of insertion parameters on compact
subintervals of $0<\gamma<2$.
\end{proof}

\begin{corollary}\label{cor:ac-persistence}
Suppose a candidate energy is real analytic in $\gamma$ on $(0,2)$,
and agrees with the GGV energy on a nonempty open subinterval.
Then the two energies agree on $(0,2)$. For the analogous one-point
comparison, assume the candidate is real analytic in $\gamma$ at each
fixed small $\alpha$, and both sides are real analytic in $\alpha$
on $(-Q,Q)$ at each fixed $\gamma$. Agreement for all small $\alpha$
on a nonempty open $\gamma$-interval implies agreement on the whole
subcritical domain.
\end{corollary}

\begin{proof}
For the second assertion, join a point of the given interval to the
desired parameter by a compact subinterval. Use the common small interval of insertion parameters in Theorem~\ref{th:ac}. Continue first in $\gamma$
for each such insertion parameter and then in $\alpha$ at the desired parameter.
The first assertion is the one-variable identity theorem directly.
\end{proof}

\subsection{The real marked trace for the full insertion interval}
\label{sec:cont-mark}

We give a version of Proposition~\ref{prop:ac-vertex} which also
specifies the representative in the singular translate of a GGV
eigenfunction.  The representation uses a positive time of free
evolution.  It is important here that a logarithmic translate need
not preserve null sets of the circle Gaussian law.

In passing from unit to physical radius we use the circle cutoff.
For a field pulled back under $z=rw$, the exact identity at
positive cutoff is
\[
 \epsilon^{\lambda^2/2} e^{\lambda X_\epsilon(rw)}\,d^2z
 =r^{2+\lambda^2/2}(\epsilon/r)^{\lambda^2/2}
        e^{\lambda (X(r\,\cdot))_{\epsilon/r}(w)}\,d^2w .
\]
For a point insertion only $r^{\lambda^2/2}$ remains.
The angular cutoff with $m$ frequencies has variance
$\sum_{j\le m}1/j$ at either radius for the stationary free slice.
Thus a purely variance-normalized angular cutoff requires a factor
$r^{\lambda^2/2}$ in physical circle normalization.  We use the
Fourier-to-circle identification of GGV, Proposition~2.2, at unit
radius only, and their circle scaling (2.14). This distinction
also fixes the constant in \eqref{eq:ac-slice}.

Let $H_R,\psi_j,E_j$ be as in Appendix~\ref{sec:ac-vertex}, with
$\lambda_j=rE_j$, $u=\mu r^{2+\gamma^2/2}$ and
$\nu=dc\,d\mathbb P_{\mathbb T}$. Write
\[
 h_s(\theta)=-\log|1-e^{-s+i\theta}|,\qquad
 d_s=\sum_{k\ge1}\frac{e^{-2ks}}k,\qquad s>0 .
\]
At a slice $X=c+\varphi$, denote by $\varphi^{[s]}(0)$ the value
at $0$ of its mean-zero part smoothed by the angular Poisson
semigroup at width $s$.

\begin{proposition}\label{prop:cont-mark}
Let $0<\gamma<2$ and $|\alpha|<Q$ be real.  For each $j$ the limit
\[
 \psi_{j,\alpha}=\lim_{s\downarrow0}\psi_j(\,\cdot+\alpha h_s)
 \quad\text{exists in } L^p(e^{D|c|}\,d\nu)
 \qquad(1\le p<\infty,\ D>0).
\]
In particular the same holds for finite linear combinations of
eigenvectors.  The limit of the Poisson-smoothed marked trace at
any $L>0$ is
\begin{equation}\label{eq:cont-mark}
 Y(L)=\sum_j w_j e^{-L(E_j-\pi/(6R))},\qquad
 w_j=r^{\alpha^2/2}\|e^{\alpha c/2}\psi_{j,\alpha}\|_2^2,\qquad
 w_1=U_G(\alpha;R,\mu).
\end{equation}
For $L=nR$ the marked real lattice integrals of
Proposition~\ref{prop:ac-vertex} converge to the same value.
The assertion over the whole insertion interval concerns real
parameters only.
\end{proposition}

\begin{proof}
\noindent\textbf{A local estimate.}
In a fixed interior chart of a torus, or on a unit-radius free
slab up to its time boundary, let $M$ be the Gaussian multiplicative
chaos of charge $\sigma\gamma$, without the Lebesgue constant.
On the torus allow also the discrete measure of
Proposition~\ref{prop:ac-vertex} with the constant removed, of mesh
$h$.  Put $h=0$ in the continuum. For $0<p<1$ and small $\rho\ge h$
the bound
\begin{equation}\label{eq:cont-ball}
 \E M(B_\rho)^p\le C\rho^{(2+\gamma^2/2)p-\gamma^2p^2/2}
\end{equation}
holds with the ball intersected with the domain.  Indeed the
underlying covariance on the ball is bounded below by
$\log(1/\rho)-C$, by \eqref{eq:IRfourier} and the estimates
following it, or by the free slab covariance.  Take $\rho$ small
enough that this bound is positive.  Kahane comparison for the
concave power with a common Gaussian of this variance yields
\eqref{eq:cont-ball}.  The total reference area is at most
$C\rho^2$, including on the mesh, and the change from variance
to physical normalization is bounded on the fixed domain.
For continuum chaos one may first use regularizations of width
less than $\rho$ and pass by Fatou.  At a slab boundary the free
angular process can be extended stationarily and the Brownian
part kept at its center, as in the GGV cutoff.

Suppose a positive deterministic multiplier is bounded by
$C(d(x,z)\vee h)^{-\gamma|\alpha|}$ near the marked point $z$,
where $d$ is distance in the chart.  Choose $p$ so small that
\[
 \eta=p\gamma(Q-|\alpha|)-p^2\gamma^2/2>0 .
\]
By dyadic annuli and subadditivity, the $p$th moment of the
weighted mass inside $B_\rho(z)$ is at most $C\rho^\eta$.
On a mesh stop with a ball of radius between $h$ and $2h$,
including the marked site.  Thus convergence on complements of
arbitrarily small disks suffices for convergence in probability
of these weighted masses.

\medskip\noindent\textbf{The translated vector.}
Use a fixed unit-radius time $T>0$.  For $s>0$ the eigenfunction
equation and the free evolution of the shifted initial data give
\begin{align}
 \psi_j(X+\alpha h_s)
 &= e^{T\lambda_j}\E_X\!\left[
       \psi_j(X_T+\alpha h_{T+s})\,e^{-u A_{T,s}}\right],
       \label{eq:cont-vector}\\
 A_{T,s}
 &=\sum_{\sigma=\pm1} e^{\sigma\gamma c}
     \int_{D_T} e^{\sigma\gamma\alpha h_{t+s}(\theta)}
                     M^\sigma_\gamma(dt\,d\theta).\nonumber
\end{align}
The notation for the free paths is that of
Appendix~\ref{sec:ggvenergy}.  The shift is smooth at $s>0$,
so the eigenfunction equation remains valid almost everywhere
after the translation.  The multiplier in the integral satisfies
the preceding local bound at $(0,0)$, uniformly in $s$, and
converges uniformly away from that point.  Thus $A_{T,s}$ has a
finite limit in probability at each fixed $c$ under the
stationary initial angular law.

The endpoint shifts converge in Cameron--Martin norm.  For the
endpoint variables, the weighted $L^p$ convergence under the free
slab law follows first for smooth cylinder tests with compact
constant support and then for $\psi_j$ by density.  In detail,
$e^{D|c|}\le e^{D|c+B_T|+D|B_T|}$, and translating the initial
Lebesgue variable to $c+B_T$ leaves the angular law independent
of $B_T$.  The angular translation densities have bounded
$L^2$ norms, uniformly for these shifts.  Hence the $p$th power
of the weighted error for a test approximation $f$ is bounded by
\[
 C\int_{\R} e^{D|v|}
 \left(\E_{\mathbb T}|(\psi_j-f)(v,\varphi)|^{2p}\right)^{1/2}dv
 \le C'\|\psi_j-f\|_{L^{2p}(e^{(2D+1)|v|}d\nu)}^p .
\]
GGV Lemma~3.10 makes approximation in this norm possible.  Having
replaced the endpoint by its limit, convergence of the damping
follows by boundedness and convergence in probability on each
bounded initial constant interval, followed by the integrable
weighted endpoint bound. Conditional Jensen in
\eqref{eq:cont-vector} proves the asserted convergence.
In particular its right hand side at $s=0$ is independent of
the chosen $T$ as an equivalence class of vectors.

\medskip\noindent\textbf{The trace.}
At a cut use the positive variable
\[
 V_{\alpha,s}=r^{\alpha^2/2}
   e^{\alpha c+\alpha\varphi^{[s]}(0)-\alpha^2 d_s/2}.
\]
Write $Y_s(L)$ for its trace with the scalar normalization of
\eqref{eq:IRtorus}.  Truncating the variable from above and then
using monotone convergence gives the spectral sum with coefficients
$\int V_{\alpha,s}|\psi_j|^2d\nu$.  A Gaussian translation on the
free slice makes these coefficients exactly
$r^{\alpha^2/2}\|e^{\alpha c/2}\psi_j(\cdot+\alpha h_s)\|_2^2$.
They converge separately to $w_j$.

Here is a bound on the entire sum which is independent of $s$.
Put $T_L=L/r$, $C_{R,L}=\sqrt{R/L}/(2\pi\eta(iL/R)^2)$, and
let $G_s(x,0)$ denote the torus kernel smoothed in the angle of
its second argument at width $s$ in unit coordinates.  Gluing
the free loops and tilting their centered Gaussian field gives
\begin{align}
 Y_s(L)&=C_{R,L} r^{\alpha^2/2}e^{\alpha^2\Delta_{T_L,s}/2}
       \int_{\R} e^{\alpha c}\E\exp\!\left(
       -\mu\sum_{\sigma=\pm1}e^{\sigma\gamma c}
           \int e^{\sigma\gamma\alpha G_s(x,0)}
                             M_{\sigma\gamma}(dx)\right)dc ,
         \label{eq:cont-tilt}\\
 \Delta_{T_L,s}&=\frac{T_L}{12}
       +2\sum_{k\ge1}\frac{e^{-2ks}}{k(e^{kT_L}-1)}.\nonumber
\end{align}
Indeed the variance of the smeared centered field is
$d_s+\Delta_{T_L,s}$.  This includes the recentered Brownian
value at the cut, which requires no smoothing in angle.
The Gaussian tilt adds a continuous function for $s>0$, so its
action on the chaos follows by passage from circle averages.
The singular part of $G_s$ near the mark in unit coordinates is
$-\log|1-e^{-|t|-s+i\theta}|$, up to a uniformly bounded term.
The multipliers obey the bound used after \eqref{eq:cont-ball}
and converge uniformly off every disk about the mark.

Fix an open disk away from the mark.  The multipliers are bounded
below there by a positive constant independent of small $s$.
Keeping only that disk and the sign of $c$, all negative moments
from Appendix~\ref{sec:IRexchange} give an integrable majorant in
$c$ after expectation.  Thus \eqref{eq:cont-tilt} converges with
$G_s$ replaced by $G$ and $r^{\alpha^2/2}e^{\alpha^2\Delta_{T_L,s}/2}$
replaced by $e^{\alpha^2g_{R,L}/2}$.  In particular
$\sup_{0<s\le1}Y_s(L/2)<\infty$ by the same argument at half time.
With $F_j=E_j-\pi/(6R)$, the tail after $J$ in the spectral sum
for $Y_s(L)$ is at most
$e^{-LF_{J+1}/2}Y_s(L/2)$.  Since $F_j\to+\infty$, the sum
converges to \eqref{eq:cont-mark}.

On the real lattice perform the Gaussian tilt at the marked site
\emph{before} taking the limit.  In \eqref{eq:cont-tilt} use
$\widetilde G_h(x)$ from Proposition~\ref{prop:ac-vertex} and
the corresponding unmarked discrete masses. Replace the two
normalizing powers after $C_{R,L}$ by
$e^{\alpha^2(\widetilde G_h(0)-l_N)/2}$.  This is an exact equality
after absorption of the Gaussian constant into Lebesgue measure.
The exponent converges to $\alpha^2g_{R,L}/2$.  Off the mark the
weighted masses converge with smooth cutoffs by the unmarked
approximation of Appendix~\ref{sec:IRexchange} and uniform convergence
of the kernels there.  Equation~\eqref{eq:cont-ball} controls the
omitted disks, and the negative moments on a disk away from the
mark are uniform also on the meshes.  This proves the same limit.
In particular no subcritical chaos of charge $\alpha$ is needed
when $2\le|\alpha|<Q$.

\medskip\noindent\textbf{The ground coefficient.}
Place $V_{\alpha,s}$ at an interior time of a stationary GGV slab.
Its mean is the first diagonal weight at width $s$.  At unit
radius tilt the free slab at that time as in the proof of
Proposition~\ref{prop:ggvcontinuity}.  Relative to the circle
approximation the only change is that the singular angular
covariance is now $-\log|1-e^{-|t-t_0|-s+i\theta}|$.
The endpoint shifts still converge in Cameron--Martin norm to
the same smooth shifts, and the variance after subtracting
$d_s$ is the Brownian variance $t_0$.  The added interaction
multipliers converge off the mark and satisfy the bound following
\eqref{eq:cont-ball}, for both regularizations.  The shifted
endpoint product converges in $L^1$ by the same weighted
approximation as in \eqref{eq:cont-vector}, using Cauchy--Schwarz
on the two endpoints.  Hence both tilts give the same limiting
mean.  The circle limit is the one in GGV Theorem~1.3, with
the physical factor specified above. This gives $w_1$.
\end{proof}

\subsection{Uniformity in the two exponents}
\label{sec:cont-joint}

We record explicitly how the projection, its Jacobian and the
passage to infinite time in Appendix~\ref{sec:ac} behave when the
insertion also varies.

\begin{proposition}\label{prop:cont-joint}
Under the hypotheses of Theorem~\ref{th:ac}, for every
$\gamma_0\in(0,2)$ there is a complex bidisk about
$(\gamma_0,0)$ on which $U_G(\alpha;R,\mu(\gamma))$ has a
holomorphic extension in $(\gamma,\alpha)$.
\end{proposition}

\begin{proof}
We use the integral obtained by the Gaussian shift following
\eqref{eq:ac-lattice}.  For complex parameters it suffices to
continue that expression.  The initial shift of Gaussian variables
is only made for real parameters.  Write $\gamma=s+it$ and put
\[
 a_1=|\Re(\gamma\alpha)|,\qquad
 a_2=|\Im(\gamma\alpha)|/\delta,\qquad
 d=2+(s^2-t^2)/2 .
\]
The phase intervals still intersect.  The term $\gamma\alpha$
alters only $A,T$ in the pair $-D+iE\pm(A+iT)$, so neither $D$
nor $E$ changes. In the proof of Lemma~\ref{lem:ac-score} the
coefficients $d'$ of the negative logarithmic drift for $V$ and
$W^\sigma$ can now be taken respectively as
\[
 d-|st|/\delta-a_1-a_2,\qquad d-(1+2\eta)a_1 .
\]
The Gaussian coefficients are unchanged.  On the compact range
of $s$, the minimum of $(p-1)(2-ps^2/2)$ is positive.  Thus for
small $\eta,|t|/\delta,a_1,a_2$ the inequality
$p d'-p^2 a^2/2>2+\nu$ in \eqref{eq:aq-score-one} holds with a
common $\nu>0$ for both Gaussian coefficients $a$.  This permits
the same order of choices of $b,B$.

For clarity, in \eqref{eq:ac-unprojected} write
$D_z=(C_{j+1}-C_j)(x,z)$.  Gaussian integration gives exactly
\[
 b^2\E e^{u'+i\widetilde\theta'}
       =e^{u+i\theta+\sigma\gamma\alpha D_z},
 \qquad
 H_{j+1} e^{\sigma\gamma\alpha D_z}=H_j .
\]
Consequently \eqref{eq:ac-mart} holds also for complex $\alpha$.
The tail estimate for the deterministic factor in
\eqref{eq:ac-Hbounds} uses only $|\gamma\alpha|$.  For $u\le0$
the power estimate for the child uses the real perturbation
bounded by $a_1(\log b+C)$.  For $u\ge0$ the real update differs
from $u_*'$ by at most $K_b(t^2+a_1)$, and the additional phase
is bounded by $K_b\delta a_2$.  Thus \eqref{eq:ac-phi} holds with
the same form of error $K_b(\delta+|\alpha|)R_Q$.  The displacement
of the phase intervals is deterministic given the parent and the
real part of the current innovation. Their endpoint Lipschitz
constants in that innovation are unchanged.

Here is the precise volume factor in the deformation.  At an
innovation of dimension $m$, use the scaled complex coordinates
$(z_1,z_2)$ for the two pieces, with covariance matrices
$R-(a/2)I$ and $(a/2)I$, where $R$ here is the innovation covariance
and $a$ is the fixed subtraction of Lemma~\ref{lem:aq-innovation}.
The holomorphic volume element contains $\gamma^{-2m}dz_1\,dz_2$.
On the contour $z_1=\gamma\zeta^{(1)}$,
$z_2=\gamma\zeta^{(2)}+i\Delta$, the factor left over is
\[
 \prod_i\left(1+\frac{i}{\gamma}
                     \partial_{\zeta_i^{(2)}}\Delta_i\right).
\]
Indeed the full derivative is block triangular by level, and
within a level the derivative in the second part is diagonal.
The formula holds almost everywhere.  The derivative
$d_i=\partial_{\zeta_i^{(2)}}\Delta_i$ vanishes almost everywhere
on the zero set of $\Delta_i$.  It satisfies $|d_i|\le |t|+\delta s$
wherever it exists, so
\[
 |1+i d_i/\gamma|^2
 =1+(2t d_i+d_i^2)/|\gamma|^2\le 1+C\delta^2 .
\]
Thus untouched nodes have Jacobian factor one.
The Gaussian density change is exactly the one estimated
before \eqref{eq:ac-cost}.  At level zero the shift vanishes in
\eqref{eq:ac-phase} and the remaining insertion has modulus at
most $\exp(K_{M_0,\tau}+C|X_0(z)|)$.  These observations preserve
\eqref{eq:ac-super} and \eqref{eq:ac-base}.  After fixing $\delta$
one takes a sufficiently small bidisk so that $|\alpha|,a_1,a_2$
and $|t|/\delta$ satisfy all preceding requirements, independently
of $n,N$.

The estimates on the moving contour only bound the integral.
Holomorphy follows on a fixed contour locally at each point of
this bidisk, as in Appendix~\ref{sec:ac-setup}.  In fact at fixed
$n,N$ all deterministic phase changes from varying
$\gamma\alpha$ on that contour are bounded by
$|\Delta(\gamma\alpha)|\max_x |C_N(x,z)-C_0(x,z)|$.
This is arbitrarily small on shrinking the local neighborhood.
The large-field phase control on the straight homotopy therefore
persists.  The resulting holomorphic integral is bounded by
$e^{Cn}$ throughout the original bidisk, uniformly in $N$.

For fixed $n$ normal families and the real limits in
\eqref{eq:cont-mark} give holomorphic limits on this bidisk.
Uniqueness follows by the one-variable identity theorem in each
variable in turn.  The common bound on the marked trace at $n=1$
makes the real exponential error in the spectral expansion uniform
on a smaller real rectangle, by the spectral gap argument of
Lemma~\ref{lem:aq-continuation}.  Its two-constants argument for
$E_n$ extends to the rectangle as follows.  For any nearby complex
point $z=x+iy$ with $y\ne0$, restrict $E_n$ to the complex line
$\lambda\mapsto x+\lambda y/|y|$.  A fixed disk of $\lambda$
lies in the bidisk with real diameter in the rectangle, uniformly
for $x$ near the center.  Evaluate the half-disk bound at
$\lambda=i|y|$.  This gives a common exponential decay rate on a
smaller bidisk.  The lower bounds on $a_n$ from that lemma require
only the variable $\gamma$.  Taking the smaller of the two decay
rates in its recursion gives summable differences of the marked
ratios on a common bidisk. Their limit has the required real values.
\end{proof}

\section{The rescaled limit at the self-dual point}
\label{sec:ggvcritical}

We give a limiting statement for the critical case. Its construction
uses the subcritical continuum measures before passing to the endpoint.
It gives no error bound for a Fourier or lattice cutoff at criticality.

\begin{proposition}\label{prop:ggvcritical}
Fix $R=2\pi r>0$. Suppose $\gamma=2\beta\uparrow2$ and
$(2-\gamma)\mu\to\kappa\in(0,\infty)$.
For each fixed real $|\alpha|<2$ the one-point function $U_G(\alpha)$
converges to the one-point function of the stationary cylinder law
defined below, with the usual subcritical vertex normalization.
The result depends on the path of couplings only through $\kappa$.
For the mass-one convention $\mu=\mu_\beta$ one has
\[
 \kappa=\frac{c_1^4}{\pi},\qquad
 c_1=\frac{\Gamma(1/4)\Gamma(5/4)}{4\sqrt\pi}.
\]
In the Seneta--Heyde normalization the coefficient per signed critical
chaos on the unit-radius slab is $\sqrt{2\pi}\,\kappa r^4$.
\end{proposition}

\begin{proof}
Write $\delta=2-\gamma$ and $v_\gamma=\delta\mu r^{d_\gamma}$,
so $v_\gamma\to v=\kappa r^4$. Keep the free paths and notation of
Appendix~\ref{sec:ggvenergy}. Define
$\mathcal M^\sigma_\gamma=M^\sigma_\gamma/\delta$ for $\gamma<2$.
These measures converge in probability on every finite slab $D_t$
to measures $\mathcal M^\sigma_2$, as follows from
Junnila--Saksman--Webb (JSW), \cite{JSW}, Theorems~5.3 and 5.5.
We spell out the boundary and normalization issues.

Under $w=e^{-s+i\theta}$, the covariance of $Y=B+\varphi$ is
$\log(1/|w-w'|)$. Add a common independent Gaussian $G$ of variance
$\log 2$. The field $Y+G$ on the open annulus is the restriction of a
log field $\widetilde X$ of covariance $\log(2/|w-w'|)$ on $|w|<2$.
One can realize the extension by conditioning the latter field on its
restriction. The closed annulus is now interior to the larger domain.
For $\gamma<2$, let $\nu_\gamma^\sigma$ denote the variance-normalized
GMC of $\sigma\widetilde X$ divided by $\delta$. By JSW it converges on
compact subsets in probability to $\nu_2^\sigma$, which is $\sqrt{2\pi}$
times the critical measure constructed with the factor
$\sqrt{\log(1/\epsilon)}$ in front of the variance-normalized smooth
approximation. By GGV, (2.16), the image of $\mathcal M_\gamma^\sigma$ is
\[
 |w|^{-d_\gamma}\,2^{\gamma^2/2}e^{-\sigma\gamma G}
 \,\nu_\gamma^\sigma(dw).
\]
Indeed the regular part of the new covariance on the diagonal is $\log2$.
Pass to the limit in this formula. The two boundary circles have zero
limiting mass almost surely. For example, the critical moment estimate
$\mathbb E[\nu_2^\sigma(B_\rho)^p]\le C\rho^{4p-2p^2}$ for $0<p<1$
on interior balls (Powell, \emph{Critical Gaussian multiplicative chaos:
a review}, \cite{Powell}, Theorem~2.11) gives the claim by a covering
by $O(\rho^{-1})$ balls with $p=1/2$.
The limit is measurable with respect to the original paths, as each
approximant is. This argument also fixes the asserted factor
$\sqrt{2\pi}$ with the GGV smooth diagonal convention, namely the
factor $e^{2s}$ times the variance-normalized critical measure in
unit-cylinder coordinates.

\par\medskip\noindent\textbf{Uniform lower-tail control.}
We need, for a fixed interior ball $D$, all $p>0$ and $\gamma_0\in(0,2)$,
\begin{equation}\label{eq:ggvcritical-neg}
 \sup_{\gamma_0\le\gamma\le2}
 \mathbb E[\mathcal M_\gamma^\sigma(D)^{-p}]<\infty .
\end{equation}
We detail the proof since pointwise subcritical estimates by themselves
need not be uniform at the endpoint. By the preceding representation it
suffices to prove the estimate for the Dirichlet GFF on the unit disk,
measuring mass on its concentric half disk. Indeed one can take a smaller
disk in the interior of the image of $D$ and split off an independent
Dirichlet GFF by the domain Markov decomposition. The remaining harmonic
field on the half disk has a Gaussian supremum tail in absolute value.
Its exponential and the common Gaussian factor are handled by H\"older.
Here and below, after a fixed dilation we use the Euclidean normalization
obtained by multiplying the variance-normalized measure by
$e^{\gamma^2 g(z,z)/2}$, where $g$ is the regular part of the covariance.
This is uniformly equivalent on the half disk and ensures multiplication
by $e^{\sigma\gamma H}$ when a smooth harmonic function $H$ is added.
The rule holds also at the endpoint by taking the subcritical limit.

Let $Z_\gamma$ be this half-disk mass, with the same $1/\delta$
rescaling and its limiting convention at $2$. Its law is continuous in
$\gamma$ on $[\gamma_0,2]$ by JSW, Theorems~6.1 and 5.5, with the boundary
handled as above. The mass is strictly positive, including at criticality
by Powell, Theorem~2.11. Thus
$\Phi(t)=\sup_{\gamma_0\le\gamma\le2}\mathbb E[e^{-t Z_\gamma}]\to0$
by compactness. Choose two disjoint closed disks of a fixed radius
$q<1$ in the half disk. Their independent Dirichlet components give
\[
 Z_\gamma\ge q^4\sum_{j=1}^2 e^{-2\|H_j\|_\infty}Z_{\gamma,j},
\]
where $Z_{\gamma,j}$ are independent copies of $Z_\gamma$, independent
of the harmonic remainders $H_j$, whose suprema are taken on the respective
half disks. The dilation factor before the bound is $q^{2+\gamma^2/2}$
by the Euclidean normalization. The joint distributional decomposition
at $\gamma=2$ follows from convergence for all these fields on the same
probability space. Fernique's theorem gives, for large $x$,
\[
 \Phi(e^x)\le \Phi(e^{3x/4})^2+C e^{-c x^2}.
\]
This implies $\Phi(e^x)\le e^{-a x^{3/2}}$ for large $x$ and some $a>0$.
Indeed take $a=A x_0^{-3/2}$ with $A$ a large fixed number, then $x_0$
so large that the bound holds on $[3x_0/4,x_0]$ and the Gaussian error
is at most half the proposed bound for $x\ge x_0$. Iterate, using
$2(3/4)^{3/2}>1$. The Laplace integral for negative moments proves
\eqref{eq:ggvcritical-neg}.

\par\medskip\noindent\textbf{Limiting transfer operator.}
On the free slab replace the subcritical weight by
\[
 W_{*,t}=\exp\!\left\{-v\sum_{\sigma=\pm1}
     e^{2\sigma c}\mathcal M^\sigma_2(D_t)\right\},
 \qquad S_{*,t}f(x)=\mathbb E_x[W_{*,t}f(X_t)] .
\]
The weights $W_{\gamma,t}=e^{-uA_t(c)}$ converge in probability to
$W_{*,t}$ for each fixed $c$. The corresponding operators converge
strongly at every $t>0$. In fact conditional Jensen bounds the squared
norm of the difference applied to $f$ by
\[
 \int dc\,\mathbb E[|f(X_t)|^2|W_{\gamma,t}-W_{*,t}|^2]\to0
\]
by free stationarity and bounded convergence in probability.
Thus $S_{*,t}$ is a self-adjoint contraction semigroup. Strong continuity
at zero follows first in matrix elements against bounded functions
compactly supported in the initial zero mode, since $W_{*,t}\to1$
almost surely as $t\downarrow0$ by finiteness and zero boundary mass.
Then use density and contractivity.
By \eqref{eq:ggvcritical-neg}, the bound \eqref{eq:ggvzero-tail} holds
uniformly near criticality with the rescaled interactions. The argument
of Proposition~\ref{prop:ggvcontinuity} gives Hilbert--Schmidt convergence
at any fixed sufficiently large $t$. The limit kernel is strictly positive
almost everywhere, since the free density is positive and the conditional
expectation of the strictly positive weight is positive. For the free
density this follows also from the Mehler product since the log factors are
absolutely summable almost surely under the product reference law,
by the geometric decay of the mode correlations.

Consequently the top eigenvalue of $S_{*,t}$ is simple, with a normalized
positive eigenfunction $\psi_*$. The semigroup property gives the
eigenvalue $e^{-t\lambda_*}$ and the same eigenfunction at every time.
The ground energies converge to $\lambda_*$, and the ground states
converge to $\psi_*$ in all the exponentially weighted $L^p$ spaces
used in Proposition~\ref{prop:ggvcontinuity}, by the same smoothing and
interpolation proof. The stationary law on any finite slab is
\[
 e^{t\lambda_*}\psi_*(X_0)\psi_*(X_t) W_{*,t}\,dc\,d\mathbb P.
\]
Indeed the subcritical slab laws converge to this law in total variation
by $L^2$ convergence of the two endpoint factors and bounded convergence
of the weights. Consistency and stationarity pass to the limit.

\par\medskip\noindent\textbf{The vertex.}
Choose a smooth nonnegative $f$ supported in the slab interior with
$\int f\,ds\,d\theta=1$. For $0<|\alpha|<2$ put
$B_\alpha=e^{\alpha c}\int f\,dM_{|\alpha|}^{\operatorname{sgn}\alpha}$,
with the original, unscaled subcritical vertex chaos. The proof of
Proposition~\ref{prop:ggvenergy}, with $\gamma$ there replaced by
$|\alpha|$ only in the observable, gives
\[
 U_G(\alpha)=r^{\alpha^2/2}\langle B_\alpha\rangle_{1,u}.
\]
The circle approximation converges in this identity uniformly in the
interaction parameter near $2$, since the endpoint bounds are uniform
and the free observable depends only on $\alpha$. Each fixed circle
approximation has convergent expectation under the slab laws. Truncate
it and use total variation, then remove the truncation using H\"older
with the weighted ground-state bounds and the Gaussian exponential
moments at fixed cutoff. The same argument for the limiting law
identifies the result with its stationary vertex expectation.
The value at $\alpha=0$ is one. Strict positivity and finiteness follow
from those of the weighted integral and of the limiting slab density.
Finally $(2-\gamma)/(1-\beta^2)\to1$ gives the stated value of $\kappa$
from the mass--coupling convention.
\end{proof}

\clearpage
\markboth{References}{}
\phantomsection

\end{document}